\documentclass[11pt]{article}
\usepackage[a4paper,left=27mm,right=27mm,top=25mm,bottom=25mm]{geometry}
\ifdefined\UseLegacyTextSymbols\UseLegacyTextSymbols\fi
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,array,longtable,needspace,enumitem,xurl}
\usepackage[hidelinks]{hyperref}
\usepackage{etoolbox}
\newcommand{\FlohrChecksURL}{https://github.com/Doctorfm98/Flohr-in-Algebras-Type-A/blob/fea748ee852b2600b727399844f3c950222ee209/Flohr-certificates-v2.zip}
\newcommand{\FlohrChecksArchive}{%
  \href{\FlohrChecksURL}{\texttt{Flohr-certificates-v2.zip}}}
\allowdisplaybreaks
\hypersetup{bookmarksdepth=3,pdftitle={Flohr Algebras of type A III: Drinfeld centres and conformal extensions},pdfauthor={David E. Evans and Andrew Riesen}}
\makeatletter
\newcommand{\equationalias}[2]{\AtEndDocument{%
  \ifcsdef{r@#2}{\begingroup
    \csletcs{series@alias@value}{r@#2}%
    \immediate\write\@auxout{\string\newlabel{#1}{\unexpanded\expandafter{\series@alias@value}}}%
  \endgroup}{}}}
\makeatother
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\numberwithin{table}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}

\newcommand{\Rep}{\operatorname{Rep}}
\newcommand{\Irr}{\operatorname{Irr}}
\newcommand{\FPdim}{\operatorname{FPdim}}
\newcommand{\Dim}{\operatorname{Dim}}
\newcommand{\Cent}{\operatorname{Cent}}
\newcommand{\Stab}{\operatorname{Stab}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Hom}{\operatorname{Hom}}

\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\ch}{\operatorname{ch}}
\newcommand{\rib}{\mathrm{rib}}
\newcommand{\rev}{\mathrm{rev}}
\newcommand{\cR}{\mathcal R}
\newcommand{\cP}{\mathcal P}

\newcommand{\cF}{\mathcal F}

\newcommand{\tC}{\widetilde{\mathcal C}}
\newcommand{\one}{\mathbf 1}
\newcommand{\W}{\mathcal W}

\newcommand{\Tr}{\operatorname{Tr}}

\newcommand{\Fun}{\operatorname{Fun}}

\newcommand{\disc}{\operatorname{disc}}
\newcommand{\Ind}{\operatorname{Ind}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\e}{\operatorname e}
\newcommand{\ee}[1]{\exp(2\pi i #1)}
\newcommand{\loc}{\mathrm{loc}}
\newcommand{\Fib}{\mathrm{Fib}}

\setlist[enumerate]{itemsep=3pt,topsep=5pt,parsep=0pt}
\title{\LARGE Flohr Algebras of type $A$~III:\\[1pt]
       Drinfeld centres and conformal extensions}
\author{David E. Evans \and Andrew Riesen}
\date{16 December 2026}

\begin{document}
\maketitle
\begin{abstract}
Let $V_{N,k}$ be the Flohr algebra of type $A_{N-1}$, where $N\ge2$ and
$k\ge3$. We prove that $\Rep(V_{N,k})$ is a Drinfeld centre if and only if
$N$ is an odd square, independently of $k$. In Part~I we embedded
$V_{N,k}$ conformally in the lattice vertex algebra of
$L=\sqrt{k-2}\,A_{N-1}$ with a shifted conformal vector. In Part~II we
determined the tensor category of modules over this extension.
We use this description to reduce the existence of a Lagrangian algebra in $\Rep(V_{N,k})$ to that of an even unimodular overlattice of $L$. We determine the least Frobenius--Perron dimension of a fusion category whose centre contains $\Rep(V_{N,k})$ and construct conformal extensions and Weyl orbifolds. For $k=3$ the centralizer of the simple currents in $\Rep(V_{N,3})$ is a centre for every $N$. We determine which objects of this centralizer admit Lagrangian algebra structures for $N=3,4$ and obtain partial results for $N=5$.
\end{abstract}

\tableofcontents

\section{Introduction}\label{main:C1}
\label{paperVI:sec:introduction}
Let $\mathcal D$ be a fusion category. The right adjoint of the
forgetful functor $Z(\mathcal D)\to\mathcal D$ takes the unit to
a Lagrangian algebra in $Z(\mathcal D)$, that is, a connected \'etale algebra whose Frobenius--Perron dimension is $\FPdim\mathcal D$. Conversely, a modular tensor category with a
Lagrangian algebra is braided equivalent to the Drinfeld centre of
its category of right modules over that algebra. This raises two
questions. When does a modular tensor category admit a Lagrangian algebra? Which sums of its simple objects admit such a multiplication?

In Part~I \cite{PartI} we constructed vertex operator algebras $V_{N,k}$ and conformal embeddings
\[
 V_{N,k}\ \subset\ V_{\sqrt M Q},\qquad
 Q=A_{N-1},\quad M=k-2,\quad N\ge2,\quad k\ge3 .
\]
Here $Q$ is the root lattice in the sum-zero hyperplane of $\Z^N$. We call its $N$ coordinates slots and $M$ the mass. The lattice vertex algebra carries a shifted conformal vector. In Part~I we proved strong rationality of $V_{N,k}$ and determined its simple modules and modular data. This leaves both questions open for $\cR=\Rep(V_{N,k})$.

Restriction along the inclusion makes the lattice vertex algebra a commutative algebra object $A$ in $\cR$. In Part~II \cite{PartII} we determined the tensor
category of all right $A$-modules, which we call the lattice boundary. Those modules which come from modules for the lattice vertex algebra are called local. Their fusion and self-braidings give a finite quadratic group. Its Witt class decides the existence question. To construct individual multiplications we also need the associativity maps determined in Part~II.

For example, only $15$ of the $54$ simple $V_{3,4}$-modules occur
on restricting simple lattice modules. In Part~I traces with insertions from the principal $W$-algebra distinguished simples even when their ordinary characters agreed. Here we use the products of lattice summands to construct two intermediate extensions inside a $D_4$ lattice vertex algebra with shifted conformal vector. At mass one we study a different consequence of the inclusion. After separating the simple currents, we can decide in three and four slots which solutions of the modular equations for a Lagrangian algebra come from module categories.

\subsection{The two categories of modules over the lattice algebra}
Put $r=N-1$, $P=Q^*$, and let $\rho$ be the Weyl vector. We
normalize roots to have squared length two. The lattice algebra
has Hamiltonian $L_0^{\rm lat}-(\sqrt M\rho)(0)$. As a module for the principal $W$-algebra, $V_{N,k}$ is the sum of the simples $L(\lambda,\lambda)$ for dominant $\lambda\in Q$ by \eqref{eq:V}. In the embedding of Theorem~\ref{thm:cutinduction} the lowest vector of this summand has leading term $e^{-\sqrt M\lambda}$. With restriction denoted by a vertical bar, write
\[
 \cR=\Rep(V_{N,k}),\qquad A=V_{\sqrt M Q}|_{V_{N,k}},
 \qquad \mathcal B=\cR_A.
\]
By Corollary~\ref{cor:H2fromH1}, $A$ is connected \'etale. The lattice boundary $\mathcal B$ has tensor product $\otimes_A$ and unit $A$. Theorems~\ref{thm:marked-rational}
and~\ref{cont:h4:thm:recognition} give the semisimplicity and
the simple labels of $\cR$. A right action is local if double braiding with $A$ leaves the action map unchanged. The local simples are the lattice modules $U_g=V_{\sqrt M Q+g/\sqrt M}$ of charge $g\in G=P/MQ$. They form the pointed ribbon category $\cP_{M,r}=\mathcal B^{\loc}$. By Theorem~\ref{thm:actual-relative-centre},
\[
           Z(\mathcal B)\simeq_\rib
            \cR\boxtimes\cP_{M,r}^{\rev}.
\]
Here $\rev$ reverses the braiding and twist. On forgetting from the centre, $X\boxtimes U_g$ goes to $F_A(X)\otimes_A U_g$, where $F_A(X)=A\otimes X$ is the free right module. The braiding supplies the half-braiding of $F_A(X)$, and the inverse braiding supplies that of $U_g$. We call the functor $U_g\mapsto\one\boxtimes U_g$ under this equivalence the central lift of the local modules. The centralizer of its image in $Z(\mathcal B)$ is the first factor.
Monodromy with the simple currents of Theorem~\ref{thm:KL} grades $\mathcal B$ by $P/Q$ (Section~\ref{detail:paired-fundamental-grading}), with $\deg U_g=g+Q$. We write $\mathcal B^0$ for the neutral component, denoted $\mathcal B_0$ in Part~II. Its intersection with $\mathcal B^{\loc}$ consists of sums of $U_g$ with $g\in T=Q/MQ$.

Write $\e(x)=\exp(2\pi i x)$. On a charge $g\in G$ the
self-braiding, pivotal dimension and twist are, by Proposition~\ref{prop:PMQ},
\[
 q_M(g)=\e((g,g)/(2M)),\qquad
 d_\rho(g)=\e(-(\rho,g)),\qquad
 \theta_g=d_\rho(g)q_M(g).
\]
Since $2\rho\in Q$, the sign $d_\rho(g)$ also equals
$\epsilon(g)=\e((\rho,g))$. The self-braiding determines the
quadratic form. The sign enters when one asks that a condensation
preserve the ribbon structure. For characters the diagonal matrix
is $T_{\rm ch}=\e(-c/24)\theta$, where $c$ is the central charge.

\subsection{The centre problem}
The centre equivalence identifies the Witt class of $\cR$ with that
of $(G,q_M)$. Indeed the product with the reverse pointed factor is a centre. A Lagrangian subgroup $J$ has $q_M|_J=1$ and $J=J^\perp$, where orthogonality refers to the polarization of $q_M$. Its inverse image under $(\sqrt M Q)^*\to G$ is an even unimodular overlattice of $\sqrt M Q$, and every such overlattice arises this way.
The rank and determinant force $N$ to be an odd square. Conversely,
when $N$ is an odd square the rational quadratic space of the root
lattice is a sum of squares in dimension divisible by eight.
Multiplication by a quaternion of norm $M$ on each block of four
coordinates removes the dependence on $M$. We obtain an even
unimodular overlattice and hence a centre presentation
(Theorems~\ref{thm:witt} and~\ref{thm:optimal-enriched-centre}).

More generally, choose an isotropic subgroup $J\subset G$ with
$d_\rho|_J=1$ that is maximal among all isotropic subgroups of $G$,
not just those on which $d_\rho$ is trivial. Such a choice always exists.
Put $U=J^\perp/J$. The least
value of $\FPdim\mathcal D$ for a fully faithful braided functor
$\cR\longrightarrow Z(\mathcal D)$ is
\[
                     \sqrt{|U|\FPdim\cR}.
\]
Restricting the vertex algebra of the overlattice for $J$ gives an algebra $A_J$ in $\cR$. Its category of right modules attains the bound. For any such embedding the centralizer of $\cR$ in $Z(\mathcal D)$ has the reverse pointed category on $U$ as its completely anisotropic Witt representative.

A different question is whether a pointed factor of $\cR$ can be
removed so that its centralizer is a centre. The simple currents $M_a$ of Theorem~\ref{thm:KL} are indexed by $a\in P/Q\cong\Z/N$. We identify their group with $H=MP/MQ\subset G$ by $a\mapsto -M\omega_a+MQ$, where $\omega_a$ is the $a$th fundamental weight for $1\le a<N$ and $\omega_0=0$. Only the orthogonal complement in $G$ of the subgroup giving the factor has to admit a Lagrangian subgroup. The answer can depend on $M$. For example, in three slots the
whole category is never a centre, whereas at mass one the
centralizer of the currents is a centre. Theorem~\ref{thm:condensed-boundary-classification}
gives the criterion in every rank. For the fusion rules we decompose induced objects according to the stabilizers for tensoring by the condensed charges (Corollary~\ref{cor:condensed-boundary-fusion}).
The lattice and current extensions in Section~\ref{main:C4}
use the shifted conformal vector. For the Weyl orbifolds we
specify the change to the standard conformal vector.

\subsection{Individual full centres}
Let $\mathcal J$ be the subcategory generated by the $M_a$ and $\mathcal K=\mathcal J'$ its M\"uger centralizer in $\cR$. At $M=1$ Theorem~\ref{thm:k3} gives
\[
 \cR\simeq_\rib\cP_{1,r}\boxtimes\mathcal K,\qquad
             \mathcal K\simeq_\rib Z(\cF^-_r).
\]
Here $\cF^-_r\simeq\mathcal B^0$ is the Yang--Lee realization of the type-$A_r$ Fibonacci--Hecke category of He and Liu \cite{HL}. It is generated by the simple objects $Y_i$ attached to the simple roots, with $Y_i^2=\one\oplus Y_i$ and $\dim Y_i=(1-\sqrt5)/2$. He and Liu proved simplicity of
the centres in connected ADE type of rank at least two and
asked for their ranks and modular data \cite[\S6]{HLC}.
Theorems~\ref{thm:k3} and~\ref{thm:centre-fourier} identify the
type-$A$ centres and their modular matrices. We use both the
Yang--Lee and the Galois conjugate Fibonacci realization.

By a boundary condition for $\cF^-_r$ we mean an indecomposable
semisimple module category. Its full centre is a Lagrangian algebra in
$\mathcal K$. Write $z_X$ for the multiplicity of $X\in\Irr\mathcal K$ in this algebra. With $S$ the modular matrix of $\mathcal K$ normalized by the positive square root of its global dimension and $\theta$ its diagonal twist matrix, we have
\[
                  z_{\one}=1,\qquad Sz=z,\qquad\theta z=z .
\]
Part~I groups labels by the cycles of permutations in $S_N$ (Definition~\ref{def:labels}). In these coordinates $S$ acts by finite Fourier transformation. Imposing also the twist condition
leaves $1,3,9,53$ nonnegative integral solutions for $N=2,3,4,5$,
respectively (Theorem~\ref{sl:counts}).

At mass one $A$ lies in $\mathcal K$ and is the full centre of the regular $\cF^-_r$-module category. Write $z_0$ for its vector. When $z$ comes
from a module category $\mathcal M$, let $(\cF^-_r)^*_{\mathcal M}$ be its category of module endofunctors. The scalar products
\[
 \langle z,z_0\rangle=\rank\mathcal M,\qquad
 \langle z,z\rangle=\rank\bigl((\cF^-_r)^*_{\mathcal M}\bigr)
\]
give the rank of the module category and that of its Morita
dual, respectively (Proposition~\ref{prop:lagrangian}). In four slots the first rank distinguishes
all nine vectors. Seven are realized. In rank eighteen the actions of the $Y_i$ would induce a transitive action of $S_4$ on the eighteen simples, contrary to the orbit size formula.
In rank six the action matrices exist, but the two ways of
associating a mixed product give different values for one matrix
entry. In three slots all three vectors occur
(Theorems~\ref{thm:N3-full-centres} and~\ref{thm:N4-full-centres}).

For the inclusion of the first two simple roots in a chain of three, and more generally of the first $r-1$ roots in a chain of $r$, induction and restriction of module categories are adjoint for the scalar product of full-centre vectors. Inducing the seven four-slot examples gives
seven of the fifty-three five-slot vectors. Restriction excludes
twenty-seven and leaves nineteen undecided
(Theorem~\ref{thm:five-restriction}). These counts concern
underlying objects. Two multiplications on the same object need
not be isomorphic.

\subsection{Simple currents and the Witt class}
We also use $n$ for $N$, and $\mathcal C$ for $\cR$. As in
Part~II, $t>1$ is determined by $t+t^{-1}=M+2$ and
$P_n(t)=P_{S_n}(t)=\sum_{w\in S_n}t^{\ell(w)}$, with $\ell$
the Coxeter length. The braiding of the currents detects exactly
the primes at which their category fails to split off. Put
$d=\gcd(M,N)$ and $S=\ker(M\colon\Z/N\to\Z/N)$. In this calculation $S$ denotes a subgroup, while $S_{00}$ will always refer to a modular matrix entry.

\Needspace{8\baselineskip}
\begin{proposition}\label{prop:pointed}
Let $V=V_{N,k}$ be the regular VOA of
Theorem~\ref{thm:marked-rational}.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item If $d=1$, then $\mathcal J$ is non-degenerate and
$\cR\simeq_\rib\mathcal J\boxtimes\mathcal K$.
More generally the subcategory on the elements of $\mathbb Z/N$
of order prime to $M$ is non-degenerate and splits off.
\item In general $\mathcal J\cap\mathcal K=\mathcal S$ is the
symmetric pointed category on $S$,
$\mathcal J\vee\mathcal K=\mathcal S'$, and $\cR$ is faithfully
graded by $\widehat S\cong\mathbb Z/d$, with neutral component
$\mathcal S'$.
\item Write $N=dN_0$, $M=dM_0$. The dimension character is trivial
on $S$. Thus for $s=jN_0$ both the self-braiding and the physical
twist of $M_s$ are
$(-1)^{M_0N_0j(d-j)(N+1)}$.
The category $\mathcal S$ is Tannakian unless $d$ is even and
$M_0N_0$ is odd, when it is super-Tannakian.
\item In the Tannakian case
$W_{N,k}=\bigoplus_{s\in S}M_s$ is a strongly rational
simple-current extension of $V_{N,k}$ of CFT type.
The category $\cR$ is the $\mathbb Z/d$-equivariantization of a
$\mathbb Z/d$-crossed braided extension of $\Rep(W_{N,k})$.
Write $\overline{\mathcal J},\overline{\mathcal K}$ for the respective images of $\mathcal J,\mathcal K$ under de-equivariantization by $\mathcal S$. The de-equivariantization of $\mathcal S'$ is
$\overline{\mathcal J}\boxtimes\overline{\mathcal K}$, where
$\overline{\mathcal J}$ is the non-degenerate pointed category on
$(\mathbb Z/N)/S$ and
\[
 \FPdim\overline{\mathcal K}
     =\frac{\FPdim\cR}{Nd}
     =\frac{M^{N-1}P_{S_N}(t)^2}{d}.
\]
\end{enumerate}
\end{proposition}
\begin{proof}
By Theorem~\ref{thm:KL} the monodromy of $M_a$ with $M_b$ is $e^{-2\pi iMab/N}$.
Its radical is $S$, and it is non-degenerate on the prime-to-$M$
part. M\"uger's decomposition proves (1). For (2),
$\mathcal J\cap\mathcal K=\mathcal S$ and
\[
 \FPdim(\mathcal J\vee\mathcal K)
   =\frac{N(\FPdim\cR/N)}d=\FPdim\mathcal S'.
\]
The containment in $\mathcal S'$ is immediate, so equality follows.
Monodromy with $\mathcal S$ gives the stated faithful grading by
non-degeneracy of $\cR$.

For (3), the current dimensions, equivalently the lattice
dimension character of Proposition~\ref{prop:PMQ}, are
\[
 d_a=d_\rho(M\omega_a)=(-1)^{Ma(N-a)}.
\]
For $s=jN_0$ the exponent is $dM_0N_0^2j(d-j)$.
Either $d$ or $j(d-j)$ is even. Thus $d_s=1$ on the radical
and $\theta_s=d_s q(s)=q(s)$ with $q(s)=q_M(-M\omega_s)$. For the lowest conformal weight, \eqref{eq:ha} gives
$h_s=M_0N_0j(d-j)(N+1)/2$. The sign $\exp(2\pi i h_s)$
is identically one unless $d$ is even and $M_0N_0$ is odd.
In this last case it is $(-1)^j$, so the symmetric category
has the indicated nontrivial parity.

In the Tannakian case the regular algebra of $\mathcal S$ is connected \'etale and
has trivial twist. Its object is $\bigoplus_{s\in S}M_s$, so the
extension correspondence gives $W_{N,k}$ \cite{HKL}.
The nonvacuum summands have positive lowest weight by
\eqref{eq:ha}, hence the extension is of CFT type. It is simple
since every current multiplies isomorphically with its inverse
onto the vacuum summand. Its categorical dimension over $V_{N,k}$
is $d$ by (3). Strong rationality now follows from
\cite[Theorem~1.2(1)]{McRae}.
De-equivariantizing $\cR$ by $\mathcal S$ gives the crossed category, from which equivariantization recovers $\cR$ \cite[\S4.4]{DGNO}. The neutral component of the crossed category is
the local-module category $\Rep(W_{N,k})$, namely the
de-equivariantization of $\mathcal S'$, of dimension
$\FPdim\cR/d^2$. The image of $\mathcal J$ has order $N/d$ and
is non-degenerate because $S$ was its radical. Splitting it off
leaves dimension
$\FPdim\cR/(d^2(N/d))=\FPdim\cR/(Nd)$.
Equation~\eqref{eq:FPdim} gives the final formula.
\end{proof}

For $N=3$ and $3\mid M$ the two nonidentity simple currents are bosons of weight $4M/3$, and $W_{3,k}=V\oplus M_1\oplus M_2$ embeds in the lattice vertex algebra of $\sqrt MP$.  For general $N$ in the exceptional parity of (3), the reduction by $\mathcal S$ is fermionic.

Put $L=\sqrt M Q$. We write $\Dim$ for the spherical global dimension and $\tau^+$ for the sum of the squared categorical dimensions of the simples weighted by their twists. Here $S$ acts on characters.

\begin{theorem}[Witt class and vacuum sign]\label{thm:witt}
Use the canonical marked lattice algebra of Corollary~\ref{cor:H2fromH1}.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $[\cR]=[\cP_{M,r}]$ in the Witt group, and $\tau^+(\cR)/\sqrt{\Dim\cR}=e^{\pi ir/4-\pi iM(\rho,\rho)}$.
\item The central charge $c=r-12M(\rho,\rho)$ is compatible with this Gauss sum for every $(M,r)$, and the vacuum entry of the modular $S$-matrix of characters satisfies
\[
 S_{00}^{-1}=(-1)^{M\binom{N+1}{3}}\sqrt{\Dim\cR};
\]
thus $S_{00}<0$ exactly when $M$ is odd and $N\equiv2\pmod4$.
\item As a braided category, $\cR$ is equivalent to a Drinfeld centre if and only if $\sqrt MA_r$ has an even unimodular overlattice.  This holds if and only if $N$ is an odd square, for every positive integral $M$.
\end{enumerate}
\end{theorem}

\begin{proof}
First take Witt classes in the ribbon equivalence of Theorem~\ref{thm:actual-relative-centre}.
The product $\cR\boxtimes\cP_{M,r}^{\rev}$ has trivial class
and Gauss sum $\Dim\cR_A>0$. Thus $\tau^+(\cR)$ has the phase
of \eqref{eq:gauss}. With $D=S_{00}^{-1}$ the character
relation $(ST_{\rm ch})^3=S^2$ gives
\[
  \tau^+(\cR)=D\e(c/8),\qquad
  D=\sqrt{\Dim\cR}\,\e(M(\rho,\rho)).
\]
Now $2(\rho,\rho)=\binom{N+1}{3}$, which gives the sign in (2).

For (3) we use the characterization of Drinfeld centres by
Witt triviality \cite{DMNO}. In the pointed category this asks
for a Lagrangian subgroup of the discriminant form. Under the
correspondence between isotropic subgroups and even overlattices
\cite[Proposition~1.4.1]{Nikulin}, the discriminant group of the overlattice for $J$
is $J^\perp/J$. Thus $J$ is Lagrangian precisely when the
overlattice is unimodular.

\emph{Necessity.} An even unimodular positive definite lattice has rank divisible by $8$, so $8\mid r$. The existence of a unimodular overlattice implies that the discriminant order $|L^*/L|=NM^r$ is a square; hence $N$ is a square, odd since $N=r+1\equiv1\pmod8$.

\emph{Sufficiency.} Suppose $N=s^2$ with $s$ odd. We first
place an even unimodular lattice in the rational quadratic space
of $L=\sqrt M A_r$. It need not yet contain $L$.

In $\Q^N$ the vector $u=(1,\ldots,1)$ has the same norm as
$se_1$. Reflection in $u-se_1$ takes $u$ to $se_1$, identifying
$A_r\otimes\Q$ with the standard sum of $r$ squares. Since
$8\mid r$, we may group the coordinates in fours. By Lagrange's
four-square theorem there is a rational quaternion of norm $M$
\cite[Theorem~6.6]{ConradDescent}. Its norm is multiplicative by \cite[(2.3)]{ConradQuaternion}. Multiplication by it on each block
identifies $r\langle M\rangle$ with $r\langle1\rangle$.
The latter space contains $E_8^{\perp r/8}$, using the index-two
even overlattice of $D_8$ in $\Q^8$.

Let $E$ be this even unimodular lattice in $L\otimes\Q$, and put
\[
 L_+=L+(E\cap L^*).
\]
For $x\in L$ and $y\in E\cap L^*$, the cross pairing $(x,y)$ is integral and both $(x,x)$ and $(y,y)$ are even, so $L_+$ is even. Duality of sums and intersections gives
\[
 L_+^*=L^*\cap(E+L)=L+(E\cap L^*)=L_+.
\]
The middle equality follows from $L\subseteq L^*$. This gives
the required even unimodular overlattice for every mass.
For odd $N$ we have $\rho\in Q$, so the dimension character is
trivial. The resulting centre presentation preserves the twist,
as we show in Section~\ref{centre:whole}.
\end{proof}

For $N=2$ and $M$ odd the formula gives $S_{00}<0$, agreeing for $M\ge3$ with the semion sign in \cite[(8.22)]{ERodd}. For $N=3$ it gives $S_{00}>0$, as in the tables of Section~\ref{sec:N3}.

%==========================================================

\subsection{Pointed completions of the current group}\label{sec:completion-problems}
The monodromy of the currents may have a radical even though
the lattice discriminant form is nondegenerate. How large a
quadratic group is needed to contain the currents? We first
allow an arbitrary ambient group and then require it to be a
subgroup of $G$. Identify the current group $H=\Z/N$ with
$MP/MQ$. For $J_a=M_a$ the self-braiding, pivotal dimension
and twist are
\[
 q_H(a)=e^{\pi iMa(N-a)/N},\qquad
 \varepsilon_H(a)=(-1)^{M(N-1)a},\qquad
 \theta_a=q_H(a)\varepsilon_H(a).
\]
The radical of the polarization has order $d$.
\begin{proposition}[Minimal nondegenerate pointed completion]\label{prop:minimal-completion}
There exists a nondegenerate finite quadratic group $B$ containing this marked $H$, with an extension of its pivotal character, of order $Nd$. No smaller such group exists.
\end{proposition}
\begin{proof}
In any such $B$ put $O=H^\perp$. Then $|O|=|B|/N$ and
$|H\cap O|=d$, so $|B|\ge Nd$. To attain the bound, consider a
cyclic primary factor of order $p^a$ with radical of order $p^b$.

If $b<a$, the quadratic value of a generator is
$\exp(\pi i v/p^{a-b})$, with $p\nmid v$ and $v$ even for odd $p$.
Send the generator to $p^b$ in the cyclic group of order $p^{a+b}$
with form $y\mapsto\exp(\pi i v y^2/p^{a+b})$. The restriction
is the required form and the polarization is nondegenerate.
If $b=a$, the original form is a sign character. For this cyclic
factor $C$ take $C\oplus\widehat C$ with form
$(x,\eta)\mapsto q_H(x)\eta(x)$.

The product has order $Nd$. The pivotal character can be nontrivial
only on the two-primary factor when $M$ is odd. Then $b=0$, so it
extends unchanged. At the minimum $O=H\cap H^\perp$.
\end{proof}
Given any such completion $B$, let $\mathcal P_B$ be its pointed ribbon category, $b$ its monodromy pairing and $O=H^\perp$ in $B$. We can replace the currents in $\cR$ by the reverse copy of $O$ and recover $\cR$ by the opposite operation. Write $\bar a$ for $a$ in $\mathcal P_B^{\rev}$. The current and its reverse have cancelling self-braidings and twists. Form the graph algebra and its category of local modules
\[
 A_H=\bigoplus_{a\in H}J_a\boxtimes\bar a,
 \qquad \mathcal E_B=(\cR\boxtimes\mathcal P_B^{\rev})_{A_H}^{0}.
\]
For $n\in O$, the free $A_H$-module $\widehat n=\operatorname{Ind}_{A_H}(\one\boxtimes\bar n)$ is local by orthogonality. These modules mark the reverse copy of $O$ in $\mathcal E_B$. In the next two displays condensation means passing to local modules over the indicated algebra. The inverse condensation is
\begin{equation}\label{eq:inverse-completion}
 \cR\simeq_\rib(\mathcal E_B\boxtimes\mathcal P_B)^0_{\oplus_{n\in O}\widehat n\boxtimes n}.
\end{equation}
In $\cR\boxtimes\mathcal P_B^{\rev}\boxtimes\mathcal P_B$ the $H$-graph on the first two factors and the $O$-diagonal on the last two centralize one another because $b(H,O)=1$. Condensing the $O$-diagonal first yields the pointed group
\[
 \{(y,z)\in B^2:z-y\in H\}/\{(n,n):n\in O\}.
\]
The classes of $(y,y)$ form a symmetric pointed category with
trivial twist and dimension character, indexed by
$B/O=\widehat H$ via $y\mapsto b(y,-)|_H$.
A simple $X\in\cR$ with current monodromy character $\chi_X\in\widehat H$ pairs with the
diagonal class $\chi_X$. This assignment is tensorial since
monodromy characters multiply and we may choose a symmetric
tensor identification of the diagonal subcategory with
$\operatorname{Vec}_{\widehat H}$. Induction for the image of the $H$-graph is fully faithful
on these pairs. Indeed every nonidentity graph summand changes
$z-y$ by a nonzero element of $H$. Conversely every local orbit
has a unique representative with $z-y=0$, and locality then gives
exactly the prescribed character. Thus induction is essentially
surjective and preserves braiding and twist.

In the condensation defining $\mathcal E_B$, each simple $X\in\cR$ has $|O|$ compatible partners $y\in B$, given by $b(y,-)|_H=\chi_X$, since $B\to\widehat H$
is onto. Translation in the pointed coordinate makes the graph
action free, with orbit size $N$. Induction preserves the
Frobenius--Perron dimension of a representative. Hence
\[
 \frac{\rk\mathcal E_B}{\rk\cR}
 =\frac{\FPdim\mathcal E_B}{\FPdim\cR}=\frac{|O|}{N}.
\]
For example at $(N,M)=(6,2)$ the radical charge $3$ is fermionic.
Its twist cancels against that of its reverse in the graph.

There is also a distinct internal completion problem in the fixed lattice discriminant group. Put $G=P/MQ$, $H=MP/MQ$, $M_N=\prod_{p\mid N}p^{v_p(M)}$ and $s=M/M_N$. The following calculation also applies when $H$ has a radical.
\begin{proposition}[Smallest internal pointed completion]\label{prop:internal-completion}
The cyclic subgroup $B_{\rm in}=\langle s\omega_1\rangle\subset G$ is nondegenerate, contains $H$, and has the least possible order $NM_N$ of any nondegenerate subgroup of $G$ containing $H$. There is an orthogonal ribbon decomposition $G=B_{\rm in}\perp T_{\rm res}$ with
\[
 T_{\rm res}=\{x\in Q/MQ:x_1\equiv0\pmod{M_N}\}.
\]
The residual factor has trivial pivotal character. For the graph local-module categories just constructed,
\[
 \mathcal E_G\simeq_\rib
 \mathcal E_{B_{\rm in}}\boxtimes\mathcal P_{T_{\rm res}}^{\rev}.
\]

\end{proposition}
\begin{proof}
The order of $\omega_1$ in $P/MQ$ is $NM$ and the self-pairing of $s\omega_1$ is $e^{2\pi i s(N-1)/(NM_N)}$, primitive of order $NM_N$. Its $M_N$-multiple generates $H$. Orthogonality to $H$ forces membership in $Q/MQ$; pairing with $s\omega_1$ then gives $M_N\mid(x,\omega_1)=x_1$. The pivotal character on $Q/MQ$ is trivial. For minimality, fix $p^a\Vert N$ and $p^e\Vert M$, allowing $e=0$. A generator of $H_p$ is $p^ez$ for $z\in G_p$ of order $p^{a+e}$. Nondegeneracy of any competing subgroup containing $H_p$ provides a pairing of this generator of order $p^a$; the pairing of $z$ with the same element must have order $p^{a+e}$. Thus that subgroup has order divisible by $p^{a+e}$. Multiplication of the primary lower bounds gives $NM_N$. Finally the graph algebra for $H$ lies entirely in the $B_{\rm in}$ factor, so taking local modules preserves the displayed residual factor.
\end{proof}
The internal order can exceed the external minimum $N\gcd(N,M)$, as at $(N,k)=(2,6)$, where the orders are eight and four. For $(N,k)=(4,4)$ the internal cyclic group has order eight, generator of self-braiding $e^{2\pi i3/16}$ and categorical dimension $-1$. Its residual group has three nonzero elements with quadratic value $-1$ (the three-fermion form). For a spherical centre presentation one must also check the dimension character on the subgroup to be condensed, as in Section~\ref{centre:optimal}.

A pointed completion contains $H$. A pointed factor of the
representation category comes from a nondegenerate subgroup of $H$. Let $H_0$ be the subgroup of order
the largest divisor $h$ of $N$ prime to $M$, and put
$W_0=H_0^\perp\subset G$. By Corollary~\ref{cont:lb:lb:invertibles}
the currents exhaust the invertibles of $\cR$. The Witt class
of the centralizer of $H_0$ is therefore represented by $W_0$.
It vanishes precisely when $W_0$ is metabolic, that is, admits
a Lagrangian subgroup. The primary calculation in
Section~\ref{detail:residual-discriminant} gives the following criteria.
\begin{itemize}
\item For odd $N$, put $b$ equal to the square-free part of $N$ and $D=(-1)^{(N-1)/2}b$. The condition is $\gcd(M,b)=1$ and $(D/p)=1$ (Kronecker symbol) at every prime occurring to odd valuation in $M$.
\item For $4\mid N$, require $M$ odd and $MN/h$ a square.
\item For $N\equiv2\pmod4$, require these same conditions and that $M$ be a sum of two squares.
\end{itemize}
Section~\ref{main:C3} gives the boundary fusion rules after condensation. Their calculation uses both the condensed subgroup and the $2$-cochain specifying multiplication on its algebra.
Proposition~\ref{prop:minimal-completion} minimizes the order of
a pointed completion of $H$. To minimize the dimension of a
fusion category whose centre contains the whole of $\cR$, we
instead take a maximal isotropic subgroup $J\subset G$ with
trivial pivotal character. Write $\mathcal P_U$ for the pointed ribbon category of the quotient $U=J^\perp/J$ with its induced form and sign. The charged overlattice algebra $A_J$ gives
\[
 \cR\simeq_\rib\Cent_{Z(\cR_{A_J})}(\mathcal P_U^{\rev}).
\]
By Theorem~\ref{thm:optimal-enriched-centre} the bound
\[
 \FPdim(\mathcal D)\geq\sqrt{|U|\FPdim(\cR)}
\]
for all such $\mathcal D$ is attained by $\cR_{A_J}$.

\subsubsection{The factor of order prime to the mass}
The splitting of the current category is already visible on
the boundary. Indeed, the charges of order prime to $M$ map
injectively to the grading group. They separate the corresponding
homogeneous components without any choice of representatives.
We use the same letters for orthogonal summands of $G$ and their pointed ribbon categories. On a braided factor $\iota_+$ and $\iota_-$ denote the lifts to its centre given by the braiding and inverse braiding. Write $R_M(A_r)$ for the based ring of the neutral boundary (Theorem~\ref{thm:RM} and Corollary~\ref{cont:actualR2}).
\begin{theorem}[Factorization prime to $M$]\label{thm:primetoM}
Write $N=h'h''$ with $h'$ the largest divisor of $N$ prime to $M$, $P/MQ=A'\oplus A''$ with $|A'|=h'$, and $\cP_{M,r}\simeq A'\boxtimes A''$ accordingly.  Let $\tC=\tC_{M,r}$ denote the model of $\mathcal B$ in
Corollary~\ref{cont:uniform:fc:h3} with charge lift
$\iota:\cP_{M,r}^{\rev}\to Z(\tC)$, and put
$\tC''=\bigoplus_{g\in T''}\tC_g$, with $T''$ the $h''$-torsion of $P/Q$.  Then
\[
 \tC_{M,r}\simeq_{\rm piv}A'\boxtimes\tC'',\qquad\Cent_{Z(\tC_{M,r})}(\cP^\rev_{M,r})\simeq_\rib A'\boxtimes\Cent_{Z(\tC'')}\bigl((A'')^\rev\bigr).
\]
Conversely, if $\gcd(M,N)=1$, let $\mathcal D$ be a spherical categorification of $R_M(A_r)$ with a braided charge lift $\iota_0:(Q/MQ,q_M)^\rev\to Z(\mathcal D)$. Adjoining the missing charge sectors by the balanced product of Corollary~\ref{cont:uniform:fc:h3} gives $A'\boxtimes\mathcal D$ with lift $\iota_-\boxtimes\iota_0$. Identifying this completion with the lattice boundary uses the specified simple-root categories, pivotal marking and coherent comparison of that corollary.
\end{theorem}

\begin{proof}
\emph{Tensor factorization.}  $A'\cap Q/MQ=0$, so $\deg\colon A'\to P/Q$ is injective with image the $h'$-torsion $T'$.  Restricting $\iota$ makes $A'$ central, and the action functor gives a tensor functor $m\colon A'\boxtimes\tC''\to\tC$, $a\boxtimes Y\mapsto a\otimes Y$.  For $a\ne b$ and simple $Y,Z\in\tC''$, $\Hom(aY,bZ)=\Hom(Y,a^{-1}bZ)=0$ since the degrees differ in $T'$, and every simple $X$ of degree $g'+g''$ is $a\otimes(a^{-1}X)$ with $\deg a=g'$; so $m$ is an equivalence.  The universal grading of $\tC_0$ is trivial by Corollary~\ref{h3:pivot:cor:physical-completion}, so pivotal structures on $A'\boxtimes\tC''$ form a torsor over characters of $A'\times T''$, and the pulled-back pivotal structure is a product.

\emph{The central lift.}  $Z(\tC)\simeq Z(A')\boxtimes Z(\tC'')$.  For $a\in A'$ write $\iota(a)=(a,\gamma)\boxtimes(\one,\beta)$; here $\beta$ is a character of the grading group $T''$, so $\beta^{h''}=1$. Since $a^{h'}=1$ also gives $\beta^{h'}=1$, we get $\beta=1$.  For $x\in A''$ write $\iota(x)=(\one,\chi)\boxtimes(x,\beta')$; $\chi$ has order prime to $h'$, so $\chi=1$.  For $b\in A'$ we have $\iota(b)=\iota_-(b)\otimes(\one,\chi_b)$ with $\chi_b(b)=1$ by comparing self-braidings; so $(b,b')\mapsto\chi_b(b')$ is alternating on a cyclic group, hence trivial, and the centralizer of $\iota_-(A')$ in $Z(A')$ is $\iota_+(A')\simeq A'$, with pivotal structure $d_\rho$.  The converse is the same computation.
\end{proof}

\Needspace{9\baselineskip}
\section{The neutral sector and minimal centre presentations}\label{main:C2}
A current of class $a\in P/Q$ occurs in the restriction of just
one lattice module, of charge $-Ma\in P/MQ$. These charges are
exactly the annihilator of $Q/MQ$ under the lattice pairing.
What remains of the centre equivalence if we restrict the
boundary to degree zero?

The centralizer of the currents is recovered by centralizing the
lift of $Q/MQ$ in the centre of the neutral boundary. This remains
true when the pairing on $Q/MQ$ is degenerate. The reason is that
each root charge acts simultaneously on the lattice coordinate by translation and on the neutral centre by tensoring with its lift. Translation is free. This identifies the neutral objects and their twists and allows us to reconstruct $\cR$.
A different reduction, by an isotropic subgroup of the lattice
charges, gives a boundary of least possible dimension.

\subsection{The neutral centre and the tube algebra}\label{paperVI:sec:neutral-centres}
\subsubsection{The two centralizers}
The grading involves two pairings. The pairing on the lattice
discriminant group is perfect. Its restriction to the root
charges has radical $T\cap T^\perp$, of order $\gcd(n,M)$.
We identify each root charge in the lattice category with its lift in the neutral centre. Orthogonal complements will be taken in the full discriminant group.
\begingroup
\providecommand{\Tube}{\operatorname{Tube}}

Put $D=V_{n,M+2}$ and $r=n-1$. In this subsection $L$ denotes the algebra $A$ obtained by restriction of the marked lattice extension. Write
\[
 \mathcal C=\operatorname{Rep}D,\quad
 \mathcal B=\mathcal C_L,\quad
 \mathcal B_0=\mathcal B^{\rm neutral},\quad
 G=P/MQ,\quad T=Q/MQ.
\]
Let $\mathcal P$ be the shifted lattice pointed ribbon category
on $G$, let $\mathcal T\subset\mathcal P$ be its subcategory
on $T$, and let $J:\mathcal T^{\rm rev}\to Z(\mathcal B_0)$
send $a$ to $U_a$ with the half-braiding of the reverse lattice lift restricted to $\mathcal B_0$. By the balanced
completion of Theorem~\ref{h3:pivot:thm:actual-balanced}
and the centre equivalence of Theorem~\ref{thm:relcentre},
\begin{equation}
 \mathcal B\simeq\mathcal P^{\rm rev}
       \boxtimes_{\mathcal T^{\rm rev}}\mathcal B_0,
 \qquad
 \mathcal C\simeq
       (\mathcal P\boxtimes Z(\mathcal B_0))^0_{A_T},
 \qquad
 A_T=\bigoplus_{a\in T}a^*\boxtimes J(a).
\label{cont:tt:tt:center}
\end{equation}
In the balanced product the two actions of a neutral charge are identified by the tensor constraint. Both equivalences preserve the charge labels and their central lifts.

In \eqref{cont:tt:tt:center} the superscript $0$ on the right
denotes local modules. The degree-zero subcategory of the
boundary is written $\mathcal B_0=\mathcal B^0$.

\paragraph*{Diagonal cancellation.}
Let $\mathcal J\subset\mathcal C$ be the simple-current
subcategory on $P/Q$. The image of $P/Q$ in $G$ is
$T^\perp=MP/MQ$. Under \eqref{cont:tt:tt:center}, $\mathcal J$ is the
free image of $T^\perp\boxtimes\mathbf1$.
This marking follows from the current-to-lattice
induction: the current at $\lambda+Q$ induces the local lattice
invertible at $-M\lambda$ in the common orientation. Changing
the orientation replaces all these labels by their inverses
and leaves the subgroup unchanged. The specified full central
completion fixes the lift. Equivalently, a difference between
two such lifts would be a grading character trivial on all
local invertibles; those invertibles represent every full
boundary grade, so that character is trivial.

\begin{theorem}[The neutral relative centre]\label{cont:tt:tt:cancellation}
There is a marked ribbon equivalence
\begin{equation}
 \Cent_{\mathcal C}(\mathcal J)
 \simeq
 \Cent_{Z(\mathcal B_0)}(J(\mathcal T^{\rm rev})).
\label{cont:tt:tt:neutral}
\end{equation}
It is valid even when $\gcd(n,M)>1$ and $\mathcal T$ is
degenerate. No orthogonal direct-product splitting is used.
\end{theorem}
\begin{proof}
Set $\mathcal E=Z(\mathcal B_0)$ and let $F$ denote free
induction for $A_T$ in $\mathcal P\boxtimes\mathcal E$.
For a local $A_T$-module, denoted here by $N$, the underlying object in $\mathcal P\boxtimes\mathcal E$ has the decomposition
\[
 N=\bigoplus_{p\in G}p\boxtimes N_p.
\]
For $k\in T^\perp$ the object $k\boxtimes\mathbf1$ centralizes $A_T$. Hence $F(k\boxtimes\mathbf1)$ is local and its monodromy on the $p$-summand is the scalar $b_{\mathcal P}(k,p)$, where $b_{\mathcal P}$ polarizes $q_M$. Hence $N$ centralizes all
such free objects exactly when every nonzero $N_p$ has
\[
 p\in(T^\perp)^\perp=T.
\]
Only the nondegeneracy of $\mathcal P$ enters the last equality.
Thus the left side of \eqref{cont:tt:tt:neutral} is the
local-module category supported in $\mathcal T\boxtimes\mathcal E$.

For $Y\in\Cent_{\mathcal E}(J(\mathcal T^{\rm rev}))$,
the object $\mathbf1\boxtimes Y$ centralizes $A_T$, so
$F(\mathbf1\boxtimes Y)$ is local. Free adjunction gives
\begin{align*}
 \Hom_{A_T}(F(\mathbf1\boxtimes Y),F(\mathbf1\boxtimes Y'))
 &\cong\bigoplus_{a\in T}
   \Hom_{\mathcal T}(\mathbf1,a^*)
       \otimes\Hom_{\mathcal E}(Y,Y'J(a))\\
 &\cong\Hom_{\mathcal E}(Y,Y').
\end{align*}
Thus $Y\mapsto F(\mathbf1\boxtimes Y)$ is fully faithful. It is braided and preserves
the twist because it is free induction on objects centralizing
the twist-free diagonal algebra.

For essential surjectivity let $N$ be a local module supported
in $\mathcal T\boxtimes\mathcal E$. Its degree-zero part $N_0$
determines $N$. Indeed, the action of $a^*\boxtimes J(a)$ is an
isomorphism $N_0\otimes J(a)\to N_{-a}$, since multiplication
by the $(-a)$ summand is inverse to it under the unit constraint.
Taking the direct sum of these maps gives
\[
 F(\mathbf1\boxtimes N_0)\xrightarrow{\ \sim\ }N.
\]
Locality on $N_0$ says that each action map is unchanged by
the double braiding with $J(a)$. Since the map is invertible,
the double braiding is the identity. Thus $N_0$ belongs to the
right side of \eqref{cont:tt:tt:neutral}, as required.
\end{proof}

\paragraph*{The twist from principal traces.}
To compute the twist on the centralizer we recall the trace coordinates of Theorem~\ref{cont:h4:thm:recognition}. For $w\in S_n$ put $K_w=M+2-w-w^{-1}$ on the root space. The graph of $w$ pairs $y$ with $wy$, where $y$ runs through $D_w=K_w^{-1}P/Q$. Current monodromy will select one fibre of $y\mapsto K_wy+Q$ in $P/Q$. Subtracting $\rho$ identifies it with the kernel and removes the constant term in the conformal weight. Put
\[
 D_w^0=K_w^{-1}Q/Q,\qquad
 q_w^0(x)=\tfrac12(x,K_wx)\pmod\Z,\qquad
 h_*=-\tfrac M2(\rho,\rho).
\]
The polarization $(x,K_wx')\bmod\Z$ of $q_w^0$ is the pairing described in mapping-torus coordinates in Lemma~\ref{lem:mtpairing}. To distinguish its quadratic refinements we use principal traces. In Part~I the traces with principal $W$-algebra insertions determine a measure $\mu_X$ for every simple $X\in\mathcal C$. Its coefficients on the lattice cosets indexed by $(w,y)$ distinguish the stabilizer resolutions. At any coordinate with nonzero coefficient Theorem~\ref{cont:h4:thm:recognition} gives
\begin{equation}
 \theta_X=
 \exp\bigl(2\pi i[h_*+\tfrac12(y,K_wy)]\bigr).
\label{cont:tt:tt:H4}
\end{equation}
The current at $\lambda+Q$ translates $y$ to $y+\lambda$.
Balancing, with the positive ribbon-twist convention, gives
its monodromy on $X$ as
\begin{equation}
 \exp\bigl(2\pi i(\lambda,K_wy-M\rho)\bigr).
\label{cont:tt:tt:monodromy}
\end{equation}
Indeed $\frac12(\lambda,K_w\lambda)
-\frac M2(\lambda,\lambda)=(\lambda,\lambda-w\lambda)$
is integral, while the current's conformal exponent is
$M(\rho,\lambda)+\frac M2(\lambda,\lambda)$.
The character-normalized negative Fourier $S$ uses the inverse
monodromy and pivotal sign, as in Part~I;
\eqref{cont:tt:tt:monodromy} is the balancing convention. The condition
that it be one is independent of that inverse convention.

\begin{theorem}[The neutral twist]
\label{cont:tt:tt:twist}\label{prop:tubetwist}
In the relative centre \eqref{cont:tt:tt:neutral}, recenter the
principal label by $x=y-\rho$. Then its graph coordinates
are exactly $x\in D_w^0$, with the same stabilizer resolutions,
and its ribbon twist is
\begin{equation}
 \boxed{\quad\theta_X=\exp\bigl(2\pi i q_w^0(x)\bigr).\quad}
\label{cont:tt:tt:neutraltheta}
\end{equation}
The formula holds at every positive mass and rank, including
even mass and all noncoprime cases. There is no residual
order-two character in this marking.
\end{theorem}
\begin{proof}
By \eqref{cont:tt:tt:monodromy}, $X$ belongs to
$\Cent_{\mathcal C}(\mathcal J)$ exactly when
$K_wy-M\rho\in Q$. Since
\[
 K_w\rho-M\rho=(2-w-w^{-1})\rho\in Q,
\]
this is equivalent to $K_w(y-\rho)\in Q$, namely
$x\in D_w^0$. The translation by $\rho+Q$ is Weyl invariant,
because $w\rho-\rho\in Q$. It remains to check that the translation preserves the cycles of states, their symmetric group stabilizers and the partitions labelling the corresponding irreducible characters.

For this check, including twisted stabilizers, use the standard sum-zero coordinates. All
$\rho_i$ have the same class $r_0=(n-1)/2\bmod\Z$.
The ordered states are $(y_i,(wy)_i)\bmod\Z^2$, with
successor
\[
 \Phi_\delta(a,b)=(b,(M+2)b-a-\delta),
 \qquad \delta=(K_wy)_i\bmod\Z.
\]
Current centralization gives $\delta=Mr_0$. The translation
$\tau(a,b)=(a-r_0,b-r_0)$ satisfies
\[
 \tau\Phi_{Mr_0}\tau^{-1}=\Phi_0.
\]
It is applied to every position in the same way and commutes
with every coordinate permutation. Hence the equal-state fibres,
their literal Young subgroups and the entire coset of permutations
transporting the ordered states to their successors are unchanged.
On a cycle of $d$ states, number the $m$ positions in each fibre. A permutation carrying each fibre to its successor determines maps $h_i\in S_m$ in these numberings. They are unchanged under translation, so the character $\chi_\lambda(h_{d-1}\cdots h_0)$ retains its partition label $\lambda\vdash m$.
The vectors $x=y-\rho$ have sum zero, and the common fractional
condition is equivalent to $K_wx\in Q$.

Expand the exponent in \eqref{cont:tt:tt:H4} at $y=\rho+x$:
\[
 h_*+\tfrac12(y,K_wy)
 =q_w^0(x)+(x,K_w\rho)
       +\tfrac12(\rho,K_w\rho)-\tfrac M2(\rho,\rho).
\]
The second term is $(K_wx,\rho)\in\Z$, because
$K_wx\in Q$ and $\rho\in P$. The last two terms combine to
$(\rho,\rho-w\rho)\in\Z$. The exponent is therefore
$q_w^0(x)$ modulo $\Z$. Apply the ribbon equivalence
\eqref{cont:tt:tt:neutral} to obtain \eqref{cont:tt:tt:neutraltheta} in the
neutral relative centre.
\end{proof}

\paragraph*{Characters of order dividing two.}\label{extra:modtwo}
The direct identification of the twist can be compared with the
space of potential order-two corrections to a quadratic refinement.
Put $c=c(w)$ equal to the number of cycles, let $o,e$ count odd and even cycles of $w$ and let
$c_3$ count cycles of length divisible by three. Set
$X=\Hom(D_w^0,\mathbb F_2)$. By Proposition~\ref{prop:neutral-order-two},
\[
\begin{array}{c|cc}
 &\dim X&\dim X^{\langle w\rangle}\\ \hline
 M\text{ odd}&2c_3&0\\
 M\text{ even}&o+2e-1+\mathbf1_{\{\text{all lengths divisible by }4\}}
       & c-1+\mathbf1_{\{o=0\}} .
\end{array}
\]
Indeed $D_w^0\simeq Q/K_wQ$, so $X$ is the kernel of $K_w$ on
$P/2P=\mathbb F_2^N/\langle\mathbf1\rangle$. At odd mass the operator
is $1+w+w^{-1}$. It fixes the constant vector, so each kernel class
has a unique representative killed before quotienting. On each
cycle the recurrence has period three and no nonzero fixed vector.
At even mass the operator is $w+w^{-1}$. A representative satisfies
$x_{i+2}=x_i+b$ on every cycle with the same $b\in\mathbb F_2$.
For $b=0$ this gives one parameter per odd cycle and two per even
cycle. The value $b=1$ is possible precisely when every length is
divisible by four. Quotienting removes one parameter. Invariance
under $w$ is the condition $x_{i+1}=x_i+a$ with a common $a$, which
implies $b=0$ and permits $a=1$ precisely when all lengths are even.
The twist in Theorem~\ref{prop:tubetwist} selects the zero correction
even in the presence of these characters.

\paragraph*{The charged twist and cyclic traces.}
Under Theorem~\ref{thm:actual-relative-centre} the twist on
the second factor is inverted. Thus for each simple
$Z=(X,g)\in\mathcal C\boxtimes\mathcal P^{\rm rev}$,
the annular twist is explicitly
\begin{equation}
 \theta_Z=\exp\left(2\pi i\left[
 h_*+\tfrac12(y,K_wy)
 -\frac{(g,g)}{2M}+(\rho,g)\right]\right).
\label{cont:tt:tt:fulltheta}
\end{equation}
Here $y$ is any occupied principal coordinate of $X$ and
$g\in P$ represents the lattice label. The term $(\rho,g)$
comes from the pivotal sign. All resolutions of the same
support have the same twist.

For each cycle $C$ of states let $d_C$ be its length and $\lambda_C$ the partition of its fibre size. By Theorem~\ref{cont:h4:thm:recognition}, the integral array of the resolved simple has entry
\begin{equation}
 \prod_C\chi_{\lambda_C}(h_{d_C-1}\cdots h_0).
\label{cont:tt:tt:twistedtrace}
\end{equation}
There is consequently no unspecified root of unity in the
actual character or modular-data normalization.
To compare with an annular operator, consider a cyclic orbit of $d$ factors, each carrying the irreducible representation $V$. In the following trace only, $P$ denotes cyclic permutation on $V^{\otimes d}$ and $\rho$ the product representation. Thus
\[
 \operatorname{Tr}\bigl(P\,\rho(h_0,\ldots,h_{d-1})\bigr)
 =\chi_V(h_{d-1}\cdots h_0),\qquad
 \operatorname{Tr}(P)=\dim V>0.
\]
Any other intertwiner for that cyclic automorphism is $\xi P$
by Schur's lemma. If it has order $d$, then $\xi^d=1$;
matching its marked identity-holonomy trace with
\eqref{cont:tt:tt:twistedtrace} forces $\xi=1$.

The principal trace theorem of Part~I supplies
\eqref{cont:tt:tt:twistedtrace}. For a proposed annular operator
the argument also requires the stated stabilizer action and
equality of its ordinary cyclic trace with that principal trace.
The formulae \eqref{cont:tt:tt:fulltheta} and
\eqref{cont:tt:tt:neutraltheta} require no choice of such an operator.

\paragraph*{The corner at the tensor unit.}
A simple boundary object gives an annulus by closing its
identity morphism. Multiplication of these annuli is tensor
product. We take the orientation of Section~\ref{cont:arith:actual-tube},
so that
\[
 \Tube(\mathcal B_0)_{\mathbf1,\mathbf1}
    =K_0(\mathcal B_0)\otimes\C.
\]
Represent $c\in\widehat T$ by colours $c_i\in\Z/M$ modulo simultaneous translation, so $c(a)=\e(\sum_i c_i a_i/M)$. The central idempotent $e_c=|T|^{-1}\sum_{a\in T}c(a)^{-1}[U_a]$ selects this character. If $m_j$ positions have colour $j$, their permutation groups form $W_c=\prod_j S_{m_j}$, the stabilizer of the list itself.
Let $\mathsf L_b$ denote the annulus obtained by closing $1_b$ for a simple boundary object $b$.
For each colour order its physical positions increasingly, and
let $\tau_i$ exchange consecutive occurrences of that colour.
Write $\ell_c$ for length in this product of Young groups and
$d(w)=n-\#\{\text{cycles of }w\}$, counting fixed points.
Use the basis $b_{a,w}$ of Theorem~\ref{thm:RM} and Corollary~\ref{cont:actualR2}. Here $b_{0,w}$ is the simple of permutation $w$ with zero charge and we use $Y_i=b_{0,s_i}$ at arbitrary mass, with $s_i=(i\,\,i+1)$. Write $H_t(W_c)$ for the Hecke algebra in the normalization below, with standard basis $T_w$.

\begin{proposition}[Unit-annular root-loop algebra]
\label{cont:tt:tt:unitcorner}\label{prop:rootloop}\label{cont:unit-tube}
For the marked boundary, the assignments
\begin{equation}
 T_i\longmapsto\sqrt{t/M}\,e_c\mathsf L_{b_{0,\tau_i}},
 \qquad
 T_w\longmapsto M^{-d(w)/2}t^{\ell_c(w)/2}
                         e_c\mathsf L_{b_{0,w}}
\label{cont:tt:tt:Hecke}
\end{equation}
give a faithful and surjective algebra map
\[
 H_t(W_c)\xrightarrow{\ \sim\ }
 e_c\Tube(\mathcal B_0)_{\mathbf1,\mathbf1}e_c.
\]
The generators satisfy $(T_i-t)(T_i+1)=0$.
The same statement holds in a full-boundary $G$-Fourier unit
corner, with the compatible charge character.
Each simple loop $\mathsf L_{b_{0,w}}$ used here is obtained by closing an idempotent on a word in the root objects.
\end{proposition}
\begin{proof}
Corollary~\ref{cont:actualR2} identifies the surviving basis
of the corner as $e_c b_{0,w}$, $w\in W_c$. Distinct $w$
have disjoint permutation support, so these vectors are
independent. For the indicated ordering of the colours, the inverse of the Fourier isomorphism in Lemma~\ref{h3:r2:formal-corners}
has exactly the normalization \eqref{cont:tt:tt:Hecke}, hence proves
the Hecke relations and faithfulness before any dimension
comparison. The displayed basis is all of the corner, proving
surjectivity.

To realize the annulus for $w$, take a reduced expression for $w$ and form the word in the corresponding $Y_i$. The simple $b_{0,w}$ is a summand. Finite Fourier projections and matrix units in the algebra generated by the charge intertwiners of Theorem~\ref{cont:physical-fullness} supply the
primitive projector. Closing that projector with the ordinary
annular multiplicity trace gives $\mathsf L_{b_{0,w}}$ with
no quantum-dimension multiplier. All resulting maps belong
to the presentation by root objects and charge intertwiners.
\end{proof}

For $g\in G$ let $e_{\chi_g}$ be the analogous projector for the full charge group, so $c=\chi_g|_T$. With $U_g$ restricted to $D$, the full boundary has the unit corner
\[
 e_{\chi_g}\Tube(\mathcal B)_{1,1}e_{\chi_g}
 \cong\operatorname{End}_D(U_g),\qquad
 \chi_g(a)=d_\rho(a)b_{\mathcal P}(a,g)^{-1}.
\]
The Gram identity in Section~\ref{cont:lattice-uniform} gives
the dimension $|W_c|$ of this corner. The branching rule of Theorem~\ref{cont:lb:lb:branch} labels its matrix blocks by the Specht modules of $W_c$. An annular corner includes a boundary object and a support
projector. The unit projector is essential here: already at mass one
and rank one, with $X^2=\one+X$, the dimensions of the tube spaces
on $\one,X$ form $\left(\begin{smallmatrix}2&1\\1&3\end{smallmatrix}\right)$.
Thus $\operatorname{Ann}(\one\oplus X)$ has dimension seven,
whereas this unit Fourier corner has dimension two. The other annular presentations of Section~\ref{cont:arith:actual-tube} use the support projections belonging to their respective boundary objects and, where necessary, amplification.

\endgroup

\subsection{Canonical lattice algebras and boundary characters}\label{paperVI:sec:lattice-algebras}
Restriction sends $U_g$ to a sum of simple $D$-modules. In the other direction, the right adjoint $I$ of $Z(\mathcal B)\to\mathcal B$ sends the unit $A$ to the sum of all these restrictions paired with the dual charges (Theorem~\ref{thm:actual-relative-centre}). The nonzero multiplicities of the simple summands in $I(\one)$ are the degrees of the irreducible characters of $K_0(\mathcal B)\otimes\C$. For the trivial coset
this is the regular multiplicity formula of
Corollary~\ref{cor:latticealgebra}. We first recover the sums
from the principal coefficients, before considering their
multiplications.

\begingroup\let\mathscr\mathcal
\subsubsection{A canonical object for every lattice coset}\label{detail:branching}
Use the notation of Section~\ref{detail:full-bulk}.
The endomorphism $B_w=K_w$ gives $D_w=B_w^{-1}P/Q$ the perfect
pairing $(y,B_wz)$ modulo $\Z$. Write
$(B^{(w)})_{yX}=m_{w,y}(X)$ for the integral coefficient of
the coset $C_w(y+Q)$ in the principal measure of a simple $X$,
where $C_w=(w-t)/\sqrt t$. More precisely, $\mu_X=(n!)^{-1}\sum_{w,y}m_{w,y}(X)[C_w(y+Q)]$, with brackets denoting counting measure (Lemma~\ref{cont:h4:lem:combs}). Put $B=B^{(e)}$ for the identity permutation $e$.
The entries of $B$ are nonnegative. In the given identity-graph coset choose a regular lift with distinct coordinates at a point on no other graph, called a private point in Part~I. Among the pairs of arrays in the same affine linkage orbit of the principal algebra, $x=y$ maximizes $(x,y)$ by rearrangement. The triangular Verma change of basis at this least energy
therefore gives an actual composition multiplicity. Put
\[
 A_y=\bigoplus_X B_{yX}X,\qquad y\in D_e=M^{-1}P/Q .
\]
The physical vacuum label is $y=\rho+Q$. A physical lattice charge
$g\in P/MQ$ has centred label $y=\rho-g/M$.

\paragraph*{Orthogonality.}
We show that rows of $B$ are orthogonal to those of $B^{(v)}$ for $v\ne e$. Comparing coefficients at private points after Poisson summation gives
$B^{(w)}s=S_wB^{(w)}$, where $s$ is the character matrix of
Part~I and
$S_w$ is the normalized finite Fourier transform on $D_w$ with
the common Fourier sign. Both Fourier matrices and the VOA matrix are
symmetric. Hence
\[
 S_e B (B^{(v)})^{\mathsf t}= B(B^{(v)})^{\mathsf t}S_v .
\]
A nonzero entry on the right index $z$ of $K=B(B^{(v)})^{\mathsf t}$
requires $vz=z$ in $D_v$. Indeed the residues $z+Q$ and $vz+Q$ on this graph must coincide, since on the identity graph both entries of the conserved pair are equal. Thus every row of $K$ and, by the intertwining identity,
each of its Fourier transforms is supported on $\ker(1-v)$. Fourier
inversion makes each such row invariant under the annihilator,
$\mathrm{im}(1-v)$. A nonzero row would force $(1-v)^2D_v=0$.
Taking representatives and using that $v$ commutes with $B_v$, this implies
\[
 (1-v)B_v^{-1}(1-v^{-1})P\subset Q .
\]
The operator on the left is $1-M B_v^{-1}$. Its real eigenvalues are
$\lambda/(M+\lambda)$, for eigenvalues $\lambda$ of $2-v-v^{-1}$,
all nonnegative and strictly less than one. If $v\ne e$, some are
positive. Its powers are nonzero and tend to zero, incompatible with
preserving the integral lattice $Q\subset P$. Thus
$B(B^{(v)})^{\mathsf t}=0$ whenever $v\ne e$.

\paragraph*{Norm and branching identities.}
Let $U$ be the simple module of the unsigned character
(Corollary~\ref{cor:unsigned-positive}) and $d_X=\FPdim X$.
The unsigned transform gives $\sum_X B_{yX}d_X=F_e(t)=P_n(t)$, where $F_w(t)$ are the weights of \eqref{eq:principal-dimension}. In that formula the coefficient of $F_w(t)$ at $z$ is $m_{w,z}(X)/n!$. Multiplying by $B_{yX}$ and summing in $X$ removes all $w\ne e$ by cross-graph orthogonality. Cancelling $F_e(t)$ shows that each row of $BB^{\mathsf t}$ sums to $n!$.
Rows $y$ and $y'$ have disjoint support unless they are Weyl conjugate,
by conserved residue, and are equal when they are conjugate. Consequently
\[
 BB^{\mathsf t}=\sum_{u\in S_n} P_u,\quad
 \dim\operatorname{Hom}_{\mathcal C}(A_y,A_z)=
 \#\{u\in S_n:u y=z\},\quad
 \operatorname{FPdim}A_y=P_n(t).
\]
Here $P_u$ is the permutation matrix on $D_e$. For $y\ne z$
the middle term counts elements carrying $y$ to $z$. If nonempty
this set is a coset of the stabilizer of $y$. Cross-graph orthogonality
and the displayed Gram identity give the whole principal trace measure
\[
 \mu_{A_y}=\frac1{n!}\sum_{u\in S_n}[C_e(u y+Q)] .
\]
In particular a free Weyl orbit yields a simple $A_y$. A point with
stabilizer of order two yields the sum of two distinct simples.
For any $y$ the squared multiplicities of the summands add to
$|\mathrm{Stab}(y)|$. These statements identify objects, with all their
principal insertions, even when simple-module scalar characters coincide.

\paragraph*{The canonical multiplication.}
The vacuum alternant gives $B_{y,\mathbf1}=\delta_{y,\rho+Q}$. At an
identity-graph atom the conformal weight modulo $\mathbb Z$ is
$h_*+M(y,y)/2$. Thus every summand of $A_y$ has the lattice twist
for $g=M(\rho-y)$. Writing $\mathcal P_G=\cP_{M,r}$ and $g^*=U_{-g}$, the object
\[
 \mathscr L=\bigoplus_{g\in G} A_{\rho-g/M}\boxtimes g^*
       \quad\text{in }\mathcal C\boxtimes\mathcal P_G^{\rm rev}
\]
contains the tensor unit once, has trivial twist, and has
Frobenius--Perron dimension $|G|P_n(t)$, the square root of its
ambient category's dimension.

The complete branching theorem~\ref{cont:lb:lb:branch} identifies
$A_{\rho-g/M}=U_g|_D$. Under the centre equivalence for
$\mathcal C_A$, the displayed object is $I(\one)$: reindex the
induced-unit formula by $g\mapsto-g$. It therefore carries the
canonical connected \'etale multiplication and has trivial local
category. In particular $[\mathcal C]=[\mathcal P_G]$, and
$A_\rho$ is the canonical lattice algebra. These multiplications
come from the extension; the principal coefficients identify
their underlying objects, rather than determining intertwining
operators from genus-one data alone.

\endgroup

\begingroup\let\mathscr\mathcal
\subsubsection{A four-point equation for a two-summand algebra}\label{detail:two-summand-obstruction}
Consider the maximal parabolic fixing the last slot (Lemma~\ref{lem:actual-onebox}). Its extension algebra in $\mathcal C$ is a subalgebra of the lattice algebra. In this calculation alone write $A=\mathbf1\oplus Y$ for the smaller algebra. At the vacuum support $y=\rho+Q$ the vacuum partition is $(1^n)$ and $Y$ has the hook partition $(2,1^{n-2})$. Once the unit and the vacuum pairing are fixed, the remaining component of multiplication is a map $Y\otimes Y\to Y$. Associativity gives a quadratic equation on the space of these maps. Put $q=t^{-1}$, so $M=(1-q)^2/q$. Then $Y$ is self-dual
by charge conjugation, with trivial twist. For $n\ge3$ slots,
\[
 \dim\operatorname{Hom}(Y\otimes Y,Y)=2,\qquad
 \dim\operatorname{Hom}(Y^{\otimes3},Y)=
 \begin{cases}M+10& n=3,\\ M+11&n\ge4.\end{cases}
\]
In two slots the corresponding dimensions are $1,M+3$. We first derive
these small conformal-block sizes exactly.

\paragraph*{The hook eigenvalue.}
For a simple $Z\in\mathcal C$, write $o$ for a cycle of its states, $l_o$ for the length and $\lambda_o$ for its partition. Put $\nu_o=\lambda_o'$ and
$C_q(\nu)=\sum_{(i,j)\in\nu}q^{j-i}$. The eigenvalue of fusion by $A$ is
$\Lambda=\sum_{l_o=1} C_q(\nu_o)$. Here $s$ is the character matrix and $s_\nu$ a Schur function. Indeed the vacuum column $a_Z=s_{Z0}$,
up to a common factor of constant absolute value independent of the record
and a phase depending only on the record, is
$\prod_o s_{\nu_o}(1,q^{l_o},q^{2l_o},\ldots)$. This follows from the
vacuum row in Theorem~\ref{thm:S}\textup{(5)} and the Schur specialization in the proof of Theorem~\ref{thm:localhecke}\textup{(1)}. Let $R$ restrict the character arrays to permutations fixing the last coordinate. In the simple bases its entries are the one-box branching multiplicities (Lemma~\ref{lem:actual-onebox}). Put $K=R^*R$. As in the positivity test for nonlocal induction in Part~II, the two Fourier transforms are unitary and $R$ intertwines them, so $Ks=sK$. For the vacuum basis vector $e_0$, $R e_0$ is the parabolic vacuum and $K e_0=[A]$. Thus $Ka=s[A]$. Verlinde diagonalization gives $\Lambda_Z=(Ka)_Z/a_Z$.
Each fixed-state orbit contributes induction after restriction, namely
multiplication by $s_{(1)}$ after differentiation by $p_1$ on symmetric
functions. At $(1,q,q^2,\ldots)$ this operator on $s_\nu$, divided by
$s_\nu$, equals $C_q(\nu)$, as shown below.

For a verification introduce the following operator on symmetric functions
in power sums $p_m$:
\[
 V(z)f=\exp\!\left(\sum_{m>0}(q^m-1)p_mz^m/m\right)
       f\big[p_m+(1-q^{-m})z^{-m}\big].
\]
Its constant term sends $s_\nu$ to $(1+M C_q(\nu))s_\nu$. To see this,
specialize to $L$ variables. Partial fractions of
$\prod_i(1-x_i z)/(1-qx_i z)$ express the constant term as
\[
 q^{-L}\left(f+(q-1)\sum_i
 \prod_{j\ne i}\frac{qx_i-x_j}{x_i-x_j}
 f(x_1,\ldots,qx_i,\ldots,x_L)\right).
\]
The Schur alternant makes the eigenvalue of the displayed sum
$\sum_i q^{\nu_i+L-i}$, giving the assertion. At geometric principal
specialization, the exponential is just $1-z$. The same constant term
is $s_\nu-(1-q^{-1})\partial_{p_1}s_\nu$, proving the required
one-box identity since $s_{(1)}=(1-q)^{-1}$ there.

\paragraph*{Three- and four-point dimensions.}
The multiplicity of the unit in $Y^j$ is the $j$th moment of
$\Lambda-1$ under $|s_{Z0}|^2$. At fixed size $n$ this measure, up to
normalization, weights the transposed partitions by
$\prod_o s_{\nu_o}(1,q^{l_o},q^{2l_o},\ldots)^2$. Recall the affine successor $\Phi_\delta$ from the proof of Theorem~\ref{cont:tt:tt:twist}. Choosing $c\in\R/\Z$ with $Mc=\delta$ and subtracting $(c,c)$ from every state gives a union of $\Phi_0$-cycles, counted with multiplicity. There are $M$ choices for each centred configuration. Conversely, for a union of total size $n$ with first coordinates $a_i$, centring requires $nc=-\sum_i a_i$ in $\R/\Z$, with $n$ choices of $c$. Hence the
common factor $n/M$ cancels from all normalized moments. On summing over
$n$ with variable $X$ the unnormalized partition series for these
untranslated unions of cycles is $1/(1-X/q)$. In fact Cauchy's identity gives its
logarithm as $\sum_{m\ge1} X^m|\operatorname{Fix}\Phi_0^m|/[m(1-q^m)^2]$,
and the fixed-point count is $(1-q^m)^2/q^m$. The normalization coefficient
at size $n$ is therefore $q^{-n}$.

Only the $M$ fixed-state colours contribute to $\Lambda$. At a single
colour, insert successively $V_0=\operatorname{CT}_z V(z)$ in the Cauchy
kernel at geometric specialization in both sets of variables, with $X$
marking total size. Dividing by the unmodified kernel gives the moment
of $1+M C_q$ as the finite constant term
\[
 H_j(u)=\operatorname{CT}_{z_1,\ldots,z_j}
 \prod_i(1-z_i)(1-u/z_i)\prod_{a<b}
 \frac{(1-z_b/z_a)^2}{(1-qz_b/z_a)(1-q^{-1}z_b/z_a)},\qquad u=X/q.
\]
The ratios are expanded in $z_b/z_a$. The factor between two insertions
comes from moving the translation in the earlier $V$ through the exponential
in the later one. The two one-point factors follow by summing the geometric
power sums. The different colours are independent before fixing $n$.
If $Z_c$ denotes the observable $1+M C_q$ in colour $c$, the desired
observable is $M^{-1}\sum_{c=1}^M Z_c-2$.

For $j=1,\ldots,4$ the moments of $\Lambda-1$ have the following numerators over $1-u$,
\[
 u-1,\quad u^2-u+1,\quad u^3+u^2+u-1,\quad
 u^4+7u^3+(M+3)u^2-u+1.
\]
The multiplicity is $[u^n]$ of the appropriate polynomial divided by
$1-u$. These four short computations can be performed by expanding the
one-site powers $z_i^{e_i}$, $e_i=-1,0,1$, and conserving them at each
vertex by directed flows $a\to b$ from $a<b$. For edge flow $m$ attach
$k_0=1,k_1=M,k_2=M(M+2)$ and $k_{m+1}=(M+2)k_m-k_{m-1}$ for $m\ge2$.
The one-site coefficients are $-u,1+u,-1$, respectively.
On passing from the resulting $H_j$ to cumulants, the $j$th
cumulant is multiplied by $M^{1-j}$, with a further subtraction
of $2$ for $j=1$. Conversion back to moments gives the four
numerators above. This computes the dimensions from the modular matrices
and the one-box rule.

\paragraph*{The associativity equation.}
Work in $\mathcal C$ with braiding $c$ and use its associator in all tensor
words. Fix a nonzero evaluation $b:Y\otimes Y\to\mathbf1$. A necessary
condition is $b\,c_{Y,Y}=b$. A nonzero vacuum coefficient in the product
can be normalized to $b$ by rescaling the $Y$ summand. For a connected
separable algebra it is necessarily nonzero: otherwise $Y$ is a proper
right submodule of the regular module, whose endomorphism algebra is
$\operatorname{Hom}(\mathbf1,A)=\mathbb C$ in the semisimple module category.
Inside the space $\operatorname{Hom}(Y^2,Y)$ put
\[
 H=\{m:m c_{Y,Y}=m,\; b(m\otimes1)=b(1\otimes m)\}.
\]
The second condition includes the associator. It is a linear equation
on three incoming $Y$'s. Choose a basis $m_i$ of $H$, and write
$\alpha:(Y\otimes Y)\otimes Y\to Y\otimes(Y\otimes Y)$. With all terms
viewed in $\operatorname{Hom}((Y\otimes Y)\otimes Y,Y)$, define
\[
 D=(1\otimes b)\alpha-(b\otimes1),\qquad
 C_{ij}=m_i(m_j\otimes1)-m_i(1\otimes m_j)\alpha.
\]
A connected commutative separable algebra exists exactly when $b c_{Y,Y}=b$ and
there is a symmetric matrix $P$ of rank at most one with
\[
                         \sum_{i,j} P_{ij}C_{ij}=D.
\]
Indeed a complex symmetric matrix of rank at most one has $P_{ij}=x_i x_j$,
and the unit, $b$, and $m=\sum x_i m_i$ then specify the entire unital
multiplication. The two outgoing channels of associativity on $Y^3$
are exactly the cyclic condition defining $H$ and the displayed vector
equation. All tensor words with a unit factor are automatic. Conversely
these components are necessary. This multiplication is Frobenius with
nondegenerate form given by its unit-channel projection since that form
is block diagonal on $\mathbf1\oplus Y$ with blocks $1,b$. The algebra
is connected and has trivial twist. Its categorical dimension
$1+q+\cdots+q^{n-1}$ is nonzero, so the Frobenius coproduct can be rescaled
to split multiplication: the multiplication--coproduct composite is a
regular-bimodule endomorphism, hence scalar by connectedness, and its
unit coefficient in the normalization just chosen is the categorical
dimension. Thus a solution is already separable.

For $n\ge4$ this is an explicit test involving at most three columns
$C_{11},C_{12}+C_{21},C_{22}$ in an $(M+11)$-dimensional conformal
block. With two basis elements the sole nonlinear condition on the
linear system is $P_{11}P_{22}=P_{12}^2$. The columns consist of
actual three-point intertwiners composed in the two channels. The canonical
maximal-parabolic extension of Lemma~\ref{lem:actual-onebox} already
supplies a solution. The displayed criterion describes its coordinates
in a chosen intertwiner basis; complete modular data give the ambient
dimensions but do not evaluate those columns.

\paragraph*{The product at lowest weight.}
The one-box rule gives, up to the vacuum sign, the permutation character of $S_n$ on slots. This suggests coordinatewise multiplication on $\C^n$ for the ground space of $A$. For $n\ge3$, Lemma~\ref{lem:actual-onebox} realizes $A$ by extending the tensor product of $V_{n-1,k}$ and the transverse lattice algebra by $n-1$ current sectors. For $n=2$ only the transverse lattice remains. The character
array is $\operatorname{sgn}(w)\#\operatorname{Fix}(w)$ on the physical
central record. Summing over a marked fixed slot in the theta series
is the $S_{n-1}$ vacuum alternant on the first $r=n-1$ slots. Put $p=(1,\ldots,1,-r)$ and write $j$ for transverse momentum in units of $\sqrt M p/r$. The longitudinal component lies in the first $r$ slots, with Weyl vector $\rho_r$. For $j=s+ar$ with $0\le s<r$ the combined
minimum of the transverse and longitudinal energies is
$M(r+1)a(2s+r(a-1))/2$. This is zero precisely at $0\le j\le r$ and is
at least $M(r+1)$ otherwise. In a fixed longitudinal coset the lowest
dominant label is the appropriate minuscule, or zero at $s=0$; a larger
label adds a nonzero positive root-lattice element $\beta$ and raises
the energy by at least $M[(\rho_r,\beta)+\|\beta\|^2/2]\ge2M$.
The longitudinal grade-one dimension is zero at $s=0$ and one at each
nonzero minuscule, by the simple-reflection terms of its principal
character. The transverse oscillator adds one on every ground sheet.
Thus $A$ is nonnegatively graded. Writing $A[h],Y[h]$ for the weight-$h$ spaces, we have
$\dim A[0]=n$, $\dim A[1]=2r$, $\dim Y[0]=r$ and $\dim Y[1]=2r$.

In this paragraph $Y(a,z)$ denotes the module action and $D=L_{-1}$ denotes translation. The latter is injective on $Y[0]$: if $Dv=0$, the formal
differential equation $\partial_zY(a,z)v=D Y(a,z)v$ forces regularity
at zero for every $a$ in the original VOA. Its creation coefficients
then give a module map from the vacuum to $Y$, which must vanish.
Since $Y$ is self-contragredient, adjunction makes $L_1:Y[1]\to Y[0]$
surjective. From $L_1D=2L_0=0$ on this bottom and the two dimensions
one obtains $DY[0]=\ker L_1$ on $Y[1]$.

Under any candidate algebra multiplication the ground fields and their
derivatives generate a commutative differential vertex subalgebra, since
two ground fields have no singular product in the nonnegative grading.
The product on $A[0]$ is therefore commutative and associative. Its
Frobenius form from the normalized vacuum channel is nondegenerate:
zero degree pairs perfectly with zero degree by invariance, and the
vacuum pair in that degree is nonzero. If $e^2=e$ in $A[0]$, then
$(1-2e)De=0$ in the commutative differential algebra. Multiplying by
$1-2e$ a second time gives $De=0$, forcing $e=0,1$. Thus $A[0]$ is a
local Frobenius algebra of length $n$. For any such coupling, multiplication by $x$ on $A[0]$ has matrix $L_x$ satisfying
$\det(z-L_x)=(z-\operatorname{tr}(L_x)/n)^n$ for every $x\in A[0]$.
This supplies a finite necessary test on the primary-to-primary couplings.
The character of the lowest space alone permits higher principal Zhu
nilpotents, so equality of this bottom product does not suffice for the
full four-point crossing equation.

\paragraph*{At most two algebra structures.}
We now show that the specified object admits at most two
isomorphism classes of connected commutative separable algebras.
The point is that the inhomogeneous term of the four-point
equation is nonzero. Put
$T(m)=m(m\otimes1)-m(1\otimes m)\alpha$. Here $D$ again denotes the four-point term. Set $D=(1\otimes b)\alpha-(b\otimes1)$ and precompose it with
$\operatorname{coev}_b\otimes1$, for a coevaluation satisfying the
snake identities. Its two terms become $1$ and $d_{\rm cat}(Y)$ times
the identity, since the necessary $b c=b$ and trivial twist identify the
symmetric circle with the categorical dimension. Here
$d_{\rm cat}(Y)=q+\cdots+q^{n-1}<1$, so $D\ne0$. An algebra can
therefore exist in a projective direction $[m]\in\mathbb PH$ exactly if
$T(m)\wedge D=0$ and $T(m)\ne0$. Normalization then fixes $m$ up to sign,
and the sign is removed by the automorphism $-1$ on $Y$.
If $\dim H=2$, these are homogeneous binary quadratic equations on a
projective line. If all their coefficients vanished identically and any
solution existed, a nonempty Zariski open subset of that projective line
would consist of algebra directions. Distinct directions cannot be
isomorphic, since a unital automorphism of the underlying object is
scalar on its unique $Y$ summand. This contradicts finiteness: every
resulting module category has rank at most
$\sum_{X\in\Irr\mathcal C}\dim\operatorname{End}_{\mathcal C_A}(F_AX)=\operatorname{tr}N_A$, where $F_A$ is free induction for this parabolic algebra and $N_A$ its fusion matrix,
by dominance of free induction. There are finitely many semisimple
module categories of any bounded rank by Etingof--Nikshych--Ostrik,
\href{https://arxiv.org/abs/math/0203060}{\emph{On fusion categories}}, Corollary~2.35. Within each, the algebra is
the internal end of the marked simple regular module. Thus some nonzero
binary quadratic cuts out the possible directions whenever the solution
set is nonempty. This yields the claimed bound. If $\dim H\le1$ the
projective parameter space has at most one point.

\endgroup

\begingroup\let\mathscr\mathcal
\subsubsection{Boundary character degrees and overlattices}\label{detail:boundary-characters}
Return to the full lattice algebra $A$. Theorem~\ref{cont:lb:lb:branch} gives $b_{\delta X}=[U_\delta|_D:X]=B_{\rho-\delta/M,X}$, the multiplicity of $X\boxtimes U_{-\delta}$ in $I(\one)$. The sums of squares at fixed $\delta$ occur
in Corollary~\ref{cor:allparabolic-gram}. We need the individual
degrees to identify the matrix blocks and their formal codegrees.

Write $C=\Rep(V_{n,k})$, $H=P/Q$ and $G=P/MQ$.
By the marked multiplication on p.~\pageref{par:rectangle-descent} of Part~I
and the branching rule \eqref{cont:lb:lb:branchformula},
the current $M_a$ with centred coordinate $\rho+a$ occurs with multiplicity
one in the coset $g=-Ma$ and with multiplicity zero in all other
cosets. Free induction sends this invertible to that local lattice
charge, by adjunction. Thus $M_a\boxtimes U_{Ma}$ forgets to the unit in $C_A$. These graphs give the faithful grading by $\widehat H$, which we identify with $P/Q$ so that $U_g$ has degree $g+Q$. In this
calculation write $\mathcal B$ for the degree-zero component of $C_A$. Each graded component contains an invertible
charge and has the same rank.

\paragraph*{The neutral boundary.}
Let $W_y$ be the Young subgroup preserving the individual coordinate
residues of $y\in D_e$. It is unchanged by adding an element of $P/Q$.
For each $y\in D_e/(P/Q)$ and each irreducible $\lambda$ of $W_y$
there is one irreducible complex representation of
$K_0(\mathcal B)$ of degree $\dim\lambda$. In particular
\[
 K_0(\mathcal B)\otimes\mathbb C\ \cong    \bigoplus_{y\in D_e/(P/Q)}\mathbb C[W_y],
 \qquad
 \operatorname{rk}\mathcal B=\prod_{j=1}^{n-1}(M+j).
\]
This is an algebra isomorphism using Wedderburn blocks. Additional
information is needed to identify an integral based ring.

Indeed, in $Z(C_A)=C\boxtimes\mathcal P_G^{\rm rev}$ a pair
$X\boxtimes g^*$ forgets to $F_A(X)\otimes_A g^*$. Its multiplicity
in the induction of the unit is therefore
$B_{\rho-g/M,X}$ by adjunction. Every contributing pair has neutral
degree. Under the relative-centre theorem, passing to $Z(\mathcal B)$
restricts its half-braiding and forgets grading equivariance, preserving
its underlying object in the neutral component. The diagonal current action
on these pairs is free on the external charge. Exactly one simple
descends per orbit, with the same multiplicity in the induced unit of
$\mathcal B$. The identity-matching character at $y=\rho-g/M$
has value $\dim\lambda$. Ostrik's induction theorem identifies these
multiplicities with the degrees of the irreducible representations
of the complex Grothendieck algebra.
In the negative-Fourier convention of Section~\ref{sec:H4}, the
central character of $T$ on this block is
$x\mapsto\exp(-2\pi i(x,g)/M)$: its external charge is $g^*$,
its record is $\rho-g/M$, and $\exp(2\pi i(\rho,x))=1$ for $x\in Q$.
Thus the individual matrix blocks and trace weights have the specified
surviving colour character.
The rank is $\sum_y|W_y|$ on the indicated quotient. There are
$M^{c(w)-1}$ fixed-colour choices there for which $w\in W_y$:
choose a colour in $\mathbb Z/M$ independently on each cycle, with
a simultaneous shift identifying $M$ choices. Summing over $w$
gives the product. The formal codegree of the block associated to
$(X,g^*)$ is $\dim\mathcal B/(\dim_C X\,\epsilon(g))$,
where dimensions here are spherical and
$\dim\mathcal B=M^{n-1}P_n(t^{-1})$. All these numbers are determined
by the bulk matrix.

\paragraph*{Every overlattice boundary when $(n,M)=1$.}
Suppose $T=Q/MQ$ has a Lagrangian subgroup $I$ with trivial pivotal
character. Put $L'=\bigcup_{g\in I}(\sqrt M Q+g/\sqrt M)$, $A'=V_{L'}|_{V_{n,k}}$ and $\mathcal K=\operatorname{Cent}_C(H)$. The algebra $A'$ belongs to $\mathcal K$ by orthogonality to $H$, has trivial twist and has Frobenius--Perron dimension $|I|P_n(t)=\sqrt{\FPdim\mathcal K}$. It is therefore Lagrangian. For $\mathcal F=\mathcal K_{A'}$ the equivalence $Z(\mathcal F)\simeq\mathcal K$ identifies the
induction of the unit with $A'$, by free--forgetful adjunction.
Consequently the degrees and formal codegrees are respectively
\[
   m_X=\sum_{g\in I} B_{\rho-g/M,X},\qquad
   f_X=\frac{\sqrt{\dim\mathcal K}}{\dim_C X}\quad(m_X>0).
\]
In particular the exact boundary rank has a group-theoretic formula
\[
 \operatorname{rk}\mathcal F
 =\sum_X m_X^2=\sum_{w\in S_n}|I\cap wI|,
\]
by the branching Gram identity. For $M=s^2$ and $I=sQ/MQ$ this
is $n!s^{n-1}$. Here $I$ is Weyl-stable and the character degree for
an orbit of $g\in I$, with $W_g=\Stab_{S_n}(g)$, together with $\lambda\in\operatorname{Irr}W_g$
is $[S_n:W_g]\dim\lambda$. Hence the complexified fusion algebra is
isomorphic to $\mathbb C[(Q/sQ)\rtimes S_n]$, by the ordinary
little-group classification (the root pairing identifies $I$ with the
dual of $Q/sQ$ since $(n,s)=1$). For $n=4$ and $s=3$, that is, for
$V_{4,11}$ the resulting spherical centre boundary has precisely
$4!\,3^3=648$ simples and Frobenius--Perron dimension $27P_4(t)$. Its matrix blocks and formal
codegrees are specified by these formulas. Its full integral products are given in Section~\ref{detail:square-higher} using the three simple roots.

The formula for induction of the unit used here holds in
arbitrary rank \cite[Theorem~2.13]{OstrikR3}.

\endgroup

\begingroup\let\mathscr\mathcal
\subsubsection{The pointed factor and its centralizer}\label{detail:recognition-summary}
By Corollary~\ref{cont:lb:lb:invertibles} the group of
invertibles of $\mathcal C$ is precisely $H=P/Q\cong\Z/n$.
Its image $MP/MQ$ in $G$ carries both the self-braiding
$q(g)=\exp(\pi i(g,g)/M)$ and the pivotal sign $d_\rho(g)$.
We write $\mathcal P_G$ for this marked lattice category.
Let $H_0$ have order the largest divisor of $n$ prime to $M$.
The monodromy on $H$ is $\exp(-2\pi i M ab/n)$, calculated on the
standard cyclic labels. At a prime dividing $M$, every nonzero subgroup
of the primary cyclic group has a degenerate pairing. At the other
primes the full primary group is nondegenerate. M\"uger's decomposition
therefore gives the largest possible pointed tensor factor
\[
 \mathcal C\simeq_{\rm rib}\mathcal P_{H_0}\boxtimes
                          \operatorname{Cent}_{\mathcal C}(H_0).
\]
This determines the location of any pointed tensor factor.

\paragraph*{Reconstruction from the three-slot boundary.}
Let $n=3$ and let $A$ be the charged lattice algebra. Its local-module
category is $\mathcal P_G$, so
$Z(\mathcal C_A)\simeq_{\rm rib}\mathcal C\boxtimes\mathcal P_G^{\rm rev}$.
Free induction identifies the three distinguished currents with their
charged lattice cosets. Their graphs forgetting to the unit give the
faithful three-grading of $\mathcal C_A$; write $\mathcal B_M$ for its
neutral component. Corollary~\ref{cont:actualR2} identifies its marked
based ring with $R_M(A_2)$, with $(M+1)(M+2)$ simples, and
Corollary~\ref{cont:uniform:fc:h3} identifies its marked pivotal
category with the category constructed from the rank-one tensor structures and their changes of basis on adjacent root words. This includes
the negative Fibonacci--Hecke category of type $A_2$ at $M=1$.

Write $\mathcal C_{3,M+2}=C$. More explicitly put $T=Q/MQ$, with its reverse pointed central marking
$j:T^{\rm rev}\to Z(\mathcal B_M)$. Then
\[
 \boxed{\displaystyle
 \mathcal C_{3,M+2}\simeq_{\rm rib}
    (\mathcal P_G\boxtimes Z(\mathcal B_M))^ {\rm loc}_{\,
                   \bigoplus_{x\in T} x\boxtimes j(x)^*}.}
\]
The diagonal group algebra uses the opposite braidings. To check the
comparison, identify the centre of the graded category $\mathcal C_A$
as above. In that centre condense the grading characters, which are the
diagonal graphs of the three distinguished currents. The local category
is the centre of the neutral component by centre de-equivariantization.
This identifies $Z(\mathcal B_M)$ with the diagonal-current reduction
of $\mathcal C\boxtimes\mathcal P_G^{\rm rev}$. The inverse operation
is exactly the displayed $T$-diagonal condensation: each pair with a
given internal monodromy has an admissible external $G$-charge and the
residual choices differ by $T$. The $T$ action is free on the external
labels. With the opposite markings, gluing in stages gives inverse
braided tensor functors; the twists descend. Using the simple-module count of
Theorem~\ref{cont:h4:thm:recognition}, the free action gives
$\operatorname{rk} Z(\mathcal B_M)=M^2(M+1)(M+4)$. If $(M,3)=1$
write $\mathcal K=\operatorname{Cent}_{\mathcal C}(H)$. One can then
express the same result as two ordinary tensor products,
\[
 \mathcal C\simeq\mathcal P_H\boxtimes\mathcal K,\qquad
 Z(\mathcal B_M)\simeq\mathcal P_T^{\rm rev}\boxtimes\mathcal K .
\]

\paragraph*{The Eisenstein norm for $A_2$.}
For $3\nmid M$, the Witt class of $\mathcal K$ is that of the binary
Eisenstein norm $q(x,y)=\exp(2\pi i(x^2-xy+y^2)/M)$ on $T$.
It is metabolic exactly when every prime $p\equiv2\pmod3$ has even
valuation in $M$, including $p=2$. This follows from the primary reduction in Section~\ref{detail:residual-discriminant}. For $3\mid M$ there is no nontrivial
nondegenerate pointed factor, while $|G|=3M^2$ is not a square, so
the Witt class of the whole lattice discriminant is nonzero. For
$3\nmid M$, deleting any pointed factor cannot remove a nonzero Witt
component supported on a prime of $M$. Conversely if the norm is
metabolic choose a Lagrangian $I\subset T$; the neutral boundary is
then reduced to $\mathcal F=(\mathcal B_M)_{\mathbb C[I]}$ using the
central algebra. It is connected after forgetting because the charges
are distinct invertibles. The centre after condensation is $\mathcal K$.
Equivalently $A'=V_{L'}$ for the associated even overlattice
$\sqrt M Q\subset L'$ is a Lagrangian algebra in $\mathcal K$.
Here $\rho\in Q$ so the pivotal character is trivial on the pointed
charges. Both descriptions give a spherical boundary and a ribbon centre.
Thus the complete criterion is
\[
 3\nmid M\quad\text{and}\quad
             v_p(M)\ \text{even for every }p\equiv2\pmod3 .
\]

\paragraph*{Root rank one and higher ranks.}
In root rank one the direct description holds precisely for
$M=s^2$ with $s$ odd. For odd $M>1$ this is
\cite[Theorem~1.2(iv)]{ERodd}, and for $M=1$ it follows from
Theorem~\ref{thm:k3}. For even $M$ the current pairing is degenerate
\cite[proof of Corollary~4.8 and Theorem~12.2(2)]{EReven}, so there is no nontrivial pointed
factor, and Theorem~\ref{thm:witt}(3) excludes a centre. In the odd square case the pointed
factor is the signed semion. Write $U_a$ for the surviving invertibles, $a\in\mathbb Z/s$, and $R$ for a simple summand of the image of the root generator. The simples are $U_a,U_aR$, with $RU_a=U_{-a}R$ and $R^2=\one+\sum_a U_aR$. At $s=1$ the boundary is Yang--Lee.
In every rank, Corollary~\ref{cont:actualR2} and
Corollary~\ref{cont:uniform:fc:h3} identify the marked boundary ring
and tensor category. In five slots the metric criterion is
$5\nmid M$ and $v_p(M)$ even for each $p\equiv2,3\pmod5$.
When it holds, a Lagrangian of the residual root metric defines a
central algebra in the identified boundary, and condensation gives
the boundary of the remaining nonpointed factor. Its marked algebra
structure, including the cochain, is part of the condensation data.
The next subsection gives the central-current graph reduction and
the resulting centre data in arbitrary rank.

\subsubsection{Modular data of the neutral boundary centre}\label{detail:corrected-center}
There is a useful converse to diagonal cancellation. Starting
with the full boundary we can calculate the modular matrices of
the centre of its neutral component. No resolution of fixed
points is needed, since translation acts freely on the charge
in the reverse factor.
For $a\in H=P/Q$ put $J_a=M_a$ and $\gamma(a)=Ma\in G$. Free induction has charge $-Ma$, so the label $\gamma(a)$ in the reverse factor is its dual. The pairs $J_a\boxtimes U_{\gamma(a)}$ form the Tannakian graph. Inverting both parameters only reindexes its summands.
Write $M_C(J,X)$ for the scalar double braiding with an invertible
and $b_G$ for the metric pairing. Define the modular category
\[
 \mathcal E=(\mathcal C\boxtimes\mathcal P_G^{\rm rev})^{\rm loc}_{
            \oplus_{a\in H} J_a\boxtimes\gamma(a)} .
\]
We suppress $U$ on the pointed factor and write $N_{XY}^Z=[X\otimes Y:Z]$ in $C$.
A simple is a free orbit $[X,g]$ of a pair satisfying
$M_C(J_a,X)=b_G(\gamma(a),g)$ for all $a$. The action takes $(X,g)$
to $(J_a X,g+\gamma(a))$. Its fusion coefficients and twists are
\[
 \bigl[[X,g][Y,h]:[Z,l]\bigr]
   =\sum_{a\in H}\mathbf1_{g+h=l+\gamma(a)}\,N_{XY}^{J_a Z},
 \qquad \theta_{[X,g]}=\theta_X\theta_g^{-1}.
\]
At most one term in the sum contributes for fixed representatives.
These formulas follow by applying free induction to the product and
using its free--forgetful adjunction. In compatible categorical
normalizations the $S$ entry on two orbits is
$n\,S^C_{XY}\overline{S^G_{gh}}$ by the free simple-current
quotient formula. The map from $G$ to the characters of $H$ via
$b_G$ is surjective by nondegeneracy of $G$ and injectivity of
$\gamma$. Thus exactly $|G|/n$ external charges are allowed per $X$
and division by the free orbit size gives
\[
             \operatorname{rk}\mathcal E
                 =\frac{M^{n-1}}{n}\,\operatorname{rk}\mathcal C .
\]
By Corollary~\ref{cont:uniform:fc:h3}, $\mathcal E$ is ribbon equivalent
to the centre of the marked neutral boundary
$\mathcal C^{\rm coh}_{M,n-1}$. The formulas therefore compute its fusion rules, twists and $S$-matrix from the identified bulk category and
current marking. They do not by themselves establish an independently
prescribed annular spectral presentation.

There is also an ordinary Deligne product with a centre and computable
fusion rules at every level if an unrestricted auxiliary modular factor
is allowed. Here we change notation and put $\mathcal K=\operatorname{Cent}_{\mathcal C}(H_0)$.
It is nondegenerate, giving the canonical ribbon identity
\[
 \mathcal C\boxtimes\mathcal K^{\rm rev}
 \simeq\mathcal P_{H_0}\boxtimes Z(\mathcal K_{\rm fus}).
\]
Indeed the two opposite half-braiding functors give the centre equivalence
for any nondegenerate ribbon category, and M\"uger's decomposition splits
$\mathcal C$. Here $\mathcal K_{\rm fus}$ retains the tensor and spherical
structure of $\mathcal K$. Its multiplication is the bulk fusion rule
restricted to $X$ with $S_{JX}S_{00}=S_{J0}S_{0X}$ for all $J\in H_0$.
It has $\operatorname{rk}\mathcal C/|H_0|$ simples. Obtaining the centre
with an auxiliary factor that is itself pointed is the stronger assertion
addressed by the charged-lattice construction.

\endgroup

\begingroup
\subsection{Cyclic reconstruction and the minimum dimension}\label{app:dossier-3}
The full lattice boundary has one local simple for every element
of $G$. Passing to an even overlattice replaces $G$ by a smaller
discriminant group. Its order for a maximal even overlattice bounds the dimension of the centralizer of $\cR$ in any centre containing it. We also recover $\cR$ from the neutral boundary with its central lift and the cyclic grading.
\begingroup
\def\C{\mathcal C}\def\B{\mathcal B}\def\F{\mathcal F}\def\E{\mathcal E}\def\PP{\mathcal P}\def\A{\mathcal A}\def\V{\mathrm{Vec}}\def\rev{\mathrm{rev}}\def\rib{\mathrm{rib}}\def\ad{\mathrm{ad}}\def\pt{\mathrm{pt}}\def\FP{\operatorname{FPdim}}\def\Cent{\operatorname{Cent}}\def\heading#1{\subsubsection{#1}}\def\ee{\mathrm e}
Let $n\ge2$, $M=k-2\ge1$ be integers. Write $\C=\operatorname{Rep}(V_{n,M+2})$
for the category of finite-length grading-restricted modules of $V_{n,M+2}$. Let $Q=A_{n-1}$, $P=Q^*$, and normalize roots to squared length two.
Put $G=P/MQ$, $T=Q/MQ$, and $H=MP/MQ$. The discriminant group of
$L=\sqrt M Q$ identifies with $G$. For $\ee(x)=\exp(2\pi i x)$ its pointed
category has self-braiding $q$, monodromy $b$, dimension character $\epsilon$
and physical twist $\theta$ given by
\[
 q(g)=\ee((g,g)/(2M)),\quad b(g,h)=\ee((g,h)/M),\quad
 \epsilon(g)=\ee((\rho,g)),\quad \theta_g=\epsilon(g)q(g).
\]
Here $\rho$ is the Weyl vector. In particular $H=T^\perp$ and $H\cong\Z/n$.

\begin{theorem}[The minimal enriched centre]\label{thm:optimal-enriched-centre} Choose a maximal $q$-isotropic subgroup $J\subset G$ on which
$\epsilon=1$, maximal also without this latter restriction. Such a choice always
exists. Let $U=J^\perp/J$, let $L_J/L=J$ be the corresponding even overlattice,
and $A_J=V_{L_J}|_{V_{n,M+2}}$ with the inherited conformal vector. Put $\F_J=\C_{A_J}$, the category of all right $A_J$-modules. Its local modules form the pointed category $\PP_U$ with the induced quadratic form and dimension character. They have a canonical reverse central lift $\iota$ giving a ribbon equivalence
\[
 \boxed{\displaystyle \C\ \simeq_{\rib} \Cent_{Z(\F_J)}\!\left(\iota(\PP_U^{\rev})\right).}
\]
The lift $\iota$ makes $\F_J$ a $\PP_U$-enriched category. The underlying braided category of its enriched centre is $\C$, with the VOA twist induced by the spherical structure on $\F_J$. Among all fusion categories
whose ordinary centres contain $\C$ by a fully faithful braided functor, the construction
attains the minimum $\FP(\F_J)=\sqrt{|U|\FP(\C)}$. In particular,
\[
 \boxed{\C\text{ is an ordinary ribbon Drinfeld centre }
        \ \Longleftrightarrow\ n\text{ is an odd square}.}
\]
\end{theorem}

The minimum depends only on the lattice algebra and its local
modules (Corollary~\ref{cor:H2fromH1}). In the cyclic description
we also use the grading and the marked lift of
Theorem~\ref{thm:relcentre}, together with the identification
of the invertibles in Corollary~\ref{cont:lb:lb:invertibles}.
\subsubsection{The optimal centralizer and its ribbon structure}\label{centre:optimal}
\paragraph*{Condensing the lattice charges.} The connected étale algebra $A$ has local
category $\PP_G$. For any isotropic $J$ with $\epsilon|_J=1$, the group algebra
of the charges in $J$ is commutative and twist-free in this category. Its
multiplication is the one on the even overlattice. Its local simple modules
are the free orbits on $J^\perp$ and have group $U=J^\perp/J$. Transitivity
of extension identifies them with the local $A_J$-modules in $\C$.
For $u\in U$, its right $A_J$-module has the reverse central structure
coming from locality. This defines the marked embedding
$\iota:\PP_U^{\rev}\hookrightarrow Z(\F_J)$. The centre theorem for
a connected étale algebra now gives
\begin{equation}
 Z(\F_J)\simeq_{\rib}\C\boxtimes\PP_U^{\rev}.
 \label{eq:enriched:centre}
\end{equation}
The braided statement is \cite[Corollary~3.30]{DMNO}. The spherical
identification uses the given ribbon structure of the lattice algebra
and the positive dimension $|J|$ of its additional group algebra.
Taking the indicated centralizer in \eqref{eq:enriched:centre} proves the first assertion of Theorem~\ref{thm:optimal-enriched-centre}.
Kong--Zheng \cite[Theorem~5.3]{KongZhengEnriched} identify this centralizer with the underlying
braided category of the enriched centre. Specifically the hom-object between
boundary objects $X,Y$ has $u$-component
$\operatorname{Hom}_{\F_J}(\iota(u)\otimes X,Y)$, using the underlying
object of the central lift. In the centre, between objects of $\C$, these
enriched homs are supported in degree zero.

\paragraph*{A test for an individual simple.} In $Z(\F_J)$ a simple $Z$ belongs to
the image of $\C$ precisely when its double braiding with each $\iota(u)$ is the identity. Write $m_Z$ for this monodromy character of $U$ and $\mathbf1_{\C}$ for the indicator of membership. With the positive Hopf-link convention for $S$ we have
\[
 m_Z(u)=\frac{S_{\iota(u),Z}S_{00}}{S_{\iota(u),0}S_{0Z}},\qquad
 \mathbf1_{\C}(Z)=|U|^{-1}\sum_{u\in U}m_Z(u).
\]
The neutral test is invariant under inversion of the crossing convention.
Tensor products, braidings, duals and twists of the selected objects are
the restrictions in the ordinary centre. Nondegeneracy of the pairing $b_U$ induced by $b$ on $J^\perp/J$ gives a
unique $v$ with $m_Z(u)=b_U(u,v)^{-1}$, so $\iota(-v)\otimes Z$ is neutral.

\paragraph*{The lower bound.}
The centralizer of the image in an arbitrary centre may have
noninvertible simples. Its Witt class nevertheless forces a
lower bound on its dimension. Maximal isotropy makes $U$ anisotropic. Its pointed
category has no nontrivial connected étale algebra. Suppose a fusion
category $\mathcal D$ admits a braided embedding $\C\hookrightarrow Z(\mathcal D)$.
Its centralizer $\mathcal X$ is nondegenerate and has Witt class
$-[\C]=[\PP_U^{\rev}]$. A maximal connected étale algebra $D\in\mathcal X$
reduces it to its unique completely anisotropic representative, hence
$\mathcal X_D^0\simeq_{\rm br}\PP_U^{\rev}$. Consequently
\[
 \FP(\mathcal X)=|U|\,\FP(D)^2,\qquad
 \FP(\mathcal D)\ge\sqrt{|U|\,\FP(\C)}.
\]
Equation \eqref{eq:enriched:centre} attains equality. At equality the complement is braided
equivalent to $\PP_U^{\rev}$ and all minimizing boundaries are categorically
Morita equivalent. The latter uniqueness is at the level of fusion-category
Morita classes. The physical ribbon marking in \eqref{eq:enriched:centre} comes from the lattice.

\paragraph*{The pivotal character.} For odd $n$, $\rho\in Q$ and
$\epsilon=1$. For even $n$,
\[
 \rho\equiv\frac n2\omega_1\pmod Q,
 \qquad j=M\rho=\frac{nM}{2}\omega_1\quad\text{in }G,
 \qquad \epsilon(g)=b(j,g).
\]
The class $\omega_1$ has order $nM$. Its $2$-primary component
generates a nondegenerate cyclic summand of order $2^s$, $s=v_2(n)+v_2(M)$, since its self-pairing has odd numerator $n-1$. We call this the long summand and the blocks in its $2$-primary orthogonal complement short. Their exponents divide $M$ by the elementary divisors of $P/MQ$. Thus $j$ is the unique involution of the long summand and has no short component. In additive notation the form on the long summand is $ux^2/2^{s+1}$ with $u$ odd.

If $s\ge3$, then $j$ is isotropic. Extend $\langle j\rangle$
to a maximal isotropic $J$; isotropy implies $J\subset j^\perp$.
If $s\le2$, an isotropic element must have even long coordinate.
There are no short $2$-blocks unless $v_2(n)=v_2(M)=1$; in that
case their quadratic values are $0$ or $1/2$, which cannot cancel
the odd eighth contributed by an odd long coordinate. With no
short block the nonzero long value likewise cannot cancel.
Hence every isotropic subgroup is orthogonal to $j$ at these
small exponents. Odd-primary subgroups are automatically orthogonal
to $j$. This proves the required existence of a maximal isotropic
$J$ with trivial physical pivotal character in every case.

\subsubsection{Unimodular overlattices and the ribbon structure}\label{centre:whole}
Theorem~\ref{thm:witt}(3) proves that the whole category is a
Drinfeld centre exactly when $n$ is an odd square, uniformly in
$M$. Its proof gives an explicit Lagrangian: in the rational
quadratic space of $L=\sqrt M A_{n-1}$, use the reflection and
four-square isometry there to place
the following lattice (here $N$ is a lattice symbol)
\[
 N=E_8^{(n-1)/8},\qquad
 E_8=D_8\cup\big((\tfrac12,\ldots,\tfrac12)+D_8\big),
 \qquad D_8=\{x\in\Z^8:\textstyle\sum x_i\in2\Z\},
\]
and set $L_+=L+(N\cap L^*)$. The proof in that theorem shows
directly that $L_+$ is even and self-dual. Its quotient
$J=L_+/L$ has order $\sqrt n\,M^{(n-1)/2}$ and is Lagrangian
in $G$. Since $n$ is odd, the pivotal character is trivial.
Equation~\eqref{eq:enriched:centre}, with the inherited charged
conformal structure, therefore gives the ribbon equivalence
\[
 \C\simeq_{\rib}Z\!\left(\C_{V_{L_+}}\right).
\]
The construction allows $n$ and $M$ to have common prime factors.

\paragraph*{Integral models.} A basis of $L_+$ can be obtained
from the lattice sum by Hermite normal form. This gives an even
positive definite integral Gram matrix $B_+$ of determinant one
and an integral inclusion matrix $D$ with
$D B_+D^{\mathsf t}=M\operatorname{Cartan}(A_{n-1})$.
For $(n,M)=(9,3)$ its Lagrangian has invariant factors $(3,3,3,9)$.
For $(25,5)$ it has eleven factors of order five and one of order twenty-five.
For $(49,7)$ the index is $7^{25}$. In each case the pair
$(B_+,D)$ determines the embedding independently of the
rational coordinates used to construct it.

\subsubsection{Reconstruction from the cyclic grading}\label{centre:cyclic}
Even when the grading group is cyclic, the sequence
$0\to T\to G\to P/Q\to0$ need not split. A choice of lift of
the generator determines the correction when two degrees add
past $n$. It also determines the charge that enters the tensor
product on returning to degree zero.
Here $\B$ denotes the neutral component of $\C_A$ for the grading from $H$, the spherical category of Corollary~\ref{cont:uniform:fc:h3}. Put $\E=Z(\B)$. For $t\in T$ (a charge in the cyclic formulas), the central lift $j(t)$ of $U_t$ has
the reverse root braiding, and has twist $q(t)^{-1}$. The central marking is
part of the construction. Write $m_Y(t)$ for the double braiding of
$j(t)$ with a simple $Y$ of $\E$. Positive crossing is used throughout.

\paragraph*{Cyclic labels.} Let $\omega=\omega_1$, $u=n\omega\in T$, and
$\chi(t)=b(\omega,t)$. With integral root coordinates of sum zero,
$\chi(t)=\ee(t_1/M)$ and $u=(n-1,-1,\ldots,-1)\bmod M$.
The simples of $\C$ are in bijection with the following pairs:
\begin{equation}
 0\le a<n,\qquad Y\in\operatorname{Irr}(\E),\qquad
                     m_Y(t)=\chi(t)^a\quad(t\in T).
 \label{eq:enriched:labels}
\end{equation}
For two such labels $(a,Y),(b,Z)$ let $r$ denote the residue of $a+b$ in $[0,n-1]$ and let
$\delta=\lfloor(a+b)/n\rfloor$. In the resulting category,
\begin{equation}
 (a,Y)\otimes(b,Z)=(r,\,j(\delta u)\otimes Y\otimes Z).
 \label{eq:enriched:product}
\end{equation}
This formula extends additively to tensor products with several summands.
The twist and dimension of an individual pair are
\begin{equation}
 \theta_{(a,Y)}=(-1)^{a(n-1)}\ee\!\left(\frac{a^2(n-1)}{2Mn}\right)\theta_Y,
 \qquad d_{(a,Y)}=(-1)^{a(n-1)}d_Y. \label{eq:enriched:twist}
\end{equation}
For $a>0$ the dual label is $(n-a,j(-u)\otimes Y^*)$. At $a=0$ it is
$(0,Y^*)$. The root character of $j(u)$ is $\chi^{-n}$, so \eqref{eq:enriched:product} lands in
the specified sector even when $\chi^n\ne1$.

\paragraph*{Associator and braiding.} Put $D_t=t\boxtimes j(-t)$ in
$\PP_G\boxtimes\E$ and $D=\bigoplus_{t\in T}D_t$ with its diagonal
regular multiplication. Opposite braidings and inverse twists make it
a twist-free commutative algebra. The reconstruction equivalence
\eqref{cont:tt:tt:center} gives
\begin{equation}
 \C\simeq_{\rib}(\PP_G\boxtimes\E)^{0}_D.\label{eq:enriched:gluing}
\end{equation}
A simple pair $(g,Y)$ centralizes $D$ exactly when $m_Y(t)=b(g,t)$.
The free local module of such a pair is simple by free--forgetful
adjunction: tensoring by $D_t$ changes the first label by $t$, so no
nonidentity term stabilizes it. All simple local modules occur this way,
since they are quotients of free modules on a simple summand of their
underlying objects, and locality forces that summand's monodromy to be
trivial. Each orbit meets $g=a\omega$ exactly once. For two pairs,
bringing $(a+b)\omega$ back to $r\omega$ inserts $j(\delta u)$, giving
\eqref{eq:enriched:labels}--\eqref{eq:enriched:twist}. Concretely all coherence maps are those of free induction and
tensoring over $D$ in \eqref{eq:enriched:gluing}. This specifies all ribbon operations even
when a simple-object relabelling changes the displayed multiplication rule.

\paragraph*{The boundary input.} The based ring $K_0(\B)=R_M(A_{n-1})$ of Corollary~\ref{cont:actualR2} has a stratum for
each $w\in S_n$, with charges $T/(1-w)(\Z/M)^n$ and total rank
$\prod_{l=1}^{n-1}(M+l)$. For $\alpha_i$ a simple root, the root object $X_i=Y_i$
satisfies $X_i^2=\bigoplus_{t\in\langle\alpha_i\rangle}U_t\oplus MX_i$.
At $M=1$ this reduces to the negative Fibonacci--Hecke case. Formula \eqref{eq:enriched:gluing}
uses the spherical tensor category determined by the extension.
Fusion coefficients alone do not determine its associator.

For the entire multiplication in this neutral ring, put $E=(\Z/M)^n$, $s_i=(i\,\,i+1)$, $H_w=(1-w)E$, and $e_K=|K|^{-1}\sum_{a\in K} z^a$ for a subgroup $K\subset E$, where $z^a$ is the group basis of $\mathbb C[E]$. Use braid
generators $h_i$ with $h_i z^a=z^{s_i a}h_i$ and
$h_i^2=1+\sqrt M e_{H_{s_i}}h_i$. If $h_w$ is a reduced word, the
simple basis and its multiplication are ordinary products in this algebra:
\[
 B_{g,w}=M^{(n-\#\mathrm{cycles}(w))/2}z^g e_{H_w}h_w,
 \qquad g\in T/H_w.
\]
This is the charged Hecke multiplication of Theorem~\ref{thm:RM}.

\subsubsection{Reversibility at shared primes and the adjoint subcategory}\label{centre:reversibility}
The inverse to \eqref{eq:enriched:gluing} can be seen by
performing the two diagonal reductions in the opposite order.
Index the currents now by the charges to which they induce, so $J_h=M_a$ for $h=-Ma\in H$. The grading graph in $\C\boxtimes\PP_G^{\rev}$ is generated by $(J_h,-h)$. The centre of the neutral component is the local
reduction by this graph. Writing $m_X(J_h)$ for the monodromy of $X\in\C$ with $J_h$, we represent its simple objects by $[X,l]$ with
$m_X(J_h)=b(-h,l)$, modulo $(X,l)\sim (J_hX,l-h)$, and $j(t)=[1,t]$.
Both diagonal reductions may be performed in the triple product
$\PP_G\boxtimes\C\boxtimes\PP_G^{\rev}$.

First reduce by $(t,1,-t)$, $t\in T$. A local pointed pair $(g,l)$ has
$g+l=c\in H$. Its other invariant is the character $\lambda(h)=b(-h,l)$.
These invariants label the quotient bijectively: $b$ is perfect,
$H^\perp=T$, and the character determines $l$ modulo $T$. Its self-braiding
is $q(c)\lambda(c)$ and its pivotal sign is $\epsilon(c)$. The pure
characters $(0,\lambda)$ thus form a Tannakian pointed subcategory, with
trivial pivotal sign. The remaining graph has components
$(J_h,-h,b(h,-))$. Its monodromy on $(X,c,\lambda)$ is
$m_X(J_h)\lambda(h)^{-1}$. The map
\[
 X\longmapsto (X,0,m_X(J_{(-)}))
\]
on homogeneous objects is a ribbon tensor embedding into this centralizer
using the symmetric pure-character factor; extend by direct sum on mixed
objects. Composing with free induction is fully faithful because any nonidentity
graph translate changes $c$. It is essentially surjective because every orbit
has a unique representative with $c=0$. Reordering the two commutative
reductions gives \eqref{eq:enriched:gluing}; the two graph groups have disjoint support in the
outer and bulk coordinates and centralize each other. In particular this
argument does not require the restricted pairing on $T$ to be nondegenerate.

\paragraph*{An intrinsic common subcategory.} The entire pointed subcategory of
$\E$ consists of the $j(t)$. Indeed, the forward graph description has
free orbits, and a simple induced from $(X,l)$ has Frobenius--Perron
dimension $\FP(X)$. By Corollary~\ref{cont:lb:lb:invertibles}
the bulk invertibles are precisely the $J_h$. Applying
a graph translate therefore puts every invertible into the form $[1,t]$
with $t\in T$, uniquely. In particular the central lift of an individual
boundary invertible $U_t$ is unique. In \eqref{eq:enriched:labels} the sector $a=0$ is the
centralizer of these lifts. In the reconstructed bulk the currents
are represented by $(h,1)$ prior to normalizing the external label.
Their pairing with $(g,Y)$ is $b(h,g)$, which is identically one
exactly when $g\in T$. The centralizer theorem for adjoint subcategories gives
\[
              \boxed{\C_{\ad}\simeq_{\rib}Z(\B)_{\ad}}.
\]
Here the adjoint subcategory is generated by the constituents of $X\otimes X^*$.

\paragraph*{Transparent objects of this subcategory.} They have group
$R=T\cap H$, cyclic of order $d=\gcd(n,M)$. The self-braiding of the
generator $r=(n/d)M\omega$ is
\[
 q(r)=(-1)^{(n/d)(M/d)(n-1)}.
\]
The sign twist is unambiguous since $\epsilon$ is trivial on $T$.
Thus the common adjoint subcategory has Tannakian transparent part except
when $v_2(n)=v_2(M)>0$, where the displayed generator has negative
self-braiding. This explains how a nontrivial transparent part can persist
in the neutral sector of two modular categories.

\paragraph*{An ordinary centre with a known boundary ring at every level.}
Taking $J=0$ in \eqref{eq:enriched:centre} gives $\C=\Cent_{Z(\C_A)}(\PP_G^{\rev})$ up to
ribbon equivalence. The boundary $\C_A$ consists of the $G/T$ charge
translates of $\B$. Local charges are invertible, lift centrally, and add
in $G$. Hence its based ring is $\Z[G]\otimes_{\Z[T]}K_0(\B)$ and its rank is
$n\prod_{l=1}^{n-1}(M+l)$. This larger boundary keeps the explicit
multiplication in Section~\ref{centre:cyclic} even when $\C$ itself is not a centre.

\subsubsection{When a pointed direct factor suffices}\label{centre:pointed}
In the minimum dimension problem the complement lies in a
larger centre. If we ask for a pointed factor inside $\C$
itself, the only possible factors come from the currents.
Let $h$ be the largest divisor of $n$ prime to $M$, and write $H_0$ for
the subgroup of $H$ of order $h$. Its complementary form in $G$ is
$W=H_0^\perp$. The current pairing on cyclic labels is $\ee(-Mab/n)$.
Every nondegenerate current subgroup is contained in $H_0$, whose whole
pairing is nondegenerate. The Müger centralizer of this pointed factor has
Witt class $[W]$. The primes in $|W|$ divide $M$, and the order of
$H_0$ is prime to $M$. Hence no smaller internal pointed factor can make
a nonzero primary part of $[W]$ disappear. The maximal factor works
exactly when $W$ is metabolic. The lattice algebra lies in this
centralizer by the charged monodromy, and its local category there is $\PP_W$,
so a Lagrangian subgroup of $W$ on which $\epsilon$ is trivial gives the spherical boundary by extension of $A$.

\paragraph*{A closed test.} Write $b_0$ for the squarefree part of $n$
(the product of primes of odd valuation). The following include all shared primes.
\begin{itemize}
\item If $n$ is odd, put $D=(-1)^{(n-1)/2}b_0$. The condition is
$\gcd(M,b_0)=1$ and $(D/p)=1$ whenever $v_p(M)$ is odd. Use the
Kronecker symbol at two. In particular the least order of the anisotropic
representative for the \emph{whole} bulk is
\[
 b_0\!\!\prod_{\substack{p:\ v_p(M)\ \mathrm{odd}\\(D/p)=-1}}p^2 .
\]
\item If $4\mid n$, the condition is that $M$ be odd and $Mn/h$ be a square.
\item If $n\equiv2\pmod4$, the condition is that $M$ be odd,
$Mn/h$ be a square, and $M$ be a sum of two integral squares.
\end{itemize}

\paragraph*{Derivation.} Section~\ref{detail:residual-discriminant}
gives the complete primary reduction, including shared primes.
For odd $n$, a prime of odd valuation in $n$ cannot divide
$M$ if $W$ is metabolic. At every remaining prime of odd valuation in $M$,
the even-dimensional residual form is split exactly when its
signed determinant has symbol $(D/p)=1$, with the binary
Gauss-sign test at two. For the order of the anisotropic part of $G$, every prime of odd valuation in $n$ contributes one line, including a shared prime by the same primary reduction. Each nonsplit even-dimensional test contributes a plane. This gives the first criterion and its displayed order.

For even $n$, a shared two is excluded by its primitive eighth
Gauss phase. At odd $M$, square order of $W$ is equivalent to
$Mn/h$ being a square. At an odd prime of odd valuation in $M$
the remaining signed-determinant test is
$((-1)^{n/2}/p)=1$. It is automatic when $4\mid n$; when
$n\equiv2\pmod4$ it is the sum-of-two-squares condition.
These are precisely the remaining two criteria.

\paragraph*{Minimal complement after extracting $H_0$.} Apply \eqref{eq:enriched:centre} in the
centralizer of $\PP_{H_0}$, replacing $G$ by $W$. This gives
$\C\simeq\PP_{H_0}\boxtimes\Cent_{Z(\F)}(\PP_{U_W}^{\rev})$
where $U_W$ is the anisotropic reduction of $W$ and $\F$ is the category of right modules in this centralizer over the associated overlattice algebra. The minimum for $\FP(\F)$ is
relative to the extracted factor. The full-bulk minimum in Section~\ref{centre:optimal} also
includes the anisotropic part of $H_0$.

\subsubsection{The examples of two, three and twenty-five slots}\label{centre:examples}
\paragraph*{Ten simples at $V_{2,4}$.} Let $\mathcal N_+$ be Evans--Riesen's
spherical near-group category with $U^2=1$, $UR=R$ and
$R^2=1+U+2R$. In $\E=Z(\mathcal N_+)$ let $f=j(\alpha_1)$ be its
central fermion. The category $\C$ has the same ten simple labels as
$\E$, six of even monodromy and four of odd monodromy under $f$.
Write $(-1)^{p(X)}$ for this monodromy, with $p(X)\in\{0,1\}$. Under this identification,
\[
 X\otimes_{\C}Y=f^{p(X)p(Y)}\otimes_{\E}X\otimes_{\E}Y,
 \qquad \theta_{\C}(X)=
 \begin{cases}\theta_{\E}(X)&p(X)=0,\\
 -\ee(1/8)\theta_{\E}(X)&p(X)=1.
 \end{cases}
\]
Evans--Riesen \cite[Theorem~12.2 and Proposition~7.2]{EReven} independently give the graph
relation and the physical twists used here. Use their labels $A_i,B_i$ for simples in this example. The simple $A_1$
has bulk weight $-3/8$ and centre representative of twist $1$.
The odd bulk object $B_1$ is self-dual; the dual of its centre representative
is the representative of $B_5$. The bulk square of $B_1$ therefore contains
the unit, and its centre square contains $f$ with multiplicity one and the
unit with multiplicity zero. In the minimal enriched realization the
lattice group is $\Z/4$ with $q(x)=\ee(x^2/8)$ and no nonzero isotropic
element. The only nonidentity bulk invertible is a fermion, which also
rules out extracting a nontrivial pointed modular factor.

\paragraph*{A shared prime at $V_{3,5}$.} Here $G\cong\Z/3\oplus\Z/9$
and $H_0=0$. Choose the order-three $J=\langle3\omega_1\rangle$.
It is isotropic, $J^\perp=T$, and $U=T/J\cong\Z/3$ has generator
$[\alpha_1]=[\alpha_2]$ and $q_U(x)=\ee(x^2/3)$. Thus $\C$ consists
of the objects with trivial monodromy against one order-three central simple
of twist $\ee(-1/3)$. The bulk has 84 simples and the centre containing it
has 252. Alternatively \eqref{eq:enriched:labels} gives three sectors of ranks $30,27,27$, with
carry $j(2\alpha_1+\alpha_2)$ in \eqref{eq:enriched:product}. The character counts here use the
actual labels of Theorem~\ref{cont:h4:thm:recognition}; the metric calculation uses only
the $A_2$ Gram matrix.

\paragraph*{A uniform family at $V_{25,k}$.} Every $k\ge3$ gives a pure centre.
For example $M=5$ gives the even unimodular rank-24 certificate of Section~\ref{centre:whole}.
Its index is $5^{13}=1,220,703,125$. This conclusion is independent
of any uniqueness assertion about a fusion category with charged Hecke
fusion rules.

The centre and anisotropic reduction arguments use
\cite[Corollaries~3.30, 3.32, 5.9 and Theorem~5.13]{DMNO}
and \cite[Theorem~3.13 and Corollary~3.27]{DGNO}.

\endgroup
\endgroup

\Needspace{9\baselineskip}
\section{Condensation and pointed factors}\label{main:C3}
For three slots the masses $4$ and $7$ give a simple comparison.
In both cases the current group splits off and its centralizer is a Drinfeld centre. A boundary for this centralizer is obtained by condensing a Lagrangian subgroup of $T=Q/MQ$ in the neutral boundary. At mass $4$ we take the doubles in $Q/4Q$. At mass $7$
we take an isotropic line in $Q/7Q$. The first subgroup is
Weyl invariant and the second is not. Both boundaries have rank $24$, with four
invertible objects at mass $4$ and seven at mass $7$.

In general the quadratic form on the orthogonal complement of the pointed factor decides whether a Lagrangian subgroup exists. To compute the fusion rules for a given subgroup
$I$ we have to keep track of its translates. A permutation $w$
transports the right action of $I$ to an action of $wI$.
The intersection $I\cap wI$ controls the simple summands over
$w$. Comparing the two multiplications on this intersection
will give their labels and the coefficients of their products.

\begingroup
\subsection{The criterion for condensation}\label{app:dossier-4}
Let $H_0$ be the largest nondegenerate subgroup of currents.
Removing $H_0$ leaves two related categories. The first is its
centralizer in $\mathcal C$. The second is the category of local modules
over the lattice algebra in that centralizer. The local modules form a pointed category whose discriminant form represents the Witt class of the centralizer.
\begingroup
\let\mathscr\mathcal

\subsubsection{The pointed factor and its complement}\label{detail:main-theorem}
\label{ho2:sec:main-classification}
Put $e(x)=\exp(2\pi i x)$. As before,
$Q=A_{n-1}$, $P=Q^*$, $G=P/MQ$, $T=Q/MQ$ and $H=MP/MQ$.
The pointed ribbon category
$\mathcal P_G$ has self-braiding $q(g)=e((g,g)/(2M))$ and pivotal
character $e((\rho,g))$. Let $H_0\subset H$ be its subgroup of order
the largest divisor of $n$ prime to $M$. Put $W=H_0^\perp\subset G$.
Orthogonality is for the symmetric pairing associated with $q$.
Throughout this section $W$ denotes this residual metric group.
We write $S_n$ for the Weyl group. Put
$\mathcal C=\Rep(V_{n,k})$. In the formulas for the ring
$R_M(A_{n-1})$, $\mathcal B$ denotes the neutral boundary
$\mathcal B^0$ of Section~\ref{main:C1}, written $\mathcal B_0$ in Part~II. Its root generators are denoted by
$X_i$ (the $Y_i$ of Part~II).

Restrict the current monodromy characters of $\mathcal C_A$ to $H_0$. Write $\mathcal D_0$ for the component with trivial restricted character. It contains $\mathcal B$, and the charges $U_g$ with $g\in W$ have central lifts there by restriction of their half-braidings.

\begin{theorem}[Pointed factors and condensed boundaries]\label{thm:condensed-boundary-classification} For all $n\ge2$, $M\ge1$, the following hold.
\begin{enumerate}
\item The maximal nondegenerate pointed factor of $\mathcal C$ is
$\mathcal P_{H_0}$. The Witt class of $\mathcal C$ is $[\mathcal P_G]$.
With its inherited spherical structure $\mathcal D_0$ satisfies
\[
 \mathcal C\boxtimes\mathcal P_W^{\rm rev}
 \simeq_{\rm rib}\mathcal P_{H_0}\boxtimes Z(\mathcal D_0),
 \qquad K_0(\mathcal D_0)=\mathbb Z[W]\otimes_{\mathbb Z[T]}R_M(A_{n-1}).
\]
In particular all fusion coefficients of $\mathcal D_0$ are specified
in every rank and mass. Its rank is $[W:T]\prod_{j=1}^{n-1}(M+j)$.
\item The unmodified category $\mathcal C$ is braided equivalent to a
pointed category times a Drinfeld centre if and only if $W$ is metabolic.
Whenever this holds there is a ribbon equivalence with the VOA
marking. Choose a Lagrangian $I\subset W$ and let $\mathcal F_I$
be the modules of its central group algebra in $\mathcal D_0$. Then
\[
       \mathcal C\simeq_{\rm rib} \mathcal P_{H_0}\boxtimes Z(\mathcal F_I).
\]
If $W$ is metabolic, the physical pivotal character is trivial on it.
Indeed, for odd $n$ the character is trivial on $G$, and for even $n$
metabolicity forces $M$ to be odd.
In general choose $I$ maximal isotropic in $W$ with trivial pivotal character, maximal also among all isotropic subgroups. For $U=I^\perp/I$ in $W$ we have $\mathcal C\boxtimes\mathcal P_U^{\rev}\simeq_{\rib}\mathcal P_{H_0}\boxtimes Z(\mathcal F_I)$ with $\mathcal F_I$ defined by the same construction. This pointed correction has least order (Sections~\ref{detail:stable-product} and~\ref{detail:residual-discriminant}).
\item Without an extra external factor one can use local modules to
retain the entire root boundary $\mathcal B$, with $K_0(\mathcal B)=R_M(A_{n-1})$.
In this formula $j$ is its central marking of the reverse root charges:
\[
 \mathcal C\simeq_{\rm rib}
 (\mathcal P_G\boxtimes Z(\mathcal B))^{\rm loc}_{\oplus_{a\in T}a\boxtimes j(a)^*}.
\]
When $M=1$, $T$ is trivial and the result is the pointed factor times
the centre of $\cF^-_{n-1}$ by Theorem~\ref{thm:k3}. At higher mass the square of each simple-root generator in $\mathcal B$
is $X_i^2=\sum_{a\in\langle\alpha_i\rangle}U_a+M X_i$.
\end{enumerate}

\end{theorem}

\begin{corollary}[Fusion after Lagrangian condensation]\label{cor:condensed-boundary-fusion} If $W$ is metabolic, the
fusion rules of the further boundary $\mathcal F_I$ are determined for
every Lagrangian $I\subset W$. In the permutation-invariant presentation of Section~\ref{detail:even-code-corner}, choose normalized root-of-unity multiplication coefficients and write $\sigma(x,y)$ for the scalar multiplying the chosen map from the tensor product of charges $x,y\in I$ to $x+y$ in the central algebra. In the condensation formulas $K_w$ denotes the intersection $I\cap wI$ for $w\in S_n$, replacing the earlier notation for a lattice operator. The simple labels of $\mathcal F_I$ above $w$ are
the functions $b:K_w\to U(1)$ with $b(0)=1$ and
\[
 \frac{b(x)b(y)}{b(x+y)}=
 \frac{\sigma(x,y)}{\sigma(w^{-1}x,w^{-1}y)}.
\]
There are $|K_w|$ such labels. For the charged Hecke algebra on $W$ let $e_x$ project to the
character $y\mapsto q(x+y)/(q(x)q(y))$ of $W$, and write
$h_w$ for the normalized braid word, so that
$h_i^2=1+\sqrt M\sum_{s_i x=x}e_x h_i$ for a simple reflection
$s_i$. Then the integral simple basis is
\[
 X_{b,w}=\sqrt{\frac{|I|}{|K_w|}}\sum_{x\in K_w}b(x)e_xh_w .
\]
The standard Hecke multiplication followed by finite Fourier inversion
gives each coefficient. Section~\ref{ho2:sec:even-code-corner} proves
this based-ring identification, including the binary signs. The subgroup cochains are found by finite additive equations;
Section~\ref{detail:binary-lagrangian-choices} gives explicit
cochains and a procedure for computing a single product.
The spherical tensor category is obtained by condensation.
The fusion coefficients alone need not specify its associator.

\end{corollary}

\begin{proof}[Proof of Theorem~\ref{thm:condensed-boundary-classification}
and Corollary~\ref{cor:condensed-boundary-fusion}]
Section~\ref{centre:pointed} proves that the maximal pointed
factor is $\mathcal P_{H_0}$ and that its centralizer is Witt
trivial exactly when $W$ is metabolic. Section
\ref{ho2:sec:stable-product} constructs $\mathcal D_0$ from the
actual charged boundary, proves the displayed ring and rank,
and condenses the specified central algebra of $I$. The
compatible pivotal choice is proved in Section~\ref{centre:optimal};
its anisotropic-kernel argument also proves minimality.
These give (1) and (2).

The free diagonal reconstruction of Sections
\ref{centre:cyclic}--\ref{centre:reversibility} gives (3), with
all tensor constraints induced by the same local algebra.
Its boundary is the marked category of
Section~\ref{cont:allrank-h3}, whose ring was proved independently
in Corollary~\ref{cont:actualR2}. Finally Section
\ref{detail:even-code-corner} proves the corollary's complete
subgroup-cochain formula and identifies its integral basis.
\end{proof}

\subsubsection{An obstruction in rank one}\label{detail:rank-one-counterexample}
The obstruction at $V_{2,4}$ in Section~\ref{centre:examples}
can also be read from the rank-one classification. In the notation
of Evans--Riesen \cite[Theorem~12.2]{EReven} the parameters are
$n_{\rm ER}=2$, $k_{\rm ER}=1/2$.

With $t=2+\sqrt3$, the Frobenius--Perron dimensions in their labelling are $1$ for $V,J$,
$t$ for $X,Y$, $t+1$ for $A_1$, and $t-1$ for
$B_1,\ldots,B_5$. Thus the only invertibles are $V,J$, and their
subcategory is $\mathrm{sVec}$. No nontrivial nondegenerate
pointed factor can split off. The discriminant group of the
actual even lattice is $\Z/4$ with $q(x)=e^{2\pi i x^2/8}$;
it has no nonzero isotropic element. The centre comparison
therefore gives a nonzero Witt class. This proves the braided
obstruction without the higher-rank constructions.

\subsection{Higher central charges and examples of condensation}
If $\mathcal C$ splits as a pointed factor times a centre, its Frobenius--Perron dimension restricts the square class of the order of the pointed factor. The higher Gauss sums give a second test for a ribbon equivalence. They also make explicit the effect of the
shift of the conformal vector. We calculate them first, then
give the boundary construction in which the residual pointed
category occurs.

\subsubsection{Higher central charges at coprime exponents}\label{detail:gauss-signature}
Write $r=n-1$, $b=n(n-1)/2$, $M=k-2$, $x=t^{-1}$ and
$P_n(z)=\sum_{w\in S_n}z^{\ell(w)}$.
Let $G=P/MQ$, of order $nM^r$, and give its pointed category the
actual charged marking
\[
 q_G(v)=\exp(\pi i(v,v)/M),\qquad
 \epsilon(v)=\exp(2\pi i(\rho,v)),\qquad
 \theta(v)=q_G(v)\epsilon(v).
\]
Here $q_G$ is self-braiding. Write $\mathcal C=\operatorname{Rep}(V_{n,k})$.
Strong rationality and the formulas for the positive and vacuum columns
of Theorems~\ref{thm:marked-rational} and~\ref{cont:h4:thm:recognition} give

\[
 \sqrt{\operatorname{FPdim}\mathcal C}=\sqrt{|G|}\,P_n(t),
 \qquad
 \sqrt{\dim\mathcal C}=\sqrt{|G|}\,P_n(x).
\]
Here $\dim$ of a category means $\Dim$. For a modular category $\mathcal X$ let $\xi_m(\mathcal X)$ denote the phase of $\sum_{X\in\Irr\mathcal X}(\dim X)^2\theta_X^m$ when this sum is nonzero.
The positive real square root is used in both formulas.
For every positive integer $m$ prime to the twist orders of both categories,
\[
        \xi_m(\mathcal C)=\xi_m(\mathcal P_G).
\]
In particular whenever $\mathcal C\simeq\mathcal P\boxtimes Z(\mathcal F)$
as braided fusion categories with $\mathcal P$ pointed, the order
$|\operatorname{Irr}\mathcal P|$ has the square class of $nM^{n-1}$.
An actual ribbon equivalence further forces
$\xi_m(\mathcal P)=\xi_m(\mathcal P_G)$ at all common admissible indices.

\paragraph*{Dimension and sign.}
Let $s$ be the analytic character matrix and $U$ the simple indexing its positive column. This module has lowest weight $h_*=-M(\rho,\rho)/2$ and a one-dimensional bottom. In the expansion of its principal measure as a sum of counting measures on Weyl graphs, Theorem~\ref{cont:h4:thm:recognition} gives coefficients $1/n!$, and for the vacuum coefficients $\mathrm{sgn}(w)/n!$ (a translation of the vacuum
comb does not change its zero Fourier coefficient). The covolume on the
$w$-graph is $\sqrt n\,t^{-r/2}\det(t-w)$, with determinant on the
reflection Cartan. The trivial and sign Molien formulas for the
symmetric group are
\[
 \frac1{n!}\sum_w\frac1{\det(1-xw)}
 = \frac1{\prod_{j=2}^n(1-x^j)},\qquad
 \frac1{n!}\sum_w\frac{\mathrm{sgn}(w)}{\det(1-xw)}
 = \frac{x^b}{\prod_{j=2}^n(1-x^j)} .
\]
Their quotient gives $\operatorname{FPdim}U=t^b$, using the
positive-column theorem. The absolute coefficient of the vacuum
high-temperature asymptotic is
\[
 s_{0U}=\frac{t^{-r/2}}{\sqrt n}\,
 \frac{x^b}{\prod_{j=2}^n(1-x^j)}
 =\frac1{\sqrt{|G|}P_n(t)}>0.
\]
Indeed $P_n(x)=x^bP_n(t)$ and $(1-x)\sqrt t=\sqrt M$.
This uses the VOA-normalized analytic matrix $s$. From
$s_{iU}/s_{0U}=\operatorname{FPdim}(i)$ and $U\cong U^*$, symmetry and
$s^2$ equal to charge conjugation give the claimed Frobenius--Perron
dimension.

Put $a=-\rho+Q$ and write $d(-)$ for categorical dimension. For an
extension $\sigma$ of $t\mapsto t^{-1}$, the quadratic conjugation
calculation of Lemma~\ref{trace:galois}, as used in the proof of
Theorem~\ref{thm:marked-rational}, identifies
$\sigma\circ\operatorname{FPdim}$ with the
open-link character at $J_a$. The open-link character at $U$ sends
$J_a$ to $1$, so the monodromy of $J_a$ with $U$ equals $d(J_a)^{-1}$.
Evaluating the character $\sigma\circ\FPdim$ at $U$ gives
\[
 d(U)=d(J_a)t^{-b},\qquad
 d(J_a)=\exp(-2\pi iM(\rho,\rho))\in\{1,-1\}.
\]
Here $2\rho\in Q$, and the sign is the established dimension
character of the distinguished currents. Since $s_{0U}=s_{00}d(U)$,
we have $|s_{00}|^{-1}=\sqrt{|G|}P_n(x)$ and
$\mathrm{sgn}(s_{00})=d(J_a)$.

\paragraph*{The charged Gauss phase.}
The VOA $T$ matrix is $\exp(-2\pi i c/24)\,\theta$ and $c=r-12M(\rho,\rho)$.
Comparing the VOA relation $(sT)^3=s^2$ with the positive-square-root
normalization of the categorical $S$ gives
\[
 \xi_1(\mathcal C)=\mathrm{sgn}(s_{00})\exp(2\pi i c/8)
 =\exp(2\pi i r/8-\pi i M(\rho,\rho)).
\]
In the second equality we used $2(\rho,\rho)\in\mathbb Z$. For the
pointed category the unshifted metric Gauss phase is $\exp(2\pi i r/8)$
by Milgram's formula for $\sqrt M Q$.
The character $\epsilon$ is the bilinear pairing with $M\rho\in G$,
so completion of the square multiplies this sum by $q_G(M\rho)^{-1}$,
proving the equality of first central charges with the charged marking.
Both real embeddings of $P_n(x)$ are positive. Thus the sign of
$\tau(\sqrt{\dim\mathcal C})$ equals the sign of
$\tau(\sqrt{|G|})$ for every absolute Galois automorphism $\tau$.
By \cite[Theorem~4.1]{NRWZ} these two quantities determine the
higher central charge at every exponent coprime to both
Frobenius--Schur exponents. This proves the assertion for the
inherited ribbon structures.

\paragraph*{Square class without a lattice extension.}
If a braided pointed factor has order $d$ and its complement is a
Drinfeld centre, then
$\sqrt{|G|/d}\,P_n(t)=\operatorname{FPdim}\mathcal F$.
The right side is totally positive. For example, squares of individual
Frobenius--Perron dimensions are eigenvalues of the positive
semidefinite integral matrices $N_XN_X^{\mathsf t}$, so their
conjugates are positive. Their sum has the same property. As
$P_n(t)$ is totally positive, $\sqrt{|G|/d}$ is totally positive
and hence rational. This proves the square-class condition even if
the equivalence is unmarked. On a distinguished nondegenerate subgroup
$H_0$ one may therefore replace $G$ by $H_0^\perp$ for its centralizer,
by dividing the dimension and Gauss charges by the pointed $H_0$
factor. At $\gcd(n,M)=1$ the result is the finite form on $Q/MQ$.
Equality of the higher charges is a numerical constraint and leaves
the Lagrangian algebra as a separate existence question.

\paragraph*{A ribbon obstruction visible without a lattice extension.}
For odd $n$ coprime to $M$, put $D=(-1)^{(n-1)/2}n$ and
\[
 s=\#\{p:v_p(M)\text{ is odd and }(D/p)=-1\}.
\]
If $s$ is odd, no pointed-times-spherical-centre ribbon equivalence is
possible. Indeed a nondegenerate subgroup of a cyclic primary current
group must be the whole primary group or zero. The square-class test
forces the unused part of $H$ to have square order. Each unused odd-primary
cyclic factor therefore has even length and is metabolic. Its marking is
ordinary since $\rho\in Q$. Its normalized first Gauss sum is one. Thus
the residual phase after removing any admissible pointed factor is that
of $Q/MQ$. Reducing to the finite-field forms as in the arithmetic section
gives $-1$ for every anisotropic plane, including the plane at two, and one
otherwise. This proves the assertion because a spherical Drinfeld centre
has phase one. For $n=3,M=2$ this argument alone already excludes the
proposed ribbon equivalence. The lattice construction below gives
the stronger braided obstruction and the minimal pointed correction.

\paragraph*{An obstruction to braided equivalence for every even size and mass.}
If $n$ and $M$ are both even, even an unmarked braided equivalence to
a pointed factor times a Drinfeld centre is impossible. Every possible
pointed factor has odd order by the current pairing, by Proposition~\ref{prop:pointed}.
The inherited phase $\exp(\pi i(n-1)/4-\pi iM(\rho,\rho))$
is a primitive eighth root since $M(\rho,\rho)$ is integral.
To remove a possible dependence on the choice of spherical structure,
extend the nontrivial real embedding $t\mapsto t^{-1}$ to a field
automorphism of $\mathbb C$. After applying it to the tensor category,
the global dimension is $|G|P_n(t)^2$, equal to its unchanged
Frobenius--Perron dimension. Thus the conjugate is pseudo-unitary.
The inherited Gauss phase remains a primitive eighth root, since the
conjugate of the chosen positive square root of the global dimension
can only change its new sign. Any two ribbon structures on the same
nondegenerate braided fusion category differ by monodromy with an
invertible of order at most two. Changing by such a $g$ multiplies the
Gauss sum by $\theta_g^{-1}$ by the balancing equation. Here the
only possible nontrivial $g$ is the order-two current. Its
self-braiding is $\exp(\pi iMn/4)=\pm1$, and its twist differs
from this by a sign, also after conjugation. The canonical positive
ribbon structure therefore still has primitive eighth phase.
A pointed metric category of odd order has fourth-root Gauss phase
by primary diagonalization. A pseudo-unitary Witt-trivial complement
has phase one by multiplicative central charge on the pseudo-unitary
Witt group \cite[\S5.5, Lemma~5.27]{DMNO}.
These facts contradict any proposed factorization, which would
persist under the field automorphism.

The same reasoning promotes the preceding odd-$n$ odd-$s$ obstruction
to unmarked braided equivalence. Here $s$ counts anisotropic primary
planes as in the preceding paragraph. There is no order-two current,
so the positive spherical structure after conjugation equals the
conjugated one. For any admissible pointed factor the square root of
the residual global dimension is a positive integer times $P_n(t^{-1})$:
its integer factor is the square root of $|G|/|\operatorname{Irr}
\mathcal P|$ from the square-class condition. Its conjugate is positive
as well. Thus the phase $-1$ of the putative complement remains $-1$
in the pseudo-unitary conjugate, a braided obstruction.

\subsubsection{A centre after adjoining the residual pointed category}\label{detail:stable-product}
\label{ho2:sec:stable-product}
The lattice extension gives a centre even when the residual form
is anisotropic. The point is to split off the same group $H_0$
from the category and the discriminant group before cancelling
the two copies. This leaves a boundary containing the neutral
category $\mathcal B$, also when $n$ and $M$ have common prime
divisors. Put $G=P/MQ$,
$H_0\subset H=P/Q$ as above with its metric embedding in $G$, and
$W=H_0^\perp\subset G$. Writing $\mathcal C_{n,M+2}=\mathcal C$, we have
\[
 \boxed{\displaystyle
 \mathcal C_{n,M+2}\boxtimes\mathcal P_W^{\rm rev}
       \ \simeq_{\rm rib}\ \mathcal P_{H_0}\boxtimes
                           Z(\mathcal D_0),\qquad
 K_0(\mathcal D_0)=\mathbb Z[W]\otimes_{\mathbb Z[T]} R_M(A_{n-1}).}
\]
Here $T=Q/MQ\subset W$, embedded by its central charges.
The boundary $\mathcal D_0$ is the neutral part of $\mathcal C_A$
for the grading coming just from $H_0$. Its simple labels can be
written $(g,w)$, $w\in S_n$, $g\in W/H_w$, $H_w=(1-w)(\mathbb Z/M)^n$.
To multiply, take the charged Hecke permutation rule and add the two
external $W$-charges. Its rank is
\[
          [W:T]\prod_{j=1}^{n-1}(M+j)
           =\frac{n}{|H_0|}\prod_{j=1}^{n-1}(M+j).
\]
This uses the spherical structure inherited by $\mathcal D_0$ from $\mathcal C_A$;
identifying the based ring makes no uniqueness assertion about
associators that realize that ring.

Indeed $Z(\mathcal C_A)=\mathcal C\boxtimes\mathcal P_G^{\rm rev}$.
For the diagonal subgroup of grading characters belonging to $H_0$,
condensation is precisely passage to the centre of the neutral
component $\mathcal D_0$. In the factorizations
$\mathcal C=\mathcal P_{H_0}\boxtimes\mathcal K$ and
$G=H_0\perp W$, that graph is Lagrangian in the two $H_0$ factors,
leaving the centre $\mathcal K\boxtimes\mathcal P_W^{\rm rev}$.
In the full $H$-grading the local charges run through $G$ and their
classes run through $G/T$. In $\mathcal D_0$ they run through $W$,
and $T$ is still its fully neutral charge subgroup. Thus the sectors
of $\mathcal D_0$ are the distinct $W/T$ translates of $\mathcal B$.
Half-braiding with any charged invertible allows translation through
arbitrary products, proving exactly the displayed based ring.

One can also take the external pointed correction of smallest possible
order. Let $I\subset W$ be maximal isotropic and let $U=I^\perp/I$
inside $W$ with its induced metric. At the level of braided categories,
\[
 \mathcal C\boxtimes\mathcal P_U^{\rm rev}\simeq_{\rm br}
    \mathcal P_{H_0}\boxtimes
    Z((\mathcal D_0)_{\mathbb C[I]}).
\]
The central group algebra forgetting into $\mathcal D_0$ is connected
because its charges are distinct invertibles. Its local reduction in
the centre removes the isotropic directions in the $W$ factor.
The subgroup $I$ can be chosen with trivial physical pivotal
character, so the minimum is attained as a ribbon equivalence.
For odd $n$ the character is trivial on $G$; for even $n$ and
odd $M$, $W$ has odd order. In the remaining case $H_0$ has
odd order, so $W$ and $G$ have the same $2$-primary form.
The complete pivotal-isotropic argument of
Section~\ref{centre:optimal} therefore applies to $W$ as well,
with $j=M\rho=(nM/2)\omega_1$. It gives a maximal isotropic
$I\subset j^\perp$ at every exponent. The anisotropic-kernel
argument in that section proves minimality of $|U|$.

At coprime levels $W=T$ and $\mathcal D_0=\mathcal B$.
For $(n,M)=(3,2)$, $W$ is the anisotropic three-fermion group,
so the minimum requires no further quotient. Both displayed
comparisons retain the physical ribbon marking.

\paragraph*{A sparse integral rule including shared primes.}
Let $h=|H_0|$, $d=n/h$, and choose $l=h\omega_1\in W$. Its class
generates $W/T$ because the monodromy condition for $H_0$ is precisely
that the $P/Q$ class be divisible by $h$. Write a simple label as
$(a,w,c)$ by writing $g=al+x$ with $0\le a<d$, $x\in T$. The entries of $c$ are the sums of the coordinates of $x$ on the cycles of $w$, with total zero modulo $M$. They determine $x$ modulo $H_w$. In multiplying two labels add their indices $a$ modulo $d$. If the sum is at least $d$, add the root
charge $d l=n\omega_1=(n-1,-1,\ldots,-1)$ to the output. This is
just addition of the representatives in $W$. The remaining
multiplication is the root Hecke rule. For each path we need
only the cycle charges compatible with that path, so that a
single product can be computed without listing all the simples.

\subsubsection{Two explicit Lagrangian algebras and an obstruction}\label{detail:concrete-cases}
\paragraph*{Centre boundaries at masses four and seven.}
Let $\mathcal C=\operatorname{Rep}(V_{3,M+2})$ and let
$\mathcal K$ be the centralizer of its distinguished order-three
pointed subcategory $\mathcal H$. In the two marked lattice
extensions at $M=4,7$ write $L=\sqrt M Q$,
$T=Q/MQ$ and
\[
 I=2Q/4Q\quad(M=4),\qquad
 I=\langle3\alpha_1+\alpha_2\rangle\subset Q/7Q\quad(M=7).
\]
At mass seven the generator has squared norm fourteen. Each $I$ is
isotropic and has order $\sqrt{|T|}$. The preimage $L'$ of $I$ in
$L^*$ is an even index-$M$ overlattice of $L$ with determinant three;
in both cases $L'$ is $A_2$. At mass four it is $Q$ itself.
At mass seven the isometry also follows from the two norm-two vectors
$(3\alpha_1+\alpha_2)/\sqrt7$ and its image by the order-three
rotation of the root hexagon, which preserves the isotropic line.
Their Cartan determinant is three. The background vector $\sqrt M\rho$ lies in $L$
and consequently the pivotal character on all $L'$-modules is trivial.
The exponential terms in the conformal vector of Theorem~\ref{thm:cutinduction} do not alter $L_0$ and hence do not affect the twist.

Regard $A=V_L$ and $A'=V_{L'}$ as objects of $\mathcal C$ by restriction to $V_{3,M+2}$. Both lie in $\mathcal K$. Indeed the filtration by lattice charges used in Theorem~\ref{thm:cutinduction} gives $V_{L'}$ neutral Fock
layers of charges $\sqrt M\eta$ with $M\eta\in Q$. Their centred
principal arrays have identity matching with $y=\rho-\eta$.
By \eqref{cont:tt:tt:monodromy} the simple-current monodromy
is constant on the fine block. At this matching $K_e=M$ and
$K_e y-M\rho=-M\eta$. Thus the monodromy with $J_j$ is
$\exp(-2\pi i j(M\eta)_1)=1$.
Restriction to the finite filtration on the ground grade of any simple
constituent gives the assertion. The retraction and the nonzero
index in Corollary~\ref{cor:H2fromH1} give a connected \'etale
algebra $A$. The overlattice algebra
is the connected separable $I$-algebra in $\mathcal C_A^{\rm loc}$.
Transitivity gives a connected \'etale $A'$ in $\mathcal C$.
Equivalently connectedness follows since
$\operatorname{Hom}_{\mathcal C}(\mathbf1,Y)=
\operatorname{Hom}_A(A,Y)$ for any local simple $A$-module $Y$.
The lattice module categories have their usual pointed braidings and,
in the present rank, ordinary pivotal marking.
Since $\mathcal C=\mathcal H\boxtimes\mathcal K$ and
$\mathcal C_{A'}^{\rm loc}$ has dimension three,
$\mathcal K_{A'}^{\rm loc}=\mathrm{Vec}$. It follows that
\[
 \mathcal C\simeq_{\rm rib}
 \operatorname{Rep}(V_{A_2})\boxtimes Z(\mathcal F),\qquad
 \mathcal F=\mathcal K_{A'} .
\]
Indeed the distinguished self-braiding is
$\exp(2\pi i M/3)=\exp(2\pi i/3)$ in both cases, with trivial
dimension character. The nondegenerate, twist-free Lagrangian algebra
$A'$ in $\mathcal K$ has nonzero spherical dimension, and hence
induces the spherical ribbon centre comparison. Its Frobenius--Perron
dimension, and that of $\mathcal F$, is $M P_3(t)$.

\paragraph*{An associator marking inside each boundary.}
The full pointed local subcategory of $\mathcal K_A$ is $\mathcal P_T$.
In fact the factor $\mathcal H$ under local induction must give the
unique order-three component of the lattice metric group $P/MQ$.
The central algebra $A_I=\bigoplus_{i\in I}i$ in this local subcategory
gives $\mathcal F=(\mathcal K_A)_{A_I}$ by transitivity. Extension of
scalars embeds the pointed fusion category
$(\mathcal P_T)_{A_I}$ fully in $\mathcal F$: for free modules on
$x,y\in T$, their morphism space is
$\bigoplus_{i\in I}\operatorname{Hom}(x,i+y)$. Consequently the
invertible objects obtained this way have exactly the labels $T/I$.
At $M=7$ the other isotropic line is a complement to $I$ in the
hyperbolic plane and realizes the ordinary $\mathrm{Vec}_{\mathbb Z/7}$
tensor subcategory. At $M=4$ this subcategory is
$\mathrm{Vec}_{(\mathbb Z/2)^2}^{\omega}$, where the coordinates of $u,v,w$ are taken modulo two in the simple-root basis and
\[
 \omega(u,v,w)=(-1)^{u_1v_1w_1+u_2v_2w_2+u_1v_2w_2}.
\]
To check the class, $Z((\mathcal P_T)_{A_I})=\mathcal P_T$ with
forgetful map $T\to T/I$. Each nonzero coset has a lift given by
one of $\alpha_1,\alpha_2,\alpha_1+\alpha_2$, all with self-braiding
$i$. The half-braiding hexagon above the order-two element $g$ gives
$c(g,g)^2=\omega(g,g,g)^{\pm1}$. Thus all three order-two
restrictions of the class are nontrivial. These restrictions detect
the three parameters of $H^3((\mathbb Z/2)^2,\mathbb C^\times)$,
as verified on the two individual cyclic cocycles and the mixed carry
cocycle in the displayed formula. This conclusion concerns an actual
pointed tensor subcategory and does not assume any mixed-root
associator comparison. Both boundaries carry the canonical action of
$\widehat I$ with equivariantization $\mathcal K_A$.

At mass seven diagram reversal carries the two isotropic lines
$\langle3\alpha_1+\alpha_2\rangle$ and
$\langle\alpha_1+3\alpha_2\rangle$ to each other. The diagram lift has scalar $(-1)^{Mab}$ at charge $\sqrt M(a\alpha_1+b\alpha_2)$. It negates the weight-three generator of the principal $W$-algebra and fixes the conformal vector, as in Part~I, p.~\pageref{par:a2-replay}. The multiplicity-one diagonal extension is stable, so the two overlattice algebras and
their actual module boundaries are exchanged by this involution.
On their common pointed sector it exchanges the two transverse
Lagrangians of $Z(\mathrm{Vec}_{\mathbb Z/7})$.
At mass four the involution preserves $I$ and exchanges the
simple-root generators of the displayed twisted pointed subcategory.

At mass ten, the two primary parts of $T=Q/10Q$ are anisotropic
planes over the fields of two and five elements. At two this is the
three-fermion plane; at five the binary norm has discriminant $-3$,
a nonsquare. The phase of each primary quadratic Gauss sum at every
admissible exponent is $-1$, since scaling a two-dimensional
nonsplit plane by a unit does not alter its isometry class.
Consequently all coprime higher central charges of the order-three-current centralizer are one, while its pointed Witt
class is nonzero (the two primary Witt components are independent).
Thus its higher central charges alone cannot recognize a Drinfeld
centre.

\subsubsection{The 24-simple boundary after condensation at \texorpdfstring{$V_{3,6}$}{V(3,6)}}\label{detail:mass-four-fusion}
At mass four the stabilizer calculation simplifies because
every permutation preserves the chosen Lagrangian. In particular
the quotient group of charges acts freely on the simples over
each permutation.

Here $M=4$, $t=3+2\sqrt2$, and $s_1,s_2$ are the two adjacent
transpositions in $S_3$. The neutral boundary $\mathcal B$ has ring $R_4(A_2)$ with the central lift of $T=Q/4Q$. The category whose centre is $\mathcal K$ is
$\mathcal F=\mathcal B_{\mathbb C[I]}$ for $I=2Q/4Q$.
Put $D=T/I=\mathbb F_2 a\oplus\mathbb F_2 b$ with
$a=\bar\alpha_1,b=\bar\alpha_2$. Write $U_g$ for the induced invertible of class $g$ and take $T_w$ to be the product of the normalized root generators along a reduced word for $w$, as in Section~\ref{detail:square-higher}. The simples are
\[
 U_g T_w\quad (g\in D,\;w\in S_3),\qquad
 \operatorname{FPdim}(U_g T_w)=(1+\sqrt2)^{\ell(w)} .
\]
Write $T_1=\mathbf1$ when the subscript is the identity permutation,
$r_i=T_{s_i}$, $a_1=a,a_2=b$. The usual $S_3$ reflection action on
$Q/2Q$ fixes $a_i$ under $s_i$ and adds $a_i$ to the other basis root.
Left multiplication by $U_h$ adds $h$ to $g$. Every remaining coefficient
is fixed by the following two rows:
\begin{equation}
 r_i U_g T_w=
 \begin{cases}
 U_{s_i g}T_{s_iw},&\ell(s_iw)>\ell(w),\\
 U_{s_i g+a_i}T_{s_iw}+
 (U_{s_i g}+U_{s_i g+a_i})T_w,&\ell(s_iw)<\ell(w).
 \end{cases}                                                    \label{eq:A2-mass-four-root-product}
\end{equation}
In particular, $r_i^*=U_{a_i}r_i$. The nonidentity invertible in
$r_i^2=U_{a_i}+(1+U_{a_i})r_i$ is essential.

\begin{proof}
Apply the square-mass theorem of Section~\ref{detail:even-square-higher}
with $n=3$, $s=2$. Its root normalization gives
$e_i=a_i$, so the displayed descent and duality shifts follow.
The pointed factor is the $A_2$ discriminant category, and this spherical central quotient is a boundary for the complementary centre
factor in $\operatorname{Rep}(V_{3,6})$.
\end{proof}

\subsubsection{The centre boundary at every coprime square mass in type \texorpdfstring{$A_2$}{A2}}\label{detail:square-A2}
The argument at mass four uses only the fact that the Lagrangian
consists of the multiples of the square root of the mass.
For a general square there is one additional distinction. An
element of order two in a root direction changes the square of
the corresponding generator when the square root is even.

Let $M=s^2$ with $(s,3)=1$. In the neutral boundary $\mathcal B$ with ring $R_M(A_2)$ take $I=sQ/s^2Q$ and form $\mathcal F=\mathcal B_{\mathbb C[I]}$. Put $D=Q/sQ$,
with $a_i=\alpha_i+sQ$ and $D_i=\langle a_i\rangle$, and put
$e_i=0$ for odd $s$ and $e_i=(s/2)a_i$ for even $s$. Up to relabelling
the generators of the two cyclic charge directions by units, the boundary
has $6s^2$ simples $U_g T_w$ for $g\in D,w\in S_3$. Their Frobenius--Perron
dimensions are $t^{\ell(w)/2}$. With $r_i=T_{s_i}$, the complete
root multiplication is
\begin{equation}
 r_i U_g T_w=
 \begin{cases}
 U_{s_i g}T_{s_iw},&\ell(s_iw)>\ell(w),\\
 U_{s_i g+e_i}T_{s_iw}+\displaystyle\sum_{h\in D_i}U_{s_i g+h}T_w,
                         &\ell(s_iw)<\ell(w).
 \end{cases}                                                       \label{eq:A2-square-root-product}
\end{equation}
Here $s_i$ in a charge subscript denotes the usual root reflection.
The centre of this spherical fusion category is the complementary factor
to the order-three pointed category in $\mathcal C$.

\begin{proof}
This is Section~\ref{detail:even-square-higher} at $n=3$.
The coprimality condition identifies the residual root metric with the
complement of the order-three pointed factor; its subgroup $sQ/s^2Q$
is Lagrangian. Central condensation therefore gives the stated ribbon
centre, with the root square and braid relations proved there at both
parities. In particular even-$s$ root generators are not self-dual.
\end{proof}

\subsubsection{The rank-24 Eisenstein condensation at \texorpdfstring{$M=7$}{mass seven}}\label{detail:eisenstein-seven-ring}
The isotropic line at mass seven meets each root direction
trivially. A root orbit therefore behaves differently from the
corresponding orbit at mass four, even though the total rank
is again $24$.

Use the neutral boundary $\mathcal B$ with marked ring $R_7(A_2)$ and the central lift of $T=Q/7Q\cong\mathbb F_7^2$.

Let $I$ be either isotropic line and let
$\mathcal F=\mathcal B_{\mathbb C[I]}$ for the algebra in the
centre with its given half-braiding. The residual invertibles form
$D=T/I\cong\mathbb F_7$. Label them $U_a$. The two simple roots and
the longest transposition give $r,s,z$, respectively. Write $P_i$ for the seven simple summands over $s_1s_2$ and $Q_i$ for those over $s_2s_1$, indexed by $i\in D$. In the multiplication table $A,P,Q$ denote sums of basis elements,
$A=\sum_a U_a$, $P=\sum_i P_i$, $Q=\sum_iQ_i$ in the based ring.
There are 24 simples. These multiplicities follow directly by the
orbit--stabilizer rule: $I$ is transverse to each root stabilizer;
each three-cycle is fixed by $I$ and its cyclic stabilizer has seven
linear projective characters after trivializing its cocycle. Put
$d=(7+\sqrt{77})/2$ and $t=d+1$, so $d^2=7t$.
The simple dimensions over the transpositions are $d,d,dt$ and
those over the three-cycles are $t$.

Up to exchange of the simple roots, set $m=2\in\mathbb F_7$ and
$m^{-1}=4$. The group $D$ acts trivially on $r,s,z$ on either side.
Its remaining actions and the products among the roots are
\[
\begin{gathered}
 U_aP_i=P_{a+i},\quad P_iU_a=P_{i+ma},\quad
 U_aQ_i=Q_{a+i},\quad Q_iU_a=Q_{i+m^{-1}a},\\
 r^2=A+7r,\qquad s^2=A+7s,\qquad rs=P,\qquad sr=Q,\\
 P_i r=sP_i=rQ_i=Q_i s=z,\\
 rP_i=s+P,\quad P_i s=r+P,\quad
 sQ_i=r+Q,\quad Q_i r=s+Q,\\
 rz=zs=Q+7z,\qquad sz=zr=P+7z .
\end{gathered}
\]
The other products are
\[
\begin{gathered}
 P_iP_j=Q_{i+mj}+z,\qquad Q_iQ_j=P_{i+m^{-1}j}+z,\\
 P_iQ_j=U_{i+mj}+r+z,\qquad Q_iP_j=U_{i+m^{-1}j}+s+z,\\
 P_i z=zQ_i=s+P+Q+7z,\qquad zP_i=Q_i z=r+P+Q+7z,\\
 z^2=A+7r+7s+7P+7Q+56z .
\end{gathered}
\]
Here $r,s,z$ are self-dual and $P_i^*=Q_{-m^{-1}i}$.
The abstract based ring does not require a choice between the two
Eisenstein lines. A fixed ordering of the two roots retains the
slope $m=2$ or $4$.

\paragraph*{Regular charge actions.}
Let $F:\mathcal B\to\mathcal F$ be extension of scalars along $\mathbb C[I]$.
Extension of scalars is monoidal for the chosen central algebra.
It sends the root squares to the displayed relations and the two
length-three words $rsr,srs$ to $7z$. Positivity and dimension thus
give the four individual products equal to $z$. Write
$rP_i=s+\sum_j L_{ij}P_j$; the coefficient of $s$ is one by Frobenius
reciprocity, and the only other terms occur in $P$ since
$r^2s=7s+7P$. The nonnegative symmetric integral matrix $L=(L_{ij})$ has
row sum seven. If the left $D$-action on these seven simples were
trivial, $r^2=A+7r$ on their span, projected to this span, would give
$L^2+\mathbf J=7\mathbf 1+7L$, where $\mathbf J$ is the all-ones
matrix and $\mathbf1$ the identity. On the six-dimensional augmentation
subspace, the two roots of $x^2-7x-7$ must occur with equal
multiplicity by rational conjugacy. Its larger root $d>7$ contradicts
the row bound. The action is therefore nontrivial; a permutation
action of the group of prime order seven on seven points is then
regular. The same argument gives the right action on the $P_i$ and
both actions on the $Q_i$, by order reversal and root exchange.
Since $U_ar=r$, regularity makes all coefficients of $P_j$ in
$rP_i$ equal; they equal one. The three other descent rules follow
in the same way.

Choose a regular left labeling of the $P_i$. The commuting right
action is translation by $ma$ for $U_a$, with some $m\in\mathbb F_7^\times$. Take
$Q_j=P_{-m j}^*$, which makes its left action the standard
translation. The slope is nontrivial by the central marking.
To see this, choose $t_0\in T\setminus I$ and a resolved three-cycle
 $X_\chi$ labelled by a projective stabilizer character $\chi$ over the $I$-fixed simple $X$. On underlying
$\mathcal B$-objects the half-braiding of $U_{t_0}$ identifies
$U_{t_0}\otimes X$ with $X\otimes U_{t_0}$. Compare the right
$I$-action on $F(U_{t_0})\otimes_{\mathbb C[I]} X_\chi$ and $X_\chi\otimes_{\mathbb C[I]} F(U_{t_0})$.
On the second object an algebra component $U_i$ passes $U_{t_0}$
using the central half-braiding of $U_i$. Transporting the first
action across the half-braiding of $U_{t_0}$ gives the opposite
passage. Their ratio is the double braiding $b_T(t_0,i)$ or its
inverse according to the orientation. This is a nontrivial character
of $I$ because $I^\perp=I$. Tensoring a projective stabilizer
character by it has no fixed point, so these two simple products
are different for every $t_0\notin I$. In particular $m\ne1$.
The argument is independent of a choice of trivialization of the
cyclic stabilizer cocycle.

\paragraph*{Individual summands.}
The root rules first give $rz=zs=Q+7z$ and $sz=zr=P+7z$. Hence
$P_iP=zs=Q+7z$. Comparison of dimensions using $t^2=t+dt$ and
$d\notin\mathbb Q$ shows that each $P_iP_j$ contains one $Q$-simple
and one $z$. Left translation and balancing of the intermediate
$U_a$ force the index of its $Q$-term to be $i+mj+c$.
Right translation now requires $m^2=m^{-1}$. Similarly,
$P_iQ=(r+P)r=A+7r+7z$. The dimensions $dt=7+8d$ and $t^2=8+9d$
force one copy each of an invertible, $r$ and $z$ in every $P_iQ_j$:
if the $z$-multiplicity vanished the product would contain eight
invertible summands, exceeding the seven in the entire sum.
Rigidity locates the tensor unit at $i+mj=0$, fixing the invertible
index as $i+mj$. The reverse product follows by interchanging the
cycles. Duality similarly sets the constant in $Q_iQ_j$ to $-mc$.
The single invertible term in $(P_iP_j)P_h=P_i(P_jP_h)$ requires
$(1-m)c=0$. Thus $c=0$. The nonidentity cube roots modulo seven are
two and four; exchanging the roots interchanges their values.
Finally $P_i z=P_i(sP_j)=(r+P)P_j$ and the reverse and dual
identities give all four mixed rules with $z$. Expanding
$z^2=P_i r^2 Q_j$ yields the stated longest square.

\paragraph*{A transverse cyclic line at general mass.}
More generally suppose a marked neutral category realizes $R_M(A_2)$
and $I\subset T=Q/MQ$ is a cyclic Lagrangian of order $M$ transverse
to each root line. Now $D=T/I\cong\Z/M$, since a root line maps isomorphically onto the quotient. Index $P_i,Q_i$ by this group. The same rules hold with $7$ replaced by $M$, $56$
by $M(M+1)$, scalar $d$ by the positive root of $d^2=M(1+d)$, and with
a slope $m\in(\mathbb Z/M)^\times$ satisfying
$m^2+m+1=0$ and $m-1$ a unit. In particular the rank is $3M+3$.
For composite $M$ the transitivity step has a direct replacement.
Let $W_0$ be the augmentation subspace of the $D$-invariant vectors
in the permutation representation on the $P_i$. The symmetric
matrix $L$ commutes with these permutations, so preserves $W_0$.
On this subspace $\sum_{a\in D}L_{U_a}=M\,\mathrm{id}$ and the
all-ones matrix vanishes. The same computation yields
$L^2=ML+M\,\mathrm{id}$. If $W_0\ne0$ rational conjugacy forces the
eigenvalue $d>M$, whereas $L$ has row sum $M$. Thus $W_0=0$, there
is just one orbit, and its size $M$ makes the action regular. The
left/right comparison by $b_T$ distinguishes the two permutations for
each nonzero class of $D$, which precisely says that $m-1$ is a unit.
Thus the additive constant again vanishes. At a split prime
$p\equiv1\bmod3$ there are two slopes, exchanged by root permutation,
so the based ring is unique up to this relabelling. Both isotropic
lines exist: the two roots of $u^2-u+1=0$ over $\mathbb F_p$ give
primitive isotropic vectors $(u,1)$, and no root line is isotropic.
Simple-root lifting gives the same uniqueness for powers of a split prime. The two parabolic subcategories determine the marked neutral category as in Theorem~\ref{h3:two:realization} and Corollary~\ref{cont:uniform:fc:h3}. The calculation below identifies the slope at all split primes simultaneously by the Chinese remainder theorem. It is $m=-u$ for the chosen isotropic line
spanned by $(u,1)$; interchanging the roots reverses it.

The integer calculation in \path{checks/nov28/certificates/eisenstein_seven/verify.py} checks every ordered product,
both Frobenius reciprocity identities, duality, and all triples.
At mass seven these are 576 products and 13,824 associativity triples.

\subsubsection{The complete boundary ring at every Eisenstein norm}\label{detail:mixed-eisenstein}
The two calculations combine prime by prime. The inert prime
powers give a square mass. At each split prime a transverse
isotropic line replaces the line used at mass seven. The
permutation indexing the product is common to all these
components.

Let $3\nmid M$ and suppose that every prime congruent to two modulo
three occurs in $M$ to even exponent. Write $M=l^2 b$ with $(l,b)=1$,
putting the inert prime powers in $l^2$ and all split prime powers in
$b$. In the marked neutral $A_2$ boundary $\mathcal B$ condense
the Lagrangian $I=lT_{l^2}\oplus I_b$ of $T=T_{l^2}\oplus T_b$,
where $T_j=Q/jQ$. Choose a primitive transverse isotropic line
$I_b=\langle u\alpha_1+\alpha_2\rangle$ modulo $b$, so
$u^2-u+1=0\bmod b$. The following is the complete based ring of
$\mathcal F=\mathcal B_{\mathbb C[I]}$. It includes both $l=1$ and
$b=1$; a cyclic group of order one, and its slope, are interpreted
trivially. Its centre gives the complementary ribbon factor to the
distinguished order-three current category of $V_{3,M+2}$.

Set $D=Q/lQ$, $B=\mathbb Z/b$, $D_i=\langle a_i\rangle\subset D$
for the images of the two roots, $m=-u\in B^\times$, and $d=(t-1)/l$.
Thus $d^2=b(1+ld)$ and $t=1+ld$. Write $s_i$ for the ordinary
reflection on $D$. Set $e_i=0$ for odd $l$ and $e_i=(l/2)a_i$ for even
$l$. The remaining charge group $T/I$ is $D\times B$. Denote its invertibles by $U_g u_j$, with $g\in D$ and $j\in B$. Every simple has the unique form $U_g X$, $g\in D$, where
\[
     X\in\{u_j\ (j\in B),\ r,s,\ P_j,Q_j\ (j\in B),\ z\}.
\]
The rank is $3l^2(b+1)$. The dimensions of $u_j,r,s,P_j,Q_j,z$ are
$1,d,d,t,t,dt$, respectively. Put
\[
 A=\sum_{j\in B}u_j,\qquad P=\sum_jP_j,\qquad Q'=\sum_jQ_j,
 \qquad H_i=\sum_{g\in D_i}U_g.
\]
Let $w_0=s_1s_2s_1$.
On $D$ the rule is $XU_g=U_{w_Xg}X$, where
$w_X=1,s_1,s_2,s_1s_2,s_2s_1,w_0$ in the same order as the six
families above. On $B$, the $u_j$ translate $P_i,Q_i$ on the left by
$j$, and on the right by $mj,m^{-1}j$, respectively. They fix $r,s,z$
on either side. All $U_g,u_j$ are group elements of $D\times B$.

The remaining multiplication is as follows. Each displayed line also
gives its reflected line by interchanging $r,s$, $1,2$, $P,Q'$,
$P_i,Q_i$ and $m,m^{-1}$. Write $wH_i=\sum_{g\in D_i}U_{wg}$.
\[
\begin{aligned}
  r^2&=U_{e_1}A+bH_1r,                 &rs&=P,\\
  P_i r&=rQ_i=z,                       &sP_i&=Q_i s=z,\\
  rP_i&=U_{e_1}s+H_1 P,                &P_i s&=U_{s_1e_2}r+(s_1H_2)P,\\
  rz&=U_{e_1}Q'+bH_1z,                 &zr&=U_{(s_1s_2)e_1}P+b((s_1s_2)H_1)z,\\
  P_iP_j&=U_{e_1}Q_{i+mj}+H_1z,\\
  P_iQ_j&=U_{e_1+s_1e_2}\,u_{i+mj}
           +U_{s_1e_2}H_1r+(s_1H_2)z .
\end{aligned}
\]
These rules give all products involving only the displayed generators
$U_g,u_j,r,s,P_i,Q_i$. Products with $z$ are determined without a
linear inversion: $Xz=(XP_0)r$ and $zX=P_0(rX)$; for $z^2$ use
$z^2=P_0(r^2Q_0)$. They specialize at $l=1$ to the explicit
Eisenstein-line table and at $b=1$ to the square-mass rules.

\paragraph*{Charges and their actions.}
For $w$ of reflection length $j$, the stabilizer of an original
charge label is $T$ in length two, a root line in length one and zero
at the identity. Its intersection with $I$ has size $1,l,M$ in the
three cases $j=0,1,2$. Every resulting stabilizer multiplier restricts
to a coboundary. On the square side its alternating commutator on
$l$ times the original stabilizer is an $l^2$-th power of the original
commutator. The split part is cyclic and its mixed pairings with the
square part have coprime orders. Thus all irreducible projective
stabilizer representations have dimension one. Orbit counting gives
$M,l^2,M,l^2$ simples over the identity, each simple reflection, each
three-cycle, and the longest transposition, respectively. Their
dimensions follow by dividing the old dimension by the stabilizer size.

To fix the charge labels, use the simple-root basis of $T$ and a strict presentation of its reverse central lift in $Z(\mathcal B)$, with braiding
$c_{h,k}=\exp(-2\pi i h^{\mathsf t}E k/M)$, where
$E=\left(\begin{smallmatrix}1&-1\\0&1\end{smallmatrix}\right)$.
Its symmetrization is the root Gram matrix. Passing to a primary
factor multiplies its Euler exponent by a unit, common to the
calculations on that factor. For an uncondensed simple $X$ fixed
by a subgroup of $T$, choose isomorphisms $\ell_h:U_h X\longrightarrow X$ for $h$ in the stabilizer. Denote the commutator of their projective multiplier by $\eta(h,k)$ and extension of scalars by $F$. For $i\in I$ fixing $X$, transport of the left $I$-action along $\ell_h$ shifts its character at $i$ by
$c_{i,h}\eta(h,i)$ under left tensoring by $F(U_h)$. Right tensoring
shifts it by $c_{h,i}^{-1}\eta(h,i)$. Indeed on $U_hX$ the left action
slides $U_i$ past $U_h$ before acting on $X$. On $XU_h$ transport it
back via the central half-braiding of $U_h$, which replaces the first
scalar by $c_{h,i}^{-1}$. The ratio is the inverse double braiding.
This last comparison holds also when $h$ moves $X$ to a different
underlying simple.

For a transposition the stabilizer is cyclic, hence $\eta=1$ on it.
Its square-side stabilizer direction acts freely on the $l$ resolved
characters, since $a^{\mathsf t}Ea=1$ for any root $a$. Together
with translations of the underlying cosets this gives a regular left
$D$-action on that stratum. The difference of right and left charge
indices lies in the root direction. To find it for $g\in D$ compare
the left-character shift for $\Delta\in\langle a\rangle$ with the
inverse double braiding of $g$ with $la$. This gives
$a^{\mathsf t}E\Delta=-(a,g)$ and hence
$\Delta=-(a,g)a$. Thus the right $D$-action is the reflection
in $a$. The split-side $B$ action fixes this stratum: it fixes its
underlying charge orbit and the possible character changes have orders
dividing $l$, prime to $b$.

For the cycle $s_1s_2$ the uncondensed simple is the product $RS$ of the root objects $R=X_1$, $S=X_2$. Choose stabilizer maps on $R$ for the
first root line and on $S$ for the second. On $RS$ the first acts on
$R$, while the second slides past $R$ by its central half-braiding
and then acts on $S$. Naturality of this sliding past the first
stabilizer map shows that their projective commutator is trivial:
the scalar $c_{\alpha_2,\alpha_1}$ is one in this gauge. Thus its
full $T$-commutator is trivial. The left square-side shifts by
$c_{i,h}$ are a regular action on the $l^2$ characters because
$\det E=1$. The right-to-left conversion is
$-E^{-1}E^{\mathsf t}=s_1s_2$ on $D$. On the split side take the
generator $h=\alpha_1$ of $T_b/I_b$ and $i=(u,1)$ of $I_b$.
The left and right exponents are $-u$ and $u-1$ times the same unit.
Their ratio is $m=-(u-1)/u=-u$. The opposite cycle has inverse
action by duality. This determines the slopes simultaneously at all
split primes.

\paragraph*{Products.}
The embedded rank-one condensing subcategory supplies a choice of
the roots $r_1=r,r_2=s$ with $r_i^*=U_{e_i}r_i$ and
$r_i^2=U_{e_i} A+bH_i r_i$.
For even $l$ this is the partial cyclic condensation of the even-mass near-group category at $h=l$, $n=M=l^2b$, in Evans--Riesen
\cite[Theorem~9.7 and Proposition~9.10]{EReven}.
Its adjoint labels have offset $l/2$ because $b$
is odd and the noninvertible coefficient is $b$.
For odd $l$, duality and the inversion action on the root charges
force $2e_i=0$, hence $e_i=0$. The invertible terms form a full
$B$-coset by rigidity. Commuting $r_i^2$ with each root charge
shows its noninvertible coefficients are invariant by doubling
translations along $D_i$. They are constant for odd $l$, and
dimensions force the value $b$. All these rank-one terms stay on
the indicated root charge directions.

The full $B$-translations fix $r,s$ and act regularly on the
$b$ resolutions over a fixed square-side charge of a three-cycle.
Consequently $rs$ and $sr$, of dimension $bt$, are each one such
orbit; choose their labels as $P,Q'$. Choose $Q_0$ so that
$P_0^*=U_{e_2+s_2e_1}Q_0$, using $(rs)^*=U_{e_2+s_2e_1}sr$.
By product support and dimension $P_i r=rQ_j=z$ and
$Q_i s=sP_j=z'$ are single simples independent of the indices,
as $B$ acts trivially on the longest stratum. Write $z=U_cz'$.
The two expansions of $rsrs$ give $zs=rz'$. Comparing their
three-cycle terms using $r^2,s^2$ gives
$c+(s_2s_1)e_2=e_1-s_1 c$, so $(1+s_1)c=0$. The other ordering
gives $(1+s_2)c=0$. For $c=(x,y)$ these maps have values $(y,2y)$
and $(2x,x)$, so $c=0$ even at even $l$.

Now divide the expansions of $r^2s,rs^2$ by $b$ on the $B$-orbits:
every $rP_i$ is identical, as is every $P_i s$. This gives the descent
rules. The expansions of $r^2Q_i,P_i r^2$ give the products with $z$.
Furthermore $P_iP=zs$ and $P_iQ'=(P_i s)r$. The root and longest
terms are fixed by $B$ on both sides, and hence each product receives
exactly $1/b$ of their aggregate coefficients. The other terms form
one regular $B$-orbit and each product contains exactly one by
equivariance and dimension. This gives all the displayed coefficients
and $D$-offsets. The $B$-index of the invertible in $P_iQ_j$ is $i+mj$ by
rigidity and the chosen dual origin. Likewise $Q_iP_j$ uses
$i+m^{-1}j$. Balancing and left equivariance initially give $i+mj+c'$
in $P_iP_j$. Comparing the unique invertible term in
$(P_iP_j)P_h=P_i(P_jP_h)$ gives $(1-m)c'=0$; products of a longest
and a three-cycle have different dimensions at the two inputs and
cannot contribute an invertible. Since $1-m=1+u$ is a unit (a common
prime factor would divide three), $c'=0$. The opposite order gives
the reflected rule. This completes the calculation.

\subsection{The residual discriminant and the least correction}
We return to arbitrary rank. The orthogonal complement of the
currents of order prime to the mass may have a nonzero Witt
class. Its anisotropic representative measures the least pointed
factor one must adjoin. We determine it by reducing the primary
parts separately. The primes dividing both $n$ and $M$ require
a separate calculation because the weight and root lattices
then have different localizations.

\subsubsection{Arithmetic of the residual discriminant}\label{detail:residual-discriminant}
Let $Q=A_{n-1}$ with root norm two, $P=Q^*$, $G=P/MQ$ and
$q(z)=\exp(\pi i(z,z)/M)$. Put $H=MP/MQ$. Let $H_0$ be the
subgroup of $H$ of largest order prime to $M$, and put $W=H_0^\perp$
in $G$. Then $G=H_0\perp W$, and the primes dividing $|W|$ divide
$M$. A finite metric group is called metabolic if it has an isotropic
subgroup of order the square root of its order.

If $(n,M)=1$, the residual form is $W=Q/MQ$. Its metabolicity is
given by the following criterion.
\begin{itemize}
\item For even $n$, $W$ is metabolic exactly when $M$ is a square.
\item For odd $n$, put $D=(-1)^{(n-1)/2}n$. Then $W$ is metabolic
exactly when $(D/p)=+1$ for each $p$ with $v_p(M)$ odd, with the
Kronecker symbol at $p=2$. In particular, all $M$ coprime to an odd
square $n$ pass.
\end{itemize}
Still assuming $(n,M)=1$, the order $a$ of the minimal anisotropic representative
of $[W]$ is
\[
 a=\begin{cases}
 \displaystyle\prod_{v_p(M)\text{ odd}}p,&n\text{ even},\\
 \displaystyle\prod_{v_p(M)\text{ odd},\ (D/p)=-1}p^2,&n\text{ odd}.
 \end{cases}
\]
It is also the smallest possible order of a pointed correction $U$
such that $W\perp U$ is metabolic. For the upper bound take the reverse
of the anisotropic kernel. For the lower bound, a Lagrangian in that
kernel times $U$ projects injectively to $U$, giving $a\le |U|$.

Write $W_p$ for the $p$-primary subgroup of $W$. Consider first a prime $p$ dividing $M$ but not $n$.
Write $p^e\Vert M$, $m=M/p^e$. Under $Q/p^e Q\simeq W_p$, $x\mapsto mx$, the additive form is $m(x,x)/(2p^e)$ modulo $\mathbb Z$. Condense the isotropic subgroup $p^{\lceil e/2\rceil}W_p$,
i.e. replace it by the quotient of its orthogonal complement by that
subgroup. For even $e$ the quotient is zero. For odd $e$ it is the
nonsingular quadratic form $m(x,x)/2$ over $\mathbb F_p$, viewed
in $\tfrac1p\mathbb Z/\mathbb Z$. For odd $p$ the standard finite-field
classification leaves an anisotropic line in odd dimension, and in
dimension $2j$ leaves a plane precisely when
$((-1)^j\det A_{n-1}/p)=-1$. Scaling does not affect this even-rank
test, and $\det A_{n-1}=n$.
At $p=2$ we have odd $n$. Identify $Q/2Q$ with the even-weight
subspace of $\mathbb F_2^n$. The quadratic polynomial is half the
Hamming weight modulo two, since each odd coordinate of an integral
lift has square $1$ modulo four. Its normalized Gauss sum is
\[
 2^{-(n-1)/2}\operatorname{Re}(1+i)^n=(2/n)=(D/2).
\]
The positive sign gives a split space and the negative sign leaves
the anisotropic plane. These primary reductions yield the assertions.

At a shared prime the discriminant has one longer cyclic
summand. In the local calculation write $a=v_p(n)>0$ and $e=v_p(M)>0$.
The following are the conditions for the $p$-primary summand
of $W$ to be metabolic.
\begin{itemize}
\item If $p=2$, $W_p$ is never metabolic.
\item If $p$ is odd and $n$ is odd, the criterion is
\[
 a\text{ even}\qquad\text{and}\qquad\left(e\text{ even}\quad\text{or}\quad
 \left(\frac{(-1)^{(n-1)/2}(n/p^a)}{p}\right)=1\right).
\]
\item If $p$ is odd and $n$ is even, the criterion is
\[
 e+a\text{ even}\qquad\text{and}\qquad\left(e\text{ even}\quad\text{or}\quad
 \left(\frac{(-1)^{n/2}}p\right)=1\right).
\]
\end{itemize}
Indeed $A_{n-2}$ has determinant $n-1$, a $p$-adic unit. Orthogonal
projection splits the root form over $\mathbb Z_p$ as
$A_{n-2}\perp\langle n/(n-1)\rangle$. For odd $p$, the finite
discriminant form of the lattice with Gram matrix $M A_{n-1}$ has
$n-2$ elementary divisors of exponent $e$ and one of exponent $e+a$.
Only odd exponents survive isotropic reduction. The determinant of each
remaining block, up to squares, is its Gram unit determinant or its
inverse, which have the same square class. Thus when both exponents
are odd the determinant has class $(M/p^e)^{n-1}(n/p^a)$, and when
only the first is odd it has class $(M/p^e)^{n-2}(n-1)$. Applying
the even-rank signed determinant test, with $n-1\equiv -1\bmod p$,
gives the two odd-prime rules. At $p=2$ the first block is the scaling
of an even unimodular form of even rank, with Gauss phase $\pm1$
by its reduction to a nonsingular binary quadratic space or zero.
The second block is cyclic of order $2^{e+a}$ with an odd-coefficient
quadratic form $u z^2/2^{e+a+1}$. Its normalized Gauss phase is a
primitive eighth root, as follows also by isotropic reduction to
a cyclic group of order two or four. The product has nontrivial phase.

These reductions also give the minimum correction at shared primes. For odd $p$ let $d=(n-2)(e\bmod2)+((e+a)\bmod2)$
be the dimension of the residual finite-field form. Its anisotropic
order is $p$ for odd $d$ and, for even $d$, is $1$ or $p^2$ according
as the metabolicity test passes or fails. At the shared prime $2$
write $s=e+a$. After reducing the even block, an anisotropic plane of
order four occurs exactly when $e$ is odd and $(2/(n-1))=-1$.
If $s$ is odd the cyclic residual is a semion group of order two.
Its product with the anisotropic plane is still anisotropic, since
its nonzero element has quadratic value $\pm i$ and each nonzero
element of the plane has value $-1$. Thus the anisotropic order is
either two or eight. When $s$ is even the cyclic residual has order
four. If the plane is present, pair a nonzero plane element with the
unique order-two cyclic element to get an isotropic subgroup of order
two. Its reduction has order four. The surviving Gauss phase is a
primitive eighth root and hence the group cannot reduce to the trivial
group. Thus the anisotropic order for even $s$ is always four.

The finite-form statements above require no VOA comparison.
For the canonical family, Theorem~\ref{thm:witt} gives
$[\mathcal C]=[\mathcal P_G]$, and Corollary
\ref{cont:lb:lb:invertibles} identifies all invertibles with the
currents $H$. Consequently $\mathcal C$ is a pointed category
times a Drinfeld centre exactly when $W$ is metabolic, as
proved in Section~\ref{centre:pointed}. The central
algebras and compatible pivots in
Theorem~\ref{thm:condensed-boundary-classification} supply the
ribbon boundaries whenever $W$ is metabolic. The arithmetic uses
self-braiding throughout; the physical twist also includes the
dimension character.

\subsubsection{The pointed Witt class from modular data}\label{detail:pointed-witt-detection}
The higher Gauss phases of different anisotropic planes can
cancel. There is a stronger test using the modular matrices and
the labelled branching coefficients. We prove that if the
braided Witt class of $\mathcal C_{n,k}$ has a pointed
representative, it must be $[\mathcal P_G]$. The lattice algebra
already supplies such a representative in our family. The
argument here uses the signed trace formulas and branching
multiplicities without using the multiplication on that algebra.

\paragraph*{Positive Fourier invariants in a finite metric group.}
Let $D$ be an ordinary finite metric group with its positive ribbon
structure. Suppose a vector $v$ in its character space has
nonnegative coefficients, $v_0>0$, and is fixed by normalized $S$
and by the diagonal twist matrix. Then $D$ is metabolic. Indeed choose any maximal
isotropic subgroup $I$. Send $v$ to
$u_{\bar x}=\sum_{i\in I}v_{x+i}$ for $x\in I^\perp$.
The quotient is $I^\perp/I$. The map intertwines twists and normalized
Fourier matrices: summation over $I$ annihilates characters nontrivial
on $I$, and $\sqrt{|D|}=|I|\sqrt{|I^\perp/I|}$. In particular
$u_0\ge v_0>0$. The quotient has no nonzero isotropic element by
maximality. Twist invariance now forces $u$ to be supported at its
origin. Fourier transformation of a nonzero point mass is nonzero
at every element. Thus the quotient is trivial and $I$ is Lagrangian.
This uses all coordinates of the invariant, and still detects a direct
sum of anisotropic planes at different primes whose Gauss phases cancel.

\paragraph*{The positive spherical structures.}
Reindex the identity-graph matrix by physical charge, so $B_{gX}=m_{e,\rho-g/M}(X)$. Its entries are nonnegative and $B_{0,\mathbf1}=1$. It intertwines
both normalized categorical $S$ and twists of $\mathcal C$ and the
charged pointed $G$. Indeed the physical translation $y=\rho-g/M$
in the Fourier kernel contributes the two dimension characters
$\epsilon(g),\epsilon(h)$ and the constant
$\exp(-2\pi iM(\rho,\rho))$. The latter is also the sign of the
VOA-normalized vacuum entry for $\mathcal C$. This gives the
intertwiner for the consistent categorical normalizations. The
twist equality on every nonzero $B_{gX}$ was proved above.
Let $b=-\rho+Q$, of order at most two, and let $\eta_X$ be the
monodromy of $J_b$ with $X$. On every branching constituent
$B_{gX}>0$, the current-monodromy congruence gives
$\eta_X=\epsilon(g)$: the current contributes the lattice pairing
with $M\rho$ and the vacuum has phase one.
Changing the two spherical structures by these characters
conjugates the corresponding normalized $S$ matrices by their
diagonal sign matrices and multiplies the twists by these signs.
The same $B$ still intertwines both.

Extend $t\mapsto t^{-1}$ to an automorphism $\sigma$ of $\mathbb C$,
applying it to the tensor categories and all their structure maps.
The calculation with the column of $J_b$ in Section~\ref{detail:gauss-signature}, using Lemma~\ref{trace:galois}, gives
$\sigma(\operatorname{FPdim}X)=\eta_X\dim X$. Both sides are in
$\mathbb Q(t)$; hence in the just-adjusted conjugate category all
simple dimensions are the positive Frobenius--Perron ones. For $G$,
adjustment by $\epsilon$ has already given the positive dimension one
on every simple. Any sign from the conjugation of the normalizing
square roots is common to the two categories: their ratio is
$P_n(t^{-1})$, with positive conjugate $P_n(t)$. Consequently the
nonnegative integer matrix $B$ intertwines the positive modular
data of $\mathcal C^\sigma$ and $\mathcal P_{G^\sigma}$.
The quadratic form of $G^\sigma$ is the Galois image of the
self-braiding of $G$.

\paragraph*{Application to the Witt class.}
The branching matrix and a Lagrangian vector can now be
composed. Positivity ensures that this contraction gives the
kind of Fourier invariant just considered.

Suppose $[\mathcal C]=[\mathcal P]$ for a pointed modular category.
Apply $\sigma$ and put the positive structures on both factors.
Their product $\mathcal C^\sigma\boxtimes(\mathcal P^\sigma)^{\rm rev}$
is pseudo-unitary and Witt trivial. It has a Lagrangian algebra. In
the positive ribbon structure that algebra has trivial twist, and
its branching vector $v$ from the trivial local category is fixed
by the normalized $S$ and the twists. These are the standard
local-module branching identities; equivalently one may identify the
category with the spherical centre of its Lagrangian-algebra modules
and use induction of the unit. This vector has nonnegative integral
entries and $v_{00}=1$. Apply $B\otimes1$ to obtain a nonnegative
invariant vector in the ordinary metric group
$G^\sigma\perp (\mathcal P^\sigma)^{\rm rev}$, with vacuum coefficient
at least one. The finite metric lemma forces a Lagrangian there.
Galois conjugation preserves exactly which subgroup elements have
self-braiding one, and hence preserves metabolicity. Undoing $\sigma$
proves $[G]=[\mathcal P]$. Taking $\mathcal P=\mathcal P_{H_0}$ shows that a centre complement would force $[H_0^\perp]=0$. By Corollary~\ref{cont:lb:lb:invertibles} and the primary calculation in Section~\ref{detail:residual-discriminant}, no smaller pointed factor removes a nonzero primary obstruction. These tests apply to braided equivalence independently of the choice of spherical structure on
a proposed boundary. The local lattice computation of Theorem~\ref{thm:witt} gives a Witt class which is
indeed pointed.

\paragraph*{Existence of a genus-one branching vector.}
Conversely suppose $W=H_0^\perp$ is metabolic. We seek the multiplicities of a possible holomorphic extension, that is, a nonnegative integral vector for $\mathcal C\boxtimes\mathcal P_{H_0}^{\rev}$ fixed by $S$ and the twist, with vacuum coefficient one. Choose a Lagrangian $I\subset W$.
Its physical pivotal character is trivial: for odd $n$ this holds on
all of $G$; for even $n$ the arithmetic test excludes even $M$, and
the remaining $W$ has odd order. In $G\perp H_0^{\rm rev}$ the
diagonal of $H_0$ times $I$ is a Lagrangian. Its indicator is fixed
by normalized Fourier and twists, including the charged marking:
the pivotal signs on the diagonal cancel. Apply $B^{\mathsf t}\otimes1$.
The result is an integral nonnegative invariant for
$\mathcal C\boxtimes\mathcal P_{H_0}^{\rm rev}$ with vacuum
coefficient one, since $B_{g,\mathbf1}=\delta_{g,0}$.
Taking the coefficient at the unit of the reverse pointed factor gives the object
\[
 A_I^{\rm num}=\bigoplus_{i\in I} A_{\rho-i/M}
 \ \in\ \operatorname{Cent}_{\mathcal C}(H_0),\qquad
 \operatorname{FPdim}A_I^{\rm num}
    =|I|P_n(t)=\sqrt{\operatorname{FPdim}\operatorname{Cent}(H_0)} .
\]
Thus the finite metric test is both necessary and sufficient for a
nonnegative genus-one holomorphic branching vector of the positive
Galois-conjugate pair. When the form is metabolic the construction also
gives the stated vector for the original VOA markings.
The genus-one argument alone does not define a multiplication.
For the canonical family, however, Theorem~\ref{cont:lb:lb:branch}
identifies the displayed object with the restriction of the
charged even overlattice $V_{L_I}$, where $L_I/L=I$.
Its inherited lattice multiplication is connected, separable and
twist-free. Thus it is the Lagrangian algebra in the
$H_0$ centralizer constructed in
Theorem~\ref{thm:condensed-boundary-classification}, and its
boundary rank is $\sum_w|I\cap wI|$. This identification uses
the specified lattice product; it does not supply multiplications
for arbitrary modular-invariant vectors.

\subsubsection{The least pointed correction in three and four slots}\label{detail:minimal-correction}
For $n=3,4$ the primary orders have particularly simple
products. Only the primes at which an anisotropic summand
survives contribute to the minimum.

For the maximal pointed factor $\mathcal P_{H_0}$ put
$\mathcal K=\operatorname{Cent}_{\mathcal C}(H_0)$. The following
integer is the least order of a pointed $\mathcal U$ for which
\[
     \mathcal C\boxtimes\mathcal U
       \simeq_{\rm rib}\mathcal P_{H_0}\boxtimes Z(\mathcal F)
\]
with a spherical fusion category $\mathcal F$. Write $e=v_2(M)$ and
$u_{\rm odd}(M)=\prod_{p\ {\rm odd},\ v_p(M)\ {\rm odd}}p$.
For $n=3$ and $n=4$ respectively the answers are
\[
 u_3(M)=3^{\mathbf1_{3\mid M}}
       \prod_{\substack{p\equiv2\bmod3\\v_p(M)\ {\rm odd}}}p^2,
 \qquad
 u_4(M)=u_{\rm odd}(M)
 \begin{cases}
 1,& e=0,\\ 8,&e\text{ odd},\\4,& e>0\text{ even}.
 \end{cases}
\]
For $n=4$, $M=1$ the same conclusion follows from Theorem~\ref{thm:k3}. The minimum at $V_{4,4}$ is
eight. A second example is $V_{3,12}$: all coprime higher Gauss
phases of its centralizer equal one, yet its smallest correcting
pointed category has order one hundred.

\paragraph*{A construction attaining the lower bound.}
Apply the minimal enriched-centre construction of
Section~\ref{centre:optimal} to
$\mathcal K=\operatorname{Cent}_{\mathcal C}(H_0)$ and its
actual lattice algebra, whose local category is $\mathcal P_W$.
Choose a compatible maximal isotropic $I\subset W$ and put
$U=I^\perp/I$. The charged even overlattice algebra $A'$ then gives
\[
 \mathcal K\boxtimes\mathcal P_U^{\rm rev}
       \simeq_{\rm rib}Z(\mathcal K_{A'}).
\]
Compatibility is automatic for three slots and for four slots
at odd mass. At even four-slot mass one may take $I$ containing
$j=M\rho$, since $(\rho,\rho)=5$ and $q(j)=1$.
Section~\ref{centre:optimal} proves that this choice attains the
lower bound among all pointed corrections. Thus the arithmetic
orders displayed above are achieved with the physical ribbon structure.

The primary calculation in Section~\ref{detail:residual-discriminant} gives the displayed
orders. For $n=3$ a shared prime three always contributes a line:
the two elementary-divisor exponents have opposite parity.
For $n=4$ each odd prime of odd valuation contributes a line. At
the shared prime two the cyclic exponent is $e+2$; for odd $e$ a
semion and an anisotropic plane survive since $(2/3)=-1$, and
for positive even $e$ only a cyclic order-four form survives.

\subsubsection{The three-fermion form and the four-slot criterion}\label{detail:other-results}
For $\mathcal C=\operatorname{Rep}(V_{3,4})$ the order-three factor is
the $E_6$ discriminant category and $T=A_2/2A_2$ is the three-fermion
form: all three nonzero elements have self-braiding $-1$.
Write $\mathcal P_{D_4}$ and $\mathcal P_{E_6}$ for the pointed categories of the respective discriminant forms. The neutral boundary $\mathcal B_2$ at mass two has twelve simples, with ring $R_2(A_2)$, and
\[
 \mathcal C\boxtimes\mathcal P_{D_4}
   \simeq_{\rm rib}\mathcal P_{E_6}\boxtimes Z(\mathcal B_2).
\]
The metric plane $T$ has no nonzero isotropic element. Its Witt class
is nonzero; a pointed modification killing it has order at least four
by the projection of a Lagrangian into the modification, and the
display realizes that minimum.

For $n=4$ Theorem~\ref{thm:witt} gives
$[\mathcal C]=[\mathcal P_G]$ at every mass. The residual
criterion holds exactly for odd square $M$, including $M=1$.
The corresponding even overlattice gives the spherical boundary.
All subsequent based-ring formulas use the marked
boundary and retain their stated isotropy and multiplication
cochains.

\subsection{The resolved boundary rings}
The existence question has now been reduced to a calculation
in a finite quadratic group. For the multiplication one has to
identify the basis of simple objects after condensation.
For a Weyl-invariant Lagrangian $I$ the quotient charges label the simples over each permutation. In general the labels depend on $I\cap wI$, and even after identifying this group one must determine the phases of
the Fourier coefficients. We begin with the invariant subgroup
at square mass.

\subsubsection{Square-mass boundary fusion in every rank}
\label{detail:square-higher}\label{detail:even-square-higher}
\label{ho2:sec:even-square-higher}
Let $M=s^2$. Use the canonical neutral boundary, its marked
root subcategories and its central charge group $T=Q/s^2Q$.
In the basis of Corollary~\ref{cont:actualR2} the stratum over $w$ is the orbit of $b_{0,w}$ under $T$, with stabilizer $H_w=(1-w)(\Z/M)^n$. Left multiplication by a root is an ascent when $\ell(s_iw)>\ell(w)$. The adjacent subcategories and the distant crossing below provide the two-root comparisons in that same
category. The calculation applies to both parities of $s$ in
every rank. Whether it presents a centre without an auxiliary
factor is governed by the preceding arithmetic conditions.

Condense $I=sQ/s^2Q$ through its central lift and write $D=Q/sQ$,
$a_i=\bar\alpha_i$, $D_i=\langle a_i\rangle$. Put $e_i=0$ for odd
$s$, $e_i=(s/2)a_i$ for even $s$. Choose a resolved root $r_i$ over $s_i$ as below. For a reduced word $w=s_{i_1}\cdots s_{i_m}$ put $T_w=r_{i_1}\cdots r_{i_m}$. All the simples of the resulting
fusion category are $U_gT_w$ for $g\in D$, $w\in S_n$, where $U_g$ now denotes the induced invertible of class $g$ in $T/I=D$, and their
Frobenius--Perron dimensions are $t^{\ell(w)/2}$. The full multiplication
is specified by translations and the formulas
\[
 r_i U_g T_w=
 \begin{cases}
 U_{s_i g}T_{s_iw},&\ell(s_iw)>\ell(w),\\
 U_{s_i g+e_i}T_{s_iw}+
     \displaystyle\sum_{h\in D_i}U_{s_i g+h}T_w,&\ell(s_iw)<\ell(w).
 \end{cases}
\]
The braid relations proved below give independence of the reduced word.
Whenever the preceding arithmetic conditions identify this
category as the spherical boundary of the unmodified residual centre,
these are the fusion rules of that boundary. In particular this
applies in four and five slots at every coprime square. Coprimality
with four makes the four-slot square roots odd. In five slots the
additional even-root cases include $V_{5,6}$, with $1{,}920$ boundary simples.

\paragraph*{The normalized root.}
Write $R_i=X_i=b_{0,s_i}$ and $H_i=H_{s_i}=\langle\alpha_i\rangle$. For $r_i$ choose any simple summand of the free module on $R_i$ in the marked rank-one quotient by $sH_i$. At even $s$
the rank-one rule of Evans--Riesen
\cite[Theorem~7.5]{EReven}, with $\nu=s/2$, is
\[
 r_i^*=U_{e_i}r_i,\qquad r_i^2=U_{e_i}+\sum_{h\in D_i}U_hr_i,
 \qquad r_iU_h=U_{-h}r_i\quad(h\in D_i).
\]
At odd $s$ the first-family rule has $e_i=0$. These formulas hold for
every choice above: all resolutions are $U_h r_i$ for $h\in D_i$, and
$h+s_i h=0$. In particular making an even-root generator self-dual by
such a translation is impossible. The rank-one categories embed after
the full quotient by free--forgetful adjunction; an outside charge
cannot map two original objects on the same root to each other.
Likewise the restricted induction of a two-root subcategory is fully
faithful after its own quotient by $I\cap(H_i+H_j)=s(H_i+H_j)$.
Indeed, in the free-object morphism sum only charges in its own
charge lattice have a nonzero summand, and resolving idempotents
preserves full faithfulness.

The induced objects over $w$ come from $T/(I+H_w)$, each orbit contributing $|sH_w|$ simples. Indeed $I\cap H_w=sH_w$ and the commutator on $sH_w$ is an $s^2$-th power, hence trivial. Since $H_w$ is a direct summand of $T$ on the difference coordinates of the cycles, $|H_w|=|sH_w|^2$. Thus every stratum has $|D|$ simples. The root resolutions form a free charge orbit. For a simple $X$ over $w$, an ascent $r_i X$ is simple by support and dimension. On applying
$r_i$ once more, the unique shorter term $U_{e_i}X$ recovers the
input, so equal cardinalities make every ascent a bijection. This also
propagates the free left torsor to every stratum. The left-right charge
comparison is $r_iU_g=U_{s_i g}r_i$: on the stabilizing generator
$s\alpha_i$, the central double-braiding exponent is $(\alpha_i,g)$
modulo $s$ while the one-sided shift on $D_i$ is primitive by the
marked rank-one rule. In standard physical charge coordinates this
is the displacement $-(\alpha_i,g)a_i$. Equivalently, in arbitrary
cyclic generator conventions the adjacent off-diagonal coefficients
are inverse units by the two-root braid, and a consistent rescaling
along the type-$A$ chain gives the standard reflection action. Such
unit changes fix $e_i$.

\paragraph*{Braid relations and the root choices.}
For neighboring roots, the rank-two computation applies within their
own embedded charge plane. It only uses that plane's free torsor,
the marked quadratic rules and the unit adjacent pairing. It does not
use nondegeneracy of the plane as a subgroup of the original discriminant.
Indeed if $r_i r_j r_i=U_c r_j r_i r_j$, the two expansions of the
fourfold word and its exchanged version give
$(1+s_i)c=(1+s_j)c=0$, because $s_js_i(e_j)=e_i$ and
$s_is_j(e_i)=e_j$. In the basis $a_i,a_j$ the two maps respectively
send $(x,y)$ to $(y,2y)$ and $(2x,x)$. Their common kernel is zero at
all $s$, proving the neighboring braid even when $3\mid s$.
For distant roots, the two-root crossing proved below carries each
charge-stabilizer idempotent to the same idempotent on the reversed
product. Hence $r_i r_j=r_j r_i$, including at even $s$.

All these comparisons hold for simultaneous choices of root objects.
Indeed replacing $r_i$ by $U_{h_i}r_i$, $h_i\in D_i$, changes the
charge on either side of a neighboring braid by the same amount:
$h_i+s_i h_j+s_is_jh_i=h_j+s_jh_i+s_js_i h_j$. For disjoint roots
$s_i h_j=h_j$ and $s_j h_i=h_i$. Thus no compatibility choice among
different pairs remains. The Coxeter word theorem defines $T_w$
unambiguously, and the marked square expands each descent as claimed.

\subsubsection{Distant roots and charge stabilizers}\label{detail:distant-crossing}
For adjacent roots the choice of a generator was fixed in the
two-root category. For distant roots the product rule is much
simpler, but one must still compare the isomorphisms which
identify a simple with its charge translates. The following
argument uses the multiplicity of the near-group object in its
own square.
Suppose two marked root subcategories $\mathcal A_i,\mathcal A_j$ in a
fusion category have the direct-product based ring on their joint support.
Write $R_i,R_j$ for their near-group objects, $H_i,H_j$ for their cyclic
charge groups, and suppose all charges have the prescribed central lifts.
In particular $xR_j$ and $R_jx$ are isomorphic simples for every simple
$x$ of $\mathcal A_i$, with distinct $x$ giving distinct simples. The
simple supports in $U_kx$ ($k\in H_j$) and $R_jx$ are pairwise disjoint
at fixed $x$. Assume the multiplicity $m=[R_j^2:R_j]$ is positive, as
it is for the original root at mass $M$. Choose an isomorphism, here called a crossing, $R_jR_i\to R_iR_j$.
It carries every stabilization map $U_hR_i\to R_i$, $h\in H_i$, unchanged
when $U_h$ is passed across $R_j$ by its central lift. The same holds
on exchanging the roots.

Here are the coherence details, with units and associators suppressed.
The functor $L:x\mapsto xR_j$ is a regular left $\mathcal A_i$-module
equivalence onto its additive image: it takes distinct simples to
distinct simples and is fully faithful. Right multiplication by any
$y\in\mathcal A_i$ preserves that image and is a left module functor.
Transport the resulting right action through $L$. Endofunctors of the
left regular module are right multiplications, so this gives a strong
monoidal autoequivalence $\beta$ of $\mathcal A_i$ fixing every simple
class, and natural isomorphisms
$\gamma_x:R_j x\to\beta(x)R_j$ satisfying the crossed tensor identity.
The inverse central half-braiding of $U_h$ with $R_j$ canonically
identifies $\beta(U_h)$ with $U_h$. These identifications are monoidal
on the pointed charges by the central hexagon. Choose also an isomorphism
$\beta(R_i)\to R_i$. On the one-dimensional spaces of charge stabilizers
$\beta$ now acts by scalars $\chi(h)$. They form a character: applying
$\beta$ to composition of two stabilizers preserves both their scalar
multiplication constant and the pointed multiplication identifications.
The chosen isomorphism on $R_i$ cancels on the two sides of each
stabilizer, so its scalar normalization is immaterial.

Apply the crossing twice, obtaining
$\gamma^{(2)}_x:R_j^2x\to\beta^2(x)R_j^2$. For inclusions
$v:R_j\to R_j^2$ and projections $p:R_j^2\to R_j$, form the composite
\[
 \beta(x)R_j\xrightarrow{\gamma_x^{-1}}R_jx
 \xrightarrow{v\otimes1}R_j^2x\xrightarrow{\gamma_x^{(2)}}
 \beta^2(x)R_j^2\xrightarrow{1\otimes p}\beta^2(x)R_j .
\]
Full faithfulness of $L$ makes this a natural transformation
$\eta^{v,p}:\beta\to\beta^2$. For a simple $x$ the $R_j$-isotypic
block of $\gamma_x^{(2)}$ is invertible: its other charge sectors have
different simple support. At $x=R_i$, choose $v,p$ giving a nonzero
entry in this $m\times m$ block, so $\eta_{R_i}^{v,p}$ is a nonzero
scalar in the chosen identifications. This natural transformation is
compatible with left multiplication by every $U_h$:
$\eta_{U_hx}^{v,p}=1_{U_h}\otimes\eta_x^{v,p}$. Indeed expand the two
crossed tensor identities; the extra crossings of $U_h$ with $R_j$ and
$R_j^2$ are the canonical ones, and their naturality moves them past
$v$ and $p$. Applying naturality to $U_hR_i\to R_i$ now gives
$\chi(h)^2\eta_{R_i}^{v,p}=\chi(h)\eta_{R_i}^{v,p}$. Thus $\chi(h)=1$.
This argument does not assert that $\eta^{v,p}$ is monoidal. For comparison
the unit channel of $R_j^2$ gives a monoidal trivialization of $\beta^2$
and alone proves $\chi^2=1$.

On exchanging $i,j$ use the inverse of the same crossing, as any two
choices are proportional on the simple $R_iR_j$. In the tensor functor
of induction by a central isotropic charge algebra, the endomorphism
algebra of the free root object is generated by its charge stabilizer
maps. The extra braidings in tensoring such a map on the second leg are
exactly the central half-braidings used above. Hence the induced crossing
intertwines both sets of stabilizer endomorphisms and carries any pair
of individual resolution idempotents to the reversed pair. The resolved
root products commute as objects. At a square mass, where a length-two
ascent is simple, this gives equality of the two resolved simple products,
including at even square root. All statements here require the genuine
two-root factorization on the stated supports.

\subsubsection{An integral Fourier basis for every Lagrangian corner}\label{detail:metabolic-corner}
The invariant case suggests compressing the charged Hecke
algebra by the idempotent of $I$. We first calculate in this
algebra over $\C$. The integrality of its proposed basis and
its identification with the simple objects of a fusion
category are separate assertions.

Let $T=Q/MQ$ with the root metric, $(n,M)=1$, and let $I\subset T$
be Lagrangian for $q(a)=\exp(\pi i(a,a)/M)$. Write $D=T/I=\widehat I$.
In the normalized type-$A$ Yokonuma--Hecke algebra let $e_x$ project to the character $y\mapsto\exp(2\pi i(x,y)/M)$ of $T$. Write $g_i$ for the braid generators denoted by $h_i$ in Corollary~\ref{cor:condensed-boundary-fusion}, carrying $x$ to $s_ix$,
with ordinary braid relations and
$g_i^2=1+\sqrt M\sum_{(x,\alpha_i)=0} e_xg_i$.
Here the pairing displayed in the sum is the integral root pairing modulo $M$.
Write $g_w$ for a reduced word. The elements $e_xg_w$ form the ordinary
colour basis. Equivalently, each colour orbit gives a matrix
algebra over the type-$A$ Hecke algebra of its stabilizer. In the corner cut out by
$\sum_{x\in I}e_x$, set
\[
 K_w=I\cap wI,\qquad
 X_{a,w}=\sqrt{\frac{|I|}{|K_w|}}
      \sum_{x\in K_w} a(x)e_xg_w,\qquad a\in\widehat K_w .
\]
These elements form a positive integral based ring. Its size is
$\sum_w|K_w|$, and the dimension of $X_{a,w}$ is
$\sqrt{|I|/|K_w|}\,t^{\ell(w)/2}$. The dimension character is evaluation
in the zero-colour Hecke character $g_i\mapsto\sqrt t$.
This construction specifies a ring at all such masses. Identifying a
particular resolved boundary with this basis requires the compatibility of
its charge marking and its matrix coefficients; the even-square
rank-one marking already gives a different duality in general.

\paragraph*{Explicit multiplication.}
Expand $g_u g_v$ by a reduced word for $u$, proceeding from right to left
on $v$. Multiplying by $g_i$ either moves the current permutation $w$ to $s_iw$ or, on a descent, allows a second term which keeps $w$ and projects to the colours fixed by $s_i$. Call the latter step stationary. For each stationary term transport its root by the
preceding prefix of the original word for $u$. Let $a_1,\ldots,a_j$ be
those transported roots, in the order their stationary choices are made.
Write $w$ for the output permutation of the path. The subgroup of allowed colours
\[
 H= I\cap uI\cap uvI\cap\bigcap_{i=1}^j a_i^\perp
 \quad\text{is contained in }K_w .
\]
Each path in the product $X_{b,u}X_{c,v}$ contributes to $X_{d,w}$
exactly when $d(x)=b(x)c(u^{-1}x)$ for all $x\in H$. Its contribution is
\begin{equation}
 \sqrt{\frac{M^j|I|}{|K_u|\,|K_v|\,|K_w|}}\ |H|.
 \label{eq:metabolic-path-multiplicity}
\end{equation}
Indeed the initial colour is $x$, the second colour is $u^{-1}x$, and
each stationary step imposes its root hyperplane. On these hyperplanes
all deleted reflections fix the colour, allowing transport by the
original prefix. Fourier inversion on $K_w$ gives the formula.
The anti-involution $e_x^*=e_x$, $g_i^*=g_i$ takes
$(a,w)$ to $(x\mapsto\overline{a(wx)},w^{-1})$.
The normalized trace supported on the identity permutation, with
$\tau(e_x)=1/|I|$ for $x\in I$, gives an orthonormal basis.
For instance the coefficient of the identity permutation in
$g_ug_{v^{-1}}$ is $\delta_{uv}$ by the usual length recursion.
The coefficient of the unit in these products is thus the required
duality coefficient.

\paragraph*{Integrality at composite masses.}
The square roots in the product can be treated without
choosing coordinates on the primary summands.
For three Lagrangians $L_0,L_1,L_2$ of a finite metric group let
$K_{ab}=L_a\cap L_b$, $J=L_0\cap L_1\cap L_2$.
Their pairwise intersections generate an isotropic group $S$ of order
$\prod_{a<b}|K_{ab}|/|J|^2$. To see this, any relation among the
three intersections must have all its components in $J$.
In $S^\perp/S$ the three Lagrangian images
$((L_i\cap S^\perp)+S)/S$ are pairwise transverse. Indeed $S$ is a sum
of subgroups in either member of any given pair, and the pair's
intersection lies in $S$. Each image is Lagrangian by perfect duality.
The third reduced Lagrangian is therefore the graph of an
isomorphism between the first two, which are in perfect duality.
Isotropy of its graph gives a perfect alternating bicharacter on the
first. Its order is a square, since a finite group with such a
bicharacter splits into pairs of dual cyclic groups (split off a
cyclic group of maximum order and a perfectly paired cyclic partner).
It follows that
\[
          \frac{|I|\,|J|^2}{|K_{01}|\,|K_{12}|\,|K_{02}|}
                 =\frac{|I|}{|S|}
\]
is an integer square. Here all Lagrangians have order $|I|$.
This proves integrality of \eqref{eq:metabolic-path-multiplicity} before the first stationary choice,
with $L_0=I,L_1=uI,L_2=uvI$.

Deleting the next letter replaces the current final Lagrangian $L$
by $s_a L$ for its transported root $a$. Let $K=I\cap L$,
$K'=I\cap s_aL$, $J'=I\cap L\cap s_aL$. Put
$c=|L\cap\langle a\rangle|$. The image of $x\mapsto(x,a)$ on $L$
has size $M/c$, as the restriction to $L$ is dual to the quotient
of $\langle a\rangle$ by $\langle a\rangle\cap L$.
The latter intersection's isotropy gives $c^2\mid M$, because
$q(ha)=\exp(2\pi i h^2/M)$. The reflection formula now gives
$[L:L\cap s_aL]=M/c^2$.
Apply the three-Lagrangian result to $I,L,s_aL$. It gives an integer
square $N=M|J'|^2/(c^2 |K|\,|K'|)$.
For this comparison only, write $H_0\subset K$ for the colours allowed before deletion and $H_1=H_0\cap a^\perp$ afterwards. Put $h=[H_0:H_1]$.
The ratio of \eqref{eq:metabolic-path-multiplicity} after the deletion to its value before is
\[
                 \frac{|K| c}{|J'| h}\sqrt N .
\]
The scalar in front is integral. Indeed $h$ divides
$[K:K\cap a^\perp]$, and $[J':K\cap a^\perp]$ divides $c$
by the reflection formula. Induction proves integrality and
nonnegativity of every path coefficient. These arguments do not use
the existence of a VOA embedding.

At odd square mass with the Weyl-stable choice of $I$ this recovers the
resolved square Hecke ring. The subsequent identification for generic
five-slot planes uses the marked category to fix matrix units.
Formula~\eqref{eq:metabolic-path-multiplicity} involves only
integer arithmetic on the supplied finite Lagrangian.

\subsubsection{Metabolic stabilizers and a complete nonsquare five-slot boundary}\label{detail:nonsquare-five}
\label{ho2:sec:nonsquare-five}
We can identify the number and dimensions of the simple
objects over a permutation before fixing their individual
Fourier coefficients. This also gives examples with no invariant
Lagrangian of the square-mass form.

Let $(M,n)=1$. We use the charge orbits of Corollary~\ref{cont:actualR2} and the stabilizer computation in the proof of Theorem~\ref{h3:div:main}. Let $I$ be Lagrangian in $T=Q/MQ$ with its perfect root pairing. Put $\mathcal F=\mathcal F_I=\mathcal B_{\mathbb C[I]}$, $D=T/I=\widehat I$ via that pairing, and $K_w=I\cap wI$.
For every permutation $w$, its resolved stratum has exactly $|K_w|$
simples, all of Frobenius--Perron dimension
\[
                   \sqrt{|I|/|K_w|}\,t^{\ell(w)/2}.
\]

It is a torsor for $\widehat K_w$. With a choice of origin the left
charge $g$ translates its character by $u\mapsto(g,u)$, the right one
by $u\mapsto(g,w^{-1}u)$, in compatible additive character conventions.

Fix $w$ and write $H=H_w=(1-w^{-1})T$, $F=\ker(1-w^{-1})=H^\perp$, $J=I\cap H$. The equality for $H_w$ uses $(n,M)=1$ to split off the constant vectors. Here $e$ is the integral form $e(\alpha_i,\alpha_j)=\delta_{ij}-\delta_{i+1,j}$ of Part~II. Exponents are read modulo $M$ via $a\mapsto\exp(2\pi i a/M)$.
The number of underlying charge orbits is $|T/(I+H)|=|I\cap F|$.
For $a=(1-w^{-1})v$ in $J$, the commutator of the stabilizer algebra
after condensation, on $b\in J$, has exponent $(v,b)$ up to simultaneous
inversion. The Euler term in the original stabilizer commutator
$e(a,b)-(v,b)$ cancels the commutative multiplication cocycle of $I$.
Thus $a$ is radical precisely when $v\in J^\perp=I+F$. It follows that
\[
 \operatorname{rad}J=(1-w^{-1})K_w,\qquad
 |\operatorname{rad}J|=|K_w|/|I\cap F| .
\]
There are this many irreducible projective stabilizer representations,
of common degree $\sqrt{|J|/|\operatorname{rad}J|}$. Multiplying the
old dimension $|H|^{1/2}t^{\ell(w)/2}$ by that degree and dividing
by $|J|$ gives the claim, since $|H||I\cap F|=|I||J|$.

For the character shifts we use the reverse charge lift, with $c_{a,b}=\exp(-2\pi i e(a,b)/M)$, and take the inverse of the preceding commutator.
If $h=(1-w^{-1})v\in H$ and $a=(1-w^{-1})u\in\operatorname{rad}J$,
then the uncondensed commutator in this convention $\eta(h,a)$ has exponent
$-e(h,a)+(v,a)$. The left and right shifts of the projective character
are $c_{a,h}\eta(h,a)$ and $c_{h,a}^{-1}\eta(h,a)$, respectively,
by transporting the central $I$-action across the charge. Their
exponents are $(w^{-1}v,a)=-(h,u)$ and $(v,a)=-(h,w^{-1}u)$.
Choosing the inverse character labeling gives the conventions above.
A left charge fixing a resolved simple must belong to $I+H$ to
preserve its underlying orbit. Within $I+H$ the computed stabilizer
is $K_w^\perp/I$; and $K_w^\perp\subseteq(I\cap F)^\perp=I+H$.
The left orbit therefore has size $|K_w|$, proving transitivity. For
arbitrary $h$, compare right translation with left: their difference
on the character is the inverse double braiding on $a$, and on
underlying orbits they agree. Subtract an element of $H$ within the
already transitive left action to obtain the asserted right formula.

\paragraph*{Five slots and a split prime.}
Let $n=5$, $M=p>5$ prime with $(5/p)=1$. The root metric is a split
four-dimensional quadratic space over $\mathbb F_p$. Let $I$ be any
maximal isotropic plane and put $J_I=\operatorname{Stab}_{A_5}(I)$, where $A_5\subset S_5$ is the alternating group.
Such planes form two rulings of $p+1$ points each. Distinct planes in
the same ruling intersect at zero; planes in opposite rulings meet in
a line. A root reflection switches rulings since $I\cap s_iI$ is the
line $I\cap\alpha_i^\perp$ (the root itself is anisotropic). Therefore
odd permutations contribute $p$ objects and even ones contribute one,
except that each $w\in J_I$ contributes $p^2$. In particular
\[
              \operatorname{rk}\mathcal F=60(p+1)+(p^2-1)|J_I|.
\]

The stabilizer $J_I$ is always cyclic of order $1,2,3$ or $5$. Indeed,
$A_5$ acts faithfully on each projective-line ruling. Its normal kernel
is trivial or the whole group; in the latter case every plane in that
ruling would be invariant. The four-dimensional standard summand is
absolutely irreducible because the action on five letters is doubly
transitive and semisimple in characteristic $p>5$. The faithful image
in $\operatorname{PGL}_2(\mathbb F_p)$ belongs to $\operatorname{PSL}_2$
by perfectness. A point stabilizer lies in a Borel and injects into its
cyclic torus because the unipotent radical is a $p$-group. An element
of order $d=2,3,5$ fixes two rational points precisely if its torus
splits, equivalently $d\mid(p-1)/2$. As $A_5$ has $15,10,6$ cyclic
subgroups of those orders and no larger cyclic orders, respectively
$30,20,12$ points in each ruling have those stabilizers if the stated
divisibility holds, and zero otherwise. Remaining points have trivial
stabilizer. For instance $p=31$ permits two boundary ranks $4800,6720$.
At $p=59$ every plane has trivial stabilizer and the rank is $7080$.

In the following formula $h_w=g_w$ denotes the normalized braid word.

\paragraph*{The full fusion rule.}
For every split prime $p>5$ and every Lagrangian plane $I$, the fusion ring has the basis
\[
 X_{a,w}=\sqrt{p^2/|K_w|}\sum_{x\in K_w}
              a(x)e_xh_w,
 \qquad K_w=I\cap wI,\quad a\in\widehat K_w.
\]
This includes planes with stabilizer of order $1,2,3$ or $5$.
It is the specialization of Section~\ref{detail:odd-metabolic-recognition}, where a simple over each $w$ is chosen to represent the trivial character of $K_w$. The compatibility of these choices with the off-diagonal products fixes the matrix units simultaneously.

More generally the same formula with $p^2$ replaced by $|I|$ holds
for every odd $M$ coprime to $5$ whose root metric is metabolic, and
for every Lagrangian $I$ at that mass. The coefficients are obtained
by the explicit path formula of Section~\ref{detail:metabolic-corner}.

\paragraph*{Squarefree products of split primes.}
For a squarefree product of primes $p>5$ with $(5/p)=1$, take
$I=\prod_{p\mid M}I_p$. Then
\[
 K_w=\prod_{p\mid M}(I_p\cap wI_p),\qquad
 \operatorname{rk}\mathcal F_I
 =60M+\sum_{w\in A_5}\prod_{p:\,wI_p=I_p}p^2.
\]
Indeed every odd permutation contributes one line at each prime,
whereas an even permutation contributes the whole plane precisely
at the primes where it stabilizes $I_p$, and otherwise contributes
only zero. All Fourier characters use the additive pairing
at mass $M$; at $p$ the Chinese remainder decomposition multiplies the exponent modulo $p$ by $(M/p)^{-1}$. The general odd-mass proof supplies simultaneous
origins across the prime factors, including all repeated-colour blocks.

\subsubsection{Multiplication projected to the product permutation}\label{detail:nofold-coherence}
\label{ho2:sec:nofold-coherence}
In a product of objects over $u$ and $v$, retain only summands over $uv$. Call this the leading term. Reassociation can mix it with other summands. We need two facts about the projected multiplication functor. It is a single equivalence of module categories over the pointed category, and its two composites for three permutations are isomorphic. We prove the
second assertion by separating off the terms in which a simple
reflection leaves the permutation unchanged.

Suppose $(n,M)=1$ and work in the neutral boundary. We use Corollary~\ref{cont:actualR2} for its charge orbits and Theorem~\ref{cont:physical-fullness} for the marked morphisms. The stabilizer form is computed in the proof of Theorem~\ref{h3:div:main}.

In this argument $P=\mathcal C(T,q)$ denotes the pointed category of root charges. Tensoring with the $U_a$ makes the additive category $\mathcal M_w$ of objects over $w$ a $P$-module category. The nondegenerate
bicharacter on its charge stabilizer $H_w$ identifies it with the invertible
pointed module category of the orthogonal transformation $w$. Precisely, in
the marking $a=(1-w^{-1})x$, its Davydov--Nikshych form pairs $a$ with
$b$ by the metric pairing of $x$ with $b$, up to the uniform opposite
convention. It is well-defined since the kernel is $H_w^\perp$, and is
nonsingular by perfect duality. The correspondence and its multiplication follow from the
Picard crossed-module description
\cite[Corollary~5.2, Proposition~5.5 and Corollary~5.6]{DNPicard}. Use the left convention in
which $\mathcal M_u\boxtimes_P\mathcal M_v$ has class $uv$.

\paragraph*{The projected functor has degree one.}
Let $F_{u,v}$ be tensor multiplication projected to the permutation
$uv$. Module balancing gives a $P$-module functor
$\mathcal M_u\boxtimes_P\mathcal M_v\to\mathcal M_{uv}$.
An inverse in the Picard group reduces the corresponding
functor category to the module endofunctors of the regular
pointed module. Its simples are the invertible translations.
Thus $F_{u,v}$ is a sum of equivalences. To count them we
compare two row sums.

Write $x,y,z$ for the ranks of the two factors and their relative product.
For simples $X\in\mathcal M_u$, $Y\in\mathcal M_v$ and $S$ in their relative product put $C_{(X,Y),S}=[X\boxtimes_P Y:S]$. Independent outer
translations give a common row sum $L$, and transitivity on the output
makes all column sums $xyL/z$. Relative induction--forgetful adjunction
shows that $(CC^{\mathsf T})_{(X,Y),(X',Y')}$ counts charges $g$ with
$X'=Xg$, $Y'=g^{-1}Y$. Its row sum is $|T|$. Since
$x=|T|/|H_u|$, $y=|T|/|H_v|$, $z=|T|/|H_{uv}|$, it follows that
\[
      L=\sqrt{|H_u||H_v|/|H_{uv}|}.
\]
The charge multiplication in Corollary~\ref{cont:actualR2}
gives the same total multiplicity in the $uv$-stratum of $XY$.
Indeed, in multiplying $u$ by a reduced word for $v$, a
stationary step would replace that word by a proper subword.
It could no longer represent $v$. This argument applies even
when $\ell(uv)<\ell(u)+\ell(v)$. Since each equivalence
contributes $L$ to the row sum, $F_{u,v}$ is a single equivalence.

\paragraph*{The resolved permutation term.}
Let $I$ be a Lagrangian of $T$ and take $D=T/I=\widehat I$. The category of right modules in $P$ over $\mathbb C[I]$ is pointed with group $D$. Denote its associator in a skeletal model by $\omega$. The
standard relative-centre monoidal 2-equivalence between $P$-modules and
bimodules over $\mathrm{Vec}_D^\omega$ transports this projected functor
to the resolved multiplication, identifying its source with
the $\mathrm{Vec}_D^\omega$-balanced product. Passing to modules over $\mathbb C[I]$ is the inverse centre construction \cite{Greenough}. Put $K_w=I\cap wI$, $H=I\cap uI\cap uvI$. Choose any origin over $uv$ and label the simples there by $X_{d,uv}$, $d\in\widehat K_{uv}$. For resolved simples $X,Y$ over $u,v$ put $m_d=[XY:X_{d,uv}]$.
The relative adjunction just used gives
\[
 \sum_d m_d^2
 =|\operatorname{Stab}_R(X)\cap\operatorname{Stab}_L(Y)|
 =\frac{|I|\,|H|}{|K_u|\,|K_v|}.
\]
Indeed the two stabilizers annihilate $u^{-1}K_u$ and $K_v$.
The balanced row-sum argument with ranks $|K_u|,|K_v|,|K_{uv}|$ gives
$\sum_d m_d=\sqrt{|I||K_{uv}|/(|K_u||K_v|)}$.
The left stabilizer of $X$ alone gives invariance on the output under
the annihilator of $H$ inside $\widehat K_{uv}$, since characters on
$K_{uv}$ trivial on $K_u\cap K_{uv}$ extend to characters of $I$
trivial on $K_u$. Divide into cosets of size $|K_{uv}|/|H|$ and let
$c_i$ be the common integer coefficient of each. The preceding two
identities give $(\sum c_i)^2=\sum c_i^2$. Thus precisely one such
coset occurs and its constant multiplicity equals
\[
            \sqrt{\frac{|I|\,|H|^2}{|K_u|\,|K_v|\,|K_{uv}|}}.
\]

\paragraph*{Associativity on isomorphism classes.}
Comparison in the group of translations suffices here. The
scalar of a chosen natural isomorphism between two functors
does not enter the calculation.
Fix the identification of autoequivalences of an invertible $P$-module
with $T$ by outer left translation. More generally
$\operatorname{Fun}_P(\mathcal M_a,\mathcal M_b)$ has module class
$b a^{-1}$ by tensoring with the dual of the source. Every simple
constituent of that functor category is therefore fixed under outer
translations by $H_{ba^{-1}}$. Under tensoring on the left by
$\mathcal M_g$ these translations are transported by $g$, and under
tensoring on the right they stay the same. This is the intrinsic action
of the Picard crossed module on the regular module's translations.
It also shows directly why right and left conventions must be used
consistently.

Take a triple $(s,u,v)$ with $s$ a simple reflection, and project its
actual product in both orders to $suv$. Choosing the leading term at each step gives two equivalences. In the left bracketing the only other possible intermediate
permutation is $u$, from a stationary term in $s\cdot u$. The corresponding
functor from class $su$ to class $u$ is invariant under $H_s$ by the
preceding paragraph. This invariance survives its right tensor and its
subsequent composition with a module functor. In the right bracketing
the only other intermediate that can reach $suv$ is $suv$ itself,
followed by a stationary $s$. The intermediate functor from $uv$ to
$suv$ is again fixed by $H_s$, and the outer left $s$ transports its
stabilizer to $sH_s=H_s$. Thus both correction terms are sums of complete
$H_s$-orbits of simple equivalences in the final functor torsor.
Full associativity therefore gives an equality in $\mathbb Z[T]$
of two sums, each consisting of a single translation and an
$H_s$-invariant term. At any character nontrivial on $H_s$ the
invariant terms vanish, so the two translations agree there.
For $M>1$ these characters generate $\widehat T$. Indeed if
$\chi$ is trivial on $H_s$ and $\psi$ is not, both $\chi\psi$
and $\psi$ are nontrivial on $H_s$, and their quotient is $\chi$.
For $M=1$ the group $T$ is trivial. Thus the two composites
are isomorphic whenever the first factor is a simple reflection.

For any triple $(a,b,c)$ let $\Omega(a,b,c)\in T$ be the outer translation comparing $F_{ab,c}(F_{a,b}\boxtimes 1)$ with $F_{a,bc}(1\boxtimes F_{b,c})$ after identifying the two relative products. Naturality of whiskering and
pasting the fourfold pentagon give the normalized twisted 3-cocycle
identity for $\Omega$ in the groupoid of isomorphism classes of
Picard equivalences. Here we compare functors up to natural isomorphism. The computation above says
$\Omega(s,b,c)=0$ for every simple generator $s$. The cocycle identity
on $(s,a,b,c)$ then gives $\Omega(sa,b,c)=s\Omega(a,b,c)$. Induction
on a generator word proves $\Omega\equiv0$. In particular the projected equivalences form a coherent multiplication in this groupoid.

\paragraph*{Comparison of coherent choices.}
Two coherent families differ by a twisted $T$-valued group $2$-cocycle,
up to a $1$-cochain changing the single-stratum identifications. Here
$H^2(S_n,T)=0$ if $(n,M)=1$. Indeed the permutation module
$(\mathbb Z/M)^n$ splits as $T$ plus the constants. By Shapiro the map
on $H^2$ from the constants is restriction to $S_{n-1}$, which is
surjective. For trivial coefficients this follows from the universal
coefficient exact sequence: the abelianization is $C_2$ from size
two onward, the Schur multiplier is $C_2$ from size four onward and
trivial at smaller sizes, and the usual Schur cover restricts
nontrivially wherever the lower multiplier is $C_2$ (lifts of disjoint
transpositions anticommute). Hence the $T$-summand vanishes.
A coherent reference Weyl action on the pointed metric category is
given by permuting $n$ identical cyclic factors and restricting to the
sum-zero metric subgroup. The cyclic quadratic form can be taken as
$\exp(\pi i a^2/M)$ for even $M$; for odd $M$ take the ordinary
inverse of two modulo $M$ in the bilinear exponent. The restriction
is the root metric in both cases. The resolved torsor coordinates are identified, up to translations,
in Section~\ref{detail:odd-metabolic-recognition} and
Lemma~\ref{lem:pointed-marking-extension};
Section~\ref{detail:even-code-corner} gives the explicit subgroup-cochain
basis whenever a Lagrangian exists. These based-ring identifications do not
determine higher associators or a scalar pentagon from isomorphism
classes alone.

\subsubsection{The Lagrangian corner basis at odd coprime masses}\label{detail:odd-metabolic-recognition}
\label{ho2:sec:all-odd-corner}
In odd order a torsor of labels admitting charge inversion
has a distinguished origin. This removes the translation
ambiguity in the projected products. The remaining coefficients
can be read from the Hecke algebras at fixed colours.

Let $M$ be odd and coprime to $n$, and let $I$ be a Lagrangian
of the residual root metric $T$. Use the neutral boundary and
the marked ring of Corollary~\ref{cont:actualR2}.

Then the formula \eqref{eq:metabolic-path-multiplicity} for the
rectangular Hecke corner gives the fusion rule of the
condensed boundary for every choice of $I$. In particular it identifies
all the odd-mass five-slot boundaries in the direct-product range,
including composite nonsquares. We use the coherent equivalences of
Section~\ref{ho2:sec:nofold-coherence}, which involve only the projected
permutation part of each product.

\paragraph*{The charge inversion fixes the leading channels.}
The braided autoequivalence $j:x\mapsto-x$ of the pointed metric
category commutes with every permutation isometry. Transport the
coherent permutation equivalences through $j$. The resulting module
categories have the same Picard classes. Comparing their products
in the groupoid of equivalence classes gives a twisted $T$-valued
$2$-cocycle. Its cohomology class vanishes by the calculation of $H^2(S_n,T)$ in Section~\ref{detail:nofold-coherence}.
There are thus $j$-semilinear equivalences $A_w$ on the separate
strata intertwining all the projected products up to isomorphism.
Only the induced maps on isomorphism classes are needed.
One may choose the unit-stratum equivalence to be $j$.

Write $S_w=B_{0,w}=b_{0,w}$ for the uncondensed simple of charge zero. Write
$A_w S_w=U_{c_w}S_w$ for a class $c_w\in T/H_w$.
The $uv$-part of $S_u S_v$ in the original charged Hecke ring is
supported on the zero coset of $(H_u+H_v)/H_{uv}$,
with $H_u+H_v=H_u+uH_v$. Consequently for a charge character
$\chi$ fixed by $u,v$ one has $\chi(c_{uv})=\chi(c_u)\chi(c_v)$.
The stabilizer $W_\chi$ is a Young subgroup in the coprime metric
coordinates: a sum-zero colour has a unique representative after
removing a common shift. Each $w\mapsto\chi(c_w)$ on $W_\chi$ is
a homomorphism to roots of odd order, and hence trivial since
transpositions generate $W_\chi$. The characters fixed by $w$
annihilate precisely $H_w$. Thus $A_w$ fixes every $S_w$ as an
uncondensed object.

Choose an algebra isomorphism $j(\mathbb C[I])\cong\mathbb C[I]$;
in the odd-order model with symmetric braiding given by the inverse
of two, multiplication on the isotropic subgroup can be taken to be
the ordinary group multiplication. The equivalences $A_w$ descend on
central base change, still respecting the projected products. They act
on the $\widehat K_w$-torsor of resolved simples by $a\mapsto-a+c$.
Let $F_I:\mathcal B\to\mathcal F_I$ denote extension of scalars along $\mathbb C[I]$.
Because $|K_w|$ is odd there is a unique fixed simple $X_w$ there.
It occurs in $F_I(S_w)$. Indeed all the distinct constituents of
this free object form a single coset of the image of $H_w$ in
$\widehat K_w$ by the stabilizer calculation; it is preserved by
inversion and has odd order. On products $X_u X_v$ the unique
support coset of the leading channel is now inversion invariant.
For $H=I\cap uI\cap uvI$ the class of this coset in $\widehat H$ is zero, since $|H|$ is odd.
Thus the exact leading formula of the previous section has zero
offset simultaneously for every pair $u,v$. These arguments do not
require inversion to preserve the other components of the tensor
product or to define an automorphism of the whole fusion category.

\paragraph*{Recovering every Fourier component by shortest transports.}
Here $e_\alpha$ denotes the Fourier projector for the residual charges $D$ at $\alpha\in\widehat D=I$. For $\alpha=w\beta$ with $\alpha,\beta\in I$, let $Y_{w,\alpha}=e_\alpha X_w
e_\beta /f_w$ with $f_w=\sqrt{|I|/|K_w|}$. For the unit-coefficient
trace, the squares of their norms are $1/|I|$, and they are
orthogonal. This follows by expanding the charge projection on the
transitive $\widehat K_w$-torsor. In the product $Y_{u,\alpha}Y_{v,u^{-1}\alpha}$, with $\alpha\in I\cap uI\cap uvI$,
the coefficient on $Y_{uv,\alpha}$ is one by the zero-offset leading
formula: the $|K_{uv}|/|H|$ summands of its support all have the
same value on $\alpha\in H$, and their common multiplicity cancels
the three $f$ factors. Every diagonal corner already has the precise
ordinary little-group Hecke basis. In fact $F_I$ embeds its original
charge corner by the norm adjunction and the dimensions $|W_\alpha|$
agree. All constituents of $F_I(S_w)$ differ from $X_w$ by the
image of $H_w$, so have the same projection on a character $\alpha$
fixed by $w$. Dividing by their total multiplicity
$\sqrt{|H_w|}/f_w$ identifies $Y_{w,\alpha}$ with the original
normalized $e_\alpha h_w$ in that corner.

For any two colours in the same permutation orbit let $m=m_{\alpha\beta}$
be the unique shortest permutation sending $\beta$ to $\alpha$.
It matches occurrences of each individual colour in their original order:
swapping an inverted equal pair strictly reduces length. These
order-preserving matches compose to order-preserving matches.
The normalized element $Y_{m,\alpha}$ is a unitary between its
two colour projections. Indeed its adjoint lies in the inverse
permutation stratum by the known charge support and duality; the
product with its adjoint on the $\beta$ side has possible support
only in $h_{m^{-1}}h_m$. Every $v$ in this support has the form
$x m$ for a subword $x$ of a reduced expression for $m^{-1}$.
If $v$ fixes $\beta$, then $m v^{-1}=x^{-1}$ also sends $\beta$
to $\alpha$, so minimality forces use of the whole word and $v=1$.
The trace norm supplies the coefficient one on $e_\beta$; the
symmetric argument gives the other unitary identity. The uncondensed
support bound used here descends because every resolved simple occurs
in a free induction and all its fusion multiplicities are nonnegative.

For any $w$ carrying $\beta$ to $\alpha$ write $w=r m$ with
$r\in W_\alpha$. The product $Y_{r,\alpha}Y_{m,\alpha}$ has
squared norm $1/|I|$ by the unitarity just proved, and it has
coefficient one on $Y_{w,\alpha}$. Orthogonality forces it to be
exactly $Y_{w,\alpha}$. The same argument on the other side identifies
$Y_{m,\alpha}Y_{r',\beta}$ for $r'\in W_\beta$. Applied to two
composable shortest transports it proves that their product is the
shortest transport for the composite endpoints. Thus every rectangular
corner, its left and right diagonal actions, and every product between
corners are determined. In the explicit Yokonuma corner the same
proof applies: the diagonal is the known Hecke algebra and the
moving path has normalized coefficient one. The resulting algebra
isomorphism matches every $Y_{w,\alpha}$ to $e_\alpha h_w$.
Inverting the charge Fourier transform gives precisely the integral
basis $X_{a,w}$ and all claimed fusion coefficients.

\subsubsection{A Weyl-stable even component and arbitrary metabolic odd components}\label{detail:hybrid-tits}
\label{ho2:sec:hybrid-tits}
The odd-order argument used the uniqueness of a fixed point
of inversion. On the two-primary group the square of a chosen
lift of a reflection retains an extra charge. When the even
Lagrangian is Weyl invariant we can compute that charge on
one root and compare the lifts on pairs of roots.

Suppose $(n,M)=1$, $M=s^2 b$ with $s=2^e$, $e\ge1$, and $b$ odd.
Write $T_j=Q/jQ$ and use $T=T_{s^2}\times T_b$ by the Chinese remainder theorem. Let $I=sT_{s^2}\times I_b$, where $I_b$ is any Lagrangian in the
odd charge metric group. The marked neutral ring, its root and distant-pair
subcategories, and the coherent projected permutation equivalences
are those established above.

Put $I_2=sT_{s^2}$,
$D_2=T_{s^2}/I_2$, $K_w=I\cap wI$, $c_w=\sqrt{|I|/|K_w|}$.
The simple basis of the condensed boundary in the rectangular Yokonuma corner is
\[
       X_{a,w}=c_w\sum_{x\in K_w}a(x)\,\omega_w(x_2)e_xh_w,
       \qquad a\in\widehat K_w .
\]
Here $x_2=s\bar x$ and the coordinates of $\bar x$ are residues modulo
$s$. Fix any total order on these residues, put $\omega_i(x_2)=1$
if $\bar x_i\le\bar x_{i+1}$ and
$\omega_i(x_2)=(-1)^{\bar x_i-\bar x_{i+1}}$ otherwise.
Use the output-colour convention, so for a reduced word $w=s_i v$,
$\omega_w(x_2)=\omega_i(x_2)\omega_v(s_i x_2)$. These phases obey
the braid relations: an adjacent three-letter braid crosses the three
unordered pairs in the same initial relative orders, and independent
crossings commute. Reversing a single crossing contributes
\[
           \omega_i(x_2)\omega_i(s_ix_2)=x_2(e_i),\qquad
                   e_i=(s/2)\bar\alpha_i\in D_2.
\]
The CRT unit in the metric is odd on the even component, so it has no
effect on this sign. The coefficient of an integral simple in a product
is obtained by charge Fourier inversion in the displayed basis. At a
square with $b=1$ it reproduces the physical even-square rule.

\paragraph*{Inversion of the odd charges and the even extension.}
Factor the pointed metric category and its Lagrangian algebra into
their even and odd primary factors. In each stratum choose its Picard
module to be the external product of the two primary Picard modules:
the orthogonal permutation and its stabilizer form are products.
Each invertible projected multiplication functor, as an isomorphism
class, is the external product of two functor classes. Indeed the
relative products and module-functor categories of external product
module categories factor, and the simple objects in their Deligne
product are the external products of simple objects. Projecting the
actual coherent system to its two factors therefore yields coherent
classes on each factor. The same remains true on descending the
external product Lagrangian algebra. Keep the identity on the entire
even system and use the simultaneous inversion comparison for the odd
system. This constructs a symmetry of the whole permutation system
which is identity on even coordinates and affine inversion on odd
coordinates. Its construction makes the even assertion independent
of any primary origin or uncomputed sign. On uncondensed odd labels its translation vanishes by testing a character
fixed by $u,v$ against the uncondensed leading rules: this gives a
homomorphism from its Young stabilizer to an odd-order cyclic group,
necessarily trivial. Here the even colour is zero. Thus inversion on the odd coordinates preserves $F(B_{0,w})$ for every $w$, where $F=F_I$ is free induction.
On each resolved torsor and at each even coordinate it singles out
one odd origin. These fixed odd origins belong to the support of
$F(B_{0,w})$ whenever the even coordinate does: its support is a
product coset, stable under the involution, and the odd subgroup
has odd cardinality. For these choices the normalized leading product
has zero odd displacement. Indeed its support is a single character
on $I\cap uI\cap uvI$; the odd part of this character is invariant
under inversion, so vanishes.

The even coordinate in stratum $w$ is a torsor for the entire $D_2$,
independent of $w$, because $wI_2=I_2$. The single-coset theorem for
the permutation constituent then gives a unique even coordinate to
its entire leading product: the triple intersection on this factor is
again $I_2$. Left and right translations of this coordinate are by $g$
and $wg$, respectively. Coherence of the permutation functors makes
this product of even-coordinate torsors associative: applying either
bracketing of equivalent leading functors gives the same deterministic
even coordinate, irrespective of the internal odd multiplicities.
They therefore form a group extension of $S_n$ by $D_2$. Each lift
induces the standard Weyl action by conjugation.

Choose the even origin of each simple-root lift $r_i$ among the
summands of the free uncharged rank-one root. The partial rank-one
condensation by $s\langle\alpha_i\rangle\subset T_{s^2}$ gives
$r_i^2=e_i$ in this group extension. This is the physical partial
cyclic condensation at subgroup order $s$ and original mass $s^2b$,
with $b$ odd, of Evans--Riesen
\cite[Theorem~9.7 and Proposition~9.10]{EReven}. Passing
from the partial even quotient to the odd quotient cannot change this
unique even coordinate: the central odd algebra acts trivially on it.
Equivalently, partial central condensation is transitive and its remaining
charge translates have odd primary coordinates only. Any other origin
over the same rank-one root changes $r_i$ by a root charge whose sum
with its reflection is zero.

The adjacent braid defect $r_ir_jr_i(r_jr_ir_j)^{-1}=c$ belongs to
the subgroup of $D_2$ spanned by $\bar\alpha_i,\bar\alpha_j$. To check this before
odd condensation, restrict the even central algebra to the marked
rank-two subcategory. Its free-to-free Hom calculation sees only even
charges in the two-root plane: any outside charge sends every such
underlying object to a different charge orbit modulo the original
stabilizer, which in these strata also lies in that plane. Consequently
both triple products have the same transverse even-charge coordinate.
The same statement holds after the remaining odd condensation. Within
the extension compare $(r_ir_jr_i)r_j$ with $r_i(r_jr_ir_j)$ and
exchange the two roots. Since $s_js_i e_j=e_i$ and $s_is_j e_i=e_j$,
these comparisons give $(1+s_i)c=(1+s_j)c=0$. On their charge plane
in simple-root coordinates the two maps send $(x,y)$ to $(y,2y)$
and $(2x,x)$, so $c=0$. For distant roots the crossing of the genuine
two near-group subcategories preserves every stabilizer projector, by
the argument in Section~\ref{detail:distant-crossing}. Applying this first at the partial even
condensation makes both leading even coordinates coincide. We have
proved the ordinary braid relations and $r_i^2=e_i$ in the extension.
Hence every even coordinate has a unique label $g r_w$ using reduced
words $r_w$. Its even leading multiplication phase is precisely the
one represented by the $\omega_i$ above. The extension presentation
needs no assumption about scalar associators.

\paragraph*{All diagonal components have their required marking.}
Let $T_w$ denote the resolved simple with even coordinate $r_w$ and odd coordinate fixed by inversion. For $x\in K_w$ put $Z_{w,x}=c_w^{-1}e_x T_w$, of squared norm $1/|I|$.
On pure even colours all intermediate Weyl colours belong to $I$.
Hence along a reduced word for $w$ the product of the normalized root
Fourier vectors is $Z_{w,x}$: on each ascent the original product has
only the permutation stratum in question and the normalized leading
coefficient is one by the reduced-word definition. Whenever $s_i x=x$
for a pure even colour, $Z_{s_i,x}$ is the canonical diagonal $e_xh_i$
from free induction, by our root choices. When $s_i x\ne x$, the
corresponding arrow between the two colours is a partial unitary. In
fact its product with the adjoint has only the unit permutation in
this corner, since the other possible root-square term does not fix
that colour; the trace norm determines the coefficient to be one.
On traversing this arrow and its opposite in root labels the scalar
is $x(e_i)$ by the group extension. Dividing each arrow by $\omega_i$
therefore makes these opposites mutual inverses; at equal colours this
division changes nothing.

Let $t$ swap two consecutive occurrences of the same residue in $x$.
These transpositions generate $W_x$. In a reduced expression
$t=u s_j u^{-1}$ one can bring the two occurrences adjacent by moving
one past the intervening entries, all distinct from it. The adjusted
vector $L=Z_{t,x}/\omega_t(x)$ is consequently a unitary conjugate of the equal-colour generator $e_yh_j$ at $y=u^{-1}x$ and satisfies
$L^2=e_x+\sqrt M L$. On the other hand it is a unit scalar multiple of
the canonical $e_x h_t$ in this diagonal: both are Fourier projections
of the same single permutation stratum and have identical norm. The
canonical reflection has the same quadratic relation, by the identical
distinct-colour conjugation calculation in the original Yokonuma algebra.
Comparing the reflection coefficient forces the unit scalar to be one.
For all $w\in W_x$ write the adjusted diagonal as $d_w e_xh_w$.
The leading coefficient of every adjusted pair is one since division
by $\omega$ cancels exactly the charge displacement from $r_i^2=e_i$. In the canonical
diagonal that coefficient is also one. Thus $w\mapsto d_w$ is a
character of $W_x$; the generators just checked make it trivial.

On pure odd colours all diagonal vectors already have their canonical
marking by partial inversion; even changes of origin are invisible there.
For a fixed permutation its unadjusted phase on $I\cap\operatorname{Fix}(w)$
is a character: compare with any single summand of $F(B_{0,w})$, whose
normalized fixed-colour projections are canonical by free-induction
adjunction and the stabilizer orbit. Every such fixed colour decomposes
into its fixed even and odd parts. This proves that the entire adjusted
diagonal agrees with the canonical one.

Finally all adjusted leading phases are one, since the odd leading
displacement vanishes and the remaining displacement is the even group
extension just computed. The shortest-transporter argument now applies
on every colour component. Its partial unitaries, their compositional
normalization, and multiplication by the marked diagonal stabilizers
identify every adjusted vector $Z_{w,x}/\omega_w(x_2)$ with $e_xh_w$
in the rectangular corner. Undoing the charge Fourier transform gives
the displayed actual based ring, including the even duality offsets.

\subsubsection{Resolved fusion at odd shared primes}\label{detail:ramified-corner}
\label{ho2:sec:ramified-corner}
Let $W=H_0^\perp\subset P/MQ$ be metabolic and let $I\subset W$ be
Lagrangian. The odd-mass corner identification, and the mixed square
even-primary identification with a stable even component, extend to
shared odd primes with the substitution of $W$ for $T$ and of
$\mathcal D_0$ for the full neutral boundary. This covers every odd
$M$ satisfying the metric criterion. If $v_2(M)>0$ is even, use the same
Weyl-stable even Lagrangian as in Section~\ref{ho2:sec:hybrid-tits}.

The essential equality concerns the image of $1-w$. The group of invertibles in the
identity permutation stratum of $\mathcal D_0$ is the nondegenerate
$W$. The permutation $w$ fixes $H_0$ pointwise. Consequently
$(1-w)W=(1-w)G=H_w$. Indeed an arbitrary integral $n$-vector
becomes a weight on subtracting its mean, and this does not change
its $1-w$ image. The form induced on $H_w$ by the marked Picard
module is the same as the original charge stabilizer form, by
restriction from the charged lattice $G$ and then from $G$ to $W$;
its value at $a=(1-w^{-1})x$ is pairing of $x$ with the second
stabilizer argument. Equivalently one can evaluate this form using
an integral lift of the differences of the coordinate weights.
Thus the projected balanced product, trace comparisons and charge
multiplicities of Section~\ref{ho2:sec:nofold-coherence} apply unchanged.
Fourier transform of the displayed ring in Section~\ref{ho2:sec:stable-product}
has the same normalized diagonal Hecke blocks, now at $x\in W$.
There are genuine colour lists: represent $x$ by the $n$ individual
trace-zero weight coordinates modulo $M\mathbb Z$. This is injective
on $G$, since two such lifts with identical residues differ by $MQ$.
The stabilizer of $x$ is exactly the Young group permuting equal
colours, even at a shared prime. The same statement holds on an
individual primary summand, viewed as a subgroup of $G$.

For every odd prime $p$, $H^2(S_n,W_p)=0$. In fact use the exact
$S_n$-lattice sequences $0\to\mathbb Z\to\mathbb Z^n\to P\to0$,
$0\to Q\to\mathbb Z^n\to\mathbb Z\to0$, and
$0\to MQ\to P\to G\to0$. By Shapiro and the integral universal
coefficient sequence, the groups $H^2(S_j,\mathbb Z)$ and
$H^3(S_j,\mathbb Z)$ are $2$-primary for all $j$ (abelianization
and Schur multiplier of the symmetric group). The first two sequences
therefore make $H^2(S_n,P)$ and $H^3(S_n,MQ)$ zero after localization
at $p$. The third gives the same for $H^2(S_n,G)$, hence for its
direct summand $H^2(S_n,W_p)$. The charge inversion argument now
picks the unique odd fixed origins, including for the free inductions
of the original zero-charge simples $b_{0,w}$. At even mass the metric test
forces $n$ odd, so the $2$-primary module is exactly the original
coprime root module. Section~\ref{detail:hybrid-tits} separates the primary factors in the projected product before computing the square of a lifted simple reflection. The odd part therefore leaves the even sign unchanged. This proves the
stated fusion rules, including the label set and rank
$\{(a,w):w\in S_n,\ a\in\widehat{I\cap wI}\}$ and
$\sum_w|I\cap wI|$, for the category obtained from $\mathcal D_0$ by condensation of $I$.

At an odd $2$-adic valuation with metabolic binary residual form,
Section~\ref{detail:even-code-corner} supplies the fusion
ring with its calibrated subgroup cochain. The simple-count formula
is unchanged.
For example take $V_{7,4}$, so $M=2$. Use the binary code
\[
 I=\{(a\cdot v)_{v\in\mathbb F_2^3\setminus\{0\}}:a\in\mathbb F_2^3\}.
\]
Its seven nonzero words have weight four and are isotropic for the root
form; order eight makes it Lagrangian. Counting pairs of codewords in
the same permutation orbit proves
\[
 \operatorname{rk}\mathcal F_I=\sum_{w\in S_7}|I\cap w I|
 =7!+7^2\,4!\,3!=12\,096 .
\]
Here $\operatorname{rk}\mathcal C=25\,704$ and its seven-element pointed
factor leaves a centre of rank $3\,672$. The marked root boundary before
this condensation has rank $20\,160$ and its full multiplication is the
charged Hecke rule. For this code Section~\ref{detail:even-code-corner} gives the multiplication cochain and shows that the product projected onto the product permutation defines a nonsplit extension of the code stabilizer by $\widehat I$.

There are also pure centres at shared-prime levels. At $V_{9,5}$ take
$M=3$. Here $H_0=0$, and $E_8$ is an index-three even overlattice of
$Q=A_8$ obtained by adjoining $\omega_3$. Partition the nine slots
into triples. The three internal $A_2$ systems are orthogonal to a fourth
$A_2$ with roots block-constant on these triples, namely
$(2,-1,-1)/3$ and $(-1,2,-1)/3$, with each entry repeated three times.
All are $E_8$ roots. Let $c$ be the product of their four Coxeter
elements. Then $1+c+c^2=0$ on the entire Cartan and
$(1-c)(1-c^{-1})=3$. The subgroup
$I=(1-c)E_8/3Q\subset P/3Q$ has order $3^5$ and is Lagrangian.
Indeed $E_8$ is even, $1-c$ scales squared lengths by three, and
$3Q\subset(1-c)E_8$; its order is the square root of $9\cdot3^8$.
The corresponding overlattice is $3^{-1/2}(1-c)E_8$, which is
isometric to $E_8$ by the same norm identity.
The subgroup $I$ has $243$ elements. Checking isotropy on
these elements and grouping them by permutation gives $16$
orbits meeting $I$. For any such subgroup $I$ let $x_{\mathcal O}$ represent the permutation orbit $\mathcal O$ in the ambient charge group. Counting pairs in $I$ in the same orbit gives
\[
 \sum_w|I\cap wI|=\sum_{\mathcal O}|I\cap\mathcal O|^2
                         |\operatorname{Stab}(x_{\mathcal O})|.
\]
For $V_{9,5}$ this gives rank $4\,199\,040$ after condensation of $I$ in $\mathcal D_0$, with fusion given by the odd-order formula above. Before condensation $\mathcal D_0$ has rank $59\,875\,200$.

\subsubsection{Extending the pointed marking}
\label{detail:even-resolved-algorithm}\label{ho2:sec:even-resolved-algorithm}
A choice of origin for each permutation determines the diagonal
Fourier coefficients on the colours fixed by that permutation.
To extend these coefficients to the intersections $I\cap wI$
we first have to know when the signs on different fixed sets
agree. Lemma~\ref{lem:pointed-marking-extension} gives the
extension. Its transport condition will follow from the Hecke
quadratic relation in Section~\ref{detail:even-code-corner}.

Write $T=W=H_0^\perp$ for the residual metric group and $T^w$ for the colours fixed by $w$. Suppose that for every $w\in S_n$ there is a
character $\gamma_w:T^w\to U(1)$, with $\gamma_1=1$, and
\[
 \gamma_{uv}(x)=\gamma_u(x)\gamma_v(x)
                 \qquad(ux=vx=x).
\]
For every $x$, the function $w\mapsto\gamma_w(x)$ is thus a character
of its Young stabilizer $W_x$. If $M$ is even and the form is metabolic, $n$ is odd and the even primary group is the trace-zero subgroup of
$(\mathbb Z/2^d)^n$, where $d=v_2(M)$. For $n\ge7$ we also impose the following tests on pairs $x,y$ in a common auxiliary Lagrangian constructed in the proof. Namely,
if the shortest order-preserving match $m$ takes $y$ to $x$, and $s$
swaps consecutive equal occurrences in $y$, require
\begin{equation}
             \gamma_s(y)=\gamma_{msm^{-1}}(x).                 \label{eq:pointed-marking:transport}
\end{equation}
For the marking these tests follow from the diagonal Hecke
quadratic relation, by comparison of the two charge actions in Section~\ref{detail:even-code-corner}.

\begin{lemma}[Extension of the pointed marking]\label{lem:pointed-marking-extension} For every Lagrangian $I\subset T$,
such a marking extends to phases $\eta_{w,x}$ on $x\in K_w=I\cap wI$
which are characters in $x$, equal $\gamma_w(x)$ when $wx=x$, and satisfy
\[
 \eta_{uv,x}=\eta_{u,x}\eta_{v,u^{-1}x}
                 \qquad(x\in I\cap uI\cap uvI).
\]
Thus changing the Fourier basis by these phases changes only the origins
of its integral simple-object torsors. At odd mass the marking is trivial.

\end{lemma}
\begin{proof}
We first determine the possible signs on the fixed sets of
transpositions. The transpositions fixing a colour generate its Young stabilizer. We then compare the signs on pairs of colours related
by a shortest permutation and extend to the full intersection.

\emph{Signs on fixed sets.}
The odd-primary marking is trivial because its values have odd order,
whereas the abelianization of a Young group has exponent two.
On the even part put $A=\mathbb Z/2^d$ and
$T_2=\{z\in A^n:\sum z_i=0\}$. Perfect duality represents
$\gamma_w$ by $c_w\in T_2/(1-w)T_2$.
For $s=(ij)$, $2c_s=0$ in this quotient. The coordinates of $c_s$ at $k\notin\{i,j\}$
are therefore $2^{d-1}a_k(i,j)$, with binary entries.
On the subspace $x_i=x_j=x_l$, the transpositions $(ij),(jl)$
are conjugate in $W_x$, so their charge vectors agree outside that
triple: its annihilator is exactly the two-root plane, also over $A$.
For each fixed $k$, pairs avoiding $k$ are connected by overlapping
triples. Their outside entry is one common $a_k$.
Writing $a=(a_k)$ and $|a|=\sum a_k$ modulo two gives
\[
 c_{(ij)}=2^{d-1}(a+|a|e_i)\pmod{(1-(ij))T_2}.
\]
Both sides of the following formula are characters of each Young
group and agree on its transpositions, hence
\begin{equation}
 \gamma_w(x)=(-1)^{\epsilon(w)(a,\bar x)
                 +|a|\epsilon(w|_{\operatorname{supp}\bar x})}. \label{eq:pointed-marking:sign}
\end{equation}
Here $\bar x$ is reduction of the even coordinates modulo two and
$\epsilon$ is permutation parity. This also shows that agreement
on all original adjacent root markings determines the whole original
marking for $n\ge4$. The odd-primary factors introduce no extra sign.

\par\smallskip\noindent\emph{Finite auxiliary transport tests.}
For odd $n\ge7$ and each four-element set of coordinate indices we
construct isotropic $x,y$ in a common even Lagrangian, with the same
permutation orbit and a repeated colour, whose parity difference is
the indicator of that set. It suffices to use $\{2,3,4,5\}$.
In the $2$-adic integers set $P(v)=v-(\sum_i v_i/n)(1,\ldots,1)$, take the even
root $B$ of $B^2-B+2=0$, and put
\[
 v=(0,1,B,0,1,u,1,0,\ldots,0),\qquad x=P(v),\quad
 y=(123)(45)x.
\]
There is an odd $u$ with $(x,x)/2=0$. Indeed the integral norm
polynomial
\[
 n(x,x)/2=((n-1)/2)\sum_i v_i^2-\sum_{i<j}v_iv_j
\]
is even at $u=1$ and has odd derivative $nu-\sum v_i$ there.
Hensel lifting gives $u$, while the permutation calculation gives
$(x,x)-(x,y)=B^2-B+2=0$. Reduction to precision $2^d$ suffices.
The pair has $x_1=x_4$ and the required binary difference.
Its span is isotropic and extends to a Lagrangian: the orthogonal
quotient has zero Witt class. Keep any fixed odd-primary Lagrangian
and use zero odd coordinates for the probes. Permuting the slots
provides the finite list of tests.

In \eqref{eq:pointed-marking:transport}, the repeated colour has the same parity at both endpoints.
Formula \eqref{eq:pointed-marking:sign} therefore forces $(a,\bar x)=(a,\bar y)$. The sum of
$a$ on every four-element set vanishes, so all its entries coincide.
Its pairing with every trace-zero parity vector is then zero.
For $n=3$ every isotropic parity vector is zero. For $n=5$ the
doubly-even self-orthogonal parity code has dimension at most one:
distinct weight-four words meet in three places. Thus in these two
sizes $(a,\bar x)$ is already constant on each orbit intersected
with $I$. If $d=1$, the tests on $I$ alone also suffice,
since every binary colour list of odd size at least three has a repeat.

\par\smallskip\noindent\emph{Extension from stabilizers to arrows.}
On the arrows $w^{-1}x\to x$ with $x\in K_w$, the first sign in \eqref{eq:pointed-marking:sign} is multiplicative by orbit constancy. For the second sign let $z$ belong to the parity code $\{\bar x:x\in I\}$ and put
\[
 \phi_w(z)=\sum_{i<j,\,w^{-1}i>w^{-1}j}z_i z_j.
\]
It is the parity of the ordered occupied-position match, hence a
groupoid cocycle. Its polarization is
$J(z,t)-J(w^{-1}z,w^{-1}t)$, where $J(z,t)=\sum_{i<j}z_i t_j$.
The parity code is self-orthogonal and doubly even, so $J$ on it
is symmetric with zero diagonal. Choose a quadratic refinement $Q_I$.
Then
\[
 \psi_w(z)=\phi_w(z)+Q_I(z)-Q_I(w^{-1}z)
\]
is both a groupoid cocycle and linear on each $K_w$, and has the
same stabilizer values as $\phi$. The product of the first sign in
\eqref{eq:pointed-marking:sign} and $(-1)^{|a|\psi_w(\bar x)}$ is the required $\eta$.
Fourier inversion identifies multiplication by this character with
a translation of the simple labels. This proves the lemma.
The auxiliary Lagrangians calibrate the common marking; none enters
the fusion ring for the chosen $I$.
\end{proof}

\subsubsection{The resolved basis by finite subgroup cochains}\label{detail:even-code-corner}
\label{ho2:sec:even-code-corner}
There are two ways of removing a charge from a simple object
over $w$. When $x\in I\cap wI$ one can remove $x$ on the left,
or move it across the object and remove $w^{-1}x$ on the
right. The ratio of these maps is a scalar. Multiplying two
charges shows exactly why this scalar need not be a character.

Let $T$ be the nondegenerate residual metric group (the group called
$W=H_0^\perp$ in Section~\ref{ho2:sec:ramified-corner}), and use $\mathfrak S_n$
for the Weyl group. We use $K_0(\mathcal D_0)$ and the equivalences for the projection of the product of strata $u,v$ onto stratum $uv$ in Section~\ref{ho2:sec:nofold-coherence}.

For every Lagrangian $I\subset T$ we determine the based ring
of the condensed boundary up to translation of the labels within
each stratum. The calculation includes shared odd primes. Write
$A_I=\bigoplus_{x\in I}x$, $K_w=I\cap wI$ and
$f_w=\sqrt{|I|/|K_w|}$.

\paragraph*{Formula and effective input.}
In this subsection write $P=\mathcal C(T,q)$ for the marked pointed category and realize it in a skeleton
with permutation-invariant abelian cocycle $(\Omega,c)$.
On the odd-primary part take trivial associator and the unique odd-order
square root of the symmetric metric bicharacter as braiding. On the
even-primary part, metabolicity for even $M$ forces $n$ to be odd. The group is
the trace-zero subgroup of $(\mathbb Z/L)^n$, $L=2^{v_2(M)}$. Use
the product over the slots of
\[
  \Omega(a,b,c)=(-1)^{u a\lfloor(b+c)/L\rfloor},\qquad
  c(a,b)=\exp(\pi i u ab/L),\qquad 0\leq a,b,c<L ,
\]
where $u$ is fixed by the restriction of the marked form to these coordinates, $q(a)=\exp(\pi i u\sum_i a_i^2/L)$. Reversing the braiding conjugates the abelian cocycle throughout.
For a coprime full even cyclic modulus $M$ one can equivalently use
these formulas with $L=M$, $u=1$. Thus every slot permutation is
literally a strict braided functor in this skeleton.

Take a normalized root-of-unity-valued multiplication of $A_I$ in the form $\sigma(x,y)$,
so that
\[
 \sigma(x,y)\sigma(x+y,z)=
 \Omega(x,y,z)\sigma(y,z)\sigma(x,y+z),\qquad
 \sigma(x,y)=c(x,y)\sigma(y,x).
\]
Isotropy gives an abelian trivialization. Dividing by its modulus preserves both identities. The phase equations are finite linear congruences with rational right sides, so fixing the integral offsets of a real solution and solving over $\Q$ gives a root-of-unity solution. Any two such choices differ by a root-of-unity coboundary since the symmetric cocycle defines an abelian extension and $\Q/\Z$ is divisible.
With $\delta b(x,y)=b(x)b(y)/b(x+y)$ put
\begin{equation}
 \mathcal S_w=\left\{b:K_w\longrightarrow U(1):\ b(0)=1, \delta b(x,y)=\frac{\sigma(x,y)}{\sigma(w^{-1}x,w^{-1}y)}\right\}.
 \label{eq:subgroup-cochain:torsors}
\end{equation}
Here and below $U(1)$ denotes the unit circle. The displayed ratio is a
symmetric cocycle by permutation invariance of $c,\Omega$.
Consequently $\mathcal S_w$ is a nonempty $\widehat K_w$-torsor.
All these cochains can be solved for by finite additive equations
over $\mathbb Q/\mathbb Z$, for example using Smith normal form.
In the ordinary rectangular charged Hecke algebra write $e_x$ for the
colour projection and $h_w$ for the normalized Hecke element of
Section~\ref{ho2:sec:all-odd-corner}. The integral simple basis, in suitable
torsor coordinates, is
\begin{equation}
             X_{b,w}= f_w\sum_{x\in K_w} b(x)e_x h_w,
                     \qquad b\in\mathcal S_w .                 \label{eq:subgroup-cochain:basis}
\end{equation}
We use the Fourier convention in which a left charge $d$ multiplies
the coefficient over $x$ by $d(x)$. Simultaneously reversing the
left-right or Fourier conventions inverts the corresponding phases.
Multiplying in the known rectangular algebra and Fourier-inverting on each
$K_w$ calculates every integer structure constant of the condensed
category. Its tensor associator is inherited by central base change and
is not specified by these structure constants alone.

\paragraph*{Transport of a central object.}
We derive \eqref{eq:subgroup-cochain:torsors} in the tensor
category. Write $S_w=b_{0,w}$ and $U_a=b_{a,1}$ in the original charged ring. The relation $S_wU_a=U_{wa}S_w$ transports $x$ to the right as $w^{-1}x$. For the invertible pointed module
$\mathcal M_w$, the two choices of braiding in the module constraint give tensor equivalences
$\alpha^\pm:P\to\operatorname{End}_P(\mathcal M_w)$, with monoidal
natural isomorphisms
\begin{equation}
        j_w(x):\alpha^+(x)\longrightarrow\alpha^-(w^{-1}x).
                                                        \label{eq:subgroup-cochain:comparison}
\end{equation}
The underlying functors on objects are the two left translations by
$x$ and by $w^{-1}x$. Their tensor constraints are the left action
associators; the braiding distinguishes their module constraints.
The Picard construction identifies the comparison with the indicated
metric isometry \cite[Section~2I, Corollary~5.6 and Remark~5.7]{DNPicard}.
Interchanging the induction signs reverses that isometry. Existence in \eqref{eq:subgroup-cochain:comparison}
uses the skeletal strict permutation lifting the given metric isometry:
the comparison in the Picard construction has this braided isomorphism
class, and it may be identified with that lift. Two such identifications
differ by a tensor character of $T$. Pasting \eqref{eq:subgroup-cochain:comparison} through a pair of
bimodules gives the comparison for their balanced product. It is
unchanged by replacing the product equivalence by an isomorphic
module functor, by naturality. Comparing through the permutation
equivalences therefore gives a normalized two-cocycle of tensor
characters for the permutation action: the triple composites are
isomorphic as module functors by Section~\ref{ho2:sec:nofold-coherence}.
The perfect bicharacter identifies the coefficient group with $T$.
Sections~\ref{ho2:sec:nofold-coherence} and~\ref{ho2:sec:ramified-corner}
give $H^2(\mathfrak S_n,T)=0$. Thus a single rescaling of the
$j_w$ by tensor characters makes these comparisons compatible
with every projected product. Changing an isomorphism of module
functors by a scalar has no effect, since it occurs together
with its inverse in the conjugation of
\eqref{eq:subgroup-cochain:comparison}.

Let $C=P_{A_I}$ denote the category of right $A_I$-modules in $P$. It is pointed with centre $P$. Under central base change
the $C$-bimodule corresponding to $\mathcal M_w$ has \eqref{eq:subgroup-cochain:comparison} in the form
\begin{equation}
  J_{w,Y}(x):\ F(x)Y\longrightarrow Y F(w^{-1}x),              \label{eq:subgroup-cochain:caps}
\end{equation}
where $F:P=Z(C)\to C$ is the forgetful functor and $Y$ is in the
resolved $w$-stratum. This is the defining central-action comparison
of an invertible bimodule: a left central object and its transported
right central object act by isomorphic bimodule functors. Equivalently
apply the monoidal relative-centre correspondence used in
Section~\ref{ho2:sec:nofold-coherence} to the two functors in \eqref{eq:subgroup-cochain:comparison};
the two actions become left and right central multiplication.
For $x\in I$ let $t_x:F(x)\to\mathbf1$ be the multiplication map
$x\otimes A_I\to A_I$ in the free-module model. Its coherent
trivializations have multiplication constants $\sigma(x,y)$, as one
sees by composing on the $(x,y,0)$ summand of the free algebra.
For $x\in K_w$ and $Y$ simple, both the left cap $t_x\otimes1_Y$
and the right cap $(1_Y\otimes t_{w^{-1}x})J_{w,Y}(x)$ lie in the
one-dimensional space $\operatorname{Hom}(F(x)Y,Y)$ of the resolved stratum. Define $b_Y(x)$ by dividing the left cap
by the right cap. The composite left caps on $x,y$ have factor
$\sigma(x,y)$, and the right caps have factor
$\sigma(w^{-1}x,w^{-1}y)$. Monoidality of \eqref{eq:subgroup-cochain:caps} therefore gives
\eqref{eq:subgroup-cochain:torsors}. Comparing on a left translate by $d\in T/I=\widehat I$ changes
the quotient by the central character $d(x)$, by the commutation of
$x$ with $d$. The pairing is perfect and all characters of $K_w$
extend to $I$. Since the translates by $T/I$ exhaust the $|K_w|$ simples over $w$,
this identifies the simple objects bijectively with \eqref{eq:subgroup-cochain:torsors}.
All these statements may equivalently be made in the opposite
convention by taking the inverse caps and Fourier characters.

In the balanced permutation component of $Y_uY_v$, slide $x$ first
through $Y_u$ and then through $Y_v$. For
$x\in H=I\cap uI\cap uvI$ the intermediate cap cancels and gives
\begin{equation}
                b_{Z}(x)=b_{Y_u}(x)b_{Y_v}(u^{-1}x)             \label{eq:subgroup-cochain:composition}
\end{equation}
on each resulting simple $Z$. Naturality gives this identity on
every summand. The calculation in Section~\ref{detail:nofold-coherence} shows that these are exactly
the restrictions cutting out the leading output coset, with the
multiplicity computed there. Consequently the vectors $L_{w,x}=e_x[Y]e_{w^{-1}x}/(f_w b_Y(x))$ are independent of the choice of $Y$ over $w$, and their coefficient in the projected product of composable arrows is one.

\paragraph*{The marking on the fixed colours.}
To recover the original marking we need the comparison on
every fixed colour, including those outside $I$. A component
of \eqref{eq:subgroup-cochain:comparison} on a simple object
does not directly give a character, since translation of its
argument introduces the monodromy.

Consider instead $\mathcal D_0\boxtimes P^{\rm rev}$ with
central group $T\oplus T^-$, where $T^-$ carries $q^{-1}$. Take the product of the original
permutation strata with the identity stratum in the second
factor. Use the external products of the comparisons
\eqref{eq:subgroup-cochain:comparison} with the unit comparison
in the second factor.
The permutation is $(w,1)$. The diagonal $\Delta T$ is Lagrangian.
Our chosen skeleton has $c$ symmetric and $\Omega$ real with
$\Omega^2=1$, so on the diagonal the product abelian cocycle is
identically trivial. Give its algebra the multiplication $\sigma_\Delta=1$.
Write $F_\Delta$ for extension of scalars to the diagonal algebra. The functor $V\mapsto F_\Delta(V\boxtimes\mathbf1)$ preserves tensor
products and is fully faithful. In free adjunction the Hom space
in the second factor vanishes for each nonzero diagonal charge. Moreover every
free object $F_\Delta(V\boxtimes t)$ is isomorphic to such an object,
since the simultaneous diagonal translation can move $t$ to zero.
Separability and semisimplicity therefore give a tensor equivalence
onto the entire resolved category. This also identifies each projected
permutation channel with the original one.

Apply the cap comparison to the simple
$F_\Delta(S_w\boxtimes\mathbf1)$. The intersection $\Delta T\cap(w,1)\Delta T$ is
$\Delta(T^w)$; \eqref{eq:subgroup-cochain:torsors} gives a true character $\gamma_w:T^w\to U(1)$.
The original permutation component of $S_u S_v$ contains $S_{uv}$
by the zero-coset rule of the original charged ring. Hence \eqref{eq:subgroup-cochain:composition} on the
doubled diagonal gives
\begin{equation}
 \gamma_{uv}(x)=\gamma_u(x)\gamma_v(x)\quad (u x=v x=x).
                                                               \label{eq:subgroup-cochain:characters}
\end{equation}
In particular $w\mapsto\gamma_w(x)$ is a character of the Young group
$W_x$, including for colours of nontrivial quadratic twist. This
normalization includes $\gamma_1=1$. The ordinary character laws in
both variables have now been derived using actual objects and caps.

For the chosen Lagrangian $I$ compare $\Delta T$ with the product
Lagrangian $I\oplus I$. Give the latter algebra
$\sigma_I\boxtimes\sigma_I^{-1}$. Its restriction to $\Delta I$ is
identically one, as is the restriction from $\Delta T$. There are
therefore algebra inclusions with exactly the same normalized summand
maps from $A_{\Delta I}$ to the two algebras. The intermediate free
object $F_{\Delta I}(S_w\boxtimes\mathbf1)$ is simple, again because
no nonzero translation fixes the second factor. For fixed
$x\in I^w$, the cap at $(x,x)$ on this object is a scalar, and extending
scalars along either inclusion gives that same scalar on every simple
summand. For completeness, this scalar comparison commutes with extension of
scalars even when the intermediate algebra is not Lagrangian.
For $A_J\subset A_L$, module-naturality of
\eqref{eq:subgroup-cochain:comparison} makes the central-action comparison
an $A_J$-module map. Balanced tensor product with $A_L$ carries it to
the comparison on the induced module, and carries the homogeneous cap
$xA_J\to A_J$ to $xA_L\to A_L$ by associativity of multiplication.
On a free module this is the same map from the summand indexed by
$j\in J$ to that indexed by $x+j$, with the restricted multiplication.
Since the intermediate free object here is simple, its scalar comparison
therefore remains scalar on the entire induced object and on every
simple summand.

On the $\Delta T$ branch the scalar just found is $\gamma_w(x)$.
Let $F_I^-$ denote induction with the inverse multiplication cochain in $P^{\rm rev}$. The $I\oplus I$ branch factors on objects, central actions and caps as
$F_I(S_w)\boxtimes F_I^-(\mathbf1)$. The second factor is the tensor unit.
Its cap ratio is one, because on the unit the central comparison is the
unit constraint. Thus every constituent $Y$ of $F_I(S_w)$ satisfies
\begin{equation}
                      b_Y(x)=\gamma_w(x),\qquad x\in I^w.       \label{eq:subgroup-cochain:fixed-marking}
\end{equation}
In particular $\gamma$ is a single marking, independent of $I$, with
the old diagonal normalized Hecke basis given in the resolved algebra by
$D_{w,x}=\gamma_w(x)L_{w,x}$ when $w x=x$. The positive normalizing
constant follows by summing the free constituents as in
Section~\ref{ho2:sec:all-odd-corner}.

\paragraph*{Matching the inherited diagonal marking.}
Perfect duality represents $\gamma_w$ by a class in $T/(1-w)T$.
Equation \eqref{eq:subgroup-cochain:characters} and the fact that every $W_x$ is Young therefore put it
under the marking lemma of Section~\ref{detail:even-resolved-algorithm}.
It remains to prove \eqref{eq:pointed-marking:transport}.
For $x,y$ in the same permutation orbit in the chosen Lagrangian or in an auxiliary one, let
$m$ be the shortest order-preserving match from $y$ to $x$, and let
$s$ swap consecutive equal occurrences in $y$.
The support and norm argument of Section~\ref{detail:odd-metabolic-recognition}
makes $L_{m,x}$ a partial unitary. Equation \eqref{eq:subgroup-cochain:composition} and norm exhaustion
show that its conjugation takes the diagonal reflection vector at
$y$ to a unit scalar times the corresponding one at $x$.
Both inherited diagonal vectors satisfy $D^2=e_z+\sqrt M D$ at their respective colours $z=y,x$.
Their nonzero linear coefficient forces that scalar to be one.
Hence $\gamma_s(y)=\gamma_{msm^{-1}}(x)$, as required.

The marking lemma supplies a groupoid character $\eta_{w,x}$,
linear in $x$ on each $K_w$, extending every fixed-colour $\gamma$.
Replace $L_{w,x}$ by $\eta_{w,x}L_{w,x}$. Its permutation-product
coefficients remain one by the cocycle law, and its diagonal vectors
now agree with the inherited Hecke vectors. The shortest-transporter
reconstruction of Section~\ref{detail:odd-metabolic-recognition}
identifies every adjusted vector with $e_xh_w$.
Fourier inversion proves \eqref{eq:subgroup-cochain:basis}: division by $\eta_{w,-}$ merely
permutes the torsor $\mathcal S_w$ in \eqref{eq:subgroup-cochain:torsors}.
For a normalized root-of-unity cochain $d$, replacing $\sigma$ by $\sigma\delta d$ conjugates \eqref{eq:subgroup-cochain:basis} by
$\sum_{x\in I}d(x)e_x$ and changes its origins. Thus every allowed
cochain choice gives a based-isomorphic description.

\paragraph*{A seven-slot nonsplit marking.}
At $n=7,M=2$ take the simplex code
$I=\{(u\cdot v)_{v\in\mathbb F_2^3\setminus0}:u\in\mathbb F_2^3\}$.
For $x=(a,b,c)$, $y=(d,e,g)$ in its parameter space a normalized
multiplication is $\sigma(x,y)=(-1)^{p(x,y)}$ with
\[
 p(x,y)=ad+be+cg+ae+ag+bg+abg+aec+dbc .
\]
Indeed its associativity defect is the triple intersection parity
(the determinant on parameter vectors), and its commutator exponent
is half the intersection size modulo two. Both identities follow by
expanding the polynomial, or by enumerating the $8^3$ triples.
Every nonzero word has weight four, and two distinct nonzero words
intersect in two places. The group $H=\operatorname{GL}_3(2)$ permutes
the seven slots and preserves $I$. For $w\in H$ we have $K_w=I$. A lift is a pair $(w,b)$ with $b\in\mathcal S_w$. The permutation-channel product of two lifts is a single simple with
coefficient one. These labels, with their leading permutation-channel
multiplication, form the extension
\[
              1\longrightarrow\widehat I\longrightarrow
              \widetilde H\longrightarrow H\longrightarrow1.
\]
By \eqref{eq:subgroup-cochain:composition}, it is the automorphism
extension of the signed basis $\{\pm u_x:x\in I\}$ of the algebra
object $A_I$, with multiplication $u_xu_y=\sigma(x,y)u_{x+y}$
in the chosen pointed skeleton. Its associator remains $\Omega$.
This leading-channel group is not asserted to be a group of invertible
objects of the full condensed fusion category. Indeed lifts act by
$u_y\mapsto b(wy)u_{wy}$ (in these real signs inverse is identical);
multiplicativity is \eqref{eq:subgroup-cochain:torsors}, and the composition rule is \eqref{eq:subgroup-cochain:composition}. For
$wI=I$ these are precisely the algebra-lift isomorphisms of the
stabilized condensate \cite[Theorems~3.6--3.7]{BJLPCondensation}. The description here also treats $wI\ne I$ through $K_w$.

This extension is nonsplit. Fix $0\ne e\in\mathbb F_2^3$ in the parameter space and let $E=\{1+ef:f\in(\mathbb F_2^3)^*,\ f(e)=0\}$, a group consisting of three transvections and the identity.
For $h=1+ef\ne1$ choose $y$ with $f(y)=1$. Any lift $A$ satisfies
$A(u_e)=s u_e$, $A(u_y)=t u_eu_y$ with $s,t=\pm1$. Here the
individual phase on each $u_x$ is a sign, since $u_x^2=-1$ for every
nonzero $x$ (substitution in $p$). Moreover $u_e(u_eu_y)=-u_y$
since the associator on $(e,e,y)$ is one. Hence $A^2u_y=-s u_y$.
An involutive lift must have $s=-1$. A section on $E$ would restrict
on the line $\mathbb C u_e$ to a sign character negative on all three
nonidentity elements, which is impossible. In particular the naive
all-character rectangular basis with split leading product on $H$ cannot
be obtained from \eqref{eq:subgroup-cochain:basis} by changing charge origins in its
permutation strata. This assertion uses the natural charge and
permutation marking. The complete ring has rank
$7!+7^2 4!3!=12\,096$.

\subsubsection{Explicit Lagrangians and algebra cochains at split binary primes}\label{detail:binary-lagrangian-choices}
Suppose the metric criterion holds and $v_2(M)=2b+1$. Then $n$ is odd and
$n\equiv1,7\pmod8$. The $2$-primary group is a unit rescaling of
$T_{2^{2b+1}}$. A binary Lagrangian code $I'$ is available for
every such $n$. On eight coordinates use the four-dimensional space
of evaluations of affine-linear functions on $\mathbb F_2^3$ (the
extended Hamming code). On seven coordinates use the three-dimensional
space of evaluations of linear functions on the seven nonzero vectors.
Both codes have all weights divisible by four. If $n=8r+1$, use $r$
eight-coordinate codes and a final zero coordinate. If $n=8r+7$, use
$r$ eight-coordinate codes followed by a seven-coordinate code. The
root metric on $Q/2Q$ has quadratic value $(-1)^{|x|/2}$, so a
code of this kind of dimension $(n-1)/2$ is Lagrangian. For $b=0$ put $I_2=I'$. If $b>0$
take its full lift
\[
 I_2=\{2^b y:y\in T_{2^{2b+1}},\quad y\bmod2\in I'\}.
\]
The fibres over $I'$ have order $2^{b(n-1)}$. The quadratic value of
$2^b y$ is $i^{u\|y\|^2}=1$, with $u$ the odd primary rescaling,
since $\|y\|^2$ is the binary weight modulo four. This proves directly
that $I_2$ is Lagrangian. Choose any of the metric Lagrangians already
constructed on the odd-primary factors.

A concrete permutation-invariant skeletal cyclic presentation at
$m_2=2^{2b+1}$ uses the product of the $n$ cyclic braidings
$\exp(\pi i u x_i y_i/m_2)$, with associator
$(-1)^{u\sum_i x_i\lfloor(y_i+z_i)/m_2\rfloor}$ in the usual residue
representatives. When $b>0$ the associator is trivial on $I_2$, and
the restricted braiding $c$ is an alternating bicharacter taking values
in signs. In an ordered cyclic basis $v_i$ of $I_2$ a multiplication
cochain is $\sigma(x,y)=\prod_{i<j}c(v_i,v_j)^{x_i y_j}$,
where $x_i,y_i$ here denote coefficients in that basis. When $b=0$
one uses the code cochain. In a binary code basis $v_i$, put
$q_i=|v_i|/4$, $c_{ij}=|v_i\cap v_j|/2$, and
$d_{ijk}=|v_i\cap v_j\cap v_k|$, reduced modulo two. One choice is
\[
 \sigma(x,y)=(-1)^{\sum_i q_ix_i y_i+\sum_{i<j}c_{ij}x_i y_j+
 \sum_{i<j<k}d_{ijk}(x_ix_j y_k+x_i y_j x_k+y_i x_j x_k)}.
\]
Indeed its diagonal is $(-1)^{|x|/4}$ by binary inclusion-exclusion.
Its antisymmetrization is $(-1)^{|x\cap y|/2}$, and its coboundary
is $(-1)^{|x\cap y\cap z|}$, by expansion of intersections in binary
basis coordinates. These are exactly the braiding and associator on
the isotropic code in the semion product. The odd unit $u$ leaves
both signs unchanged. This gives the algebra cochain explicitly.

\paragraph*{Computing a product.}
Return to the weight lattice $P=Q^*$. Given independent cyclic generators of $I$, we represent $g\in P/MQ$ by the coordinates of $ng$ modulo $nM$. This works also at shared odd primes. Only the
permutation strata contributing to the product are required.

To obtain $\sigma$ for an arbitrary Lagrangian, represent each
element by its ordered tensor word in the generators. Choose
scalar one for contracting a generator's full-order
tensor power to the unit, and obtain multiplication by reassociating,
sorting and removing complete powers. On the isotropic subgroup the
braiding is symmetric, and a permutation of identical generators acts
trivially since each self-braiding is one. Thus symmetric tensor
coherence makes the sorting independent of the chosen swaps; powers
can be moved through the remaining factors by naturality, and deleting
overlapping powers of the same generator gives identical maps. This
proves associativity and braided commutativity of the resulting
multiplication. Odd-primary associativity and braiding are trivial
on $I$ in the half-pairing presentation. For the even-primary
presentation above the two associators around an adjacent swap cancel,
since the carry in their last two arguments is symmetric.
Reassociation phases must be retained when forming and
removing complete powers.

To solve $\delta b=\tau_w=\sigma/\sigma^{w^{-1}}$ on $K_w$, extend
a solution on a subgroup $J$ by one generator $a$. If $d$ is least
positive with $da\in J$, take any $d$th root of
$b(da)\prod_{j=0}^{d-1}\tau_w(ja,a)$ for $b(a)$, and extend by
$b(x+a)=b(x)b(a)/\tau_w(x,a)$. Symmetry and the cocycle equation
ensure consistency on the enlarged subgroup. All phases may be
expressed in $\Q/\Z$. For the seven-slot binary code and the
standard square $A_2$ example one can verify the ordered-word
multiplication on every triple of algebra summands. One may
also start with a prescribed cochain, for instance the seven-slot
polynomial above.

For the seven-slot simplex code take the cochain $(-1)^p$ above. Index the slots by $v=(v_1,v_2,v_3)$ in order of increasing $v_1+2v_2+4v_3$. For $s=(45)$, $t=(67)$ and $w=st$ we have $w(a,b,c)=(a,b,c+a)$ on code parameters, $K_w=I$ and $K_s=K_t=\{a=0\}$. In the subscripts of $X$ and $U$ record the signs of the cochain on the parameter basis in order $e_3,e_2,e_1$, omitting $e_1$ on $\{a=0\}$ and writing $0$ for $+1$, $1$ for $-1$. Thus $U_{001}$ has character $(-1)^a$. In these coordinates
\[
 X_{000,w}^2=U_{001}+X_{00,s}+X_{00,t}+X_{000,w}+X_{001,w}.
\]
Indeed the cochain $b_0$ labelled $000$ over $w$ satisfies $b_0(x)b_0(w^{-1}x)=(-1)^a$ by substitution in $p$, and restricts to $1$ on $a=0$. Each stationary term in the two commuting quadratic relations restricts to this plane. For two such terms the coefficient is $2\mathbf1_{\{a=0\}}=1+(-1)^a$. Changing the signs used for the torsor origins can permute
these labels. The nonsplitting of the whole permutation-channel
extension over the binary code stabilizer is independent of that choice.

\endgroup
\endgroup

\Needspace{9\baselineskip}
\section{Conformal extensions and orbifolds}\label{main:C4}
For $V_{3,4}$ the three nonzero lattice charges in $Q/2Q$
all have self-braiding $-1$. There is no isotropic
line to condense. The order-three group of currents, however,
can be paired with the opposite charges of an auxiliary $A_2$ lattice. Gluing $\sqrt2 A_2\oplus A_2$ along their order-three subgroups gives $D_4$. The two simple roots of the
original $A_2$ give two intermediate extensions of $V_{3,4}\otimes V_{A_2}$ inside the charged $D_4$ lattice algebra.

This construction has a useful general form. Given two orthogonal
lattice factors, glue opposite current sectors on which the
quadratic forms cancel. The lattice multiplication then supplies
the product on the extension. The conformal vector matters in
this argument. In particular, a symmetry of the lattice need
not preserve the Hamiltonian of the higher Flohr algebra.

\subsection{Rectangular level--rank constructions}\label{sec:rectangular}
An array of $n$ rows and $m$ columns gives two orthogonal
copies of root lattices. Transposition interchanges the number
of slots and the mass. Let $n,m\ge2$, $d=\gcd(n,m)$, and put
$D_{n,m}=V_{n,m+2}$. Write $J^{n,m}_a$ for the current of
charge $a\in\Z/n$ in $D_{n,m}$. Consider the lattice
\[
 L_{n,m}=\{(r_i+c_a)\in\Z^{n\times m}:r_i,c_a\in\Q,\ \sum_i r_i=\sum_a c_a=0\}.
\]
The orthogonal integral row and column lattices are $\sqrt m A_{n-1}$ and $\sqrt n A_{m-1}$. The quotient of $L_{n,m}$ by their direct sum is cyclic of order $d$: the row entries share a fractional part $j/d$, and the column entries share its negative. The two fractional parts specify opposite embeddings of $\Z/d$ in the current groups. The corresponding sum of modules over $D_{n,m}\otimes D_{m,n}$ is
\begin{equation}\label{eq:rectangular-graph}
 \mathcal R_{n,m}=\bigoplus_{j\in\Z/d}J^{n,m}_{jn/d}\otimes J^{m,n}_{-jm/d}.
\end{equation}
The product of the self-braidings on the generator is
$\exp(2\pi i\,nm(d-1)/d^2)=1$, and the pivotal signs also
cancel. The isotropic graph gives a simple-current extension
by the extension theorem used in Proposition~\ref{prop:pointed}.
For $0\le j<d$ its $j$th sector has lowest weight
\[
 h_j=\frac{nm}{2d^2}(n+m+2)j(d-j).
\]
Each nonneutral summand has strictly positive lowest weight for
both factors. Thus the kernel of the row $L_0$ consists of the
row vacuum tensored with the neutral column factor. Interchanging
rows and columns proves that the two factors are mutual commutants.
Transpose exchanges the constructions with compatible lattice
cocycles. In the full lattice the same conclusion for the lattice
commutants follows from the kernel of translation.

Put $l=\operatorname{lcm}(n,m)$. The homomorphism
\[
 \Z/n\oplus\Z/m\longrightarrow\Z/l,\qquad
 (a,b)\longmapsto (ma+nb)/d\pmod l
\]
has kernel the graph of order $d$ in \eqref{eq:rectangular-graph}.
The product quadratic form and pivotal character descend to
those of the currents of $V_{l,d+2}$, with radical of order $d$.
This identifies the marked group of currents alone.

One can also restore the constant direction. For the all-ones
array $v$ take $K=\Z v$ if $nm$ is even and $K=2\Z v$ otherwise.
For currents indexed by $(a,b)$ take the momentum classes $uv$ modulo $K$ with $u=-a/n-b/m+j$, $j\in\Z$, and $nm\,u$ even. The same isotropic graph argument
gives a current extension of $D_{n,m}\otimes D_{m,n}\otimes V_K$.
In this extension the graph algebra and $V_K$ are mutual
commutants. This second construction of the abstract extension
is independent of the marked lattice embedding.

The markings in both factors follow from Theorem~\ref{thm:cutinduction} and the decorated multiplication comparison in Section~\ref{par:rectangle-descent}. For the row factor put $A=V_{\sqrt m A_{n-1}}|_{D_{n,m}}$ and let $U_g$ be its local module of lattice charge $g$. In particular $J^{n,m}_a$ is a submodule of $U_{-m\omega_a}$. Under free-module adjunction this inclusion gives a nonzero morphism of $A$-modules $F_A(J^{n,m}_a)\to U_{-m\omega_a}$. Both are invertible (the former by tensoriality, the latter by its lattice product), hence isomorphic. The same adjunction gives multiplicity one in that sector. The second factor has the identical statement with $m,n$ exchanged. The sign can be changed on both discriminant markings together.

In each of the $d$ glue sectors of $V_{L_{n,m}}$ take the tensor product of these two marked current summands of opposite charge. The product stays in the prescribed summand: the source fusion product is simple, and its multiplicity in the target sector is one. For $v\ne0$ in the lattice vertex algebra,
$\{u:Y(u,z)v=0\}$ is an ideal by weak associativity. It excludes the
vacuum and hence vanishes by simplicity. Hence every graph multiplication is nonzero. Comparing this multiplication with the abstract one gives a scalar two-cocycle of the cyclic group, which is a coboundary over $\C^\times$. This proves the conformal realization of \eqref{eq:rectangular-graph} for every $n,m\ge2$, including the three-sector square at $(3,3)$. The sum of the two conformal vectors acts on every glue sector with the prescribed row and column translations and Hamiltonians.

For example, at $(n,m)=(3,6)$ we have $d=3$. The two nontrivial
sectors both have lowest weight $8+14=22$ and the central
charge is $-767$. Restoring the constant boson gives nine
sectors. The construction uses the marked multiplication and
requires no classification of the other simple modules.

\subsection{Current extensions and characters in three slots}
There are two possibilities for the order-three group of
currents. If $3\mid M$ it gives a conformal extension and
we must resolve the fixed points of its action. For $3\nmid M$ it splits off as a nondegenerate factor. We consider masses one and two in detail. The remaining
characters can then be compared with the centres of the
two-root boundaries.

\paragraph*{The current extension for $3\mid M$.}
Write $e=1$, $s=(23)$ and $c=(123)$ for the three cycle types. With $K_w=k-w-w^{-1}$, the full groups of Part~I are $D_w=K_w^{-1}P/Q$ and their charge-zero subgroups are $G_w=K_w^{-1}Q/Q$. For $3\mid M$ the three currents are mutually local bosons, so we retain the full groups. The modular matrices and nonnegative integral fusion of the resolved labels are covered by
Corollary~\ref{prop:N3checks}. For example, at $M=9$ the groups are
\[
\begin{aligned}
 G_e&=(\Z/9)^2,&G_s&=\Z/117,&G_c&=(\Z/12)^2,\\
 D_e&=\Z/9\oplus\Z/27,&D_s&=\Z/351,&D_c&=\Z/12\oplus\Z/36.
\end{aligned}
\]
With the stabilizer labels of Section~\ref{sec:N3}, the $390$ labels comprise nine fixed-coset labels, $28$ free identity
labels, $48$ wall labels, $162$ transposition labels, and $143$
three-cycle labels.

Proposition~\ref{prop:pointed}(4) constructs the extension
$W_{3,k}=V_{3,k}\oplus M_1\oplus M_2$. Put $J=M_1$, so that $J^2=M_2$. Its local simples come from
length-three current orbits of trivial monodromy and three resolutions
of each fixed label. The table gives the first three examples, with $N_0$ the
number of labels of trivial monodromy.
\begin{center}\small
\begin{tabular}{c|r|r|r|r|r}
\toprule
$k$ & $N_0$ & $3$-orbits & fixed labels
 & $\operatorname{rank}\Rep W_{3,k}$ & twist order\\
\midrule
$5$ & $30$ & $9$ & $3$ & $18$ & $42$\\
$8$ & $72$ & $23$ & $3$ & $32$ & $180$\\
$11$ & $132$ & $43$ & $3$ & $52$ & $468$\\
\bottomrule
\end{tabular}
\end{center}
Counting neutral labels in sectors $e,s,c$, respectively, gives $N_0$ as
\[
 \frac{M^2+3M+6}{6}
 +\frac{M(M+5)}2
 +\frac{(M+3)^2+6}{3}
 =M^2+5M+6.
\]
Among the labels with trivial Weyl stabilizer, $J$ fixes one identity label $f_1$ and two free
three-cycle labels $f_2,f_3$, represented by the coordinates
$0,1/3,-1/3$. The cyclic stabilizer multiplier is trivial: rescale its
generator intertwiner to have cube one, giving its three characters.
The extension rank is consequently the number of nonfixed orbits
plus nine. Applying the quadratic forms to these representatives
gives the fixed-label twist exponents
\[
 M/9,\quad (M+3)/9,\quad (M+3)/9\pmod1.
\]
The orbit count determines the size of the modular matrices.
To determine their entries we must still separate the three
characters at each fixed point.

\begin{theorem}[The order-three fixed-point matrices]
\label{prop:W3k}\label{thm:N3-fixed-point-rigidity}
For every positive multiple $M$ of three, choose cube-one actions of $J$ on the $J$-fixed simples of $\Rep(V_{3,M+2})$ and label their resolutions in $\Rep(W_{3,M+2})$ by $p\in\Z/3$. Write $S^{J^r}$ for the block of the extended modular matrix $\widetilde S$ on the Fourier sums with coefficients $\exp(2\pi i rp/3)$, and $S$ for the unextended matrix. For a coherent choice of actions,
\[
 S^J=F_3=\frac1{\sqrt3}
 \begin{pmatrix}1&1&1\\1&\zeta&\zeta^2\\1&\zeta^2&\zeta\end{pmatrix},
 \qquad S^{J^2}=F_3^{\rm t}=F_3,
 \qquad \zeta=e^{2\pi i/3}.
\]
The order is $f_1$, the free identity-sector fixed label, followed by
the two dual free three-cycle labels $f_2,f_3$. The complete
fixed--fixed block is
\begin{equation}\label{eq:N3-fixed-point-resolved}
 \widetilde S_{(f_i,p),(f_j,q)}
 =\frac13\left(S_{f_i f_j}
       +\zeta^{p-q}S^J_{ij}
       +\zeta^{2(p-q)}S^{J^2}_{ij}\right),
 \qquad p,q\in\Z/3.
\end{equation}
Changing the coherent generator intertwiners conjugates $S^J$ by
a diagonal matrix in $\mu_3^3$ and relabels the resolutions. The
displayed matrix is the unique such gauge class compatible with
the fusion.
\end{theorem}

\begin{proof}
The dual action of the cyclic group splits the fixed-point
space into three eigenspaces. On the invariant space the
entries follow from branching. On the other two spaces the
modular relation leaves a sign, which we determine by a
fusion coefficient of multiplicity one.

Put $\mathcal C=\Rep V_{3,M+2}$,
$A_J=\one\oplus J\oplus J^2$, and
$\mathcal D=\mathcal C_{A_J}^0$.
These are the algebra and category of
Proposition~\ref{prop:pointed}(4).
Every current-fixed label has trivial monodromy. Recall from Section~\ref{sec:allrank-tube} that a label determines a multiset of three states $(u,v)\in(\mathbb Q/\mathbb Z)^2$ permuted by $(u,v)\mapsto(v,(M+2)v-u)$. A generator of the current group translates both entries by one third, so a fixed
three-state multiset is one such translation orbit, with multiplicity
one. Its return map commutes with translation and therefore acts by
one of the three translations of this orbit. The sum-zero condition
forces its first-coordinate set to be $\{0,1/3,-1/3\}$.
These three possibilities are exactly the labels represented by
$x=(0,1/3,-1/3)$ in the identity sector and by $x,-x$ in a
three-cycle sector. Thus $f_1^*=f_1$ and $f_2^*=f_3$.
All have charge zero, since $Mx,(M+3)x\in Q$.

Normalize the action of $J$ on each fixed simple to have cube one,
and write $f_{i,p}$ for its three actions, differing on $J^r$ by
$\zeta^{pr}$. Twisting an $A_J$-action by the algebra automorphism
which scales $J^r$ by $\zeta^r$ is a ribbon tensor automorphism
$\sigma$ of $\mathcal D$. It sends $f_{i,p}$ to $f_{i,p+1}$ and
fixes every simple induced from a nonfixed current orbit.
The tensorator is induced by the identity on the balanced product;
braiding, twist and the Frobenius trace are preserved.
Since a tensor automorphism commutes with duality,
\[
 f_{i,p}^*=f_{i^*,p+\kappa_i},\qquad
 \kappa_i+\kappa_{i^*}=0\pmod3.
\]
Hence $\kappa_1=0$, and a cyclic relabelling over $f_2$ or $f_3$
makes both remaining shifts zero. This uses only the allowed
$\mu_3$ gauge.

In $K_0(\mathcal D)\otimes\C$ the two nontrivial character spaces $W_r$ of $\sigma$ have bases
\[
 v_i^{(r)}=\frac1{\sqrt3}\sum_{p=0}^2
                 \zeta^{rp}[f_{i,p}],\qquad r=1,2.
\]
They are three-dimensional and invariant under the modular
operators. Write $B=\widetilde S|_{W_1}$. The symmetry of the extended matrix $\widetilde S$ gives $\widetilde S|_{W_2}=B^{\rm t}$: the ordinary bilinear pairing pairs these
two Fourier bases. The invariant character component is the bulk
$S_{f_i f_j}$ by the induction--restriction intertwining.
Fourier inversion therefore gives
\eqref{eq:N3-fixed-point-resolved}, with $S^J=B$ and
$S^{J^2}=B^{\rm t}$. This also recovers the conjugated column
character in \cite[(5.1)]{FSS}, without using its candidate matrices
as input.

Use the categorical $S$ with the physical ribbon normalization.
Here $S_{00}>0$. Condensation divides both the Gauss sum $\tau^+$
and the total dimension root by $d_{A_J}=3$, so the Gauss phase
is unchanged \cite[Theorems~1.18 and 4.5]{KirillovOstrik}; its
value is $e^{2\pi i(2-24M)/8}=i$.
The fixed twists are
$\zeta^{M/3}\operatorname{diag}(1,\zeta,\zeta)$, whose common
factor has cube one. With the normalized duality this yields
\begin{equation}\label{eq:N3-fixed-point-reduction}
 B^2=C_3=\begin{pmatrix}1&0&0\\0&0&1\\0&1&0\end{pmatrix},
 \qquad (BD)^3=iB^2,
 \qquad D=\operatorname{diag}(1,\zeta,\zeta).
\end{equation}
This argument uses duality and the categorical modular relation.
It remains valid for coincident scalar characters and does not
require unitarity.

Since $B$ commutes with $C_3$, use the basis
$e_1,(e_2+e_3)/\sqrt2,(e_2-e_3)/\sqrt2$.
On the last line, \eqref{eq:N3-fixed-point-reduction} forces
the eigenvalue $i$. On the first two coordinates, $B_+^2=1$;
$B_+=\pm1$ contradicts the cubic relation. Thus
\[
 B_+=\begin{pmatrix}a&b\\c&-a\end{pmatrix},\qquad a^2+bc=1.
\]
For $U=B_+\operatorname{diag}(1,\zeta)$, one has
$\det U=-\zeta$, $U^3=i$, and $U$ is not scalar.
Cayley--Hamilton gives
\[
 U^3=((\operatorname{tr}U)^2-\det U)U
                 -(\operatorname{tr}U)(\det U)1.
\]
Consequently $\operatorname{tr}U=i\zeta^{-1}$,
$a=\operatorname{tr}U/(1-\zeta)=1/\sqrt3$, and $bc=2/3$.
Returning to the original basis gives
\begin{equation}\label{eq:N3-fixed-point-one-phase}
 B=D_zF_3D_z^{-1},\qquad
 D_z=\operatorname{diag}(z,1,1),\qquad z\in\C^*.
\end{equation}

It remains to determine $z$ from actual fusion.
Let $\alpha=(0,(2,1))$ be the standard-character label at the
vacuum fixed coset. Its monodromy is trivial and its current orbit
has length three, so $X=A_J\otimes\alpha$ is a simple local module:
\[
 \End_{\mathcal D}(X)
  =\bigoplus_{r=0}^2\Hom_{\mathcal C}(\alpha,J^r\alpha)=\C.
\]
It is self-dual and fixed by $\sigma$.
Proposition~\ref{prop:fullgraftfusion} gives
\begin{equation}\label{eq:N3-fixed-point-one}
 N_{\alpha f_1}^{\ f_2}=N_{\alpha f_2}^{\ f_1}=1.
\end{equation}
In the notation of that proposition $\sigma$ is a scalar average, distinct from the automorphism above. The quantities $\sigma,\tau$ are the trivial and standard character averages of the sector Fourier transforms at a fixed coset, and $\psi$ is the sum of the identity and reflection transforms on the reflection wall. All three charges here are zero, so the averages are independent of the fixed coset and
$\sigma_\alpha=0$, $\tau_\alpha=1$, and
$\sigma_{f_1}=\sigma_{f_2}=1$.
The signed convolution $\alpha f_1$ is $2f_1$ and therefore has
no $f_2$ coefficient. The reflection correction vanishes because
$\psi_{f_2}=0$, while the fixed-coset correction is
$\frac13\sum_{a\in P/Q}1=1$.
The reversed coefficient follows by self-duality of $\alpha$.

The free-module identity gives
\[
 \operatorname{For}(X\otimes_{A_J}f_{1,p})
       \cong\alpha\otimes f_1,
 \qquad
 \sum_q N_{X,f_{1,p}}^{\ f_{2,q}}=1.
\]
Only the three resolutions over $f_2$ contain $f_2$ on restriction,
each once. Thus their $3\times3$ multiplicity block is an actual
nonnegative integral matrix of column sum one. The $\sigma$-action
makes it circulant, so it is a cyclic permutation matrix.
Its transpose has the same property because $X=X^*$.

For clarity, take output labels as fusion-matrix rows and input
labels as columns. The normalized free-induction link identity and
Proposition~\ref{prop:S3}(1) give
\[
 \frac{S^{\mathcal D}_{X,f_{j,q}}}
      {S^{\mathcal D}_{\one,f_{j,q}}}
 =\frac{S^{\mathcal C}_{\alpha,f_j}}
        {S^{\mathcal C}_{\one,f_j}}
 =\begin{cases}2&j=1,\\-1&j=2,3.\end{cases}
\]
The link identity uses the same physical crossing on both sides:
the underlying balanced product is $\alpha\otimes f_j$, and
both the local trace and the total dimension root divide by three.
Actual Verlinde diagonalization on $W_1$ now gives
\begin{equation}\label{eq:N3-fixed-point-fusion-block}
 N_X|_{W_1}
 =B\operatorname{diag}(2,-1,-1)B^{-1}
 =\begin{pmatrix}0&z&z\\z^{-1}&0&1\\z^{-1}&1&0\end{pmatrix}.
\end{equation}
Its $(1,2)$ entry $z$ is the character eigenvalue of the cyclic
permutation block just proved. Hence $z^3=1$.
Equivalently, the literal block with output $f_{1,p}$ and input
$f_{2,q}$ is
\[
 P_{pq}(z)=\frac13\left(1+z\zeta^{p-q}
                              +z^{-1}\zeta^{q-p}\right).
\]
Its integral nonnegative entries and row sum one force it to be
one of the three cyclic permutation matrices.
A permitted cyclic relabelling over $f_1$ removes $D_z$ in
\eqref{eq:N3-fixed-point-one-phase}. This proves the asserted
actual matrix and its uniqueness up to the stated markings.
\end{proof}
\paragraph*{Two words with the same trace.}
Part~I also associates sector groups to a hyperbolic word $\phi\in\mathrm{SL}_2(\Z)$, by taking the cokernels of $1-\phi\otimes w$ on $\Z^2\otimes Q$ with the linking pairings of Lemma~\ref{lem:mtpairing}. Resolving stabilizers on these groups gives the reduced graft. Its product need not be determined by the trace of $\phi$ and the orders of the groups. We distinguish two products by diagonal coefficients.

\begin{proposition}[An exact trace-$27$ comparison]
\label{prop:trace27-diagonal}
Let $L=\left(\begin{smallmatrix}1&1\\0&1\end{smallmatrix}\right)$ and
$R=L^{\mathsf t}$. For the two reduced formal grafts attached to
$\phi=LR^{25}$ and $\phi=L^5R^5$,
the numbers of labels with $N_{aa}^{\ a}=30,31,33,34$ are respectively
$(20,4,60,20)$ and $(0,24,80,0)$. Consequently no isomorphism of the
two formal products permutes their distinguished label bases.
\end{proposition}
\begin{proof}
Put $A=\operatorname{coker}(1-\phi)$. Exact Smith reduction gives
$A=\Z/25$ or $(\Z/5)^2$ respectively, and the three sector orders
are $625,725,784$ in both cases. Their covolumes are therefore
$1/25,1/\sqrt{725},1/28$. The identity sector is
\[
 G_e=\{(x_1,x_2,x_3)\in A^3:x_1+x_2+x_3=0\},
\]
with coordinate permutations. Its reflection fixed subgroup
$F=\{(u,u,-2u):u\in A\}$ is the common fixed subgroup of $G_e$ and
$G_s$, with the same restricted form: on strictly reflection-fixed
representatives the word lattice matrices coincide. Such representatives
exist because the sector orders are odd. There is only one full fixed
point, and the three-cycle sector has no nonzero fixed point, since all
relevant fixed classes would have order three. Thus the derivation of
\eqref{eq:closedfusion}, including its universal local cubic identities,
applies to these two specific formal grafts.

If $b_A$ is the perfect scalar linking pairing of $A$, restriction to $F$ is $B_e(x,(u,u,-2u))=-3b_A(x_3,u)$. The perfect-pairing isomorphism and
multiplication by $-3$ preserve all additive relation counts. Write $m$ for the multiplicity function on $\widehat F$ in the reflection correction of Theorem~\ref{thm:closedfusion}, and $\delta_u$ for a point mass. Thus a free identity label with coordinate multiset $\{a,b,c\}$ has
$m=\delta_a+\delta_b+\delta_c$, while a wall-plus label represented by
$(u,u,-2u)$ has $m=\delta_{-2u}+\delta_u$.

For a nonzero wall, the signed self-convolution vanishes. The only
possible additive relation in its two-point $m$ is
$(-2u)+(-2u)=u$, equivalent to $5u=0$. Its diagonal coefficient is
therefore $30+\mathbf1_{5u=0}$, giving counts $(20,4)$ or $(0,24)$.
The wall-minus self-coefficient is zero.

A free identity label without zero has no self-convolution: in an
equation $v+w=x$ between permutations of its coordinates, neither input
can equal the output, and two different other inputs would force the
output to be zero. Thus $v=w$, with a three-cycle of coordinate values,
forcing $7x=0$, which is impossible. Its correction counts doubling
edges $2a=b$; there is at most one, since two edges force $3a=0$ or
$7a=0$. Such an edge gives $\{a,2a,-3a\}$ with distinct entries exactly
when $a$ has order $25$. This yields twenty labels of value $34$ for
$\Z/25$ and none for $(\Z/5)^2$. All other zero-free labels have value
$33$. There are $92$ free identity labels, of which twelve are
$\{0,a,-a\}$; those twelve have convolution $2$, correction $7$, and
value $42$. The counts at $33,34$ are consequently $(60,20)$ and
$(80,0)$.

Finally the central labels have diagonal values $1,28,2$. A free
transposition label has nonpositive convolution and correction at most
one, hence value at most $28$. A free three-cycle label has correction
$24$ and convolution at most three, hence value at most $27$. These
families exhaust the $754$ labels, proving the claimed counts. Their
multiset is preserved by any permutation of a distinguished product
basis. No categorical realization is used.
\end{proof}

\subsubsection{\texorpdfstring{$V_{3,3}$}{V33}}\label{sec:V33}

Here $\cF^-_2$ denotes the Yang--Lee boundary on two adjacent roots. Write $I:\cF^-_2\to Z(\cF^-_2)$ for the right adjoint to the forgetful functor. The identification of the lattice algebra with $\one\boxtimes I(\one)$ fixes the marking independently of the character calculation.

\begin{theorem}\label{thm:V33}
$V_{3,3}$ is strongly rational and regular, has thirty simple modules, and
\[
 \Rep(V_{3,3})\simeq_\rib\Rep(V_{A_2})\boxtimes Z(\cF^-_2).
\]
The lattice algebra $V_{A_2}|_{V_{3,3}}=V_{3,3}\oplus\mathsf M\oplus2\mathsf F$, with its vertex multiplication, is $\one\boxtimes I(\one)$; $\mathsf M$ has lowest weight $-1$ and $\mathsf F$ lowest weight $0$ with two-dimensional lowest space.
\end{theorem}
\begin{proof}
Apply Theorem~\ref{thm:marked-rational} and Theorem~\ref{thm:k3}.
The pointed pivot is trivial. The ten centre labels in
Theorem~\ref{thm:centre-fourier} (three partitions at zero, two
orbits of length two and five of length three) give thirty simples.
Corollary~\ref{cor:lattice-characters} gives the three multiplicities.
With $T_w$ as in that corollary, the unsigned numerator for $\mathsf M$ has constant term one.
For $\mathsf F$ the numerator is $(T_e(0)-T_{(123)}(0))/3=2q+O(q^2)$
since there are six roots and $K_{(123)}=4\,\mathrm{id}$.
Division by $\eta^2$ at $c=-22$ gives the stated lowest spaces.
\end{proof}

Put $\varphi=(1+\sqrt5)/2$. Here $c=-22$, $t=\varphi^2$, $P_{S_3}(t)=20+8\sqrt5$, and $|D_e|,|D_s|,|D_c|=3,15,48$.  In the following table $\Xi$ denotes the resolved theta character and $P$ labels a central simple. In a row $(w,Y)$, $Y$ denotes an orbit of sector points under the centralizer of $w$. The centre $Z(\cF^-_2)$ has ten simple objects $\one,P,A_\pm,B_{\epsilon,\delta},C_\pm$ ($\epsilon,\delta=\pm$) with twists $1,1,1,1,\epsilon i,\zeta_5^{\mp1}$ and dimensions $1$, $9-4\sqrt5$, $5-2\sqrt5$ (six times), $8-4\sqrt5$ (twice), and $I(\one)=\one\oplus P\oplus2A_+$ \cite{GI}.  The pointed factor has twists $1,e^{2\pi i/3},e^{2\pi i/3}$.  Table~\ref{tab:V33} lists the thirty labels of Definition~\ref{def:labels}: the lowest weight $h$, the dimension $n_0$ of the lowest weight space and the next coefficients of $q^{-h+c/24}\,\Xi$, the categorical dimension $S_{\alpha0}/S_{00}$, and the object of $Z(\cF^-_2)$ with the same twist and dimension.  The data for charge $a=\pm1$ are those of the product with the simple current $M_{\pm1}$; the lowest weights are not simply shifted.  The twists and dimensions of the thirty labels are exactly those of $\Rep(V_{A_2})\boxtimes Z(\cF^-_2)$, and the labels $\one,o,f$ are $V,\mathsf M,\mathsf F$.

\begin{table}[ht]
\centering\small
\begin{tabular}{llcccl}
\toprule
label & $Z(\cF^-_2)$ & $h$ ($a=0$) & $q$-expansion ($a=0$) & $h$ ($a=\pm1$) & $\dim$\\
\midrule
$(a,\sgn)$ & $\one$ & $0$ & $1+0q+q^2+3q^3$ & $\tfrac43$ & $1$\\
$(a,{\rm triv})$ & $P$ & $-1$ & $1+3q+9q^2+21q^3$ & $-\tfrac23$ & $9-4\sqrt5$\\
$(a,{\rm std})$ & $A_+$ & $0$ & $2+4q+12q^2+24q^3$ & $-\tfrac23$ & $5-2\sqrt5$\\
$(c,Y)$ & $A_-$ & $0$ & $2+4q+12q^2+24q^3$ & $-\tfrac23$ & $5-2\sqrt5$\\
$(c,Y)$, two labels & $B_{+,\pm}$ & $-\tfrac34$ & $1+2q+6q^2+14q^3$ & $-\tfrac5{12}$ & $5-2\sqrt5$\\
$(c,Y)$, two labels & $B_{-,\pm}$ & $-\tfrac14$ & $1+4q+9q^2+20q^3$ & $-\tfrac{11}{12}$, $\tfrac1{12}$ & $5-2\sqrt5$\\
$(s,Y)$ & $C_+$ & $-\tfrac15$ & $3+7q+17q^2+37q^3$ & $-\tfrac{13}{15}$ & $8-4\sqrt5$\\
$(s,Y)$ & $C_-$ & $-\tfrac45$ & $1+4q+9q^2+25q^3$ & $-\tfrac7{15}$ & $8-4\sqrt5$\\
\bottomrule
\end{tabular}
\caption{The thirty simple modules of $V_{3,3}$: ten for each charge $a\in\Z/3$.  For $a=\pm1$ the two labels over $B_{-,\pm}$ have weights $-\frac{11}{12}$ (one-dimensional lowest space) and $\frac1{12}$ (two-dimensional).}\label{tab:V33}
\end{table}

The vacuum-coset block \eqref{eq:vac3} uses $u_w=|D_w|^{-1/2}$, here $(u_e,u_s,u_c)=(\frac1{\sqrt3},\frac1{\sqrt{15}},\frac1{4\sqrt3})$, $S_{00}=\frac16(u_e+3u_s+2u_c)=(2160-960\sqrt5)^{-1/2}$, and the fusion coefficients are at most $4$.

\paragraph*{An exact comparison with the centre of $2D2$.}\label{sec:gi-example}
Remove the nondegenerate order-three factor at the level of the formal data. The charge-zero part has ten labels. In the Grossman--Izumi notation take $G=(\Z/2)^2$ with $q_1(x,y)=i^{x^2-y^2}$ and $\Gamma=\Z/5$ with $q_2(x)=\zeta_5^{2x^2}$ \cite[Definition~6.1 and \S6.1.3]{GImetric}. The following matching gives their matrix and their ribbon twists after applying $\sigma_{17}:\zeta_{20}\mapsto\zeta_{20}^{17}$. Write $s=(23)$ and $c=(123)$. The two fractions in a row of the middle column are the first two coordinates of a representative $y$ modulo integers, with the third determined by the sum-zero condition.
\begin{center}\small
\begin{tabular}{llll}\toprule
Grossman--Izumi label & Flohr sector and representative & partition at $0$ & $h\bmod1$\\\midrule
$0$ & $e,\;(0,0)$ & $(1,1,1)$ & $0$\\
$\pi$ & $e,\;(0,0)$ & $(3)$ & $0$\\
$((1,1),+)$ & $e,\;(0,0)$ & $(2,1)$ & $0$\\
$((1,1),-)$ & $c,\;(0,1/2)$ & & $0$\\
$((1,0),+),\,((1,0),-)$ & $c,\;(0,1/4),\;(0,3/4)$ & & $1/4$\\
$((0,1),+),\,((0,1),-)$ & $c,\;(1/4,1/4),\;(1/2,3/4)$ & & $3/4$\\
$\gamma=1,2$ & $s,\;(0,1/5),\;(0,2/5)$ & & $1/5,\;4/5$\\\bottomrule
\end{tabular}\end{center}
For a reproducible exact check set $z=\zeta_{20}$ and work modulo $\Phi_{20}(z)=z^8-z^6+z^4-z^2+1$. For each pair of labels $\alpha,\beta$ let $\lambda_w^\alpha,\lambda_w^\beta$ be their integral components from \eqref{eq:components}. Sum the following expression over representatives $w$ of the cycle types of $W=S_3$, with $x,y\in G_w$,
\[
 \frac{\sigma_{17}(1/\sqrt{|G_w|})}{|C_W(w)|}
 \sum_{x,y}\lambda^\alpha_w(x)\lambda^\beta_w(y)\,
 z^{-17\cdot20(x,K_wy)} .
\]
Only occupied charge-zero points enter, where the exponent is integral. The three respective transformed prefactors before division by the centralizer order are $1,-1/\sqrt5,1/4$; use $\sqrt5=1+2(z^4+z^{16})$. Substitution of the representatives above yields the entries of \cite[Definition~6.1]{GImetric}. For example, the identity, transposition and Coxeter contributions to $S_{00}$ sum to $1/6-1/(2\sqrt5)+1/12=1/4-1/(2\sqrt5)$. Exact Verlinde evaluation gives coefficients $0,1,2,3,4$ occurring $333,454,186,12,15$ times, respectively. Thus the comparison of the two formal data sets is an equality over a cyclotomic field. Theorem~\ref{thm:V33} is the independent categorical identification used in this manuscript; the finite comparison alone cannot give a braided equivalence. The centre data of the $2D2$ subfactor itself are computed in \cite[Theorem~6.8, Table~6 and Example~6.9, p.~659]{GI}.

There is a direct way to recover the individual characters in
this example. Once the representation of the modular group
is fixed, the polar part leaves only a constant vector to be
determined. We give the argument since the possible ambiguity
is a permutation of two labels.

\begin{theorem}[All thirty characters at $V_{3,3}$]\label{thm:thirty-characters}
There is a labelling of the thirty actual simples of $V_{3,3}$ for which their characters are the resolved theta functions of Definition~\ref{def:labels} and their genus-one matrices are those of Section~\ref{sec:modular}. The vacuum, positive simple, order-three currents and the induced-unit decomposition have their indicated markings. Choosing which of the two charge-one simples of central twist $-i$ has a one-dimensional space at weight $-11/12$ fixes the last character ambiguity.
\end{theorem}
\begin{proof}
First fix the representation on labels. Theorem~\ref{thm:V33} gives the pointed $A_2$ category times $Z(\cF^-_2)$. Its centre matrices are given by Theorem~\ref{thm:centre-fourier}. For comparison with $2D2$ use the tube calculation \cite[Theorem~6.8, Table~6 and Example~6.9]{GI}. The exact rank-ten comparison above, together with Proposition~\ref{prop:Dw}(3) for the pointed factor, identifies its normalized modular matrices with those of the theta vector. Indeed the two centre matrices of Theorem~\ref{thm:centre-fourier} are related by quadratic conjugation. All extensions of that conjugation to $\Q(\zeta_{20})$ give the same data up to renaming: changing the sign of $i$ exchanges the two coordinates of $(\Z/2)^2$, and changing the sign of the coefficient of $x^2$ on $\Z/5$ is compensated by $x\mapsto 2x$. Write $U$ for the simple with positive $S$-column, marked by $o$. The sign of the normalized $S$ is fixed by $S_{0U}>0$. The genus-one $T$ includes the common factor $e^{2\pi i11/12}$ from $c=-22$. The modular matrices used in Part~II already draw on Theorem~\ref{cont:h4:thm:recognition}. The argument below compares the individual characters once those matrices are fixed.

The characters have just one polar term, $q^{-1/12}$ at the positive simple $U$. Here are the details of this assertion. No simple has weight below $-1$ by Theorem~\ref{thm:marked-rational}. Write the lattice index as $p_0=P_{S_3}(t)=20+8\sqrt5$, by Theorem~\ref{thm:V33} and its three summands, or by the dimensions in its centre. With $v=\sqrt3$ and $j=P_{S_3}(t^{-1})$ the last two paragraphs of the proof of Corollary~\ref{cor:parabolic-ring} apply verbatim: branching gives $S_{0U}=1/(vp_0)$ and $d_U=p_0/j$, and the Poisson leading term of $S\ch U$ equals $1/(vj)=S_{UU}$. Any other simple of weight $-1$ would contribute a strictly positive term to the same leading coefficient. Thus $U$ is alone at $-1$ and its bottom is a line. For this argument at mass one the irreducible marking and the index come directly from Theorem~\ref{thm:V33}. No free orbit is required. The possible twists are the product of those of the rank-ten factor and $1,e^{2\pi i/3}$, and have no exponent strictly between $0$ and $1/12$. Thus no other negative exponent occurs in $\ch$. The theta vector has the same polar part: only the zero vector in the three Weyl lattices can give $q^{-1/12}$, and the character average at zero selects the trivial representation of $S_3$.

Subtract the two vectors. The difference is holomorphic on the upper half-plane, is bounded at infinity, and transforms in the common finite-image representation \cite[Theorems~I and~3.10]{DLNg}. Each component is therefore holomorphic at every cusp for its finite-index kernel and is constant on the compact modular curve. The constant vector must be fixed by $S,T$.

Use $e_a$ and $e_B$ for the coordinate vectors of the pointed and central factors. Write $B_1,B_2$ for the two central labels with twist $-i$, and $a=0,1,2$ for the pointed charge. The $T$-fixed coordinates are precisely $(a,B_j)$ with $a=1,2$. In the vacuum row of the centre the entries on $B_1,B_2$ agree and are nonzero. The three pointed Fourier rows paired with that row force the sum of the two constants to vanish at each $a$. The centre matrix on $e_{B_1}-e_{B_2}$ is a nonzero scalar, as seen in Table~6 of \cite{GI} or Definition~6.1 of \cite{GImetric}. The zero-charge Fourier row on that difference then forces opposite constants at charges one and two. Thus the invariant space is contained in
\[
 \C(e_1-e_2)\otimes(e_{B_1}-e_{B_2}).
\]

Swapping $B_1,B_2$ simultaneously at all charges commutes with both modular matrices. Subtract the swapped theta vector from the theta vector. The result has no pole and is again constant, by the same compact-curve argument. At either nonzero charge the two constant coefficients of the original theta characters are $0,1$ in some order. In the three-cycle lattice $K_c=4\,\mathrm{id}$, a vector $y$ contributes at $q^0$ exactly when $4y\in P$ has squared norm $2/3$. The six such weights form one three-cycle orbit at each nonzero charge; in its coset the shortest vector is unique. The other label has no such vector. Hence the original and swapped theta vectors differ by a generator of the displayed line, with entries of absolute value one on its support. For the characters the two constant coefficients are nonnegative integers with the same sum, one. Only the original ordering and the simultaneous swap are possible. Both preserve the common modular matrices. This proves the claim for all thirty individual characters.
\end{proof}

\subsubsection{\texorpdfstring{$V_{3,4}$}{V34}}
Here $c=-46$, $t=2+\sqrt3$ and $P_{S_3}(t)=45+25\sqrt3$.
Theorems~\ref{thm:existence} and~\ref{thm:cutinduction}
realize $V_{3,4}$ inside $V_{\sqrt2 A_2}$ by the principal
generators of weights $2,3$ and the adjoint of weight $6$. The three discriminant
groups have orders $12,36,75$.

The $15$ constituents of the lattice restrictions in Part~I
can be read from the stabilizers. There are three fixed cosets
as in Theorem~\ref{thm:uniformS}, each giving the three irreducible characters of $S_3$. The
three nonzero cosets in $Q/2Q$ make up one orbit with stabilizer
of order two. With the two current translates this gives
three wall orbits, each with two labels $(X,\pm)$. There is
no free orbit in $D_e$. The other $15+24=39$ labels come from
the transpositions and the three-cycles. In charge zero the
eighteen labels have the following lowest weights and categorical
dimensions. The calculation in Section~\ref{par:charge-spectrum} (p.~\pageref{par:charge-spectrum} of Part~I)
gives the least weight at each of the ten twists.
\begin{center}
\small
\begin{tabular}{lccc}
\toprule
label & number & lowest weights $h$ (lowest dimension) & $\dim$\\
\midrule
$(0,\sgn)$ & 1 & $0$ & $1$\\
$(0,{\rm triv})$ & 1 & $-2$ & $26-15\sqrt3$\\
$(0,{\rm std})$ & 1 & $0$ $(2)$ & $9-5\sqrt3$\\
$(X,+)$ & 1 & $-\tfrac32$ & $35-20\sqrt3$\\
$(X,-)$ & 1 & $-\tfrac32$ & $10-5\sqrt3$\\
$(s,Y)$ & 5 & $-\tfrac{11}6,\ -\tfrac{19}{12},\ -\tfrac{19}{12},\ -\tfrac43,\ -\tfrac54\,(2)$ & $25-15\sqrt3$\\
$(c,Y)$ & 8 & $-\tfrac95,\ -\tfrac75,\ -\tfrac65,\ -\tfrac35\,(2)$, each twice & $18-10\sqrt3$\\
\bottomrule
\end{tabular}
\end{center}
where the number in brackets is the dimension of the lowest weight space when it is not one, and $S_{00}=\frac1{12}+\frac{\sqrt3}{20}$, $(u_e,u_s,u_c)=(\frac1{2\sqrt3},\frac16,\frac1{5\sqrt3})$; the simple currents have weight $\frac83$.  On the categorical side, let $\mathcal N$ be the
neutral lattice boundary of Theorem~\ref{h3:two:realization}
at $M=2$, with the physical pivotal structure of
Corollary~\ref{h3:pivot:cor:physical-completion}. Its rank is
twelve and its centre contains the three-fermion category on $Q/2Q$.
With $\cP_{A_2}=\Rep(V_{A_2})$, write $\tC_{2,2}$ for the full lattice boundary at $V_{3,4}$. The marked comparison of Proposition~\ref{prop:N3k4} gives
$\tC_{2,2}\simeq_{\rm piv}\cP_{A_2}^{\rm rev}\boxtimes\mathcal N$.
Consequently the relative centre \eqref{eq:relcentre} is the product
of that pointed $\Z/3$ category with the rank-$18$ centralizer: rank $54$ and Frobenius--Perron dimension $3\cdot4\cdot(45+25\sqrt3)^2=46800+27000\sqrt3$.

The next result is a special case of the classification in
Part~I. We give a second argument which uses the fusion ring
of the mass-two boundary to bound the rank. It explains why
the thirteen neutral labels missing from the lattice restrictions
are determined individually.

\begin{theorem}[The fifty-four characters at $V_{3,4}$]\label{thm:fifty-four}
There are $54$ simple $V_{3,4}$-modules. In a labelling compatible with the lattice restrictions, their individual characters and their genus-one $S,T$ matrices are the resolved theta characters and matrices of Part~I. The argument uses principal traces and the physical boundary fusion ring without identifying the mixed associators.
\end{theorem}
\begin{proof}
We compare two counts in the centralizer of the currents.
The forgetful multiplicities bound the number of its simples
from above. Disjoint supports in the principal trace give the
opposite inequality. Equality will determine the unknown rows.

\emph{The rank upper bound from the boundary.}
In the dimension calculation write $s=\sqrt3$. Put $\cR=\Rep(V_{3,4})$, $\mathcal J=\langle M_1\rangle$, $\mathcal K=\Cent_{\cR}(\mathcal J)$ and $\mathcal B=(\cR_A)^{\mathrm{neu}}$ for the neutral boundary, where $A$ is the restricted lattice algebra. The order-three currents are nondegenerate and their free images are the local order-three charges. Splitting them off gives $\cR=\mathcal J\boxtimes\mathcal K$ and $\cR_A=\mathcal J\boxtimes\mathcal B$, with $K_0(\mathcal B)=R_2(A_2)$ by Corollary~\ref{cor:parabolic-ring} and its ensuing mass-two paragraph in Part~II. The local lattice group left in $\mathcal K$ is $Q/2Q$, whose three nonzero twists are $-1$. The centre theorem for an actual connected \'etale algebra \cite[Corollary~3.30]{DMNO} gives $Z(\mathcal B)=\mathcal K\boxtimes(3F)^{\rm rev}$, where $3F$ denotes that four-object pointed category. Its central lifts forget to the four different invertibles of $\mathcal B$. Thus central simples fall in free orbits of four, one per simple of $\mathcal K$. The Frobenius--Perron dimension of $\mathcal K$ is $D=(180+100s)^2/4$. The following argument computes the induction Gram matrix from the twelve-object ring, bounds the rank of the physical centralizer, and then uses principal traces to distinguish the remaining possibilities.

Let $F:Z(\mathcal B)\to\mathcal B$ forget the half-braiding. For each simple $Z\in Z(\mathcal B)$ write $v_i=[FZ:i]$ for the forgetful multiplicities. If $I$ is right adjoint to $F$, then
\[
 K_{ij}=\dim\Hom(I(i),I(j))=[\textstyle\bigoplus_k k j k^*:i]
       =\sum_Z v_i v_j ,
\]
with the middle expression denoting the multiplicity of $i$ in the sum. This is the adjunction formula of \cite[Proposition~2.4]{OstrikR3}. For precision, group the twelve boundary basis elements $b_{a,w}$ by $w=1,s_1,s_2,s_1s_2s_1,s_1s_2,s_2s_1$ in this order, of respective block sizes $4,2,2,2,1,1$. Let $e$ be the sum of the four invertible entries of $v$, let $u$ be the sum on $s_1$ and $w$ the entry on $s_1s_2$. The kernel of $K$ makes the sum on $s_2$ equal to $u$, the entry on $s_2s_1$ equal to $w$, and the sum on $s_1s_2s_1$ equal to $u+2w$. Hence the Frobenius--Perron dimension of $Z$ is
\[
 d=e+(7+5s)u+(18+10s)w.
\]
The entries aggregated over $(s_1,s_1)$, $(s_1s_2,s_1s_2)$ and $(s_1,s_1s_2)$ give $48,60,32$. Tensoring by the four invertibles preserves $u,w$; thus on the orbit representatives the three second moments are $12,15,8$. All these integers can be checked by multiplying $b_{a,w}$ by the length recursion in Theorem~\ref{thm:RM}.

The five neutral lattice-supported simples have dimensions
$1,26+15s,9+5s,35+20s,10+5s$. These follow from their characters in Corollary~\ref{cor:lattice-characters}, the two wall ratios, and uniqueness at the minimum in Corollary~\ref{cor:parabolic-ring} and its ensuing mass-two paragraph in Part~II. Their $e$ values are $1,1,2,3,3$ by adjunction with the four local charges. The last two objects occur once on each of the three walls. Solving the displayed dimension equation gives $(u,w)=(0,0),(1,1),(1,0),(2,1),(1,0)$. The remaining objects have $e=0$, and their three residual moments are, in the same order,
\[
                  \sum u^2=5,\qquad \sum w^2=13,\qquad \sum uw=5 .
\]
Since $\mathcal K$ is modular, $D/d^2$ is an algebraic integer. Indeed the categorical version is a formal codegree, and the conjugation of Corollary~\ref{cor:unsigned-positive} carries it to the Frobenius--Perron version. Taking field norms gives $|{-26u^2-48uw+24w^2}|\mid600$. Checking $0\le u\le2$, $0\le w\le3$ and $(u,w)\ne(0,0)$ leaves $(0,1),(1,1),(2,2)$. If their multiplicities are $n_C,n_S,n_{2S}$ the moments give $n_C=8$ and $n_S+4n_{2S}=5$. In particular the neutral rank is either $18$ or $15$.

\emph{The lower bound and the individual nonlattice characters.}
Use the full principal restriction vector, with coordinates the coefficients of principal Verma characters at their Harish-Chandra parameters. These coordinates can be recovered with principal insertions by triangular inversion and the higher Zhu projectors in Section~\ref{sec:projective-proof}. Write $\boldsymbol\Theta_{v,x}$ for the corresponding vector of Focks with centred momenta $C_v(x+Q)$, so its uninserted function is $\Theta_v(x)/\eta^2$. Distinct simultaneous Weyl orbits of $(v,x)$ give independent such vectors. Indeed in the coset choose a representative $y$ with distinct coordinates. Equality of centred momenta up to a permutation compares coefficients of $1,t$ separately and recovers $y$ and $vy$ up to that same permutation. Regularity of $y$ then determines $v$. The modular $S$ transform on these vectors is the lattice Fourier transform: shifting the square-bracket Heisenberg current by its background-charge scalar gives zero mode paired with the centred momentum; all pair contractions in Zhu recursion are unchanged. The full derivation is given in Lemma~\ref{trace:fourier}.

Every simple has one conserved simultaneous pair $\pi=(vy\bmod Q,y\bmod Q)/S_3$ by the fundamental edge calculation in Theorem~\ref{thm:marked-rational}. Write $S_i$ for the simple modules, $d_i=\operatorname{FPdim}(S_i)$, and $U$ for the simple of minimum weight. The Fourier transform of the unsigned principal measure of $U$ in that theorem gives the identity on full restriction vectors
\[
  S_{0U}\sum_i d_i\operatorname{Res}_{\W} S_i=
     \frac16\sum_{v\in S_3}|D_v|^{-1/2}
                    \sum_{x\in D_v}\boldsymbol\Theta_{v,x}.
\]
Here $S_{0U}=1/(\sqrt{12}\,P_{S_3}(t))$. In each charge, outside the diagonal pairs there are five pairs of transposition type and eight of three-cycle type; each is a single simultaneous orbit with trivial stabilizer. To check this directly form $D_v=K_v^{-1}P/Q$ and record the two coordinate residue triples of $x,vx$ up to a common permutation. If two coordinates of $x$ are equal, two types on the same off-diagonal pair would require both $2(a-b)=0$ and $5(a-b)=0$ modulo one for the unequal residues $a,b$, which is impossible. On three different residues the image determines the permutation. Within a charge there are $12$ transposition points and $25$ three-cycle points. Of these, respectively two and one are fixed by the given permutation: the full fixed subgroups have orders $3M=6$ and $3$, evenly divided among the three charges. The remaining orbits have sizes $2$ and $3$, giving $(12-2)/2=5$ and $(25-1)/3=8$.

Projecting the vector identity onto an off-diagonal pair leaves one nonzero row $|D_v|^{-1/2}\boldsymbol\Theta_{v,x}$. There is at least one actual simple there, and the five neutral lattice-supported simples are on diagonal pairs. This forces neutral rank $18$ and exactly one simple on each of the thirteen remaining pairs. In the other two charges the order-three currents give the same count. For the simple at such a pair its principal vector is $\sqrt{12}P_{S_3}(t)/(d_i\sqrt{|D_v|})$ times that row's unscaled Fock sum. This scalar is rational, since both restriction vectors have integral Verma coordinates and the row has a private, nonzero regular coordinate as above. The two possible dimensions left by the rank calculation are $d_S=25+15s$ and $d_C=18+10s$, whose ratio is irrational. Since $\sqrt{12}P_{S_3}(t)/\sqrt{|D_v|}$ is respectively $d_S$ and $d_C$ for $|D_v|=36,75$, the dimension is forced and the scalar is one. This identifies all thirty-nine nonlattice characters, including pairs of equal scalar characters.

\emph{Lattice-supported rows and the labelled matrices.}
On a wall the lattice restriction gives the unweighted sum of its two principal vectors. Projection of the last Fourier identity gives their weighted sum with the distinct dimensions above, so both vectors are determined. At a fixed point the current has the signed principal Fock resolution by \cite[\S5]{AF}. The whole lattice row has multiplicities $1,1,2$ and the Fourier identity supplies weights $1,26+15s,9+5s$. The two equations for the remaining two rows are independent. These equations have the formal resolved rows as their solutions: restriction of the regular stabilizer character gives the unweighted lattice row; for the weighted sum the coefficient of a resolved row is its $o$-column entry from \eqref{eq:S}. At fixed points the normalized entries are the three displayed fixed-point dimensions, and at a wall they are the two wall dimensions. More explicitly, for a resolved row with components $\lambda_{v,x}$ as in \eqref{eq:components}, write $C(v)=C_{S_3}(v)$ and let $l_v=|C(v)|^{-1}\sum_x\lambda_{v,x}$. Its normalized positive-column entry is $P_{S_3}(t)(l_e+s l_{s_1}/3+2l_{(123)}/5)$. The same equations apply at the current translates, since the column at $o$ has no charge phase. Thus all fifteen lattice-supported principal vectors agree with their resolved rows. The full set of resolved rows is independent, by the regular coordinate argument and the invertible stabilizer character tables. Transforming on principal insertions therefore determines the matrix entries on actual labels. The Fourier matrix and the twists, with the common character normalization of $T$, give precisely those of Part~I. This proof uses no identification of the mixed associators in Part~II.
\end{proof}

\subsection{The marked boundary at mass two}
The rank calculation used the fusion rule of the boundary.
For an extension we also need to know where the three fermions
lie in its centre. The marked equivalence of Part~II specifies
their embedding and the spherical structure.
\begin{proposition}[$k=4$]\label{prop:N3k4}
At $(M,r)=(2,2)$, $(Q/2Q,q_2)$ is the three-fermion category $3F$.
Let $\mathcal N$ be the neutral two-root category of
Theorem~\ref{h3:two:realization} with its physical marking.
Then the boundary has the marked pivotal identification
\[
 \cR_A\simeq_{\rm piv}\tC_{2,2}
       =\cP^{\rm rev}_{A_2}\boxtimes\mathcal N,
\]
where the central lift of $3F$ has trivial pivot. Hence
\[
 \Rep V_{3,4}\simeq_\rib
       \cP^{\rm rev}_{A_2}\boxtimes\Cent_{Z(\mathcal N)}(3F).
\]
The second factor has rank $18$, and the full relative centre has
rank $54$.
\end{proposition}

\begin{proof}
On $Q/2Q$ every nonzero class is a root class, so $q_2=-1$ and
$b_2(\alpha_1,\alpha_2)=-1$, the mutual monodromy of distinct fermions in $3F$. The physical
two-root realization and its central completion give the marked
boundary comparison of
Theorem~\ref{h3:two:realization} and Corollary~\ref{h3:pivot:cor:physical-completion}.
Since $\gcd(2,3)=1$, Theorem~\ref{thm:primetoM} splits off
$\cP_{A_2}^{\rm rev}$. The remaining central lift on
$Q/2Q$ is the restriction of the pointed lift in
Corollary~\ref{h3:pivot:cor:physical-completion}, with
$d_\rho|_{Q/2Q}=1$. Its reverse has the same three-fermion
form. The lattice algebra is the
one of Corollary~\ref{thm:N3local}, and Theorem~\ref{thm:relcentre}
identifies its relative centre with $\Rep V_{3,4}$.
Theorem~\ref{thm:fifty-four} gives rank $54$, so the second factor
has rank $54/3=18$.
\end{proof}

\begingroup
\let\mathscr\mathcal
The twelve simple objects of $\mathcal N$ in this marking have a particularly short description.
There are four invertibles, two labels above each of the three
transpositions, and one above each of the two $3$-cycles. The adjacent
simples $X_i=b_{0,s_i}$ satisfy $X_i^2=1+U_{\alpha_i}+2X_i$. Moreover $X_1X_2$ and
$X_2X_1$ are the single labels on the two opposite $3$-cycles. Both
$X_1X_2X_1$ and $X_2X_1X_2$ are the sum of the two objects above
$(13)$. Indeed there is no length descent in these words, the root
averages span $T$, and $T/H_{(13)}$ has two elements. Thus for $T=Q/2Q$ the three-letter braid words have two summands, whereas each two-letter reduced word gives a single simple.

\endgroup

\subsection{Orthogonal lattice embeddings and branching}\label{sec:exceptional-connections}
An orthogonal sum of root lattices need not arise from a
rectangle. At mass one the marked embeddings of
Theorem~\ref{thm:cutinduction} identify the current sectors
in each factor. The following subgroups of their discriminant
groups give graph extensions by the same multiplication
argument. The charges are taken modulo the number of slots of
the corresponding factor.
\begin{center}\begin{tabular}{lll}\toprule
Lattice frame & Graph charges & $c$\\\midrule
$E_6\supset A_1+A_5$ & $(j,3j)$, $j\in\Z/2$ & $-210$\\
$D_6\supset A_3+A_3$ & $(2j,2j)$, $j\in\Z/2$ & $-114$\\
$E_7\supset A_2+A_5$ & $(j,2j)$, $j\in\Z/3$ & $-227$\\
$E_8\supset A_4+A_4$ & $(j,2j)$, $j\in\Z/5$ & $-232$\\
$E_8\supset A_1+A_2+A_5$ & $(j,j,j)$, $j\in\Z/6$ & $-232$\\\bottomrule
\end{tabular}\end{center}
Each row uses the isotropic subgroup indicated in the middle column
and the conformal vectors of the marked embeddings. A different
charged $E_6$ at $c=-66$ gives a larger extension with explicit
branching.
Put $D=V_{3,3}$ and set $X=\mathsf M$, $Y_1=\mathsf F$ in the notation of Theorem~\ref{thm:V33}. The vacuum branching is $A=\one\oplus X\oplus2Y_1$ for its charged $A_2$ lattice extension, as in Section~\ref{sec:V33}. If $J_a=M_a$ and $B_a=[J_a\boxtimes_D A]$ is the multiplicity column of the fusion product, the three lattice coset modules of $A_2$ restrict to the columns $B_a$: the free $A$-module on an invertible current is simple and multiplication maps it nontrivially to the marked lattice coset module. The lattice obtained by adjoining $(\omega_1,\omega_1,\omega_1)$ to $A_2^3$ is $E_6$ (the glue vector has norm two, and the index is three). Its three cosets give the branching columns
\[
 B^{E_6}_r=\sum_{h\in\Z/3}B_{h+r}\otimes B_{h-r}\otimes B_h,
 \qquad r=0,1,2.
\]
The pointed grades distinguish their supports. Each column has squared norm $3(1+1+4)^3=648$, so the type-I invariant $\sum_r B^{E_6}_r(B^{E_6}_r)^{\rm t}$ has rank three and trace $1944$. This is a statement about labelled branching, not linear independence of characters. The intermediate graph algebra is $T_3=\bigoplus_{h\in\Z/3}J_h^{\otimes3}$. Induction of $\one\otimes\one\otimes Y_1$ to $T_3$ is simple because the diagonal current action is free; it occurs with multiplicity two in the lattice extension by induction--restriction adjunction. An invertible module in a connected extension with simple regular module cannot occur with multiplicity exceeding one, so this enlargement is not a simple-current extension. The Frobenius--Perron index over $T_3$ is also irrational, $(20+8\sqrt5)^3$, by the rank-two dimension calculation.

\paragraph*{The $D_4$ lattice at $c=-44$.}
At mass two we can realize the cancellation of the pointed
factor of $V_{3,4}$ by an ordinary $A_2$ lattice. This leaves
the three-fermion form seen in Section~\ref{detail:other-results}.

We now put $D=V_{3,4}$. The neutral algebra is $D\otimes V_{A_2}$,
with central charge $-46+2=-44$. In the physical lattice
$\Lambda=\sqrt2 A_2\perp A_2$, put $\gamma_i=\sqrt2\alpha_i$ and take
$p=\gamma_1+2\gamma_2$ in the first factor and a minuscule weight
$b$ in the second. The glue $p/3-b$ has order three modulo
$\Lambda$, norm $4/3+2/3=2$, and integral pairing with $\Lambda$.
The resulting even overlattice has determinant
$(12\cdot3)/3^2=4$. Its six ordinary $A_2$ roots and nine shortest
vectors in each nonzero glue coset give 24 roots. Their differences
span the first $A_2$ plane as well as the ordinary second plane.
The rank-four simply-laced root system is therefore $D_4$; its
determinant four shows that it generates the entire overlattice.

Let $\mathcal L$ be the charged lattice algebra of this $D_4$, let $J_a$ denote the current of $D$ indexed by $a$, and put
$H=\bigoplus_{a\in\Z/3}J_a\otimes U_a$ for the graph extension,
numbering the external $A_2$ cosets $U_a$ by the glue. For $i=1,2$
let $q_i=\gamma_i$, $p_i=\gamma_i+2\gamma_{3-i}$. Then
$q_i\perp p_i$ and $\gamma_1+\gamma_2=(q_i+p_i)/2$.
Inside $A=V_{\sqrt2 A_2}$ let $E_i$ be the root parabolic of Part~II, p.~\pageref{par:parabolic-tower}, transported to the common marked copy of $D$. It has the even and odd longitudinal sectors along $q_i$, paired respectively with $\Z p_i$ and $\Z p_i+p_i/2$ in the transverse direction.

The two choices of longitudinal root lead to different
transverse lattices inside the same extension. We first
determine the two subalgebras and their position relative to
one another. Their common ribbon category will be identified
in Theorem~\ref{d4:main}.

\begin{proposition}[The two intermediate algebras]\label{prop:D4rankten}
There are subalgebras $H\subset Y_i\subset\mathcal L$ with
\[
 Y_1\cap Y_2=H,\qquad \langle Y_1,Y_2\rangle=\mathcal L,
 \qquad [Y_i:H]_{\rm FP}=10+5\sqrt3,\quad
 [\mathcal L:Y_i]_{\rm FP}=3+\sqrt3.
\]
In the split coordinates of the $i$th parabolic, put $F=V_{2,4}$
and let $I$ be its order-two current of weight $3/2$. Then
\begin{equation}\label{d4:voa}
 Y_i=(F\otimes V_{A_3}^{p_i/2})\oplus
       (I\otimes V_{A_3+\omega_2}^{p_i/2}).
\end{equation}
The superscript records the transverse background.
\end{proposition}
\begin{proof}
Write $A^{(a)}$ for the first lattice factor in glue sector $a$.
The current marking gives $J_a\boxtimes_D A\simeq A^{(a)}$
by the free-module adjunction of Section~\ref{sec:rectangular}.
By the weight-sector parabolic construction of Part~II,
p.~\pageref{par:parabolic-tower}, the marked current lies in
the two longitudinal sheets just described. We take $Y_i=\bigoplus_a(J_a\boxtimes_D E_i)\otimes U_a$ inside $\mathcal L$. The rank-one current
rule therefore maps $J_a\boxtimes_D E_i$ into the corresponding
parabolic in $A^{(a)}$. Multiplication by $J_{-a}$ gives the
inverse by associativity. After tensoring with $U_a$ and summing
over $a$, the product of $\mathcal L$ restricts to the required
multiplication on $Y_i$.

Explicitly the transverse lattice is obtained from
$\Z p_i\perp A_2$ by adjoining $p_i/3\mp b$, since
$p_2/3\equiv-p_1/3\bmod\sqrt2 A_2$. Its determinant is
$12\cdot3/9=4$. The added root and a simple system of $A_2$
with the appropriate signs span a root lattice of type $A_3$
and determinant four. The other longitudinal sheet has transverse
shift $p_i/2$, of squared norm three and order two in the
discriminant group. This is the class $\omega_2$, proving
\eqref{d4:voa}.

The two indices can be computed on the neutral sheet. Indeed each of the three translates has the same
Frobenius--Perron dimension. Put $t=2+\sqrt3$. The rank-one
lattice index in the split parabolic is $1+t$ by the proof of
Lemma~\ref{lem:physical-root-generation}. Thus
\[
 [A:D]_{\rm FP}=(1+t)(1+t+t^2),\qquad
 [A:E_i]_{\rm FP}=1+t,\qquad [E_i:D]_{\rm FP}=1+t+t^2 .
\]
These give the stated indices.

The same lemma gives $E_1\cap E_2=D$. Tensoring with the
invertible $J_a$ preserves intersections, so the intersection
in sector $a$ is precisely $J_a\otimes U_a$.
For the join, the lattice restriction has length four over $D$,
with multiplicities $1,2,1$ from the three partitions of $3$.
Each $E_i$ has length at least two, so $E_1+E_2$ has length at
least three. If the generated subalgebra in $A$ were proper,
it would equal $E_1+E_2$. In particular the quotient by this sum
would be a right $E_1$-module. Its Frobenius--Perron dimension
in the fusion category of $E_1$-modules would be
\[
 \frac{(45+25\sqrt3)-2(10+5\sqrt3)+1}{10+5\sqrt3}
       =\frac{7+4\sqrt3}{5}.
\]
This is impossible since its field norm is $1/25$. Thus the
neutral join contains $A\otimes V_{A_2}$. Multiplication by
the graph currents supplies every glue sector of $\mathcal L$.
\end{proof}

Theorem~\ref{d4:main} identifies the ribbon categories of both
intermediates.

\subsection{The complementary lattice for the mass-one centre}
\label{extra:co}
At mass one a complementary lattice removes the entire pointed
factor, leaving the centre of the Yang--Lee boundary $\cF^-_{N-1}$ of
Theorem~\ref{thm:k3}. We give the construction with $N$ coordinates, so that the root rank is
$N-1$. The hypothesis on the marked embedding and its conformal
vector is retained below.

\paragraph*{Cancellation of the pointed factor.}
Put $D=V_{N,3}$, $Q=A_{N-1}$ and
$s=8(\lfloor N/8\rfloor+1)$. In $L=D_s^+$ take $Q$ on the first
$N$ coordinates, write $K=Q^\perp\cap L$ and take $\mu_j\in K^*/K$ paired with $-\omega_j+Q$ in $L/(Q\perp K)$ for $j\in P/Q$. Let $\kappa=0$ for odd
$N$. For even $N$, let $\kappa$ vanish on the first $N$ coordinates
and alternate $\frac12,-\frac12$ on the remaining coordinates.
The current $J_j$ is placed in $V_{Q-\omega_j}$.
We use the following marking. The equivalence of
Theorem~\ref{thm:k3} sends $J_j=M_j$ to $(j,\one)$ and the
lattice algebra, with its multiplication, to $\one\boxtimes I(\one)$,
where $I$ is right adjoint to $Z(\cF^-_{N-1})\to\cF^-_{N-1}$.
Use the actual current inclusions with their lattice products and
the diagonal constituents of Theorems~\ref{thm:KL}
and~\ref{thm:cutinduction}. We require stress
$\omega_Q+\rho(-2)\one+\partial^2 u$ with $u$ of shifted weight zero.
In the construction of Theorem~\ref{thm:cutinduction} the two-slot
correction has this form, the column lifts commute with translation,
and the terminal stress correction is again a double derivative.
The extra mass-one hook affects only the cubic. The weight-one
zero modes used in matching preserve this form by skew symmetry
(the energy and translation terms cancel). For another realization
this condition is retained separately from equality of Hamiltonians.
With this marking the extension is
\begin{equation}\label{extra:glue}
 B^0_{N-1}=\bigoplus_{j\in P/Q}J_j\otimes V_{K+\mu_j}^{(\kappa)}
 \ \subset V_L,\qquad
 \Rep B^0_{N-1}\simeq_{\rib}Z(\cF^-_{N-1}).
\end{equation}

Indeed the nonempty tail of length $m=s-N$ excludes half-integral
vectors from the span of $Q$, so $Q$ is primitive. Unimodularity
identifies the opposite discriminant forms. One can take
$\mu_j=((-j/N)^N,(j\bmod2),0^{m-1})$ for $0\le j<N$, since $-\omega_j+\mu_j\in L$.
Also $\rho+\kappa\in L$ (in the even case its coordinates are
half-integral with sum zero), so $\kappa\in K^*$ and $2\kappa\in K$.
Pairing these two lattice vectors shows that the complementary
pivotal character $e^{-2\pi i(\kappa,\mu_j)}$ is $(-1)^{(N-1)j}$.
Thus both the braiding form and the twist cancel on the graph.

The shifted lattice factor is regular and self-contragredient
\cite[Theorems~4.1 and~4.4]{DMshift}. Its intertwining operators
and braiding are unchanged, with twist computed using the shifted
energy. The products in $V_L$ close by the current marking. They
are nonzero on every pair of summands, hence isomorphisms on their
fusion products. The graph algebra is connected and separable
(average the inverse products over the $N$ decompositions of each
charge). Its dimension $N$ makes it Lagrangian in the two pointed
factors. Local modules therefore leave precisely the centre in
\eqref{extra:glue}, by the extension correspondence \cite[Theorem~3.65]{CKM}.
The ambient algebra is induced from the neutral lattice algebra.
Multiplication by each current identifies its free translate with
the corresponding lattice coset by adjunction and simplicity.
Associativity identifies the induced products, so the ambient
extension corresponds to $I(\one)$ as an algebra.

For regularity restrict a weak module to the regular tensor product
base, using Theorem~\ref{thm:marked-rational}. Each simple base
summand generates a finite sum of ordinary base modules. Its
translates have only one possible simple type per charge and
intertwiner multiplicity one. Indeed projection to the isotypic
copies gives a single multiplicity vector, of finite support by
evaluating one nonzero coefficient. Associativity closes this sum.
These finite modules are semisimple by separability and locality,
so the weak module is a sum of ordinary simples. The regular
extension module is simple by connectedness, and its contragredient
contains the base vacuum, hence is isomorphic to it by induction.

For the grading, odd $N$ gives an unshifted complement. For even
$N$, put $\epsilon_i=2\kappa_{N+i}$. At momentum $(c^N,y)\in K$
the energy is
\[
 \tfrac12 Nc^2+\tfrac12\sum_i y_i(y_i-\epsilon_i).
\]
It is nonnegative on integral vectors and at least $(N-m)/8$ on
half-integral ones. Only $N=2$ needs a check. The possible minima
$-1/2$ have $c=\pm1/2$ and $y$ equal to the tail of $\kappa$,
of odd total sum, and the next energy is nonnegative. For even $N$ in a nonzero
charge the sum is bounded below by
$(N^2-1)/(2N)-m/8\ge0$ from the current weights and completion
of the square. Thus the extension is of CFT type for odd $N$,
whereas $e^{2\kappa}$ gives an additional weight-zero state for even $N$.

For $N=3$ the five tail coordinates give $D_5$ roots and adjoining
$-\tfrac12(1,\ldots,1)$ to the standard simple roots gives $E_6$
of determinant three, hence all of $K$. Thus $A_2\oplus E_6\subset E_8$
gives the mass-one centre realization $B^0_2$ of central charge
$-22+6=-16$. This example removes the pointed
factor by extending the algebra. The odd-square criterion in
Theorem~\ref{thm:witt} concerns the entire category before extension.

\paragraph*{The mass-two comparison.}
For the twelve-object neutral boundary the three-fermion centralizer
has rank eighteen by Proposition~\ref{prop:N3k4}. Write $D=V_{3,4}$
and $\mathcal K$ for this factor in $\Rep D$. The graph extension $H$
cancels the two opposite order-three factors, so $\Rep H\simeq\mathcal K$.
Under this equivalence $Y_i|_H$ is the connected \'etale algebra
$B=E_i|_D$ in $\mathcal K$. Indeed $E_i$ lies in the neutral lattice
restriction and Proposition~\ref{prop:D4rankten} constructs $Y_i$
by free graph induction from $E_i\otimes V_{A_2}$, with its multiplication.

For simple $X\in\mathcal K$ and simple local $B$-module $L$ put
$b_{XL}=[L|_D:X]$. In
$Z(\mathcal K_B)\simeq\mathcal K\boxtimes(\mathcal K_B^{\loc})^{\rev}$
\cite[Corollary~3.30]{DMNO}, the right adjoint of forgetting applied
to the unit contains $X^*\boxtimes L$ with multiplicity $b_{XL}$,
by free-module adjunction. Its endomorphism dimension is
$\operatorname{rank}(\mathcal K_B)$ by the induction formula
\cite[Proposition~9.2.2]{EGNO}. Thus the rank is $\sum_{X,L}b_{XL}^2$.

Since $B$ is neutral, the $B$-modules in $\mathcal K$ are exactly
the charge-zero summands of the category of $E_i$-modules in
$\Rep D$, and the same holds for local modules.
Apply Lemma~\ref{lem:actual-onebox} and Part~II, \S8.1.5, to the
charge-zero labels of Theorem~\ref{thm:fifty-four}, reversing the
diagram for the other parabolic. Each removal has multiplicity one.
At the fixed coset the three partitions of $3$ give $1+2+1$ removals
to two labels. On the wall the two partitions of $2$ each give one
removal from the repeated state and one from the singleton, reaching
one common and two distinct labels. Each of the five transposition
records has a single fixed state and each three-cycle record has none.
The remaining record and the distinguished removed state recover the
original multiset, so different records stay distinct.
Thus there are $4+4+5=13$ simple modules, of which $2+3+5=10$ are local.

\subsection{The rank-ten category in the charged \texorpdfstring{$D_4$}{D4} lattice}\label{fc:d4}
We now return to the two extensions in
Proposition~\ref{prop:D4rankten}. A common list of twists
would not determine their ribbon categories. Instead we
identify the two orders of condensation of a single algebra.
One order comes from the intermediate lattice. The other gives
a description by quantum groups, with a specified Galois
conjugation.

\subsubsection{The two intermediate extensions}
Recall the decomposition \eqref{d4:voa} of $Y_i$ in Proposition~\ref{prop:D4rankten}, with
$F=V_{2,4}$ and $I$ its current. Both transverse lattices have
background class $\omega_2$ in $A_3^*/A_3$.

Write $\mathcal S=\mathcal C(SU(2)_{10})$ and
$\mathcal I_3=\mathcal C(SU(2)_2)$, with their usual positive
spherical structures. Their order-two invertibles are $g=[10]$
and $\psi=[2]$, where $[j]$ denotes the simple of highest weight $j$. Let
\begin{equation}\label{d4:named}
 \mathcal E=(\mathcal S\boxtimes\mathcal I_3)^
 {\loc}_{\one\oplus(g\boxtimes\psi)}.
\end{equation}
The algebra in this formula is the regular algebra of the indicated
boson, not just its underlying two-term object.

\begin{theorem}\label{d4:main}
Choose an automorphism $\sigma$ of $\overline{\mathbb Q}$ with
$\sigma(\zeta_{48})=\zeta_{48}^{-5}$. Apply it to all associator,
braiding, algebra, duality and pivotal coefficients of
\eqref{d4:named}. For both actual intermediates there is a ribbon
equivalence
\[
                         \Rep(Y_i)\simeq\sigma(\mathcal E).
\]
It sends the descended current $I\boxtimes\one$ to the class of
$g\boxtimes\one$, the unique nontrivial invertible. The construction
is by explicit changes of order of condensation and a marked
Ising tensor equivalence. It includes the multiplication, associators,
braiding and physical pivotal structure.
\end{theorem}

The comparison uses the classification of the four half-$E_6$
tensor categories and the classification of braided Ising
categories. The functors below also specify the images of the
fermions and of the algebra multiplications.

\subsubsection{Maps for condensation in stages}\label{d4:stages}

To compare the two orders of condensation we identify local modules over the larger algebra before and after extension by the smaller one. Let
$A\subset B$ be connected commutative separable algebras in a braided
fusion category $\mathcal D$, with trivial twist. A local right
$B$-module $(M,r_M)$ restricts to a local right $A$-module; the same
map $r_M$ factors through $M\otimes_A B$ and gives a local
$B$-module internal to $\mathcal D_A^\loc$. Conversely an internal
$B$-action composes with the quotient $M\otimes B\to M\otimes_A B$
to give the original action. These operations are inverse on objects
and on module maps.

The tensorator is the identity induced on the common balanced
quotient of $M\otimes N$: both constructions impose precisely the
$B$-balance relation. It sends $[m\otimes n]$ to $[m\otimes n]$ in
an element notation for the quotient. The unit is the same regular
module $B$. The pentagon and triangle commute because every route
is induced from the same map on the unbalanced tensor product.
Locality makes the ambient braiding descend to these quotients;
the two induced braidings and twists therefore agree. This describes
the full ribbon equivalence for condensation in stages.

We also use the following harmless choice of algebra coordinates.
For a fixed isotropic pointed subgroup, any two commutative
multiplications on its regular object with all products nonzero
are isomorphic. Their ratio is a symmetric normalized two-cocycle,
and hence a coboundary over $\overline{\mathbb Q}^{\times}$. For
$K=\langle a,b\rangle\cong(\Z/2)^2$, set
$c=m_{\rm old}/m_{\rm new}$ in fixed scalar product coordinates.
An explicit diagonal isomorphism is obtained by choosing
\[
 \lambda(a)^2=c(a,a),\qquad \lambda(b)^2=c(b,b),\qquad
 \lambda(a+b)=\frac{\lambda(a)\lambda(b)}{c(a,b)},\qquad
 \lambda(0)=1.
\]
The cocycle and symmetry equations give all remaining products.
Transport a module action through this diagonal algebra isomorphism.
It induces the identity on underlying objects and maps, with the
balanced-quotient tensorator just described. Thus changing the
generators of an isotropic subgroup below does not discard a
multiplication or introduce an untested associator.

In fact both rank-four regular algebras below admit the same
explicit coordinates. In the product of three order-two subcategories generated by individual fermions
write $a=(1,1,0)$, $b=(1,0,1)$, after permuting factors when
necessary. For the basis element $e_{x,y}$ of $a^xb^y$, use
\begin{equation}\label{d4:totalmultiplication}
 e_{x,y}e_{x',y'}=(-1)^{yx'}e_{x+x',y+y'},
 \qquad x,y,x',y'\in\Z/2.
\end{equation}
The ambient braiding on these labels is
$(-1)^{xy'+yx'}$, so this multiplication is commutative in the
braided sense and associative. In particular the product on
$c=ab$ has $e_c^2=-1$; rescaling its basis by $i$ identifies
its two-term subalgebra with the convention $e_c^2=1$.
These phases must be transported in the change of stages.
They are retained by the algebra-isomorphism functors above.

All the algebras condensed here have dimension two or four. Module
traces are the ambient traces divided by the algebra dimension.
The successive divisions equal the single division by the total
algebra dimension. Thus the stage equivalences also preserve the
induced pivotal structures. These statements remain valid after
Galois conjugation; positivity is not required there.

\subsubsection{The \texorpdfstring{$D_4$}{D4} category as a fermion condensation}

The rank-one algebra in each intermediate has a distinguished
fermion. Pairing it with the transverse lattice current gives
a boson. We first perform the condensation in the pointed
factors to identify the surviving three fermions.

Let $\mathcal H_-$ be the neutral half-$E_6$ boundary of
$F$, and $f\in Z(\mathcal H_-)$ its marked central fermion.
Applying the marked relative-centre description of Theorem~\ref{thm:relcentre} with the rank-one identification \cite[Theorem~12.2]{EReven} gives
\begin{equation}\label{d4:rankone}
 \Rep(F)\simeq
 (\mathcal P_K\boxtimes Z(\mathcal H_-))^
 {\loc}_{\one\oplus(2\boxtimes f)},
 \quad K=\Z/4,
 \quad q_K(x)=\ee{x^2/8},\quad \epsilon_K(x)=(-1)^x.
\end{equation}
Here $q$ is self-braiding, and the physical twist is $q\epsilon$.
The free-module marking sends $I$ to the class of
$2\boxtimes\one$, equivalently $0\boxtimes f$.
This identification is a statement about the current and
central functor, not a choice made from its twist.

The charged transverse category in \eqref{d4:voa} is
\[
 \mathcal P_J,\qquad J=\Z/4,\qquad
 q_J(y)=\ee{3y^2/8},\qquad \epsilon_J(y)=(-1)^y.
\]
Indeed $\omega_1^2=3/4$ in $A_3$ and the background class is
$\omega_2$, whose pairing with $\omega_1$ is $1/2$. Its
$\omega_2$-module is label $2$. The extension theorem and
\eqref{d4:voa} therefore give
\begin{equation}\label{d4:actualextension}
 \Rep(Y_i)\simeq
 (\Rep(F)\boxtimes\mathcal P_J)^
 {\loc}_{\one\oplus(I\boxtimes2)}.
\end{equation}
The nonzero product in the lattice fixes the regular order-two
algebra; the preceding coordinate argument identifies it with the
chosen algebra in this formula.

In $\mathcal P_K\boxtimes\mathcal P_J\boxtimes
Z(\mathcal H_-)$ the two stages \eqref{d4:rankone}--\eqref{d4:actualextension} amount to condensing the regular algebra of the subgroup generated by
\[
                         a=(2,0,f),\qquad b=(2,2,\one).
\]
Both generators and their product have self-braiding and physical
twist one. Their mutual monodromy is trivial. Condense $b$ first.
In the pointed factors its orthogonal subgroup and quotient are
\[
 b^\perp=\{(x,y)\in(\Z/4)^2:x+y\equiv0\pmod2\},\qquad
 b^\perp/\langle(2,2)\rangle\cong(\Z/2)^2.
\]
For
\[
                   u=[(2,0)],\qquad v=[(1,1)]
\]
the three nonzero classes $u,v,u+v$ have self-braiding $-1$.
The pivotal character $(-1)^{x+y}$ is identically one on
$b^\perp$. Thus this is the three-fermion ribbon category
$\mathcal P_{3F}$, with positive dimensions and with $u$ specified.
The image of $a$ is $u\boxtimes f$. The stage functors above prove
\begin{equation}\label{d4:actualrelative}
 \Rep(Y_i)\simeq
 (\mathcal P_{3F}\boxtimes Z(\mathcal H_-))^
 {\loc}_{\one\oplus(u\boxtimes f)}.
\end{equation}
This step uses the full physical pivotal character: using the
unshifted $A_3$ factor would give a different marking before
condensation.

\subsubsection{The quantum group description and the spherical structure}
The preceding equivalence involves the half-$E_6$ category
with the dimension character of the lattice boundary. To use
the quantum double description we must identify the conjugate
of the positive category with that character.

Let $\mathcal I_{11}=\mathcal C(\operatorname{Spin}(11)_1)$, with simple objects $\one,\psi,s$. As in $\mathcal I_3$, $\psi$ denotes the fermion. Their respective dimensions and
twists are $(1,1,\sqrt2)$ and $(1,-1,\ee{11/16})$. Bischoff's actual quantum-double construction
\cite[Corollary~4.7 and Example~5.4]{BischoffDoubles} supplies a ribbon
equivalence
\begin{equation}\label{d4:bischoff}
 Z(\mathcal H_+)
 \simeq(\mathcal S\boxtimes\mathcal I_{11})^
 {\loc}_{\one\oplus(g\boxtimes\psi)},
\end{equation}
where $\mathcal H_+$ is the indicated unitary half-$E_6$ category.
The centre's unique nonidentity invertible $f_+$ is the class of
$g\boxtimes\one$, equivalently $\one\boxtimes\psi$.

We fix the orientation in \eqref{d4:bischoff} categorically. The
local simple-current orbits in its right-hand side give the table
below. Labels $j$ refer to the integer labels $0,\ldots,10$ of
$SU(2)_{10}$; the fixed pair at $j=5$ resolves into two simples.
\[
\begin{array}{c|c|c}
 \text{representative}&\text{dimension}&\text{weight modulo one}\\\hline
 (0,\one),(10,\one)&1&0,1/2\\
 (2,\one),(8,\one)&1+\sqrt3&1/6,2/3\\
 (4,\one),(6,\one)&2+\sqrt3&1/2,0\\
 (1,s)&1+\sqrt3&3/4\\
 (3,s)&3+\sqrt3&0\\
 (5,s)_+,(5,s)_-&1+\sqrt3&5/12,5/12
\end{array}
\]
If $R$ is the noninvertible of $\mathcal H_+$, every noninvertible
in this table forgets with multiplicity one to $R$: compare the
coefficient of $\sqrt3$ in its positive dimension with
$d(R)=1+\sqrt3$. The invertibles forget with multiplicity zero.
The actual-centre indicator formula \cite[Theorem~4.1]{NS} then gives
\begin{equation}\label{d4:indicator}
 \nu_4(R)=
 \frac{(1+\sqrt3)(1+4\ee{2/3})+2(2+\sqrt3)+(3+\sqrt3)}
      {6+2\sqrt3}=1-i.
\end{equation}
For the physical category $\mathcal H_-$ the noninvertible simple, again denoted $R$, has $d(R)=1-\sqrt3$ and $\nu_4(R)=1+i$
by the rank-one theorem \cite[Theorem~12.2 and
Proposition~12.4]{EReven}. The half-$E_6$ classification
\cite[Theorem~1]{HH} has exactly four Galois tensor categories.
Their universal grading is trivial, because both $R$ and the
nonidentity invertible occur in $R^2$. Hence the pivotal structure
is unique, and the two displayed invariants identify the physical category as
\begin{equation}\label{d4:seedgalois}
       \mathcal H_-\simeq\sigma(\mathcal H_+),
       \qquad\sigma(\sqrt3)=-\sqrt3,\quad\sigma(i)=-i.
\end{equation}
The stipulated $\sigma(\zeta_{48})=\zeta_{48}^{-5}$ has these
restrictions. Any algebraic extension of it acts on the entire
tensor category; the four-category classification makes the
result independent up to tensor equivalence of the extension
chosen. This is the choice of spherical structure in the
marked boundary theorem of Part~II.

The equivalence \eqref{d4:seedgalois} induces a ribbon equivalence
of centres. It preserves the specified central fermion: that
invertible lift is unique since the half-$E_6$ category's universal grading is
trivial. Equivalently it is the unique nonidentity invertible of
the centre. The order-two algebra marking can therefore be
transported, not merely its simple-object name.

\subsubsection{The change of Ising category}
The next condensation preserves the fermion and changes the
twist of the noninvertible object. Tracking this object gives
an explicit functor between the two Ising descriptions.

\begin{lemma}\label{d4:ising}
For the distinct fermions $u,v$ chosen above,
\[
 (\mathcal I_{11}\boxtimes\mathcal P_{3F})^
 {\loc}_{\one\oplus(\psi\boxtimes u)}
 \simeq\mathcal I_3
\]
as positive ribbon categories, sending the class of
$\psi\boxtimes\one$ to $\psi$.
\end{lemma}
\begin{proof}
Put $A=\one\oplus(\psi\boxtimes u)$ and let $p(X)\in\Z/2$
be the Ising grading in $\mathcal I_{11}$, with $p(\one)=p(\psi)=0$ and $p(s)=1$. The two
monodromy signs cancel on $X\boxtimes v^{p(X)}$, so free
induction gives a local $A$-module. On
$\langle v\rangle\simeq\mathrm{Vec}_{\Z/2}$ we take the
trivial associator. The self-braiding of $v$ is $-1$.
The functor
\begin{equation}\label{d4:isingfunctor}
 X\longmapsto \bigl(X\boxtimes v^{p(X)}\bigr)\otimes A
\end{equation}
has tensorator given by the multiplication
$v^p\otimes v^q\to v^{p+q}$ and the free-module tensorator.
For example, the latter sends the balanced class of
$(x\otimes a)\otimes(y\otimes b)$ to
$(x\otimes y)\otimes m_A(a\otimes b)$, with the ambient braiding
moving $a$ past $y$. Associativity of the pointed multiplication
and $m_A$ proves its pentagon and unit equations.

Adjunction shows that it is fully faithful on simples: the second
summand in
$\operatorname{Hom}(X\boxtimes v^p,
 (Y\boxtimes v^q)\otimes A)$ is zero because
$u\notin\langle v\rangle$. Its three simple images have dimensions
$1,1,\sqrt2$, so exhaust the local category of dimension four.
On homogeneous objects the induced braiding is
\[
                       c'_{X,Y}=(-1)^{p(X)p(Y)}c_{X,Y}.
\]
Thus \eqref{d4:isingfunctor} is a braided tensor equivalence from
this sign-modified Ising category, with unchanged associator.
The positive pivot is unchanged and the twist of $s$ becomes
$-\ee{11/16}=\ee{3/16}$.

The same comparison determines the associator and both
braiding eigenvalues. In the explicit gauges of \cite[Appendix~B,
Remarks~B.6, B.17 and Corollary~B.16]{DGNO}, both this category
and $\mathcal I_3$ have parameter $\lambda=-\sqrt2$ and
\[
 F^{sss}_s=\frac1\lambda
    \begin{pmatrix}1&1\\1&-1\end{pmatrix},\qquad
 R^{ss}_{\one}=\ee{5/16},\qquad R^{ss}_{\psi}=\ee{1/16},
 \qquad R^{\psi s}_s=R^{s\psi}_s=i.
\]
The remaining nontrivial associators are
$F^{\psi^a s\psi^b}_s=(-1)^{ab}$ and
$F^{s\psi^a s}_{\psi^b}=(-1)^{ab}$; the pointed braiding is
$(-1)^{ab}$. All other associators are the identity in that
gauge. The positive spherical structure has the DGNO sign
$\epsilon=-1$, so $d(s)=\epsilon\lambda=\sqrt2$ and
$\theta_s=\epsilon\zeta^{-1}$ for $\zeta=R^{ss}_{\one}$.
The identity on these common skeleta gives the
specified ribbon equivalence. Composing it with
\eqref{d4:isingfunctor} proves the lemma with full tensor data.
\end{proof}

\subsubsection{The two orders of condensation}
It remains to identify the algebra in the product of the three
factors. We keep the two generating currents visible, since
changing the order of condensation also changes the representative
of the surviving current.

Before Galois conjugation work in
$\mathcal S\boxtimes\mathcal I_{11}\boxtimes\mathcal P_{3F}$.
Combining \eqref{d4:bischoff} with condensation of $u\boxtimes f_+$ as in \eqref{d4:actualrelative}, we obtain a second regular algebra. In these three factors its generators are
\[
                    a=(g,\psi,0),\qquad b=(g,\one,u).
\]
Its third nonidentity element is $c=ab=(\one,\psi,u)$.
All three are bosons and their mutual monodromies are trivial.
Use the same total multiplication \eqref{d4:totalmultiplication},
now condensing $c$ first, with the specified basis change if its
square is normalized to one. Lemma
\ref{d4:ising} identifies this first local category with
$\mathcal S\boxtimes\mathcal I_3$. The remaining generator $a$
becomes $g\boxtimes\psi$. The second stage is exactly
\eqref{d4:named}. We have proved a ribbon equivalence
\begin{equation}\label{d4:unitaryidentity}
 (\mathcal P_{3F}\boxtimes Z(\mathcal H_+))^
 {\loc}_{\one\oplus(u\boxtimes f_+)}
                         \simeq\mathcal E.
\end{equation}

A $Y_i$-module restricts to a local algebra module
in \eqref{d4:actualextension}. Use \eqref{d4:rankone} and restrict
its action to the two generators $a,b$ of the first total algebra.
Reorder the stages to obtain \eqref{d4:actualrelative}. Transport
the central factor and its action by \eqref{d4:seedgalois} and the $\sigma$-conjugate of \eqref{d4:bischoff}. The resulting module over the second total
algebra is unchanged while its action is first restricted to
$\langle c\rangle$. Apply the inverse of the explicit Ising
functor \eqref{d4:isingfunctor} in the conjugate gauge, retaining the residual $\langle a\rangle$ action. This gives an object of $\sigma(\mathcal E)$. On a morphism perform the same
restrictions and transport; every step preserves the underlying
module map. Inverse operations give a quasi-inverse.

Each stage tensorator is the balanced-quotient identification of
Section~\ref{d4:stages}, composed with the stated central and Ising tensorators.
Their unit constraints are the corresponding algebra units.
Consequently their composite obeys the pentagon and preserves the
braiding. The trace divisions and inherited twists show that it
preserves the pivotal structure as well. The current represented
by $I\boxtimes\one$ becomes $u\boxtimes\one$, hence
$\one\boxtimes f_+$, and finally $g\boxtimes\one$.

All structures admit algebraic coordinates. Apply $\sigma$ to
every defining map, including multiplication, separability
splittings, associators, duality maps and the comparison tensorators.
The polynomial coherence and locality identities remain valid.
Balanced tensor products can be formed by separability idempotents,
which are taken to their Galois conjugates. Thus Galois conjugation
commutes with all the stages used here. Since $\mathcal P_{3F}$ has
rational ribbon coordinates, it is fixed. Equations
\eqref{d4:actualrelative}, \eqref{d4:seedgalois} and
\eqref{d4:unitaryidentity} prove Theorem~\ref{d4:main}.

\begin{remark}[Scope of the comparison]\label{d4:scope}
The equivalence in Theorem~\ref{d4:main} concerns the ribbon
categories. The two embeddings in $\mathcal L$ are distinct by
Proposition~\ref{prop:D4rankten}. Whether the algebra objects
are isomorphic over the fixed $H$ is a separate question.
\end{remark}

\subsection{Weyl orbifolds of the standard lattice}\label{sec:weyl-orbifold}

The permutation group used to label the sectors of the modular
matrices also acts on the unshifted lattice algebra. This
action gives an orbifold. We determine the associator class
of the pointed category of twisted $V_Q$-modules graded by the twisting permutations, where $Q=A_{N-1}$ for odd $N$, and then examine
what happens to the action under the Flohr shift.

Let $Q=A_{N-1}$, $P=Q^*$, and give $V_Q$ its standard positive
lattice conformal vector. The permutation subgroup $S_N\subset PGL_N$
acts through the affine level-one realization. It fixes every module
label, since $w\lambda-\lambda\in Q$ for $\lambda\in P$.
The fixed VOA is strongly rational by
\cite[Theorem~1.4]{RiesenFiniteOrbifolds}. The pointed-orbifold theorem
\cite[Theorem~4.1 and Corollary~4.1]{GannonRiesenOrb} therefore applies
to this conformal action.

\begin{theorem}[The standard odd-slot Weyl orbifold]\label{thm:standard-weyl-cocycle}
For every odd $N\ge3$ there is a ribbon equivalence
\[
 \Rep(V_{A_{N-1}}^{S_N})\simeq_{\rm rib}
 \mathcal P_{A_{N-1}}\boxtimes Z(\mathrm{Vec}_{S_N}^{\nu_N}),
\]
where $\mathcal P_{A_{N-1}}=\Rep(V_Q)$ has the positive lattice marking, $\nu_N$ is the associator on the permutation factor and
\begin{equation}\label{eq:standard-weyl-cocycle}
 [\nu_N]=-c_2(\operatorname{sgn}_{\C}\otimes\C^N)
 =-c_2(\C^N)+\left(\frac{N-1}{2}\bmod2\right)c_1(\operatorname{sgn}_{\C})^2.
\end{equation}
Here $\C^N$ is the permutation representation and
$H^4(BS_N;\Z)\cong H^3(S_N;U(1))$ is normalized by the cyclic
cocycles in \cite[(2.13)]{EGTwistedDoubles}. The class has order six
for $N=3$ and twelve for odd $N\ge5$.
The category has Frobenius--Perron dimension $N(N!)^2$; its rank
at $N=3$ is twenty-four.
\end{theorem}

\begin{proof}
There are two parts to the calculation. The odd order of the
lattice discriminant group separates the lattice and permutation
factors. The remaining cohomology class is detected by a small
number of cyclic restrictions, which we obtain from fixed
sublattices.

By the pointed-orbifold theorem the crossed category of twisted $V_Q$-modules is $\mathrm{Vec}_{\Gamma}^{\omega}$, where
$1\to P/Q\to\Gamma\to S_N\to1$ is central. For odd $N$ the
two-primary abelianization and Schur multiplier of $S_N$ give
$H^2(S_N;\Z/N)=0$, and the splitting is unique because
$\operatorname{Hom}(S_N,\Z/N)=0$.
The integral K\"unneth formula in degree four has no mixed terms:
$H^1(BS_N;\Z)=0$ and $H^2,H^3(BS_N;\Z)$ are two-primary.
The lattice metric on $\Z/N$ is realized by a bicharacter, so its
ordinary associator is trivial. Hence $\omega$ is inflated from
a unique class $\nu_N$ on $S_N$.

The centralizer theorem of \cite{GannonRiesenOrb} identifies
the orbifold with the centralizer of the reverse lattice category
in $Z(\mathrm{Vec}_{\Gamma}^{\omega})$.
The reverse lattice factor has odd order, whereas the invertibles
of $Z(\mathrm{Vec}_{S_N}^{\nu_N})$ are the two linear characters
of the centreless group $S_N$. It therefore lies entirely in
$Z(\mathrm{Vec}_{\Z/N})$. In this hyperbolic metric group a generator
$(u,v)$ of the reverse lattice factor has
$uv=-(N-1)/2\pmod N$. Both coordinates are units, and its perpendicular
is generated by $(u,-v)$, with the original lattice metric.
This proves the asserted categorical factorization. The positive
categories have their canonical spherical structures, so the
equivalence is ribbon. It remains to identify the associator.

\emph{Cyclic restrictions.}
For $g\in S_N$ of order $m$, let $P_g$ be its permutation matrix. The signed lift
$\varrho(g)=\operatorname{sgn}(g)P_g$ lies in $SU_N$. After inner
conjugation choose a Cartan logarithm $h$ with
$e^{2\pi i h}=\varrho(g)$, $\sum_i h_i=0$ and $mh\in Q$.
Then $g$ fixes the oscillators and acts on $e^q$ by
$e^{2\pi i(h,q)}$. Consequently its fixed VOA is literally $V_{L_0}$,
where
\[
 L_0=\{q\in Q:(h,q)\in\Z\},\qquad
 [Q:L_0]=m,\qquad L_0^*=P+\Z h.
\]
The character has exact order $m$, since a nonidentity permutation
matrix is not scalar.
The extension algebra $A=\bigoplus_{q\in Q/L_0}V_{q+L_0}$
has pointed module group $(P+\Z h)/Q$: free induction of every
lattice simple has endomorphism space $\C$, labels coincide
precisely modulo $Q$, and separability exhausts the modules.
The grading is the monodromy character on $Q/L_0$, so $h+Q$ lies
over the chosen generator, up to inversion.
The global splitting selects over $g$ an order-$m$ simple represented
by $h+\lambda$, with $\lambda\in P$ and $m\lambda\in Q$.

In the category of $A$-modules in $\Rep(V_{L_0})$, central induction of $V_{h+\lambda+L_0}$ gives an actual central
object with this underlying simple and twist
$\theta=e^{\pi i(h+\lambda,h+\lambda)}$.
Restrict its half-braiding to the cyclic tensor subcategory generated
by that simple, with the inherited pivotal structure and unchanged
twist. The generator-flux formula
\cite[(2.13)--(2.14)]{EGTwistedDoubles} gives
$\theta^m=e^{2\pi i r_g/m}$, where $r_g$ represents
$\nu_N|_{\langle g\rangle}$ in $\Z/m$.
The cross term disappears because $(mh,\lambda)\in\Z$.
The odd lattice quadratic form
$q(j)=\exp(2\pi i(N-1)j^2/(2N))$ satisfies
$q(\lambda)^m=1$ when $m\lambda\in Q$. Hence
\begin{equation}\label{eq:standard-weyl-cyclic-value}
 r_g=\frac12\sum_i(mh_i)^2
     =-\sum_{i<j}(mh_i)(mh_j)
     =-c_2(\varrho)|_{\langle g\rangle}\pmod m.
\end{equation}
The half-sum is integral since $Q$ is even. Reversing the cyclic
grading generator leaves this calculation unchanged. This computes
an actual central lift, including at orders dividing $N$.

\emph{Detection of the class.}
The cyclic restrictions determine the entire class. Put
$p=-c_2(\C^N)$, $a=c_1(\operatorname{sgn}_{\C})^2$ and
$b=\beta w_3(\R^N)$, with $\beta$ the integral Bockstein.
On each cyclic subgroup let $u$ be the first Chern class of its weight-one character, $\bar u$ its reduction modulo two and $x$ the degree-one sign class for even order. The restrictions, in units of $u^2$, are
\[
\begin{array}{c|c|ccc}
g&m&p&a&b\\\hline
(12)&2&0&1&0\\
(123)&3&1&0&0\\
(1234)&4&1&0&2\\
(12)(34)(56)&2&1&1&1.
\end{array}
\]
The first two columns follow from the permutation eigenweights.
For $b$, a four-cycle splits over the reals as a trivial line,
a sign line and an oriented plane, giving
$\beta(x\bar u)=2u^2$; three transpositions give
$\beta(x^3)=u^2$.
The orders of $H^4(BS_N;\Z)$ are $6,24,48$ for $N=3,N=5,N\ge7$,
respectively \cite[\S4.8]{EGTwistedDoubles}.
For $N=3$, the first two rows give a surjection onto
$\Z/2\oplus\Z/3$; for $N=5$, the first three give one onto
$\Z/2\oplus\Z/3\oplus\Z/4$. For $N\ge7$, $b+6p$ has detector
vector $(0,0,0,1)$, and together with $p,a$ generates the full
product of orders $2,3,4,2$. The matching orders prove injectivity
in every case. Thus \eqref{eq:standard-weyl-cyclic-value} determines
$\nu_N=-c_2(\varrho)$ globally, with no undetected two-primary term.

Writing $\ell=c_1(\operatorname{sgn}_{\C})=c_1(\C^N)$ gives
$c_2(\C^N\otimes\operatorname{sgn}_{\C})
=c_2(\C^N)+((N-1)+\binom N2)\ell^2$.
Since $\ell^2$ has order two, this is
\eqref{eq:standard-weyl-cocycle}. The detector values are
$(N-1)/2\pmod2$, $1\pmod3$, $1\pmod4$ and $(N-3)/2\pmod2$,
giving the stated orders. The centralizer dimension is $N(N!)^2$.
At $N=3$, the twisted double has rank $3+2+3=8$ (the two nontrivial
centralizers are cyclic), and the lattice factor has rank three.
\end{proof}

\begin{proposition}[The shifted-conformal comparison]\label{prop:weyl-shifted-obstruction}
No lift of a nonidentity Weyl lattice isometry preserves a conformal
vector on $V_{\sqrt M Q}$ with the marked Flohr Hamiltonian
$L_0^{\rm lat}-\sqrt M\rho(0)$, where $\rho$ is the Weyl vector.
\end{proposition}
\begin{proof}
The state $e^{\sqrt M\alpha}$ for a root $\alpha$ has weight
$M-M(\rho,\alpha)$; its Weyl transform has weight
$M-M(\rho,w\alpha)$. Preservation on all roots forces
$w^{-1}\rho=\rho$, hence $w=1$ because the Weyl vector is regular.
In particular a simple reflection sends a weight-zero root state
to one of weight $2M$. The zero-mode-trivial corrections to the
marked stress tensor leave this obstruction unchanged.
\end{proof}

The distinction between the two conformal structures is thus
already visible on the root states. For the shifted inclusion
the lattice multiplication nevertheless provides a specified
algebra object. At mass one its image in the centralizer of the
currents is Lagrangian. We next fix this centralizer and ask
which other objects admit such a multiplication.

\Needspace{9\baselineskip}
\section{From modular invariants to full centres}\label{main:C5}
\label{paperVIII:sec:introduction}
At mass one the image of the lattice algebra in
$Z(\cF^-_{N-1})$ is $I(\one)$, where $I$ is right adjoint to the forgetful functor to $\cF^-_{N-1}$. This is the full centre of the regular module category. Even in three slots there are
two other possibilities for the underlying object of a full
centre. How can we recognize them from the modular matrices,
and what must be added to obtain a multiplication?

The modular equations give a finite list of multiplicity
vectors. Two scalar products then determine the ranks of the
proposed module category and its Morita dual. In four slots
these ranks already distinguish the nine vectors. They do
not decide existence. For example, one of the nine has the
action matrices of a based module of rank six, but no choice
of associativity maps gives a module category with those
matrices.

\subsection{Lagrangian algebras of the centralizer}\label{sec:lagrangian}
We begin with the centralizer for arbitrary coprime mass.
The restriction on the mass permits us to separate the lattice
charges from the currents. It also makes explicit the choice
of square root in the modular equations.

Put $r=N-1$ and $M=k-2$. Assume $\gcd(M,N)=1$ and write
$\cR=\Rep(V_{N,k})\simeq\mathcal J\boxtimes\mathcal K$ as in Proposition~\ref{prop:pointed}, with $\mathcal J$ generated by the simple currents and $\mathcal K=\mathcal J'$. Index vectors by the simples $Z_i$ of $\mathcal K$. A \emph{Lagrangian vector} of
$\mathcal K$ is a nonnegative integral vector $z$ with
$z_{\one}=1$, $Sz=z$ and $\theta z=z$, using the positive real
square root of the global dimension. A Lagrangian algebra means
a connected \'etale algebra of Frobenius--Perron dimension
$\sqrt{\FPdim\mathcal K}$. We justify the passage from algebras
to vectors for this particular ribbon structure below.

\begin{proposition}\label{prop:lagrangian}
Let $\gcd(M,N)=1$. Every Lagrangian algebra in $\mathcal K$
has a Lagrangian vector. Moreover the following statements hold.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item In the Witt group $[\mathcal K]=[(Q/MQ,q_M)]$.  Hence $\mathcal K$ is a Drinfeld centre, equivalently contains a Lagrangian algebra, if and only if $(Q/MQ,q_M)$ has a Lagrangian subgroup.  This holds if $M$ is a square, and fails if $r$ is odd and $M$ is not a square.
\item Let $k=3$.  Then $\mathcal K\simeq Z(\cF^-_r)$, the lattice algebra is a Lagrangian algebra in $\mathcal K$ with multiplicities $\dim\pi$ on the labels $(\rho+Q,\pi)$, and isomorphism classes of Lagrangian algebras in $\mathcal K$ correspond bijectively to equivalence classes of indecomposable $\cF^-_r$-module categories $\mathcal M$. If the full centre $L_{\mathcal M}$ of $\mathcal M$ has multiplicity vector $z$, then
\[
 \operatorname{rank}\bigl(\cF^-_r\bigr)^*_{\mathcal M}=\sum_iz_i^2,\qquad\operatorname{rank}\mathcal M=\sum_iz_ia_i,
\]
where $a$ is the multiplicity vector of the lattice algebra.
\item Let $L$ be a Lagrangian algebra in $\mathcal K$ with multiplicities $z$, and $\mathcal D$ a fusion category with $Z(\mathcal D)\simeq\mathcal K$ and $I(\one)\cong L$, where $I$ is now right adjoint to the forgetful functor for $\mathcal D$.  Then $K_0(\mathcal D)\otimes\C\cong\bigoplus_i\operatorname{Mat}_{z_i}(\C)$; the forgetful functor $F\colon\mathcal K\to\mathcal D$ maps $K_0(\mathcal K)$ into the centre of $K_0(\mathcal D)$, and
\[
 \dim\Hom_{\mathcal D}(FZ_i,FZ_j)=G_{ij}:=\sum_lN_{jl}^{\ \ i}z_l .
\]
If $z_i\le1$ for all $i$, then $K_0(\mathcal D)$ is commutative
and the classes $FZ_i$ span $K_0(\mathcal D)\otimes\Q$.
Consequently the forgetful multiplicity matrix
$b_{ij}=[FZ_i:X_j]$ determines all products, where $X_j$ ranges
over the simples of $\mathcal D$. In particular, uniqueness of
the nonnegative integral factor $G=bb^{\mathsf T}$ with
$\sum_i z_i^2$ columns and $b_{\one}=e_{\one}$, up to column
permutation, suffices to determine the based ring.
\end{enumerate}
\end{proposition}

\begin{proof}
There are three points to check. Witt cancellation decides
existence, the spherical structure determines the signs in the
modular equations, and the induction of the unit distinguishes
the two ranks. We first check the signs, using the order
condition in (1).

\emph{The ribbon normalization.}
The restriction to $\mathcal K$ of the dimension sign used in
Section~\ref{detail:pointed-witt-detection} is trivial, since it is
monodromy with a current. Thus any extension of $t\mapsto t^{-1}$
to an automorphism of $\C$ takes the spherical dimensions of
$\mathcal K$ to the Frobenius--Perron dimensions. With $n=N$ and $P_n$ the length polynomial of $S_n$, we have
\[
 \sqrt{\Dim\mathcal K}=M^{r/2}P_n(t^{-1}).
\]
If there is a Lagrangian algebra, $M^r$ is a square by (1) below.
The displayed square root therefore goes to the positive square
root. Connectedness, separability and commutativity transport
with the structure maps. The conjugate category is pseudo-unitary,
as is its fusion category of modules over the conjugate Lagrangian
algebra. Indeed the centre of the module category is braided equivalent to the conjugate of $\mathcal K$ by \cite[Corollary~4.1]{DMNO}, and both global and
Frobenius--Perron dimensions square on taking centres.
The equivalence preserves the unique positive spherical structures.
The algebra corresponds to induction of the unit. Its twist
is trivial and its vector is fixed by the normalized $S$ by
\cite[Theorem~2.5 and Proposition~2.8]{OstrikR3}.
Conjugating back proves the assertion. The inverse crossing
convention gives the same fixed vectors.

\emph{The Witt class.}
For the current image $H=MP/MQ$ we have $G=H\perp (Q/MQ)$ and the currents give the marked
factor on $H$. Theorem~\ref{thm:witt} gives the assertion by
Witt cancellation. Metabolicity of the finite form is equivalent
to Witt triviality by \cite{DMNO}. For $M=m^2$ the subgroup
$mQ/MQ$ is isotropic by evenness of $Q$ and has order $m^r$.
For $r$ odd and $M$ nonsquare the order $M^r$ already precludes
a Lagrangian subgroup.

\emph{The rank pairing.}
Theorem~\ref{thm:k3} identifies the centre at mass one, so the
full-centre correspondence
\cite[Proposition~4.8 and Remark~4.9]{DMNO} applies. There is a
useful bilinear form of the rank formula. The scalar product of
two full-centre vectors counts the simple module functors
between the corresponding module categories.
Given two indecomposable modules $\mathcal M_i$ over a fusion
category $\mathcal B$, take the multifusion category $\mathcal L$
of module endofunctors of their direct sum, with corners $\mathcal L_{ij}=\Fun_{\mathcal B}(\mathcal M_j,\mathcal M_i)$ and unit summands $e_i$. Its centre identifies
with $Z(\mathcal B)$ by Morita equivalence. The right adjoint $I$
of the forgetful functor $F$ takes $e_i$ to $L_i$, the full centre
of $\mathcal M_i$. In fact a map $FZ\to e_i$ factors through the
$i,i$ corner, where it is exactly the map represented by the
induction of the unit of the dual category.
The semisimple formula for central induction, with the unit
summands retained, gives
\[
 \dim\Hom(L_i,L_j)
 =\dim\Hom_{\mathcal L}(FI(e_i),e_j)
 =\sum_{X\in\Irr\mathcal L_{ji}}
       \dim\Hom_{\mathcal L}(X\otimes X^*,e_j)
 =\rk\mathcal L_{ji}.
\]
Indeed the end for $FI(e_i)$ is a direct sum of
$X\otimes e_i\otimes X^*$ over all simples $X$, and projection
onto $e_j$ selects exactly the indicated corner. Each surviving
summand contributes one by rigidity. Taking equal modules gives
the dual rank. Taking one regular gives the module rank, since a
module functor out of the regular module is determined by its
value at the unit.

\emph{The forgetful matrix.}
For $\mathcal D$ in (3), the unit corner of its tube algebra (Section~\ref{cont:arith:actual-tube}) is the complexified fusion
algebra. Its simple blocks are the multiplicity spaces in $I(\one)$,
giving the stated matrix sizes (see also
\cite[Theorem~2.13]{OstrikR3} in the spherical case).
The half-braiding makes $FZ$ central. Adjunction and the projection
formula give
\[
 \Hom_{\mathcal D}(FZ_i,FZ_j)
 \cong\Hom_{Z(\mathcal D)}(Z_i,Z_j\otimes L).
\]
When all blocks have size one the ring is commutative. In that
case $FI$ on its rational span is multiplication by
$\sum_X[X][X^*]$. In the regular representation this is
$\sum_X N_X N_X^{\mathsf T}$, positive definite since the unit
contributes the identity. Hence $F$ is rationally surjective.
Expressing the simple basis in terms of the rows of $b$ and using
$(FZ_i)(FZ_j)=\sum_kN_{ij}^{\ \ k}FZ_k$ proves the last claim.
\end{proof}

For example, $\mathcal K$ has no Lagrangian algebra at
$(N,k)=(2,5),(2,7),(3,4)$ or $(4,5)$. In the third case the
obstruction is the three-fermion form on $Q/2Q$. At $(2,11)$
and $(3,6)$ there is a Lagrangian algebra. The modular equations
give one and six vectors, respectively (Theorem~\ref{sl:other}).
At $(3,6)$ existence alone leaves the status of the other
vectors open. When $k=3$ the lattice supplies a Lagrangian
algebra in every rank.

\subsection{Module categories and modular invariants}\label{sec:new-module-invariants}
Two uses of branching lead to modular invariants. For a local
extension the matrix of multiplicities has a column for every
simple module of the extension. For a Lagrangian algebra there
is only one such column.

\subsubsection{Algebras and boundary conditions}
Let $\mathcal C$ be a nondegenerate ribbon fusion category,
for instance $\Rep V_{N,k}$ by Theorem~\ref{thm:marked-rational}.
A connected commutative separable algebra $A$ of trivial twist
defines the fusion category $\mathcal C_A$ of right modules
and the braided category $\mathcal C_A^0$ of local modules.
The centre theorem \cite[Corollary~3.30]{DMNO} gives
\[
 Z(\mathcal C_A)\simeq_{\rm br}\mathcal C\boxtimes(\mathcal C_A^0)^{\rm rev},\qquad
 \FPdim(\mathcal C_A^0)=\frac{\FPdim(\mathcal C)}{\FPdim(A)^2}.
\]
For a ribbon equivalence the spherical structures must agree,
as in the lattice construction. On the other hand an
indecomposable semisimple module category over a fusion
category $\mathcal B$ is specified by a connected separable
algebra in $\mathcal B$ up to Morita equivalence. Its full centre
is a Lagrangian algebra in $Z(\mathcal B)$. Passing from this
algebra to the multiplicities of its summands forgets the
multiplication.

\subsubsection{The modular invariant of a local extension}
For the lattice extension of Corollary~\ref{cor:H2fromH1}, take $\mathcal C=\Rep(V_{N,k})$ and $A$ the restricted lattice algebra. Here $b$ denotes branching from local modules. Let $X_i$ be the simple objects of $\mathcal C$, $Y_\alpha$ those of $\mathcal C_A^0$. Write
\[
 b_{i\alpha}=\dim\Hom_{\mathcal C}(X_i,U(Y_\alpha)),
 \qquad Z_{ij}=\sum_\alpha b_{i\alpha}b_{j\alpha},
\]
where $U$ forgets the module structure. Thus the type-I
invariant is the matrix $Z=bb^{\mathsf T}$. With the compatible
spherical structures the categorical branching identities for
the normalized matrices are
\[
 S_{\mathcal C}b=bS_{\mathcal C_A^0},\qquad
 T_{\mathcal C}b=bT_{\mathcal C_A^0}.
\]
Taking transposes and using symmetry gives $SZ=ZS$ and $TZ=ZT$.
The entries of $Z$ are nonnegative integers. Since induction
takes the tensor unit to the simple local module $A$, reciprocity
gives $b_{0\alpha}=\delta_{\alpha,0}$ and $Z_{00}=1$.

This calculation is independent of unitarity. To recover the
matrix from characters one needs the labelled branching rule
and compatible conventions for the character transformations.
Linear relations among ordinary characters can otherwise hide
a change of branching coefficients.

\subsubsection{The canonical lattice invariant and other full centres}
For the marked lattice extension, the complete branching matrix and
type-I invariant are given in \eqref{cont:lb:lb:branchformula}
and~\eqref{cont:lb:lb:Z}. Their principal-trace proof identifies the
actual labels and proves the modular intertwining, rank and trace
formulas. The algebra multiplication is inherited from the lattice VOA.

For a Lagrangian algebra the matrix reduces to $zz^{\mathsf T}$.
Conversely the equations $Sz=z$ and $\theta z=z$ say nothing
about the product maps between the summands of $z$.
Theorems~\ref{thm:N3-full-centres} and~\ref{thm:N4-full-centres}
determine precisely which vectors occur in three and four slots.
A type-II invariant need not have the branching form considered
here.

\subsection{Four slots and the neutral modular matrices}
The four-slot example makes the change of labels in passing
to the centralizer particularly transparent. There are five
partitions of four. They index both the permutation sectors
of the lattice calculation by cycle type and the resolutions at the zero record by irreducible character. The zero record is the vacuum coset after translation by $-\rho$, with all four states $(0,0)$.
For $V_{4,3}$ we have $c=-57$. For general $k$ take one $w$ of each cycle type in $W=S_4$ and put $L_w=(Q,K_w)$, $K_w=k-w-w^{-1}$. Write $D_w=K_w^{-1}P/Q$ and $G_w=D_w^0=K_w^{-1}Q/Q$ as in Section~\ref{paperVI:sec:neutral-centres}. The pairing on $G_w$ has radical $\ker(M\colon\Z/4\to\Z/4)$ by Proposition~\ref{prop:Dw}(3). By part~(1) the orders are
\begin{gather*}
 |G_{(1^4)}|=M^3,\qquad|G_{(2,1^2)}|=M^2(M+4),\qquad|G_{(2^2)}|=M(M+4)^2,\\
 |G_{(3,1)}|=M(M+3)^2,\qquad|G_{(4)}|=(M+4)(M+2)^2,
\end{gather*}
and $|D_w|=4|G_w|$. With $L,R$ as in Proposition~\ref{prop:trace27-diagonal}, put $\phi=LR^M$ and write $A_\mp=\operatorname{coker}(1\mp\phi)$ and $P_j=\operatorname{coker}\Phi_j(\phi)$ with $\Phi_j$ cyclotomic. For a prime $p\nmid2\operatorname{ord}(w)$ the $p$-primary parts of the groups $G_w$ are respectively those of $A_-^{\,3}$, $A_-^{\,2}\oplus A_+$, $A_-\oplus A_+^{\,2}$, $A_-\oplus P_3$, $A_+\oplus P_4$ (Theorem~\ref{thm:blocks}). At $k=3$ the orders are
\[
 |G_{(1^4)}|=1,\quad|G_{(2,1^2)}|=5,\quad|G_{(2^2)}|=25,\quad|G_{(3,1)}|=16,\quad|G_{(4)}|=45 .
\]
The coefficient of $x^4$ in Theorem~\ref{thm:zeta} gives
$4(M^3+7M^2+14M+7)$ labels. At $k=3$ there are $116$,
consisting of $64$ free labels, $20$ untwisted and $32$
twisted resolved labels. Their fusion coefficients are
nonnegative integers by Theorem~\ref{cont:h4:thm:recognition}.
By Theorem~\ref{thm:k3},
\[
 \Rep(V_{4,3})\simeq_\rib\cP_{A_3,\rho}\boxtimes Z(\cF^-_3).
\]
Here $\cP_{A_3,\rho}=\cP_{1,3}$ is pointed of order four. Its centralizer has rank $29$. For the central simples $Z_\lambda$ indexed by generic degrees in Theorem~\ref{thm:k3}, the lattice algebra is
$I(\one)=\bigoplus_{\lambda\vdash4} f^\lambda Z_\lambda$,
where $f^\lambda=1,3,2,3,1$ are the degrees of the ordinary
characters. The corresponding categorical dimensions are
\[
 1,\qquad14-6\sqrt5,\qquad27-12\sqrt5,\qquad94-42\sqrt5,\qquad161-72\sqrt5
\]
for $\lambda=(4),(3,1),(2,2),(2,1,1),(1^4)$, summing with multiplicities to $\Dim\cF^-_3=540-240\sqrt5$.
With the generic-degree indexing of Theorem~\ref{thm:k3},
the recentred neutral label is
$Z_\lambda=(0,\lambda')$. Thus $Z_{(4)}=\one$.
All bare partition labels in the vector lists and certificates below
are the partitions of Part~I, with vacuum $(0,(1^4))$.
With $C$ the Cartan matrix in the basis of simple roots, the Gram matrices $CK_w$ of the five lattices are
\begin{gather*}
 L_{(1^4)}:\begin{pmatrix}2k-4&2-k&0\\2-k&2k-4&2-k\\0&2-k&2k-4\end{pmatrix},\quad
 L_{(2,1^2)}:\begin{pmatrix}2k-4&2-k&0\\2-k&2k-2&-k-2\\0&-k-2&2k+4\end{pmatrix},\\
 L_{(2^2)}:\begin{pmatrix}2k+4&-k-2&0\\-k-2&2k&-k-2\\0&-k-2&2k+4\end{pmatrix},\quad
 L_{(3,1)}:\begin{pmatrix}2k-2&-k-1&0\\-k-1&2k+2&-k-1\\0&-k-1&2k+2\end{pmatrix},\\
 L_{(4)}:\begin{pmatrix}2k+2&-k-2&2\\-k-2&2k+2&-k-2\\2&-k-2&2k+2\end{pmatrix},
\end{gather*}
for $w=e,s_3,s_1s_3,(234),(1234)$, respectively. The vacuum character is
\[
 \ch V_{4,k}=\frac{\Theta_{(1^4)}-6\Theta_{(2,1^2)}+3\Theta_{(2^2)}+8\Theta_{(3,1)}-6\Theta_{(4)}}{24\,\eta^3}(\rho+Q).
\]
By Burnside's lemma, the contribution of the sector of $w$ to
\eqref{eq:rankformula} is
\[
 |C_W(w)|^{-1}\sum_{u\in C_W(w)}|D_w^{\,u}|.
\]
To count fixed points for all masses at once, replace
invariants by coinvariants. This reduces the determinant to
one on a root lattice with one coordinate per cycle.
For $u$ commuting with $w$, let $j$ be the number of cycles of
$u$ and let $\bar w$ permute those cycles. Then
\[
 |D_w^{\,u}|=
 4\det\!\left((M+2)-\bar w-\bar w^{-1}\mid A_{j-1}\right).
\]
Indeed a finite group endomorphism has kernel and cokernel of
the same size. Thus it suffices to compute the order of
$P/((1-u)P+K_w Q)$. Identify $P$ with $\Z^4/\Z\mathbf 1$
by orthogonal projection. Summing over the $u$-cycles gives
$\Z^j$ modulo their length vector, and $Q$ maps onto the
sum-zero lattice $A_{j-1}$ before this last quotient. The
length vector has coordinate sum four, accounting for the
factor four. For $j=1$ the determinant is one. Averaging gives
\begin{center}
\small
\begin{tabular}{lll}
\toprule
cycle type & $|D_w|$ & orbits of $C_W(w)$ on $D_w$\\
\midrule
$(1^4)$ & $4M^3$ & $\frac16(M+1)(M+2)(M+3)$\\
$(2,1^2)$ & $4M^2(M+4)$ & $M(M+1)(M+5)$\\
$(2^2)$ & $4M(M+4)^2$ & $\frac12(M+5)(M^2+5M+2)$\\
$(3,1)$ & $4M(M+3)^2$ & $\frac43M(M^2+6M+11)$\\
$(4)$ & $4(M+2)^2(M+4)$ & $M^3+8M^2+21M+22$\\
\bottomrule
\end{tabular}
\end{center}
with sum $4(M^3+7M^2+14M+7)$; at $k=3$ the contributions are $4,12,24,24,52$.  Of the $32$ twisted resolved labels at $k=3$, sixteen pairs share a $T$-eigenvalue: eight pairs join the $(2,1^2)$- and $(2^2)$-sectors, and eight join the $(2^2)$- and $(4)$-sectors.  In the partition resolution of Definition~\ref{def:labels} the first come from a stabilizer $S_2$, the second from a stabilizer $S_2\times S_2$ whose two factors are exchanged by the return map on states. Writing $\Theta,\Theta'$ for the theta functions of the two sectors in such a pair, the resolved vectors $\frac12(\Theta\pm\Theta')/\eta^3$ are
individual simple characters by
Section~\ref{detail:full-bulk}, so their Fourier coefficients are
nonnegative integers at every grade.

The second indicators of the neutral category follow from
\cite[Theorem~7.5]{NS}:
\[
 \nu_2(X)=\sum_{i,j}N_{ij}^{\ \ X}S_{0i}S_{0j}
                     (\theta_i/\theta_j)^2 .
\]
Using the $29$ neutral labels in $\Q(\zeta_{60})$ gives $17$
values $1$ and $12$ values $0$.
On $\Z/4$ the two self-dual labels have indicator one, since
$\theta_a^2=\theta_{g-a}^2$ for $g=0,2$. The product therefore
has $34$ self-dual simples with indicator one and $82$ other
simples with indicator zero. Its Gauss sum gives $c\equiv7\pmod8$,
in agreement with $c=-57$.

%==========================================================

\subsection{Full-centre vectors in small rank}\label{paperVIII:sec:classification}
From now on $M=1$ unless otherwise indicated. For
$N=2,3,4,5$ the neutral ranks are $4,10,29,72$. Only the
columns of $S$ indexed by twist-one labels can contribute to a
Lagrangian vector. In the table the fixed space is taken on
this support. Put $\mathcal C=\cF^-_{N-1}$. The pairs give the required ranks of the dual and of the module category, in that order, if the vector occurs. The pairing of
Proposition~\ref{prop:lagrangian} computes both from the vectors
of Theorem~\ref{sl:counts} and Lemma~\ref{r7:Llist}.

\begin{center}
\small
\begin{tabular}{cccc>{\raggedright\arraybackslash}p{0.42\textwidth}}
\toprule
$N$ & twist $1$ & $\dim\{Sz=z\}$ & vectors & pairs $(\operatorname{rank}\mathcal C^*_{\mathcal M},\operatorname{rank}\mathcal M)$\\
\midrule
$2$ & $2$ & $1$ & $1$ & $(2,2)$\\
$3$ & $4$ & $2$ & $3$ & $(4,4)$, $(6,2)$, $(6,6)$\\
$4$ & $7$ & $3$ & $9$ & $(7,2)$, $(7,10)$, $(8,4)$, $(8,8)$, $(12,12)$, $(12,16)$, $(15,6)$, $(15,18)$, $(24,24)$\\
$5$ & $14$ & $5$ & $53$ & from $(9,2)$ to $(120,120)$\\
\bottomrule
\end{tabular}
\end{center}
In each case the lattice algebra, the pair $(N!,N!)$, is among them.  By Proposition~\ref{prop:lagrangian}(2), each vector that is the multiplicity vector of a Lagrangian algebra gives a module category $\mathcal M$ over $\cF^-_{N-1}$ with the ranks shown.  The vector with every twist-one label once solves the modular equations for $N=2,3,4$ but not for $N=5$.

\paragraph*{$N=3$.}
The twist-one labels are $\one=(0,\sgn)$, $o=(0,{\rm triv})$,
$\mathsf f=(0,{\rm std})$, with physical dimensions
$1$, $9-4\sqrt5$, $5-2\sqrt5$, and one three-cycle label
$\mathsf c$ of dimension $5-2\sqrt5$ (the object $A_-$ in
Table~\ref{tab:V33}). The complete list of Lagrangian vectors is
\[
 L_a=\one+o+a\,\mathsf f+(2-a)\,\mathsf c,
 \qquad a=0,1,2.
\]

\begin{theorem}[The three two-root full centres]\label{thm:N3-full-centres}
Every vector $L_a$ is realized by an actual Lagrangian algebra in
$Z(\cF^-_2)$. The corresponding module categories have ranks
$2,4,6$, respectively. The rank-four module has a spherical Morita
dual with basis $\one,g,X,gX$ and fusion rules
\[
 g^2=\one,\qquad gX=Xg,\qquad X^2=\one+2X+2gX,
 \qquad \FPdim X=2+\sqrt5.
\]
The dual has Frobenius--Perron dimension $20+8\sqrt5$ and formal codegrees $20\pm8\sqrt5,4,4$. Its second indicators in the order $\one,g,X,gX$ are $(1,-1,1,1)$.
\end{theorem}

\begin{proof}
Propositions~\ref{l10:pair} and~\ref{l10:rankfour} construct the
rank-two and rank-four modules with complete algebra, separability
and module-trace data. Their physical Galois transport and actual
full-centre labels are proved in Theorem~\ref{l10:N3fullcentres};
the regular module gives the third vector. The complete Gram,
multiplication and indicator calculation for the rank-four dual
is Theorem~\ref{sl:rankfour}. These results give every assertion
above without inferring an algebra from its modular vector.
\end{proof}

The vector with $a=2$ comes from the regular module. The
two other values replace copies of $\mathsf f$ by $\mathsf c$,
which has the same twist and dimension. The result is an
existence statement for each underlying object.

\paragraph*{$N=4$.}
Write $\varphi=(1+\sqrt5)/2$. Five of the twist-one labels
are $(0,\lambda)$, $\lambda\vdash4$, with dimensions
$G_{\lambda'}(\varphi^{-2})$, the generic degrees of Theorem~\ref{thm:k3} for the transposed partitions. In the order
$(1^4),(4),(3,1),(2,2),(2,1,1)$ these are
\[
 1,\quad161-72\sqrt5,\quad94-42\sqrt5,\quad
 27-12\sqrt5,\quad14-6\sqrt5.
\]
There are two more, $\mathsf b$ in the $(3,1)$-sector and
$\mathsf d$ in the $(2,2)$-sector, of dimensions $135-60\sqrt5$
and $108-48\sqrt5$. The fixed space of $S$ on this support
has dimension three. Writing $d$ for the multiplicity of $\mathsf d$ and $f$ for that of $(2,2)$, we obtain
\begin{equation}\label{paperVIII:eq:Ldf}
 L(d,f)=\one+(4)+(f+1-d)\bigl((3,1)+(2,1,1)\bigr)+f\,(2,2)+(2-f)\,\mathsf b+d\,\mathsf d,
\end{equation}
with $f\in\{0,1,2\}$ and $0\le d\le f+1$,
giving nine vectors. The regular module gives $L(0,2)$.

\Needspace{23\baselineskip}
\begin{theorem}[The four-slot full-centre vectors]\label{thm:N4-full-centres}\label{thm:L10-realization}
Exactly seven of the nine vectors $L(d,f)$ are realized by Lagrangian
algebras in $Z(\cF^-_3)$. The table lists the corresponding
constructions and the obstructions in the two remaining cases.
\begin{center}
\normalfont
\begin{tabular}{ccl}
\toprule
$(d,f)$ & Module rank & Construction or obstruction\\\midrule
$(0,0)$ & $8$ & Induced two-root rank-two algebra\\
$(1,0)$ & $2$ & Explicit three-root action\\
$(0,1)$ & $16$ & Induced two-root rank-four algebra\\
$(1,1)$ & $10$ & Three-summand algebra with dual ring $R_7$\\
$(2,1)$ & $4$ & Explicit three-root action\\
$(0,2)$ & $24$ & The regular module (lattice full centre)\\
$(1,2)$ & $18$ & Excluded by the based-module action\\
$(2,2)$ & $12$ & Induced outer regular bimodule\\
$(3,2)$ & $6$ & Excluded by mixed associativity\\
\bottomrule
\end{tabular}
\end{center}
For the excluded rows, the displayed rank is the necessary rank of a
hypothetical module. This theorem classifies the realisable vectors;
it does not assert uniqueness of algebra multiplication from a vector.
\end{theorem}

\begin{proof}
The full-centre pairing with the regular module gives
\begin{equation}\label{eq:N4-module-rank}
 \dim\Hom(L(0,2),L(d,f))=8+8f-6d.
\end{equation}
Its nine values are distinct, so a constructed module's rank
identifies its vector in the exact list of Lemma~\ref{r7:Llist}.

The regular module gives $L(0,2)$. Theorem~\ref{r7:main} constructs
the rank-ten module giving $L(1,1)$. The full source-descent and
module-trace proofs for the rank-two and rank-four actions are
Theorems~\ref{l10m:main} and~\ref{n4r4:main}, giving $L(1,0)$
and $L(2,1)$. Theorem~\ref{n4p:main} constructs the three
parabolic inductions giving $L(0,0),L(0,1),L(2,2)$.

Theorem~\ref{n418:main} excludes rank eighteen already on the
Grothendieck group. At rank six Theorem~\ref{n4r6:main} rules out
every choice of the pairwise associativity maps.
\end{proof}

For $L(1,0)=\one+(4)+2\mathsf b+\mathsf d$, the exact forgetful
Gram reconstruction gives a noncommutative seven-simple based ring
with complexification $\C^3\oplus\operatorname{Mat}_2(\C)$.
Its two oriented tables are associative and are exchanged by
interchanging the mutually dual pair (Theorem~\ref{l10:correction}).
The spherical module construction of
Theorem~\ref{l10m:main} gives the ribbon centre $Z(\cF^-_3)$.

For $L(1,1)$, all seven twist-one multiplicities are one.
Lemma~\ref{r7:ringcertificate} reconstructs its unique nonnegative
Gram factor and its commutative based ring $R_7$, with self-dual
basis $\one,x,y,z,u,v,w$. Its $21$ nonunit products are
given after the lemma.

\begin{theorem}[A seven-simple spherical boundary]\label{prop:R7}
The vector $L(1,1)$ is the multiplicity vector of the full centre of an indecomposable
rank-ten module category over $\cF^-_3$. Its spherical Morita dual
$\mathcal D_7$ has the based ring $R_7$ reconstructed in Lemma~\ref{r7:ringcertificate} and
\[
                         Z(\mathcal D_7)\simeq_{\rm rib}Z(\cF^-_3).
\]
The following invariants hold.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item The ring is commutative, with Frobenius--Perron dimensions
\[
 1,\ 5+2\sqrt5,\ 9+4\sqrt5,\ 4+2\sqrt5,\
 11+5\sqrt5,\ 1+\sqrt5,\ 5+2\sqrt5.
\]
Its global Frobenius--Perron dimension is
$D=540+240\sqrt5=60t^3$, where $t=(3+\sqrt5)/2$.
It has no nontrivial invertible, no nonidentity based-ring automorphism,
and no proper nontrivial fusion subring.
\item The basis element $v$ generates $R_7\otimes\Q$, with minimal polynomial
\[
 p(V)=V(V-1)(V-2)(V^2-2V-4)(V^2+V-1).
\]
Thus $R_7\otimes\Q\cong\Q^3\oplus\Q(\sqrt5)^2$. Its formal codegrees are
\[
 540\pm240\sqrt5,\qquad (45\pm15\sqrt5)/2,\qquad20,\ 5,\ 4.
\]
The order $\Z[v]$ has index $4$ in $R_7$, and
\[
 \operatorname{disc}R_7=324\,000\,000=2^8 3^4 5^6,
 \qquad \operatorname{disc}\Z[v]=5\,184\,000\,000.
\]
For every based simple $a$, $D/\FPdim(a)$ is an algebraic integer.
\item The second indicators, in the order $\one,x,y,z,u,v,w$, are
$(1,1,1,1,1,1,-1)$. The twist exponent is exactly $60$, and the
higher indicators of each simple $a$ satisfy
\[
 |\nu_m(a)|\le\dim\operatorname{Hom}(\one,a^{\otimes m})
 \quad(1\le m\le60),\qquad \nu_{60}(a)=\dim(a).
\]
The physical dimension character is the $\sqrt5\mapsto-\sqrt5$
conjugate of the positive vector in \textup{(1)}.
\end{enumerate}
\end{theorem}

\begin{proof}
The algebra, its complete ten-simple module category and its
physical spherical transport are constructed in
Theorem~\ref{r7:main} and Section~\ref{fc:r7}. The exact Gram
and character reconstruction is Lemma~\ref{r7:ringcertificate}.
Proposition~\ref{r7a:arithmetic} proves all arithmetic and based-ring
assertions, and Proposition~\ref{fs:exact} computes the indicators
and their exact bounds from the spherical centre formula.

\end{proof}

\subsection{The Fibonacci and Yang--Lee realizations}\label{fc:scope}
Let $\cF^+_r$ be the positive Fibonacci realization of the type-$A_r$ category, with generators $X_i$ corresponding to the roots of $\cF^-_r$. Orthogonal splittings in $\cF^+_r$ are convenient for explicit constructions. To obstruct a module over $\cF^-_r$ we transport in the reverse direction.
Both arguments require transport of the maps and their
identities, including the trace.
Fix an automorphism of $\C$ sending
$\varphi=(1+\sqrt5)/2$ to $-\varphi^{-1}$. Apply it to compositions,
associators, tensorators and duality maps in finite semisimple
coordinates. The result on the positive category $\cF^+_r$ is
$\cF^-_r$ by \cite[\S15.3]{HL} and Theorem~\ref{thm:k3}.
A tensor automorphism of the identity has scalar $\lambda_i$
on $X_i$ with $\lambda_i^2=\lambda_i$ since $X_i\subset X_i^2$.
Thus the pivotal structure is unique.

Every indecomposable module over the positive category has the
Frobenius--Perron module trace \cite[Proposition~5.8]{Schaumann}.
The induced pivotal structure on its dual is spherical
\cite[Theorem~4.5 and Proposition~5.10(iv)]{Schaumann}.
It is positive. Indeed the action of a nonzero simple module
endofunctor multiplies the trace vector by its pivotal dimension,
and this scalar is positive by the positive weights and nonnegative
multiplicities. Equivalently this follows by taking the trace of
its identity in the module-trace construction. Consequently the
braided Morita equivalence of the centres preserves the canonical
positive pivots and hence the twists. Transporting these identities
gives the claimed ribbon equivalences and nondegenerate traces on
the physical branch. For a dagger splitting on the positive side
we transport the splitting map itself. Complex conjugation of
coefficients need not commute with this field automorphism.
This argument applies also to a hypothetical physical module by
first applying the inverse automorphism. It avoids any field-of-definition
assumption on that module.
\subsection{Fourier transformation on the neutral sectors}\label{fc:fourier}
At mass one write $n=N$ for the number of slots and put $\mathcal K_n=Z(\mathcal F^-_{n-1})$.
We use the centre matrices of Theorem~\ref{thm:centre-fourier}
of Part~II in a form adapted to solving $Sz=z$. The rank
formula of Theorems~\ref{thm:zeta} and~\ref{thm:k3} is
\[
 \rk\mathcal K_n=[x^n]\prod_{j\ge1}\frac{(1-x^j)^2}{1-3x^j+x^{2j}}.
\]
Theorems~\ref{thm:actual-relative-centre} and~\ref{cont:h4:thm:recognition}, with the translation of Theorem~\ref{prop:tubetwist}, identify the simple labels of $\mathcal K_n$ with the resolved periodic records for
\[
 B_w=K_w=3-w-w^{-1},\qquad D_w^0=G_w=B_w^{-1}Q/Q,
 \qquad q_w(x)=\tfrac12(x,B_wx)\pmod\Z.
\]
All occurrences of $S$ below use the canonical spherical centre
normalization. A Lagrangian vector is a nonnegative integral vector
$z$ with $z_{\mathbf1}=1$, $Sz=z$, and support on twist one.
No algebra structure is inferred merely from these conditions.

We use the following Fourier convention.
Choose $w$ in each cycle type. For $x\in D_w^0$, form the
multiset of states $(x_i,(wx)_i)$ modulo one, with successor
$(a,b)\mapsto(b,3b-a)$. A label $\lambda$ consists of such a
multiset and a partition $\lambda_C$ of the common multiplicity
on each primitive orbit $C$. Set $A_w(x,\lambda)=0$ if the
multisets differ. Otherwise $w$ transports the fibres along the
cycles, up to reversing the orientation. A fibre consists of the slots carrying a given state. For a successor orbit $C$ of length $d_C$ let $h_C$ be the return permutation on one fibre, and put
\[
 A_w(x,\lambda)=\prod_C\chi^{\lambda_C}(h_C).
\]
The choices of starting fibre and orientation do not affect the
character. In the convention of \eqref{eq:S} we obtain
\begin{equation}\label{sl:fourier}
 S_{\lambda\mu}
 =\sum_{[w]}\frac1{|C_{S_n}(w)|\sqrt{|D_w^0|}}
   \sum_{x,y\in D_w^0}
     A_w(x,\lambda)A_w(y,\mu)\e(-(x,B_wy)).
\end{equation}
Here $\e(a)=\exp(2\pi ia)$ and all square roots are positive.
The character coefficients are real integers and satisfy
\[
 \sum_{[w]}|C_{S_n}(w)|^{-1}A_w^{\mathsf T}A_w=1.
\]
Indeed replace the class sum by the average over all $w$.
A given multiset has $n!/|H|$ orderings, where $H$ is the
product of the permutation groups of its fibres. Each ordering
has $|H|$ transporters forming a coset of $H$. The return
permutations on the different cycles are independent and uniform
when averaged over this coset, since fixing all but the last
bijection around a cycle leaves that last bijection free.
Ordinary character orthogonality proves the identity.
The vacuum is the all-zero state record with sign partition $(1^n)$.
The generic-degree notation uses
$Z_\lambda=(0,\lambda')$, with physical Hecke parameter
$q=\varphi^{-2}$, where $\varphi=(1+\sqrt5)/2$.
With $t=\varphi^2$, the relation
$X_i^2=1+X_i$ gives generators $T_i=\varphi X_i$ and
$T_i'=-\varphi^{-1}X_i$ for the parameters $t$ and $t^{-1}$. This change exchanges
the trivial and sign eigenvalues and transposes the Young index.
The Fourier arrays retain the partition convention of Part~I.
For $Z(\cF^+_{n-1})$ one applies the inverse of the automorphism
in Section~\ref{fc:scope} to the entries of \eqref{sl:fourier}
and to the eigenvalues $\e(q_w(x))$. This includes the square
roots in the prefactors. In particular $S_{00}$ goes from
$P_n(t^{-1})^{-1}$ to $P_n(t)^{-1}$.

The neutral labels of Part~I satisfy
$B_wy-\rho\in Q$. Put $x=y-\rho$. Since
$B_w\rho-\rho\in Q$, this is precisely $x\in D_w^0$.
Translation of every ordered state by the same vector preserves
each stabilizer subgroup and its partition labels. The twist
recentring gives exactly $\e(q_w(x))$ by Theorem~\ref{prop:tubetwist}.
In the Fourier exponent the cross terms are integral, while
\[
 (\rho,B_w\rho)=(\rho,\rho)+\|\rho-w\rho\|^2
                  \equiv(\rho,\rho)\pmod\Z.
\]
The full discriminant has order $n|D_w^0|$. Thus the unreduced
character matrix restricted to the neutral sector has the common
pointed factor $\e(-\rho^2)/\sqrt n$. Cancelling that pointed
factor gives \eqref{sl:fourier}. For $n=2$ the sign of the
factor is negative. Retaining that sign in the cancellation
gives the required vacuum entry
\begin{equation}\label{sl:vacuum}
 S_{00}=\frac1{\Dim\mathcal F^-_{n-1}}
       =\left(\prod_{j=1}^n(1+t^{-1}+\cdots+t^{-(j-1)})\right)^{-1},
 \qquad t=\frac{3+\sqrt5}{2}.
\end{equation}
This fixes the spherical normalization used below.

\subsubsection{The centre formula for indicators}
The same matrices give a further invariant of the Morita dual
when its forgetful multiplicities are known. For a spherical
fusion category $\mathcal D$ with this neutral centre, write
$B_{Zi}=[F(Z):X_i]$ for the forgetful matrix, where $Z\in\Irr Z(\mathcal D)$ and $X_i\in\Irr\mathcal D$.
Theorem~4.1 of Ng--Schauenburg~\cite{NS} gives
\begin{equation}\label{fs:formula}
 \nu_m(X_i)=\frac1{\Dim\mathcal D}
          \sum_Z\theta_Z^m\dim(Z)B_{Zi}
        =\sum_Z\theta_Z^m S_{Z0}B_{Zi}.
\end{equation}
The last equality uses the centre normalization
$S_{00}=1/\Dim\mathcal D$. No positivity of the physical
pivotal dimensions is assumed.

\subsection{Mass-one Lagrangian vectors}\label{fc:vectors}
Although $S$ mixes the labels of different permutations,
its expression in the character basis is a compression of
a direct sum of unitary Fourier transforms. A vector fixed
by the compression has the same norm before and after the
projection. Thus the fixed-vector problem separates into
one problem for each cycle type.

\begin{theorem}\label{sl:counts}
For $n=2,3,4,5$ there are $1,3,9,53$ Lagrangian vectors in
$\mathcal K_n$, respectively. More precisely, the dimensions
and counts are as follows.
\[
\begin{array}{c|r|r|r|r}
 n&\rk\mathcal K_n&\text{twist-one labels}&\dim\ker(S-1)&\text{vectors}\\\hline
 2&4&2&1&1\\
 3&10&4&2&3\\
 4&29&7&3&9\\
 5&72&14&5&53.
\end{array}
\]
The kernel in this table is restricted to vectors supported on the
twist-one labels.
\end{theorem}

With two slots the vector is $(1,1)$. With three slots order
the labels as $(o,\mathsf f,\mathbf1,\mathsf c)$, with the first
three carrying partitions $(3),(2,1),(1^3)$ at the zero record.
The complete list is
\[
 (1,a,1,2-a),\qquad a=0,1,2.
\]
For four slots the coordinates are given in
\eqref{paperVIII:eq:Ldf}. For five slots order the seven
zero-record labels by
\[
 (5),\ (4,1),\ (3,2),\ (3,1,1),\ (2,2,1),\ (2,1,1,1),\ (1^5).
\]
The remaining labels, in order, are $B_+,B_-,D,E_1,E_2,E_3,E_4$.
Their records are the following multisets of states. All partition
labels not displayed are $(1)$.
\[
\begin{array}{c|l|l}
\text{label}&\text{ordered-state multiset}&\text{extra resolution}\\\hline
B_+,B_-& (0,0)^2,(0,\tfrac12),(\tfrac12,0),(\tfrac12,\tfrac12)
 &(2),(1,1)\text{ on the zero orbit}\\
D&(0,0),\tfrac15(1,4),\tfrac15(2,3),\tfrac15(3,2),\tfrac15(4,1)&\\
E_1&\tfrac1{11}\{(1,5),(3,4),(4,9),(5,3),(9,1)\}&\\
E_2&\tfrac1{11}\{(1,9),(3,5),(4,3),(5,1),(9,4)\}&\\
E_3&\tfrac1{11}\{(2,7),(6,10),(7,8),(8,6),(10,2)\}&\\
E_4&\tfrac1{11}\{(2,10),(6,8),(7,2),(8,7),(10,6)\}&
\end{array}
\]
In these fourteen coordinates every vector fixed by $S$ with $z_{\one}=1$ is
\begin{equation}\label{sl:n5}
\begin{split}
z(a,b,c,d)={}&(1,\ 4-a-b-c-d,\ 5-2a-b-c-d,\ 6-2a-2b-c-d,\\
 &5-2a-b-c-d,\ 4-a-b-c-d,\ 1,\ a,\ a,\ b,\ d,\ c,\ c,\ d).
\end{split}
\end{equation}
It is a Lagrangian vector exactly when $a,b,c,d$ are nonnegative
integers satisfying
\begin{equation}\label{sl:ineq}
 a+b+c+d\le4,\qquad 2a+b+c+d\le5,
 \qquad 2a+2b+c+d\le6.
\end{equation}
For fixed $a,b$, set
$K=\min(4-a-b,5-2a-b,6-2a-2b)$. If $K\ge0$ there are
$\binom{K+2}{2}$ choices of $c,d$. The totals for $a=0,1,2$
are $32,17,4$, respectively; larger $a$ are impossible.
This gives $53$ integral points.

For $\mathcal C=\cF^-_4$ a module category $\mathcal M$ realizing \eqref{sl:n5} would have
\[
 \rk\mathcal M=120-40a-30b-24(c+d),\qquad
 \rk\mathcal C^*_{\mathcal M}=\sum_i z_i^2.
\]
The lattice algebra has $(a,b,c,d)=(0,0,0,0)$ and gives $(120,120)$.
In the order (dual rank, module rank), the pair $(9,2)$ occurs at $(1,1,1,1)$. The all-ones vector is not
in the fixed space. These are necessary full-centre ranks and do
not by themselves construct the corresponding module categories.
\begin{proof}[Proof of Theorem~\ref{sl:counts}]
For a permutation $w$ put $f_w=A_w z$, using the rectangular
arrays of \eqref{sl:fourier}, and let $\mathscr F_w$ be normalized
Fourier transformation on $D_w^0$. Give the direct sum of these
function spaces weights $|C_{S_n}(w)|^{-1}$, one summand per
conjugacy class. Character orthogonality says that $A=(A_w)_w$
is an isometry. At mass one each $D_w^0$ is nondegenerate, so
$\mathscr F=\bigoplus_w\mathscr F_w$ is unitary. Hence
\[
 Sz=z\quad\Longleftrightarrow\quad
 \mathscr F_w f_w=f_w\quad\text{for all }w .
\]
Indeed $S=A^*\mathscr F A$ and
$\|\mathscr F Az-Az\|^2=2\|z\|^2-2\operatorname{Re}\langle z,Sz\rangle$.
Twist one restricts $f_w$ to the isotropic elements.

The twist condition is most restrictive on cycles whose
quadratic group is anisotropic. On the other cycles we shall
need the indicators of just a few isotropic subgroups.

\emph{Cycle groups.}
The equation $B_w x\in Q$ on residues is the recurrence
$x_{i+1}=3x_i-x_{i-1}$ on each cycle, modulo one. Summing on
that cycle gives $\sum x_i=0\bmod 1$. We may therefore lift to
sum zero on each cycle separately. This gives an orthogonal
product, with a trivial group for each fixed point. The nontrivial
single-cycle groups in the range at hand are
\[
\begin{array}{c|c|l}
\text{length}&D&\text{quadratic form in }\Q/\Z\\ \hline
2&\Z/5&a^2/5\\
3&(\Z/4)^2&(a^2+ab+b^2)/4\\
4&(\Z/3)^2\perp\Z/5&(a^2+b^2)/3+2c^2/5\\
5&(\Z/11)^2&\text{a split plane}.
\end{array}
\]
For lengths two and three use $(a,-a)/5$ and
$(a,b,-a-b)/4$. For length four use $(a,b,-a,-b)/3$
and $(c,-c,c,-c)/5$. At length five the residues
$(1,\lambda,\lambda^2,\lambda^3,\lambda^4)/11$ for
$\lambda=5,9$ span two lines, since $\lambda^2-3\lambda+1=0$
modulo $11$. Both are isotropic by invariance under rotation,
which acts by a scalar whose square is different from one.
These subgroups have the full orders $5,16,45,121$ obtained
by taking the determinants of the cycle matrices. Their
pairings are perfect, since on a cycle the residue group is
$B_w^{-1}\Z^j/\Z^j$ with its matrix pairing, where $j$ is the
cycle length.

\emph{Fourier invariance.}
Write $p(w)=f_w(0)=\sum_{\pi\vdash n} z_\pi\chi^\pi(w)$
for the zero-record part. A single transposition, possibly with fixed
points, or a four-cycle, has an anisotropic group. A point mass
at zero cannot be Fourier invariant there, so $p(w)=0$.
For cycle type $(3,2)$ the support is contained in the product
of the three-cycle group with $\{0\}$, by coprimality. Its Fourier
transform is constant in the second variable, forcing the whole
function to vanish. In particular the two resolutions $B_+,B_-$
occur with equal coefficient $a$, since their values on the
transposition of the two zero states have opposite signs.

For a three-cycle the isotropic subgroup is $2D$, of order four.
Rotation permutes its three nonzero elements transitively.
The only invariant function with this support is a multiple of
$\mathbf1_{2D}$, since the transform is constant on its cosets
and $(2D)^\perp=2D$. Thus $p(3)$ is the coefficient of
$\mathsf c$ or $\mathsf b$ at $n=3$ or $4$, respectively, and
$p(3)=2a$ at $n=5$. We omit fixed points from cycle types.

For two transpositions the form is $(a_1^2+a_2^2)/5$.
The two isotropic lines $a_2=\pm2a_1$ are self-perpendicular.
Signed permutations of the two coordinates act transitively on
their eight nonzero points. With common value $b'$ there, the
function must be $b'$ times the sum of the line indicators,
since subtracting this invariant leaves a point mass at zero.
Thus $p(2,2)=2b'$, where $b'$ is the coefficient of $\mathsf d$
at $n=4$ and $b'=b$ at $n=5$.

Finally the four nonzero rotation orbits on the two isotropic
lines at length five are the displayed $E_i$. Fourier inversion
squared acts by negation, pairing $E_1$ with $E_4$ and $E_2$
with $E_3$. The function is consequently constant off zero on
each line. As in the previous case it is the sum of the two
line indicators with the corresponding coefficients, so that
$p(5)=c+d$. This accounts for every partition resolution on the
isotropic support.

\emph{Character inversion.}
Only even permutations can now have $p(w)\ne0$. The sign
coefficient is one, whence $\sum_{w\in S_n}p(w)=n!$. For example
in five slots
\[
 p(1)=120-40a-30b-24(c+d).
\]
For every $\pi$ the zero-record coefficient is
\[
 z_\pi=f^\pi+
 \sum_{[w]\ne[1]}\frac{p(w)}{|C_{S_n}(w)|}
                   \big(\chi^\pi(w)-f^\pi\big),\qquad f^\pi=\dim\pi .
\]
For $S_5$ the character values needed in the stated order are
\[
\begin{array}{c|rrrrrrr}
 1&1&4&5&6&5&4&1\\
 (3)&1&1&-1&0&-1&1&1\\
 (2,2)&1&0&1&-2&1&0&1\\
 (5)&1&-1&0&1&0&-1&1.
\end{array}
\]
Substitution gives \eqref{sl:n5}. The same inversion for $S_3$
gives $(1,2-p(3),1)$ on the zero record. For $S_4$, in order $(4),(3,1),(2,2),(2,1,1),(1^4)$, the rows for $(3)$ and $(2,2)$ are $(1,0,-1,0,1)$ and $(1,-1,2,-1,1)$,
giving \eqref{paperVIII:eq:Ldf}. Every step is reversible since
each subgroup indicator used above is Fourier invariant.
Allowing a free sign coefficient in place of one gives the
stated kernel dimensions. The ambient ranks follow from
Theorem~\ref{thm:zeta} after division by $n$.
\end{proof}

\subsubsection{The equations over a cyclotomic field}
The calculation can also be made on the modular matrices
themselves. Besides checking the dimensions of the fixed
spaces, this specifies the columns used in the ring
reconstructions. Order the multisets of ordered states
lexicographically, retaining repetitions, and the partitions
at each primitive orbit in decreasing order.

For each cycle type enumerate $B_w^{-1}Q/Q$ by the columns
of $B_w^{-1}(e_i-e_n)$, reducing coordinate residues modulo one.
A sum-zero lift is then used for every pairing. For five slots, in cycle types $1^5,2\,1^3,2^2\,1,3\,1^2,3\,2,4\,1,5$, the seven orders are $1,5,25,16,80,45,121$. Every Fourier phase in
\eqref{sl:fourier} is a power of $\zeta_{660}$, and denominator
$1320$ clears all square-root prefactors after rationalization.
Polynomial reduction is performed modulo $\Phi_{660}$, of degree
$160$.

Only the twist-one columns are needed. Their coordinates are checked
exactly in the four-dimensional basis
\[
 1,\quad\sqrt5,\quad G_{11},\quad\sqrt5G_{11},\qquad
 G_{11}=\sum_{a=1}^{10}\left(\frac a{11}\right)\zeta_{11}^a,
 \quad G_{11}^2=-11.
\]
The nonreal Gauss term is essential for the five-cycle columns;
those complete columns do not all lie in $\Q(\sqrt5)$.
The identity for $G_{11}^2$ is itself checked in the cyclotomic
polynomial basis. The vacuum row is in $\Q(\sqrt5)$ and satisfies
\eqref{sl:vacuum}.

Splitting $S z-z$ into this rational field basis gives all equations
for rational multiplicity vectors. For $n=2,3,5$, respectively, their ranks are $1,2,9$.
To certify the same ranks over the complex numbers, the program
also produces nonzero minors by the well-defined reduction
\[
 \Z[\zeta_{660},1/1320]\longrightarrow\mathbb F_{661},
 \qquad\zeta_{660}\longmapsto2.
\]
The image has order $660$ and the denominator is invertible.
The minor determinants are $11,493,546$, respectively, modulo $661$.
The five-slot minor has rows
$(0,1,2,3,4,5,7,38,54)$ and selected-column positions
$(0,1,2,3,4,5,7,10,11)$, in the zero-based certificate ordering.
A nonzero reduction proves a nonzero algebraic minor. Conversely,
the displayed rational kernel basis gives the matching upper rank
bound. Thus this is a certificate of the complex fixed-space
dimension as well as of all rational solutions.

For the integral enumeration the vacuum equation is added and
exact rational row reduction expresses every other coordinate in
free multiplicity coordinates. Boundedness follows from the
vacuum equation after the positive Galois conjugation: every
coefficient in that vacuum row is strictly positive, checked in
$\Q(\sqrt5)$ by rational square comparisons. All rational vertices
are found by setting the appropriate number of independent
nonnegativity inequalities to equality. For five slots there are
twelve vertices, and the resulting integer upper bounds on the
four free coordinates are $(2,3,4,4)$. All $300$ grid points are
tested exactly. The resulting list agrees with
\eqref{sl:n5}--\eqref{sl:ineq}.

The output \path{checks/exact_columns.json} of \path{checks/verify_columns.py} gives the labels, twists, selected modular columns,
kernel bases, minors, polytope vertices and integral points.
The Fourier sums use arbitrary-precision integer coefficients.
A second calculation solves the Fourier equations on the individual
sectors and gives the same lists of integral points.

\subsubsection{The nine vectors in four slots}
For the four-slot constructions we need the individual
twist-one columns as well as their kernel. In this case a
smaller cyclotomic field suffices.
For $n=4$, put $K_w=B_w=3-w-w^{-1}$. The five cycle types have
\[
 |D_w^0|=1,5,25,16,45
 \quad\text{for }(1^4),(2,1^2),(2^2),(3,1),(4).
\]
There are $29$ resolved labels. Formula~\eqref{sl:fourier} lies in
$120^{-1}\mathbb Z[\zeta_{60}]$, with
$\sqrt5=1+2(\zeta_{60}^{12}+\zeta_{60}^{48})$.
In this specialization $\rho^2=5$ and
$(\rho,K_w\rho)=5+\|(1-w)\rho\|^2$ is integral, so recentring
introduces no Fourier phase. Removing the pointed factor,
whose vacuum entry is $1/2$, gives the denominator in
\eqref{sl:fourier}. In particular
\[
 S_{00}=\frac3{20}+\frac{\sqrt5}{15}
       =\frac1{540-240\sqrt5},
\]
the canonical centre normalization. This is a specialization of the
actual relative-centre normalization above, not recognition from
matching matrices.

\begin{lemma}\label{r7:Llist}
Exactly seven labels have twist one. In the order
\[
 (4),(3,1),(2,2),(2,1,1),(1^4),\mathsf b,\mathsf d,
\]
the kernel of $S-I$ on the subspace supported on these labels has basis
\[
 (1,3,2,3,1,0,0),\quad
 (0,-1,-1,-1,0,1,0),\quad
 (0,-1,0,-1,0,0,1).
\]
Its nonnegative integral vectors with vacuum coefficient one are
exactly the nine vectors $L(d,f)$ in \eqref{paperVIII:eq:Ldf}.
\end{lemma}

\begin{proof}
The three-cycle and double-transposition records of the preceding proof are
\[
 \mathsf b:\ \{(0,0),(0,\tfrac12),(\tfrac12,0),
                         (\tfrac12,\tfrac12)\},
\]
\[
 \mathsf d:\ \{(\tfrac15,\tfrac45),(\tfrac25,\tfrac35),
                         (\tfrac35,\tfrac25),(\tfrac45,\tfrac15)\}.
\]
With $b,d$ the multiplicities of $\mathsf b,\mathsf d$, we have $p(3)=b$ and $p(2,2)=2d$. Thus, the character calculation above
gives the first basis vector and the two directions displayed in
the lemma. As a check, the seven columns of \eqref{sl:fourier}
lie in $\mathbb Q(\sqrt5)$. The leading four-by-four minor of
$S-I$ in this ordering has determinant
\[
 \frac{2}{75}-\frac{\sqrt5}{150}\ne0.
\]
Thus the kernel has exactly dimension three, including over
$\mathbb Q(\sqrt5)$ and over $\mathbb C$.

The $29$ by $7$ matrix, the minor and the labels with their
twists are given with the calculations of
Section~\ref{fc:certificates}. They require only rational
points and integer cyclotomic polynomials.

With vacuum coefficient one, any kernel vector is
\[
 (1,3-b-d,2-b,3-b-d,1,b,d).
\]
Nonnegative integrality gives $b\in\{0,1,2\}$ and
$0\le d\le3-b$. Put $f=2-b$; these are exactly
$f\in\{0,1,2\}$ and $0\le d\le f+1$. This proves both the list and
its exhaustion.
\end{proof}

\Needspace{9\baselineskip}
\section{Module categories and their Morita duals}\label{main:C6}
Two of the four-slot vectors give Morita duals of rank seven.
For $L(1,1)$ every nonzero multiplicity is one. The dual ring
is commutative. For $L(1,0)$ one multiplicity is two, so the
complexified ring contains a two by two matrix block. The
module categories themselves have ranks ten and two.

These examples suggest two ways of constructing a boundary.
For $L(1,1)$ we give the multiplication on a sum of three
simple objects and decompose its free modules. For $L(1,0)$
we let the three roots act on a category with two simples and
construct the maps which intertwine the action with the regular
one. In either description it is the verification of the tensor
identities which produces a module category. The full-centre
vector can then be identified from the rank pairing.
\subsection{Morphisms in the regular model}\label{fc:regular}
In the regular model the generators act by left tensor product. A morphism between the resulting endofunctors is determined by its component at the unit. To evaluate it on another
simple object we move the right tensor factors past the left
ones. We fix the order of the paths, since later signs depend
on this order.
Let $\varphi=(1+\sqrt5)/2$ and let $\mathcal F^+_r$ be the
positive Fibonacci--Hecke category of type $A_r$, for $r=2,3$.
Its simples are $X_w$, $w\in S_{r+1}$, where $X_i=X_{s_i}$ and $X_i^2=\mathbf1\oplus X_i$.
Reduced words denote tensor products. We use the regular
endofunctor construction of He--Liu~\cite[Sections 4--6]{HL}.
The physical category $\mathcal F^-_r$ is its marked Galois conjugate.

Put $z=\varphi^{-1/4}>0$. The regular interchange coefficients belong to
\[
 \mathbb Z[z]/(z^8+z^4-1),\qquad z^{-1}=z^7+z^3.
\]
The rank-two algebra of Section~\ref{fc:two} also adjoins $\sqrt2$.

In the regular construction the auxiliary category has simple objects
$e_w$, $w\in S_{r+1}$. Write $e=e_{\mathrm{id}}$ for the unit vertex and $L_i,R_i$ for the left and right root functors. The functor $L_i$ sends $e_w$ to $e_{s_iw}$ on an ascent
and to $e_{s_iw}\oplus e_w$ on a descent; a right root acts in the same
way using $ws_i$. On a descent the moving summand is always first.
A tensor word $i_1\cdots i_k$ executes its left actions in the order
$i_k,\ldots,i_1$.

Order paths lexicographically by their choices in execution order. At the first differing step the moving choice precedes the stationary one. Restriction to paths with a fixed endpoint gives the multiplicity basis.
A reduced word has just one path starting at $e$.

The elementary interchange $L_iR_j\longrightarrow R_jL_i$ has all
one-dimensional endpoint blocks equal to $1$. Its only two-dimensional
block occurs when
\[
 s_iw=ws_j,\quad \ell(s_iw)<\ell(w),\quad\text{and the final vertex is }w.
\]
With both intermediate-vertex lists ordered as $(s_iw,w)$ it is
\begin{equation}\label{r7:U}
 U=\begin{pmatrix}z^4&z^2\\z^2&-z^4\end{pmatrix},\qquad U^2=1.
\end{equation}
These are the interchanges of \cite[(4.3)--(4.4)]{HL}.

For a word $W$ and a reduced word $v$, move the right letters of $v$
past the left letters of $W$, one adjacent interchange at a time. Write
the resulting orthogonal matrix as
\[
 \Gamma_{W,v}(e):L_W R_v(e)\longrightarrow R_vL_W(e),
\]
where $R_v$ denotes execution of the letters of $v$ in their written order.
If a morphism $f:L_W\to L_V$ is given at the unit, its component at $e_v$ is
\begin{equation}\label{r7:propagate}
 f(e_v)=\Gamma_{V,v}(e)^t\,R_v(f(e))\,\Gamma_{W,v}(e).
\end{equation}
Evaluation at $e$ is faithful by \cite[Lemma 4.3 and Proposition 5.1]{HL}.
On the regular fusion subcategory it is also full: each simple $X_w$
evaluates to the distinct simple $e_w$, and both Hom dimensions between
arbitrary word objects are the sums of products of their simple
multiplicities. Hence each basis map at the unit in \eqref{r7:propagate} extends
uniquely to a morphism. The multiplication tables below specify
these components at the unit.

\subsection{All three two-root full centres}\label{fc:two}
The regular module accounts for $L_2$. For $L_0$ and $L_1$
we construct two separable algebras. In each case the dimensions
of the spaces of maps between free modules will determine the
rank. This identifies the vector without having to compute
the half-braiding of each summand of its full centre.

In $\mathcal F^+_2$ write
\[
 A_0=\one,\quad A_1=X_{12},\quad A_2=X_{21},\quad A_3=X_{121}.
\]
For each allowed channel $A_iA_j\to A_k$, use the regular path
basis at the unit, with moving choices preceding stationary choices.
Every such channel is one-dimensional except $33\to3$, which
has the two paths, with vertices now in one-line permutation notation,
\[
\begin{split}
123&\to213\to312\to321\to312\to312\to321,\\
123&\to213\to312\to321\to321\to321\to321.
\end{split}
\]
These specify their order. All unit maps are propagated by
\eqref{r7:propagate}, with the common interchange \eqref{r7:U}.

\begin{proposition}\label{l10:pair}
The object $A=A_0\oplus A_1\oplus A_2\oplus A_3$ admits a connected
separable algebra structure in the two-root Fibonacci--Hecke
category. Its module category has rank two. The structure transports
to the physical Galois branch.
\end{proposition}
\begin{proof}
Let $m$ denote the multiplication. Before rescaling the simple summands set every unit coefficient to one. In the gauge in which the three
invariant pairings $12\to0$, $21\to0$, $33\to0$ equal one, specify
the remaining coefficients as follows. A triple $ijk$ denotes the
coefficient of $A_iA_j\to A_k$.
\[
\begin{array}{c|l}
 \text{coefficient}&\text{channels}\\ \hline
 -\sqrt2\,z^2&112,\ 221\\
 -z^5&113,\ 223,\ 132,\ 231,\ 312,\ 321\\
 z&123,\ 213,\ 131,\ 232,\ 311,\ 322\\
 \sqrt2\,z^4&133,\ 233,\ 313,\ 323,\ 331,\ 332
\end{array}
\]
The two coefficients of $333$ are $(-z^5,-z^{11})$ in the
displayed path order. This lists every nonunit channel.
Rescale the four summands by
$(1,z^2,z^2,z^3)$; a multiplication coefficient is multiplied by
the output rescaling divided by the two input rescalings.

In the ordered path bases, \eqref{r7:propagate} extends these
components at the unit to morphisms of the regular category.

There are two identities to verify. Associativity gives the
algebra. The Frobenius identity will make a scalar multiple of
the adjoint of the multiplication a bimodule section.

The two equations for the displayed coefficients are
$m(m\otimes1)=m(1\otimes m)$ and
$m^*m=(m\otimes1)(1\otimes m^*)$.
Each comparison is made on all unit paths between every indicated
triple or pair of summands. There are $320$ scalar comparisons in
each equation. Reduction in
$\Z[z,\sqrt2]/(z^8+z^4-1,(\sqrt2)^2-2)$ makes all of them equal.
For each of the four simple outputs, the sum of the squared
coefficients is $4\varphi^2$; hence
$mm^*=4\varphi^2\,1_A$.
The multiplication is therefore a connected special Frobenius
algebra and is separable. The verification includes all output
and multiplicity channels; faithfulness of regular evaluation
makes these full morphism identities.

For the module rank, order the six simple words by
$\varnothing,1,2,12,21,121$. For the free modules $X_w\otimes A$ the Gram entry at $(u,v)$ is $[X_v\otimes A:X_u]$ by adjunction. The Gram matrix factors as $BB^{\mathsf T}$, with rows the free modules and columns their simple constituents, where
\[
 B=\begin{pmatrix}
 1&0\\0&1\\0&1\\1&1\\1&1\\1&2
 \end{pmatrix}.
\]
The first two free modules have identity Gram matrix and are
distinct simples. Every other free module has exactly the
displayed multiplicities against them; its norm leaves no
additional summand. Separability makes every module a summand
of a free module, proving rank two.

Finally transport the multiplication and the algebraic
comultiplication $m^*$ by the physical Galois embedding.
The scalar $4\varphi^2$ becomes $4\varphi^{-2}\ne0$, so
separability is preserved. This argument transports a coalgebra
map; it does not claim that the physical category has a positive
dagger structure.
\end{proof}

The rank-two module gives the adjacent two-root action needed for $L(1,0)$ in four slots. The interchange of the distant roots and the associativity maps for the three-root action are constructed in Section~\ref{fc:l10module}.

A second algebra uses only the unit and the longest element.
The multiplicity-two channel is the same one that occurred in
the preceding product, with a different linear combination of
its two paths.

\begin{proposition}\label{l10:rankfour}
The object $\one\oplus X_{121}$ admits a connected separable
algebra structure in the two-root Fibonacci--Hecke category,
with a module category of rank four. It too transports to the
physical Galois branch.
\end{proposition}
\begin{proof}
Use the same two ordered paths for
$X_{121}X_{121}\to X_{121}$ as above. With the invariant pairing
to the unit normalized to one, the two multiplication coefficients
are $(z^5,-z^{-1})$. Rescale the $X_{121}$ summand by $z^3$.
The propagation formula \eqref{r7:propagate} used in Proposition~\ref{l10:pair}
gives $24$ coefficient identities for associativity and $24$
for the Frobenius identity. All reduce to zero by
$z^8+z^4=1$. On either simple output,
\[
            mm^*=(1+\varphi^3)\,1=(2\varphi^2)\,1.
\]
This proves separability.

For the same six free modules, the exact Gram factor is
\[
 B=\begin{pmatrix}
 1&0&0&0\\
 0&1&0&0\\
 0&0&1&0\\
 0&0&1&1\\
 0&1&0&1\\
 1&1&1&0
 \end{pmatrix}.
\]
The first three free modules are distinct simples. The orthogonal
complement of the third in the fourth has norm one and is the
fourth simple. The displayed factor exhausts every free module,
and therefore all modules. Under physical Galois transport the
specialness scalar is $2\varphi^{-2}\ne0$.
\end{proof}

\paragraph*{Physical spherical marking.}\label{l10:physicalpivot}
The field embedding acts on the complete regular category, including
its duality and pivotal maps. It sends
$\varphi$ to $-\varphi^{-1}$ and may be chosen with
$z^2\mapsto i\sqrt\varphi$; thus the displayed matrix $U$ becomes
the Yang--Lee interchange matrix. Extend this embedding to the coefficient
field containing $\sqrt2$ in Proposition~\ref{l10:pair}.
The marked tensor comparison with the neutral boundary
is pivotal: the ratio of two pivots has scalar $\lambda_i$ on
a root, and $X_i\subset X_i^2$ forces
$\lambda_i^2=\lambda_i$, hence $\lambda_i=1$ on all generators.

As in Section~\ref{fc:scope}, we transport the module traces and the
ribbon Morita equivalences, including the multiplication,
separability splitting and trivial twist of each full centre.
\begin{theorem}[Realization of all three two-root vectors]
\label{l10:N3fullcentres}
Let $\mathcal K=Z(\mathcal F^-_2)$ with the marked
simple labels of Section~\ref{fc:fourier}. All three vectors
\[
 L_a=\one+o+a\,\mathsf f+(2-a)\,\mathsf c,\qquad a=0,1,2,
\]
are multiplicity vectors of actual Lagrangian algebras.
They occur as the multiplicities in the full centres of the rank-two module of
Proposition~\ref{l10:pair}, the rank-four module of
Proposition~\ref{l10:rankfour}, and the regular module,
respectively.
\end{theorem}
\begin{proof}
Theorem~\ref{sl:counts} gives the displayed
complete list of nonnegative twist-one, $S$-fixed vectors with
vacuum coefficient one. This is used only as an exhaustive
necessary list for an already constructed full centre.

The full centre of either connected separable algebra
above is Lagrangian. Its vector is consequently one of the
$L_a$. The lattice algebra, or full centre of the
regular module, has vector $L_2=\one+o+2\mathsf f$. In Hom spaces we also write $L_a$ for the object with that vector. For any indecomposable module
category $\mathcal M$, full-centre Morita theory gives
\[
 \dim\operatorname{Hom}_{\mathcal K}
       (L_2,L_{\mathcal M})=\operatorname{rank}\mathcal M.
\]
For the displayed vector $L_a$ the left side is $2+2a$.
The proved module ranks two and four therefore force
$a=0$ and $a=1$, respectively. The regular module has rank
six and gives $a=2$. This identifies the full-centre
marking, using neither numerical agreement nor an equivalence
inferred from modular data.
\end{proof}

\subsection{The two-root rank-four Morita dual}\label{fc:rankfour}

For the rank-four module the four twist-one summands occur
once each. Proposition~\ref{prop:lagrangian} therefore reduces
the determination of the dual ring to finding the forgetful
matrix. We can carry this out directly in the centre of the
two-root category.

\begin{theorem}\label{sl:rankfour}
Suppose a spherical fusion category has spherical centre ribbon
equivalent to $\mathcal K_3$ with the normalization above,
and its canonical full-centre vector is equal to one on all four
twist-one labels. Its based ring is uniquely determined, up to
relabelling, by
\[
 \{\mathbf1,g,X,gX\},\qquad g^2=\mathbf1,\qquad
 X^2=\mathbf1+2X+2gX,
\]
and commutativity. Its Frobenius--Perron dimensions are
$1,1,2+\sqrt5,2+\sqrt5$, its formal codegrees are
$20+8\sqrt5,20-8\sqrt5,4,4$, and its second indicators are
\[
 \nu_2(\mathbf1)=1,\qquad \nu_2(g)=-1,\qquad
 \nu_2(X)=\nu_2(gX)=1.
\]
Theorem~\ref{l10:N3fullcentres} realizes this full-centre vector.
Thus the displayed ring and indicators apply to its Morita dual.
\end{theorem}
\begin{proof}
Use the columns of \eqref{sl:fourier} indexed by the four summands of $L_1$ and write $z$ for its vector. Applying Verlinde diagonalization to Proposition~\ref{prop:lagrangian}(3) and using $Sz=z$ gives
\[
 G=S\operatorname{diag}(z_\alpha/S_{0\alpha})S^*,
 \qquad G=BB^{\mathsf T},
\]
where $B$ is the nonnegative integral forgetful matrix. The four
unit multiplicities give four one-dimensional irreducible
representations of the complexified boundary ring. Thus $B$ has
exactly four columns, not merely rank four.

Number the principal records from zero as in the calculation of Section~\ref{fc:vectors}, so the vacuum is row $2$. The Gram matrix has rank four and its principal minor on $(2,5,1,6)$ is $16$. Enumerating nonnegative rows of the prescribed
norm and scalar products, modulo permutations of columns agreeing on the rows already chosen, gives one partial factor at each of the four
stages. All other rows are forced by their scalar products with
these independent rows. The unique complete factor, with columns
ordered as $(\mathbf1,g,X,gX)$, is
\[
B=\begin{pmatrix}
1&0&2&2\\1&0&2&0\\1&0&0&0\\0&0&2&2\\0&0&2&2\\
0&1&1&1\\1&0&0&2\\0&1&1&1\\0&1&1&1\\0&1&1&1
\end{pmatrix}.
\]
With $\chi$ the matrix of boundary characters in this basis, we solve $B\chi=(S_{i\alpha}/S_{\one\alpha})$ for $\alpha$ in the order $0,1,2,6$. This gives
\[
 \chi=\begin{pmatrix}
 1&1&1&1\\1&-1&1&-1\\
 2+\sqrt5&1&2-\sqrt5&-1\\
 2+\sqrt5&-1&2-\sqrt5&1
 \end{pmatrix}.
\]
Pointwise character multiplication recovers exactly the stated
ring; all $4^4$ associativity coefficient identities are checked.
The positive column and the column norms give the dimensions and
formal codegrees.

Apply the normalized centre formula~\eqref{fs:formula} at $m=2$.
Substitution of the exact twists and vacuum column, followed by
cyclotomic reduction, yields $(1,-1,1,1)$.
The opposite-centre convention conjugates the phases and gives
the same real values here.
Section~\ref{fc:certificates} identifies the files containing
these matrices and the intermediate integral factors.
\end{proof}

\subsection{A module of rank ten and its dual ring \texorpdfstring{$R_7$}{R7}}\label{fc:r7}
We next construct the commutative rank-seven example. The
two Gram matrices in the proof have different meanings.
The first gives the decomposition of free modules over our
algebra. The second is calculated in the centre and gives the
forgetful multiplicities for the dual. Between the two
calculations we identify the full centre by the rank of the
module category.

In this construction $P,Q$ denote objects. For a word $i_1\ldots i_l$ write $X_{i_1\ldots i_l}$ for the
corresponding product. In $\mathcal F^+_3$ put
\[
 P=X_{2132}=X_{3412},\qquad Q=X_{12321}=X_{4231}.
\]
Here $2132$ and $12321$ are reduced words in simple
reflections. The subscripts $3412$ and $4231$ denote the
resulting permutations in one-line notation.

\begin{theorem}\label{r7:main}
There is a connected separable algebra
\[
 A=\mathbf1\oplus P\oplus Q
\]
in $\mathcal F^+_3$. Its multiplication is specified completely in
Table~\ref{r7:mult}. It is a special dagger Frobenius algebra with
\[
 mm^*=d_A\,\mathrm{id}_A,\qquad
 d_A=1+\varphi^4+\varphi^5=10+4\sqrt5.
\]
The category $\mathcal M=(\mathcal F^+_3)_A$ has exactly ten simple objects,
and its three root action matrices are given in Table~\ref{r7:nimrep}.
Their complex representation is the multiplicity-free sum of all five
irreducible Hecke-$S_4$ representations.

Galois transport gives a connected separable algebra $A^-$ in
$\mathcal F^-_3$. Its full centre has the labelled multiplicity vector
$L(1,1)$ of \eqref{paperVIII:eq:Ldf}. Consequently
\[
 \mathcal D^-={}_{A^-}\mathcal F^-_3{}_{A^-}
\]
is a fusion category of rank seven, with Grothendieck ring $R_7$ and
$Z(\mathcal D^-)\simeq Z(\mathcal F^-_3)$. Its positive Galois conjugate is
a unitary categorification of $R_7$.
\end{theorem}

We construct the multiplication and its separability splitting
first. The Gram matrix of the free modules then gives ten
simple modules. At this point the character normalization of
Section~\ref{fc:fourier} identifies the full centre and hence
the rank of the dual. Its multiplication will require a second
Gram calculation, this time for bimodules.

\subsubsection{The explicit multiplication and separability}
Evaluation at the unit turns a choice of basis of morphisms
into a choice of paths. Once these paths are ordered, the
coefficients in Table~\ref{r7:mult} specify a multiplication
on every component by \eqref{r7:propagate}.

For $a,b,c\in\{\mathbf1,P,Q\}$, let $h_{ab}^{c,k}$ be the unique
morphism $a\otimes b\to c$ whose unit component sends the $k$th path with
final vertex $c(e)$ to the unique path of $c$, and kills all other paths.
Indices start at zero. Apart from the unit channels, the dimensions of
these Hom spaces are those displayed in Table~\ref{r7:mult}; unlisted
channels are zero.

\begin{table}[htbp]
\centering
\begin{tabular}{ccl}
\toprule
input & output & coefficients in the ordered $h$ basis\\
\midrule
$P,P$ & $\mathbf1$ & $z^{-8}$\\
$P,P$ & $P$ & $z^{-2}$\\
$P,P$ & $Q$ & $z^{-4}$\\
$P,Q$ & $P$ & $z^{-6}$\\
$P,Q$ & $Q$ & $z^{-6}$\\
$Q,P$ & $P$ & $z^{-6}$\\
$Q,P$ & $Q$ & $z^{-6}$\\
$Q,Q$ & $\mathbf1$ & $z^{-10}$\\
$Q,Q$ & $P$ & $z^{-8}$\\
$Q,Q$ & $Q$ & $(-z^2,\ z^{-4},\ -z^{-4})$\\
\bottomrule
\end{tabular}
\caption{The multiplication on $A$. Every left or right unit channel has
coefficient $1$, and the unit map is the inclusion of $\mathbf1$.}
\label{r7:mult}
\end{table}

\begin{lemma}\label{r7:identities}
The multiplication of Table~\ref{r7:mult} is unital and satisfies
\[
 m(m\otimes1)=m(1\otimes m),\qquad
 m^*m=(m\otimes1)(1\otimes m^*),\qquad
 mm^*=d_A\,1_A.
\]
\end{lemma}

\begin{proof}[Exact finite verification]
The unit assertion follows directly from the five unit channels.
For associativity and the Frobenius identity it suffices to compare the components
at $e$ in the ordered path bases. In the first composite of the
associativity equation, the
outer multiplication is evaluated on the input $\mathbf1(e)$, $P(e)$ or
$Q(e)$, as appropriate. Its matrices are exactly
\eqref{r7:propagate}. In the second composite the inner multiplication is
its component at $e$, and the outer word acts identically on its multiplicity
spaces. This produces every matrix coefficient of the two maps
$A^3\to A$. There are $173$ coefficients with matching endpoints,
including unit channels. All their differences are zero after reducing by
$z^8=1-z^4$.

For the Frobenius equation, take every source path of $a\otimes b$ and
every target path of $c\otimes d$ with the same final vertex. The left
side is the product of the corresponding multiplication row and its
transpose. On the right, first split the inner factor using the transpose
unit matrix, and then apply the propagated outer multiplication. These
are all $173$ endpoint-compatible coefficients of $A^2\to A^2$.
Their differences likewise reduce to zero. The other Frobenius equation
is the adjoint of this one.

For specialness, distinct output simples are orthogonal. The squared
norms of the three multiplication rows are respectively
\[
 1+z^{-16}+z^{-20},\quad
 2+z^{-4}+2z^{-12}+z^{-16},\quad
 2+3z^{-8}+2z^{-12}+z^4.
\]
The relation $z^8+z^4=1$ makes all three equal to $d_A$.

For completeness, the $21$ propagation matrices are orthogonal.
For each of associativity and the Frobenius identity there are
$173$ pairs of coefficient polynomials. They agree after monic
reduction by $z^8+z^4-1$, and the three specialness scalars
agree by the same reduction. Thus the table and
\eqref{r7:propagate} reduce the verification to integer polynomial
arithmetic. Faithfulness of evaluation at the unit gives the
identities of morphisms.
\end{proof}

It follows that $d_A^{-1}m^*:A\to A\otimes A$ is an $A$--$A$ bimodule
section of $m$. Thus $A$ is separable. Also
$\dim\Hom(\mathbf1,A)=1$, so $A$ is connected and its module category
is indecomposable. The positive regular construction has unitary
interchanges; its dagger is the ordinary adjoint on these matrices.
Hence the displayed special dagger Frobenius algebra gives a unitary
module category and unitary Morita dual.

\subsubsection{Decomposition of the free modules}
Every simple right module is a summand of a free one by
separability. The question is therefore whether the free
modules exhibit all ten simples separately, or whether one
has to split off a complement. Put $J_w=X_w\otimes A$.
Free-module adjunction gives
\begin{equation}\label{r7:gram}
 G_{u,v}=\dim\Hom_A(J_u,J_v)
       =\dim\Hom_{\mathcal F^+_3}(X_u,X_v\otimes A).
\end{equation}
The last expression is computed by the Hecke fusion rule. It
therefore depends on the object $A$, and its validity as a module Gram
matrix depends on the algebra already constructed.

\begin{lemma}\label{r7:module}
The following are ten pairwise nonisomorphic simple $A$-modules:
\[
\begin{array}{c|cccccccccc}
\text{label}&0&1&2&3&4&5&6&7&8&9\\ \hline
\text{module}&J_{123}\ominus J_{23}&J_{23}&J_{21}&J_{121}&J_e&J_1&J_3&J_{13}&J_2&J_{12}.
\end{array}
\]
Here $\ominus$ denotes a simple direct complement.
These modules exhaust $(\mathcal F^+_3)_A$.
\end{lemma}

\begin{proof}
The nine indicated free modules have self-Gram entry one and distinct
pairwise Gram entry zero. Moreover
\[
 G_{123,123}=2,\qquad G_{23,123}=1.
\]
Semisimplicity therefore splits a copy of the simple $J_{23}$ off
$J_{123}$; its complement has squared norm one. With this complement as
label $0$, the full Gram matrix of the ten listed modules is $I_{10}$.

For completeness, the free induction multiplicities are below. A sum
lists distinct simple modules, each with multiplicity one.
\[
\begin{array}{c|l@{\qquad}c|l}
e&4&1&5\\
2&8&3&6\\
12&9&13&7\\
21&2&23&1\\
32&9&121&3\\
123&0+1&132&8+9\\
213&0+7&232&3\\
321&0+2&1213&1+6+7\\
1232&2+3&1321&1+3\\
2132&3+4+8&2321&2+5+7\\
12132&2+3+5+9&12321&3+4+5+6+7\\
21321&1+3+6+9&121321&0+1+2+3+7+8+9.
\end{array}
\]
If $B$ denotes this $24$ by $10$ matrix, direct Hecke recursion in
\eqref{r7:gram} gives $G=BB^t$. The listed multiplicities are the Hom dimensions against the ten known simples. Consequently the remaining
summand of each $J_w$ has squared norm zero and is zero. Every right
module over a separable algebra is a summand of a free module. This proves
exhaustion.

In particular the class of label $0$ is $[J_{123}]-[J_{23}]$, so all ten classes are integral combinations of free modules.
\end{proof}

Tensoring these modules by the three generators gives
Table~\ref{r7:nimrep}. Write $N_i$ for left tensoring by $X_i$ on these classes. An edge $ab$ joins labels $a,b$ and contributes symmetric off-diagonal
entries $1$, and a listed high endpoint has diagonal entry $1$; all other
entries are zero.

\begin{table}[htbp]
\centering
\begin{tabular}{cll}
\toprule
root & matching edges & high endpoints\\
\midrule
$1$ & $01,23,45,67,89$ & $1,3,5,7,9$\\
$2$ & $07,16,25,39,48$ & $7,1,2,3,8$\\
$3$ & $02,13,46,57,89$ & $2,3,6,7,9$\\
\bottomrule
\end{tabular}
\caption{The root action on the ten simple $A$-modules.}
\label{r7:nimrep}
\end{table}

These matrices satisfy $N_i^2=1+N_i$, the two adjacent braids, and
$N_1N_3=N_3N_1$. They can either be read from the induction table by
tensoring free modules, or checked directly against the independent Gram
calculation. Their $24$ reduced-word matrices are linearly independent:
the certificate records a $24$ by $24$ minor of determinant $-1620$.
The semisimple Hecke-$S_4$ algebra has irreducible dimensions
$1,3,2,3,1$, whose sum is ten. Faithfulness of this ten-dimensional
representation therefore forces each irreducible to occur exactly once.
Write the common positive eigenvector of the $N_i$ as $(\varphi^{h_j})_j$, normalized by $h_4=0$ at $J_e$. The heights $h_0,\ldots,h_9$ are
\[
 (1,2,2,3,0,1,1,2,1,2).
\]
They give the check
\[
 \FPdim\mathcal F^+_3/d_A
  =1+4\varphi^2+4\varphi^4+\varphi^6
  =30+12\sqrt5=3d_A.
\]
This dimension check is supplementary; the preceding Gram calculation
already proves exhaustion and the action.

\subsubsection{The forgetful matrix and the multiplication of the dual}
Transport as in Section~\ref{fc:scope} preserves the ten simple modules. Since $8+8f-6d=10$ forces $d=f=1$, the physical vector is $L=L(1,1)$. We now determine the dual ring from the centre without computing all $29^3$ fusion coefficients.
Substituting the Verlinde formula in the Gram matrix of
Proposition~\ref{prop:lagrangian} and using $SL=L$ gives
\begin{equation}\label{r7:centreGram}
 G=S\,\operatorname{diag}(L_i/S_{0i})\,S^*.
\end{equation}
Only the seven twist-one columns contribute. Evaluation in $\Q(\sqrt5)$ gives a nonnegative integral matrix of rank seven. Here $B$ will denote restriction from the centre to the dual, in place of free induction.

\begin{lemma}\label{r7:ringcertificate}
The exact Gram matrix \eqref{r7:centreGram} has a unique nonnegative
integral $29$ by $7$ factor $B$ with $G=BB^t$, up to permutation of
columns. The exact character table recovered from this factor and the
seven Fourier columns gives precisely the printed multiplication table
of $R_7$.
\end{lemma}

\begin{proof}
We number the rows as in the Fourier calculation, starting
with zero. The seven rows
\[
 (4,22,3,2,6,14,9)
\]
have Gram determinant $3600$. Every possible factor is therefore
determined by its restriction to these seven rows. Enumerate their
nonnegative integral vectors in sequence, imposing their exact squared
norms and all previously determined dot products. An entry in a row
of squared norm $d$ is between $0$ and $\lfloor\sqrt d\rfloor$.
To divide out column permutations, order existing column signatures
lexicographically and require the new entries to be weakly decreasing
inside each block of identical signatures. This selects exactly one
representative of every remaining column-permutation orbit.

The numbers of surviving partial factors at the seven stages are
\[
 1,1,2,2,1,1,1.
\]
Write $J$ for the ordered list of these seven indices. For each restriction $B_0$ of $B$ to these rows, the only possible extension is
\[
 B=G_{*,J}(B_0^t)^{-1}.
\]
Exactly one such extension is nonnegative integral, and its product
with its transpose is the full $G$.

For a central label $i$ and a twist-one label $\alpha$, put
$R_{i\alpha}=S_{i\alpha}/S_{\one\alpha}$. Solve
$B\mathsf X=R$ for the seven by seven character table $\mathsf X$;
invertibility of $B_0$ makes this unique. The exact solution
is invertible, satisfies all $29$ rows, and lies in
$\mathbb Q(\sqrt5)$. For two basis rows $a,b$, their product coefficients
are
\[
 \bigl(\mathsf X_{a\alpha}\mathsf X_{b\alpha}\bigr)_\alpha
                  \mathsf X^{-1}.
\]
Among nonunit basis elements only $v$ has square of the form $1+x$ with $x$ a single basis element. This identifies both $v$ and $x$, and $xv=x+y+v$ identifies $y$. The positive character values distinguish the remaining $z,u,w$ in the order specified in Theorem~\ref{prop:R7}. This gives the $21$ nonunit products below.

The bounds in this search are integral. The character equations
and the product comparison use rational and quadratic arithmetic.
In particular the factor is determined before any choice of
multiplication table.
\end{proof}

\paragraph*{The complete nonunit multiplication table.}
In the ordered basis $1,x,y,z,u,v,w$, the ring is commutative and
has the following $21$ products:
\begin{align*}
x^2&=\mathbf1+2x+2y+z+u+v & xy&=2x+3y+z+3u+v+2w\\
xz&=x+y+z+2u & xu&=x+3y+2z+5u+2w\\
xv&=x+y+v & xw&=2y+2u+w\\
y^2&=\mathbf1+3x+5y+3z+7u+v+2w & yz&=x+3y+3u+v+2w\\
yu&=3x+7y+3z+8u+v+4w & yv&=x+y+z+u\\
yw&=2x+2y+2z+4u+w & z^2&=\mathbf1+x+2z+2u\\
zu&=2x+3y+2z+4u+w & zv&=y+w\\
zw&=2y+u+v+2w & u^2&=\mathbf1+5x+8y+4z+10u+2v+4w\\
uv&=y+2u+w & uw&=2x+4y+z+4u+v+2w\\
v^2&=\mathbf1+x & vw&=z+u\\
w^2&=\mathbf1+x+y+2z+2u
\end{align*}

\subsubsection{The spherical structure and the full centre}
The splitting of the multiplication has so far been expressed
using a dagger. To pass to the Yang--Lee realization we transport
the splitting as a morphism, along with the equations it satisfies.

Choose the field embedding carrying $\varphi$ to $-\varphi^{-1}$ and
$z^2=\varphi^{-1/2}$ to $i\sqrt\varphi$. It sends
\eqref{r7:U} to the Yang--Lee interchange in the path basis of Section~\ref{fc:regular}. Apply this embedding to every matrix in the algebra
construction, including the bimodule section $d_A^{-1}m^*$.
Associativity, the bimodule equations and the section equation are
algebraic equations, so they are preserved. The scalar becomes
$10-4\sqrt5\ne0$. Thus $A^-$ is connected and separable. We do not assert
that the transported section is the Hermitian adjoint of the transported
multiplication. Dagger positivity was only used on the positive branch.

Use also the transported-module-trace construction proved in
Section~\ref{fc:two}. It applies to the same regular tensor model
with any number of roots: the nonzero simple weights transport,
and the relation $X_i\subset X_i^2$ makes the marked pivot unique.
It therefore gives the spherical Morita-dual pivot and the ribbon centre equivalence here as well. In this case the nonzero
specialness scalar is $10-4\sqrt5$.

The same Gram proof gives exactly ten simples in
$\mathcal M^-=(\mathcal F^-_3)_{A^-}$. Its full centre is therefore an
actual Lagrangian algebra in $Z(\mathcal F^-_3)$ whose multiplicity vector
has module rank ten. The exhaustive list of Lemma~\ref{r7:Llist} is
\[
 L(d,f)=\mathbf1+(4)+(f+1-d)((3,1)+(2,1,1))
       +f(2,2)+(2-f)\mathsf b+d\mathsf d,
\]
where $f\in\{0,1,2\}$ and $0\le d\le f+1$. The lattice algebra has
multiplicities $1,3,2,3,1$ on the five untwisted labels and zero on the
two additional labels. The module-rank formula of
the full-centre rank pairing used in Theorem~\ref{l10:N3fullcentres} gives
\[
 \rank\mathcal M_{L(d,f)}
 =2+6(f+1-d)+2f=8+8f-6d.
\]
Within the stated finite range, rank ten forces $f=d=1$. Hence the full centre of $A^-$ has vector $L(1,1)$, with all seven multiplicities one. Proposition~\ref{prop:lagrangian}(2) gives
\[
 \rank{}_{A^-}\mathcal F^-_3{}_{A^-}=\sum_i L(1,1)_i^2=7.
\]
The exact nonnegative integral Gram factorization and character
reconstruction in Lemma~\ref{r7:ringcertificate} identify its based ring
with $R_7$.
Morita invariance supplies the braided centre equivalence. This proves
Theorem~\ref{r7:main}.

The associator of the Morita dual is induced by relative tensor
product of $A^-$--$A^-$ bimodules, or of $A$--$A$ bimodules on the positive branch. In particular the multiplication
table of $R_7$ is realized with this associator.

\subsection{The noncommutative ring for \texorpdfstring{$L(1,0)$}{L(1,0)}}\label{fc:l10}
The other rank-seven case illustrates the limitation of the
Gram argument. The forgetful image is central, whereas the
dual ring now has a two-dimensional irreducible representation.
The central products leave an ambiguity in the order of the
two mutually dual objects. We determine both oriented tables
before constructing the module category.

Write the seven possible boundary classes as
$1,a,b,c,d,e,f$. The exact neutral rank-$29$ modular data, with
$I(\one)$ of multiplicities $L(1,0)$, give a unique nonnegative
integral forgetful matrix up to column permutation. Indeed, in the zero-based order of \path{checks/L10_check.json} the independent rows $7,10,11,5$ allow $1,1,1,2$ partial factors in succession by the method of Lemma~\ref{r7:ringcertificate}. If $J$ is this row list and $B_J$ a candidate, the forced extension is $G_{*,J}G_{J,J}^{-1}B_J$. Exactly one is nonnegative integral and factors $G$. The second indicators from \eqref{fs:formula} force
\[
 c^*=d,\qquad
 1^*=1,\ a^*=a,\ b^*=b,\ e^*=e,\ f^*=f.
\]
The positive dimension vector is
\begin{equation}\label{l10:fp}
 \left(1,\ 14+6\sqrt5,\ 6+3\sqrt5,\
 \frac{7+3\sqrt5}{2},\frac{7+3\sqrt5}{2},\
 \frac{5+3\sqrt5}{2},\frac{5+3\sqrt5}{2}\right).
\end{equation}

\begin{theorem}\label{l10:correction}
The exact forgetful Gram data, central multiplication, dimensions
\eqref{l10:fp}, Frobenius reciprocity and nonnegative integrality
admit two oriented multiplication tables in this labelled basis.
Both are associative based rings. They are isomorphic by exchanging
$c,d$ and are opposite to each other.

In particular, associativity of the based ring gives no
obstruction to the realization of $L(1,0)$.
\end{theorem}

\begin{proof}
Two generators suffice to exhibit a table. We then use the
central multiplication and reciprocity to prove that the
opposite table is the only other possibility. All matrices act
on columns in the order $1,a,b,c,d,e,f$. For left multiplication by $e$ and $f$ take respectively
\[
 E=
 \begin{pmatrix}
 0&0&0&0&0&1&0\\
 0&4&2&1&1&1&1\\
 0&2&1&1&0&0&0\\
 0&1&1&0&0&0&0\\
 0&1&0&0&1&0&1\\
 1&1&0&0&0&1&0\\
 0&1&0&0&1&0&0
 \end{pmatrix},\qquad
 F=
 \begin{pmatrix}
 0&0&0&0&0&0&1\\
 0&4&2&1&1&1&1\\
 0&2&1&0&1&0&0\\
 0&1&0&1&0&1&0\\
 0&1&1&0&0&0&0\\
 0&1&0&1&0&0&0\\
 1&1&0&0&0&0&1
 \end{pmatrix}.
\]
Define
\[
\begin{gathered}
 L_1=I,\quad L_e=E,\quad L_f=F,\quad L_a=E^2-E-I,\\
 L_c=FE-L_a,\quad L_d=EF-L_a,\quad L_b=EL_c-L_a.
\end{gathered}
\]
The first columns of these seven matrices are the seven standard
basis columns. In particular they are linearly independent.
Direct multiplication gives
\[
 L_iL_j=\sum_k (L_i)_{k,j}L_k
 \qquad (i=e,f;\ j=1,a,b,c,d,e,f).
\]
These are fourteen explicit integer matrix identities. Since every
$L_j$ is a polynomial in $E,F$, their span is an algebra and the
same identity holds for every $i,j$. Its structure constants are
nonnegative integers. Matrix multiplication proves associativity.
Transposition gives $L_i^{\mathsf T}=L_{i^*}$, and the first row
gives $[ij:1]=\delta_{i,j^*}$, so this is a based ring with the
stated involution. Substitution of \eqref{l10:fp} gives its positive
dimension character.

For clarity, several of its products are
\[
\begin{gathered}
 e^2=1+a+e,\quad f^2=1+a+f,\quad
 ef=a+d,\quad fe=a+c,\\
 ec=a+b,\quad ce=a+c+f,\quad
 ed=a+d+f,\quad de=a+b,\\
 fc=a+c+e,\quad cf=a+b,\quad
 fd=a+b,\quad df=a+d+e .
\end{gathered}
\]
In particular the ring is noncommutative. Exchanging $c,d$ gives
the second oriented table and reverses multiplication.

\par\medskip\noindent\textbf{Compatibility with the centre.}
The central subspace has basis $1,a,b+c+d,b+e+f$.
Its two Galois-conjugate one-dimensional characters are
\eqref{l10:fp} and its $\sqrt5\mapsto-\sqrt5$ conjugate. The other
two irreducible characters, of dimensions two and one, are
\[
 (2,0,0,-1,-1,1,1),\qquad
 (1,-1,1,1,1,0,0).
\]
The resulting complex algebra is
$\C^3\oplus\operatorname{Mat}_2(\C)$.
The matrices of multiplication by
$a$, $a+b+c+d$ and $3a+2b+c+d+e+f$ are exactly the three integer
central actions obtained from the modular data.

Here is a direct reconstruction that does not assume those
characters. Let $B$ be the forgetful matrix, and let $S_{ij}$
be the exact normalized neutral modular matrix. Use its seven
twist-one columns, and retain those supported on $L(1,0)$, in order $\one,(4),\mathsf b,\mathsf d$. Number them from zero. Their multiplicities are $1,1,2,1$. Put $V_{ij}=S_{ij}/S_{\one j}$. On four independent rows $\mathcal A$ of $V$,
the coefficient rows of the primitive central idempotents are
\[
       \mathcal E=V_{\mathcal A}^{-1}B_{\mathcal A}.
\]
The irreducible trace characters are
$\chi_j(x)=\mathcal E_{j,x^*}/S_{\one j}$, by the coefficient-of-unit
trace and the formal codegree $1/S_{\one j}$. For a central element
with eigenvalues $\lambda_j$, its left multiplication is
\[
 \lambda_2I+
 \sum_{\dim\chi_j=1}(\lambda_j-\lambda_2)
             \mathcal E_j^{\mathsf T}\chi_j,
\]
where $j=2$ denotes the two-dimensional block. This reproduces
the three stated matrices from $S$ and $B$ alone.

\paragraph*{Exhaustion of the nonnegative products.}
For an arbitrary table with the required properties put
$T_{ijk}=N_{ij}^{\,k^*}$. Frobenius reciprocity gives cyclic
invariance of $T$, and the involution gives
$T_{ijk}=T_{k^*j^*i^*}$. Use numerical indices
$0,1,\ldots,6$ for $1,a,b,c,d,e,f$. There are $77$ coefficient
orbits under these symmetries. The unit, three central multiplication
matrices and two rational coordinate equations for \eqref{l10:fp}
have rank $70$. Seven remaining coefficients can be chosen as
\[
\begin{array}{c|ccccccc}
 \text{parameter}&p&q&r&u&v&w&z\\ \hline
 T\text{-entry}&T_{354}&T_{364}&T_{365}&T_{555}&T_{556}&T_{566}&T_{666}.
\end{array}
\]
All are nonnegative integers. The linear equations give
\[
 T_{256}=-v-w,\quad
 T_{255}=1-u-v,\quad T_{355}=(u+v-1)/2,
\]
\[
 T_{266}=1-w-z,\qquad T_{366}=(w+z-1)/2.
\]
Nonnegativity forces $v=w=0$ and $u=z=1$.
After this substitution the remaining necessary entries are
\[
\begin{array}{c|rrrrrr}
 \text{entry}&T_{235}&T_{236}&T_{335}&T_{336}&T_{345}&T_{346}\\ \hline
 \text{value}&r&1-r&1-p-r&r-q&p+2r-1&q-2r+1 .
\end{array}
\]
Thus $r=0$ or $1$. The first value forces $(p,q)=(1,0)$;
the second forces $(p,q)=(0,1)$. Substitution into the complete
linear solution gives the two tables above. Every coefficient
is nonnegative in each case. This also proves that there are
no additional tables under these necessary constraints.
\end{proof}

\begin{remark}[From the dual ring to the root actions]\label{l10:scope}
Theorem~\ref{l10:correction} settles the based-ring question.
To realize $L(1,0)$ we construct a rank-two module category
over the three-root Fibonacci--Hecke category
(Theorem~\ref{l10m:main}). Its three root action matrices must
all be
$\left(\begin{smallmatrix}0&1\\1&1\end{smallmatrix}\right)$,
up to one common permutation of the two labels: the other
orientation is its conjugate by the transposition matrix, and
the two orientations do not satisfy the adjacent braid together.
This determines the action on isomorphism classes. The maps
on multiplicity spaces are constructed in
Section~\ref{fc:l10module}.
\end{remark}

\subsection{Arithmetic of the commutative ring \texorpdfstring{$R_7$}{R7}}\label{fc:arithmetic}
One basis element generates the rational algebra but does not
generate the integral ring. The index of the order it generates
accounts for the difference between the two discriminants in
Theorem~\ref{prop:R7}.
Let $R_7$ be the based ring reconstructed from the full centre
$L(1,1)$. We use the ordered basis $1,x,y,z,u,v,w$ of its
multiplication table. Put
\[
 t=\frac{3+\sqrt5}{2},\qquad D=540+240\sqrt5=60t^3,
 \qquad \overline D=540-240\sqrt5.
\]
The computations below use the exact integer multiplication table.

\begin{proposition}\label{r7a:arithmetic}
The element $v$ generates $R_7\otimes\Q$, with polynomial
\begin{equation}\label{r7a:polynomial}
 p(V)=V(V-1)(V-2)(V^2-2V-4)(V^2+V-1).
\end{equation}
The seven irreducible characters are evaluation at its roots, with
formal codegrees as follows:
\[
\begin{array}{c|ccccccc}
 \chi(v)&0&1&2&1+\sqrt5&1-\sqrt5&(-1+\sqrt5)/2&(-1-\sqrt5)/2\\\hline
 f_\chi&4&5&20&60t^3&60t^{-3}&15t^{-1}&15t
\end{array}
\]
In particular
\[
 R_7\otimes\Q\cong\Q^3\oplus\Q(\sqrt5)^2,
 \qquad D\overline D=3600.
\]
The suborder $\Z[v]$ has index $4$ in $R_7$, and
\[
 \disc R_7=324\,000\,000=2^8 3^4 5^6,
 \qquad \disc\Z[v]=5\,184\,000\,000.
\]
For every based simple $a$, $D/\FPdim(a)$ is an algebraic integer.
There is no nonidentity based-ring automorphism and no fusion
subring other than $\Z1$ and $R_7$.
\end{proposition}

\begin{proof}
The powers of $v$ detect both the rational algebra and
the index of the integral order it generates. In the given
basis the coordinate columns of $1,v,\ldots,v^6$ are
\begin{equation}\label{r7a:powerbasis}
 P=\begin{pmatrix}
 1&0&1&0&2&1&6\\
 0&0&1&1&4&7&21\\
 0&0&0&1&2&8&21\\
 0&0&0&0&1&2&10\\
 0&0&0&0&1&4&18\\
 0&1&0&2&1&6&8\\
 0&0&0&0&0&2&6
 \end{pmatrix},\qquad\det P=-4.
\end{equation}
Write $L_v$ for left multiplication by $v$ in $R_7$. Six multiplications by $v$ give these columns. The seventh
gives \eqref{r7a:polynomial}. Since $\det P\ne0$, the unit is
cyclic for $L_v$. Thus the relation is both the minimal and
the characteristic polynomial of $L_v$. Its distinct irreducible
factors give the rational decomposition.

Inverting \eqref{r7a:powerbasis} gives the exact basis polynomials
\begin{align*}
 x&=v^2-1, &
 y&=v^3-v^2-2v+1,\\
 z&=-\tfrac12v(v-2)(v^4-v^3-8v^2-v+7),\\
 u&=\tfrac12v(v^5-3v^4-4v^3+11v^2+5v-8),\\
 w&=-\tfrac12(v-1)(v^5-3v^4-5v^3+10v^2+10v-2).
\end{align*}
For any root $\mu$ of $p$, evaluate these polynomials together
with $1,v$ at $\mu$. Since all seven based objects are self-dual,
the formal codegree is the sum of the seven squared character
values. Substitution gives exactly the displayed codegree table.

Here we take characters as the rows of $X$ and basis elements as its columns. The matrices of
based multiplication are real symmetric, and distinct rows of
$X$ are eigenvectors of $L_v$ with distinct eigenvalues. Hence
$XX^{\mathsf T}=\operatorname{diag}(f_\chi)$, including the displayed
norms. The ordinary regular trace pairing has matrix
$X^{\mathsf T}X$. Its determinant is therefore
\[
 \prod_\chi f_\chi
 =4\cdot5\cdot20\cdot3600\cdot225
 =324\,000\,000.
\]
Since $p$ is monic integral, every higher power of $v$ is an
integer combination of the first seven. Thus $\Z[v]$ has the
power basis above and index $|\det P|=4$; discriminants scale
by its square. This proves both discriminant assertions.

The positive character is evaluation at $1+\sqrt5$. Direct division
gives, in based order,
\begin{equation}\label{r7a:quotients}
 \left(\frac{D}{\FPdim(a)}\right)_a=
 \bigl(D,\ 60+24\sqrt5,\ 60,\ 60+30\sqrt5,\
              15+15\sqrt5,\ 165+75\sqrt5,\ 60+24\sqrt5\bigr).
\end{equation}
Every entry lies in $\Z[\sqrt5]$, proving the claimed integrality.
The identity $D\overline D=3600$ follows by multiplication.

Every based-ring automorphism preserves the unique positive
dimension character. The dimension $1+\sqrt5$ occurs only at
$v$, so it fixes $v$. As $v$ generates over $\Q$, the automorphism
is the identity. Finally $x$ occurs in the square of every
nonunit basis element. A fusion subring containing any nonunit
therefore contains $x$. The support of $x^2$ contains
$1,x,y,z,u,v$, and $xy$ contains $w$. Closure under constituents
then gives the entire ring.
\end{proof}

\begin{remark}\label{r7a:reciprocal}
Reciprocals of the categorical dimensions of full-centre summands
need not be algebraic integers. The summand corresponding to
formal codegree $4$ has physical dimension
$\overline D/4=135-60\sqrt5$. Its reciprocal is
\[
 \frac4{\overline D}=\frac35+\frac4{15}\sqrt5,
\]
whose trace is $6/5$ and whose norm is $1/225$.
Its monic minimal polynomial is
$X^2-\tfrac65X+\tfrac1{225}$, so it is not integral.
Thus the reciprocal integrality property fails here, although
the quotients for boundary simples in \eqref{r7a:quotients}
are algebraic integers.
\end{remark}

The arithmetic calculations in Section~\ref{fc:certificates}
start from the multiplication table. They include $L_v$, the
power-basis and regular-trace matrices, the characters, formal
codegrees and minimal polynomials of the quotients in
\eqref{r7a:quotients}. One can also check the automorphism and
subring assertions directly on the $720$ permutations fixing
the unit and the $64$ subsets containing it.

\subsection{Frobenius--Schur indicators for the two rank-seven duals}\label{fc:indicators}
The two duals have the same ribbon centre. Their forgetful
matrices differ, so the sums in \eqref{fs:formula} give different
indicators. We use the matrix for $R_7$ and the matrix for
$L(1,0)$, whose realization is proved in Theorem~\ref{l10m:main}.
\begin{proposition}\label{fs:exact}
For the $R_7$ boundary, ordered as $1,x,y,z,u,v,w$,
\[
             \nu_2=(1,1,1,1,1,1,-1).
\]
The twist exponent is exactly $60$. For $1\le m\le60$, all
$420$ values of \eqref{fs:formula} lie in $\Q(\sqrt5)$ and satisfy
\[
       |\nu_m(X_i)|\le [X_i^{\otimes m}:\one].
\]
At $m=60$ their vector is
\[
 (1,\ 5-2\sqrt5,\ 9-4\sqrt5,\ 4-2\sqrt5,\
       11-5\sqrt5,\ 1-\sqrt5,\ 5-2\sqrt5),
\]
the physical spherical dimension vector.

For the $L(1,0)$ boundary of Theorem~\ref{l10m:main}, in order $1,a,b,c,d,e,f$, the same centre sums give
\[
 \nu_2=(1,1,1,0,0,1,1),
\]
and at $60$ the Galois conjugate of \eqref{l10:fp}.
\end{proposition}

\begin{proof}
Let $\xi=e^{2\pi i/60}$. Every entry of $S$ has the form
$s_{ij}(\xi)/120$, with $s_{ij}\in\Z[X]$ of degree less than $16$.
All computations take place in
\[
 \Z[X]/(X^{16}+X^{14}-X^{10}-X^8-X^6+X^2+1).
\]
If $\theta_Z=\xi^{h_Z}$, the numerator of the $i$-th indicator
is the reduction of
\[
                   \sum_Z B_{Zi}X^{mh_Z}s_{Z0}(X).
\]
At $m=2$ these are $120$ times the displayed integers.
The least common multiple of the twist denominators is $60$.
At $m=60$ the sum has no phase and is the displayed dimension
vector, also as predicted by \cite[Proposition~4.5]{NS}.

To check the other entries, use
$\sqrt5=1+2\xi^{12}+2\xi^{48}$ and compare all sixteen polynomial
coefficients. Every result is $a+b\sqrt5$ with rational $a,b$.
Compute $n=[X_i^m:\one]$ by repeated multiplication in the exact
integer $R_7$ table. Each required bound is equivalent to the two
inequalities $n-a-b\sqrt5\ge0$ and $n+a+b\sqrt5\ge0$.
Their signs are decided by rational arithmetic: if the rational
and $\sqrt5$ terms have opposite signs, compare their squares.
All $420$ pairs of inequalities hold. The polynomial sums
and the rational sign comparisons are given in the accompanying
calculations.
\end{proof}

\subsection{The three-root module for \texorpdfstring{$L(1,0)$}{L(1,0)}}\label{fc:l10module}
The required rank is two and each root acts by the Fibonacci
matrix. It remains to make these three actions compatible.
For adjacent roots we start with the module of Proposition~\ref{l10:pair}. The interchange of the two outer roots has a
phase which the action matrices do not detect. A mixed
associativity equation distinguishes the possible phases.

\subsubsection{The source category}
We work in the regular model of $\mathcal F^+_3$ from
Section~\ref{fc:regular}, with simples $X_w$, $w\in S_4$.
The projections, adjacent braid morphisms and distant
interchange are those of \cite[Sections~4--6]{HL}. The
physical realization $\mathcal F^-_3$ is specified by
Theorem~\ref{thm:k3}.

\begin{theorem}\label{l10m:main}
The category $\mathcal F^+_3$ has an indecomposable two-simple-object
module category. Explicitly, there are two conjugate such actions
$\mathcal M_h$, with $h^2-h+1=0$, given by the matrices below.
Each root acts by
\[
 A=\begin{pmatrix}0&1\\1&1\end{pmatrix}.
\]
All source morphisms, including the mixed three-root associators,
act coherently. The two displayed module categories are inequivalent
over the fixed marked source, and its diagram reflection $1\leftrightarrow3$
exchanges them.

Transport to the physical pivotal branch gives indecomposable
module categories over $\mathcal F^-_3$. Their full centres have
multiplicity vector $L(1,0)$. Their dual fusion categories have rank
seven and the noncommutative based ring already reconstructed for
$L(1,0)$; the two opposite oriented tables describe this same based
ring after exchanging the dual pair $c,d$.
\end{theorem}

We give the maps on the generators and compare them with
the regular action on each of the $24$ simple objects of the
source. The comparison is what allows us to deduce all relations
from a finite system. Reduced words alone only determine the
objects.

In the matrix calculations $r$ denotes the scalar $z^2$ of Section~\ref{fc:regular}. Set
\[
 \varphi=\frac{1+\sqrt5}{2},\qquad
 r=\varphi^{-1/2}>0,\qquad s=\sqrt2>0,\qquad h=e^{\pm\pi i/3}.
\]
All displayed coefficients lie in
\begin{equation}\label{l10m:field}
 R=\Z[r,s,h]/(r^4+r^2-1,\ s^2-2,\ h^2-h+1).
\end{equation}
Complex conjugation fixes $r,s$ and sends $h$ to $1-h=h^{-1}$.
In particular all equations over this ring certify both choices of $h$.

In the source regular category, a left root $i$ sends a permutation
$w$ to $s_iw$ and, when $\ell(s_iw)<\ell(w)$, also to $w$.
The moving summand precedes the stationary summand. The corresponding
right root swaps positions rather than values. The only nonidentity
mixed two-by-two block is
\begin{equation}\label{l10m:U}
 U=\begin{pmatrix}r^2&r\\r&-r^2\end{pmatrix}.
\end{equation}
Iterated mixed interchanges give $\Gamma_{u,w}$; the component at $w$
of a unit-normalized source map $f:X_u\to X_v$ is
\begin{equation}\label{l10m:sourceprop}
 f_w=\Gamma_{v,w}^{-1}\,R_w(f_e)\,\Gamma_{u,w}.
\end{equation}
This is the moving-first basis of Section~\ref{fc:regular}. In particular the reduced maps $121\to212$,
$232\to323$ and $13\to31$ have value $1$ at the source unit.

\subsubsection{The action on two simple objects}

Let $\mathcal M$ be the semisimple category underlying the proposed action $\mathcal M_h$, with simples $m_0,m_1$. Here the indices $0,1$ in path lists and matrices denote these objects. For each root let $F_i$ be
the same matrix functor
\[
 F_i(m_0)=m_1,\qquad F_i(m_1)=m_0\oplus m_1,
\]
with the displayed summand order. A path in a word of length $k$ is
$(a_0,a_1,\ldots,a_k)$, with the rightmost letter executed first.
At each step $0$ has successor $1$; $1$ has successors $0,1$ in
that order. This fixes every matrix ordering below.

The two projections $F_i^2\to\mathrm{Id},F_i$ have matrices
\begin{equation}\label{l10m:seed}
\begin{array}{c|cc}
 &F_i^2\to\mathrm{Id}&F_i^2\to F_i\\ \hline
0&(1\ \ 0)&(0\ \ 1)\\[2pt]
1&(r^2\ \ 0\ \ r)&
\begin{pmatrix}0&1&0\\r&0&-r^2\end{pmatrix}.
\end{array}
\end{equation}
The inclusions are their adjoints. Together they give the regular Fibonacci
action, including its full fusion splitting, in moving-first
coordinates.

For each of the adjacent maps $121\to212$ and $232\to323$ use
\begin{equation}\label{l10m:B}
 B_0=\begin{pmatrix}
 -sr^2&0&-r^3\\0&1&0\\-r^3&0&sr^2
 \end{pmatrix},\qquad
 B_1=\begin{pmatrix}
 -sr^2&0&0&-r^3&0\\
 0&-r^4&r^2&0&sr^3\\
 0&r^2&-r^4&0&sr^3\\
 -r^3&0&0&sr^2&0\\
 0&sr^3&sr^3&0&-r^6
 \end{pmatrix}.
\end{equation}
Both are symmetric involutions. Their path orders at $0$ and $1$ are
\[
 (0101,0110,0111),\qquad
 (1010,1011,1101,1110,1111),
\]
respectively. Reverse adjacent maps use their inverses, which are
the same matrices.

The distant interchange $13\to31$ is
\begin{equation}\label{l10m:C}
 C_0(h)=\begin{pmatrix}h^2&0\\0&h\end{pmatrix},\qquad
 C_1(h)=\begin{pmatrix}
 r^2h^{-2}&0&rh^{-1}\\
 0&h&0\\rh^{-1}&0&-r^2
 \end{pmatrix}.
\end{equation}
The reverse map is $C_a(h)^*=C_a(h^{-1})$. The orders are
$(010,011)$ at $0$ and $(101,110,111)$ at $1$.
Equation~\eqref{l10m:C} rescales the edges of the regular Fibonacci bimodule interchange by the relative phase $h$. We shall see how compatibility with the adjacent braids distinguishes the sixth roots in \eqref{l10m:field} from $h=1$.

Direct multiplication using \eqref{l10m:field} proves that the combined
quadratic splitting, $B_a$ and $C_a(h)$ are unitary. Taking adjoints will give the intertwining equations for the inverse maps.

\subsubsection{Descent from the generators}
There are two issues in passing from matrices to a module
category. The specified morphisms must generate each space of
maps in the source. Further, every relation among them in
the source must hold for the proposed action. We prove the
first assertion by reduction of words. For the second we use
the regular representation.

\begin{lemma}[Generators for the source morphisms]\label{l10m:fullness}
The category $\mathcal F^+_3$ is generated on morphisms by the
two projections for each root and their inclusions, the two adjacent reduced
braid maps and their inverses, and the distant interchange and its
inverse, together with scalar maps, finite sums and summands.
\end{lemma}
\begin{proof}
The Coxeter deletion and reduced-word theorems move a nonreduced word
by the indicated braids to one containing $ii$. The quadratic splitting
$X_i^2\cong1\oplus X_i$ shortens both resulting words. Induction reduces
every word to a direct sum of chosen reduced words. Every reduction
and its inverse are compositions of the listed generators. A reduced word
of product $w$ is the simple $X_w$ in the regular construction;
distinct $w$ give distinct simples. Consequently
\[
 \Hom(X_u,X_v)=0\ (u\ne v),\qquad \End(X_w)=\C.
\]
Between the resulting direct sums every morphism is therefore a matrix
of scalar identities on equal simple summands. Conjugating it by the
two reductions expresses the original morphism in the listed generators.
This proves fullness.
\end{proof}

To compare the proposed action with the regular one, choose one reduced word $r_w$ for each permutation. Starting at $r_e=\varnothing$, visit the roots in order $1,2,3$ in a breadth-first search, setting $r_v=ir_w$ on first reaching $v=s_iw$. On the underlying linear category with simples $e_w$ define the functor
\begin{equation}\label{l10m:T}
 T:\mathrm{Vec}_{S_4}\longrightarrow\mathcal M,
 \qquad T(e_w)=F_{r_w}(m_0),
\end{equation}
with the path basis already fixed. In particular $T(e)=m_0$ and
$T(e_{s_1})=m_1$ are the two simple objects of $\mathcal M$.

We now define invertible maps
\begin{equation}\label{l10m:alpha}
 \alpha_{i,w}:F_iT(e_w)\longrightarrow T(L_i e_w).
\end{equation}
Use breadth-first search among reduced words, visiting distant swaps
from left to right before adjacent length-three swaps, to choose a
braid path between any two reduced expressions. When $v=s_iw$ is
longer, $\alpha_{i,w}$ is the image of the path $ir_w\to r_v$.
When $v$ is shorter, first use $r_w\to ir_v$, with the external $i$
unchanged. Split $ii$ using \eqref{l10m:seed}. The unit branch is
$r_v$; the root branch is $ir_v$, which is transported back to $r_w$.
Stack them in that order. This defines the $72$ matrices
\eqref{l10m:alpha} without an unknown associator. They are unitary.

For a word $u$ put $F_u$ equal to the ordered composite of its root functors. Starting with $\Theta_i(e_w)=\alpha_{i,w}$, define
\begin{equation}\label{l10m:theta}
 \Theta_u:F_uT\longrightarrow TL_u,\qquad
 \Theta_\varnothing=1,\qquad
 \Theta_{uv}=(\Theta_uL_v)(F_u\Theta_v).
\end{equation}
The codomain at $w$ has ordered basis
\begin{equation}\label{l10m:tbasis}
 \{(p,q):p\text{ is a regular source path for }u\text{ starting at }w,
 \ q\text{ is a module path for }r_{p_{\rm end}}\text{ from }0\}.
\end{equation}
Write $\Theta_{u,w}$ for this component and $T(w)$ for $T(e_w)$.

For a generating source morphism $f:u\to v$, write $\widehat f$ for
the candidate matrix in \eqref{l10m:seed}--\eqref{l10m:C}. The comparison $\Theta$ must satisfy the
naturality equation
\begin{equation}\label{l10m:finiteeq}
 \Theta_{v,w}\,\widehat f_{T(w)}
       =T(f_w)\,\Theta_{u,w}
       \qquad(w\in S_4).
\end{equation}
Here $f_w$ is the source map \eqref{l10m:sourceprop}; $T(f_w)$
acts by its scalar coefficient on the regular path and by the identity
on the second path in \eqref{l10m:tbasis}. The map $\widehat f_{T(w)}$
acts only on the outer word paths, leaving the inner $r_w$ path fixed.
This specifies all entries on both sides of \eqref{l10m:finiteeq}.

For comparison, substitute $h=1$ in the matrices before imposing $h^2-h+1=0$. In \eqref{l10m:finiteeq} for $232\to323$ at the source permutation $2341$, take input module path $0110110$ and output regular path $2341\to2431\to3421\to4321$, with output module path $0101010$. The two coefficients are $2r-2r^3$ and $r$. Their difference $r-2r^3$ is nonzero because $r^2\ne1/2$. Thus a single entry of the mixed equation detects the choice of phase.

\begin{proposition}[Exact finite system]\label{l10m:certificate}
Equation~\eqref{l10m:finiteeq} holds over the ring \eqref{l10m:field}
for all the following generators and all $24$ source simples:
\[
 ii\to\varnothing,\quad ii\to i\quad(i=1,2,3),\qquad
 121\to212,\quad232\to323,\quad13\to31.
\]
There are $216$ matrix equations, comprising $35\,688$ matrix entries
or $571\,008$ integral coefficient identities in the sixteen monomials $r^as^bh^c$ with $a<4$, $b,c<2$ and nonnegative exponents. The inverses, projection inclusions,
units, cups and caps obey the same intertwining identities.
\end{proposition}
\begin{proof}
Evaluate \eqref{l10m:sourceprop} and
\eqref{l10m:alpha}--\eqref{l10m:finiteeq} in the basis
$r^as^bh^c$ indexed by $a+4b+8c$, with $0\le a<4$ and
$0\le b,c<2$. Reduce each product by the three monic
polynomials in \eqref{l10m:field}. The two sides have equal
coefficients in every position. The largest absolute integer
coefficient in either final reduced matrix, over all equations,
is $391$. Section~\ref{fc:certificates} specifies the matrix
records and a second evaluation.

All $\Theta$ matrices and all source and candidate braid matrices
are unitary, as are the combined source and candidate quadratic
splittings. Taking adjoints of \eqref{l10m:finiteeq} and multiplying
by these unitaries gives the identity for each adjoint generator.
This includes the projection inclusions and the inverse braids.
The root evaluation and coevaluation are $\sqrt\varphi=r^{-1}$ times
the unit-channel projection and inclusion, so their identities follow
by scalar multiplication. Units act by the identity.
\end{proof}

An intertwiner for each generator gives one for every composite.
For descent it is essential that the comparison functor meets
both simple objects of the target.

\begin{lemma}[Descent through all source relations]\label{l10m:descent}
The generator data define a unitary strong monoidal functor
\[
 \mathcal F^+_3\longrightarrow\End(\mathcal M),
\]
and hence an actual module category.
\end{lemma}
\begin{proof}
Start with the free linear dagger monoidal category on the root
objects and the generating maps above. Write $L(f)$ for the image of a diagram $f$ in the regular action and $\widehat f$ for its proposed matrix image. For words, use
\eqref{l10m:theta}. Proposition~\ref{l10m:certificate}, horizontal
composition and ordinary composition show that every diagram $f:u\to v$
satisfies
\[
 \Theta_v(\widehat f T)=T(L(f))\Theta_u.
\]
The recursive product identity in \eqref{l10m:theta} is precisely what
is needed for horizontal composition. It holds by construction for
arbitrary word lengths, not just for the words in the certificate.

If the source image of a linear combination $f$ is zero, then $L(f)$
is zero on every $e_w$. Invertibility of $\Theta$ implies that
$\widehat f$ vanishes on every $T(e_w)$. In particular it vanishes
on $T(e)=m_0$ and $T(e_{s_1})=m_1$, the two simple labels of $\mathcal M$.
It therefore vanishes as a natural transformation on all of
$\mathcal M$. Thus the candidate assignment factors through every
source relation.

Lemma~\ref{l10m:fullness} identifies the resulting quotient with the
full source word category. Extend additively and split its orthogonal
idempotents in $\End(\mathcal M)$. Tensor products and compositions
of the source splitting maps give the tensorators; their unit and
pentagon identities hold because their source differences are relations
just proved to vanish. Dagger compatibility was built into the
assignment. This gives the claimed unitary strong monoidal functor.
The connected root matrix $A$ makes its two-object module category
indecomposable.
\end{proof}

\subsubsection{Pivotal transport, the algebra and the full centre}

We now identify the module trace and the internal end of
a simple object. These determine the spherical structure of
the dual and give a separable algebra representing the module
category.

The common trace on $\mathcal M_h$ has weights $(1,\varphi)$.
For each root, \eqref{l10m:seed} is the regular Fibonacci action,
so this is its ordinary module trace. The module-trace equation
is stable under composition of acting objects, sums and retracts.
Since the roots generate the source, it holds for the entire action.
This also supplies the physical transport of the trace: the weights
become $(1,-\varphi^{-1})$, both nonzero.
By \cite[Theorem 4.5 and Proposition 5.10(iv)]{Schaumann}, this
transported module trace induces the spherical pivotal structure on
the Morita dual. The ribbon centre equivalence, including its twist
identity, is the transport of the positive unitary Morita equivalence.
Thus its pivotal and ribbon markings accompany the algebra transport;
they are not inferred from equality of Grothendieck rings.

The internal end of $m_0$ in $\mathcal F^+_3$ is obtained by representing the functor $X\mapsto\Hom_{\mathcal M_h}(X\cdot m_0,m_0)$. Put
\begin{equation}\label{l10m:internalend}
 V_w=\Hom_{\mathcal M_h}(F_{r_w}(m_0),m_0),\qquad
 A_h=\bigoplus_{w\in S_4} V_w\otimes X_w.
\end{equation}
Let $f_0=0$, $f_1=1$ and $f_{j+2}=f_{j+1}+f_j$. Counting paths from $m_0$ back to $m_0$ gives $\dim V_1=1$ and $\dim V_w=f_{\ell(w)-1}$ for $\ell(w)>0$, in particular zero at length one. Evaluation
$A_h\cdot m_0\to m_0$ evaluates each morphism in $V_w$ on $F_{r_w}(m_0)$;
the multiplication is the unique adjoint of its two successive
evaluations, and the unit is adjoint to $1_{m_0}$.

More concretely, let $f:X_w\to X_uX_v$ be an orthonormal
source fusion inclusion, and let $a\in V_u,b\in V_v,d\in V_w$ be
the fixed path basis maps. The corresponding multiplication entry is
\begin{equation}\label{l10m:multentry}
 \bigl(a\,F_{r_u}(b)\,\widehat f\bigr)d^*\in\C.
\end{equation}
The source inclusion is expressed in the generators of Lemma~\ref{l10m:fullness} and
its image is unambiguous by Lemma~\ref{l10m:descent}. Thus
\eqref{l10m:multentry} is an independent finite algorithm for every
algebra coefficient. The adjunction triangle identity gives its unit;
composition of three evaluations gives associativity. The internal-end reconstruction
\cite[Section~3.3, Theorem~1]{Ostrik} gives
$(\mathcal F^+_3)_{A_h}\simeq\mathcal M_h$. Its dual category
of $A_h$-bimodules is semisimple \cite[Remark~7.12.5 and Corollary~9.3.3]{EGNO}.
The multiplication $A_h\otimes A_h\to A_h$ is an epimorphism of
bimodules and hence splits there. This proves separability.

Extend the embedding $\varphi\mapsto-\varphi^{-1}$ of Section~\ref{fc:scope} to the algebraic coefficients of the action.
Apply it to \emph{all} action, algebra, splitting, duality and trace
coefficients. The exact equations, including a separability splitting,
remain true. The physical marked boundary equivalence identifies the
transported source with the boundary, and its pivotal uniqueness
identifies the transported pivotal structure with the physical one.
The full-centre correspondence of \cite[Proposition 4.8 and
Remark 4.9]{DMNO} consequently gives an actual ribbon-marked
Lagrangian algebra. This step uses neither a positive dagger nor a
positive trace on the physical category.

Lemma~\ref{r7:Llist} gives the exact four-slot list of possible full-centre vectors:
\[
 L(d,f)=\one+(4)+(f+1-d)((3,1)+(2,1,1))
       +f(2,2)+(2-f)\mathsf b+d\mathsf d,
\]
where $0\le f\le2$ and $0\le d\le f+1$ are integers. Its module-rank pairing is
\[
 \rank\mathcal M_{L(d,f)}=8+8f-6d.
\]
Rank two forces $(d,f)=(1,0)$ in this finite range. This identifies
the full centre of \eqref{l10m:internalend} with the
$L(1,0)$ vector, without inferring algebra existence from a modular
invariant. Its dual category has rank
\[
 \sum_i L(1,0)_i^2=1+1+4+1=7.
\]
The exact forgetful Gram factor and complete nonnegative central
calculation for this vector leave the two opposite oriented tables
recorded in Theorem~\ref{l10:correction}. They are isomorphic by
$c\leftrightarrow d$, so this determines the underlying based ring.

\subsubsection{The two phases over a fixed source}
The parameter $h$ is invisible in the full-centre vector.
Nevertheless a change of bases for a module over the fixed
source cannot invert it. The diagram symmetry of the source
can do so.

\begin{proposition}\label{l10m:twophases}
The two displayed values of $h$ give conjugate, inequivalent module
categories over the fixed marked source. Reflection of the source
diagram exchanges them. The construction does not require a choice
between the two labellings of the rank-seven dual ring.
\end{proposition}
\begin{proof}
A module equivalence must fix the two simple labels: their exchange
does not commute with the root matrix $A$. Identify the underlying linear equivalence with the identity. Its constraint $\gamma_i(a)$ on $F_i(m_a)$ has the form
\[
 \gamma_i(0)=p_i,\qquad
 \gamma_i(1)=\operatorname{diag}(p_i^{-1},1),\quad p_i\ne0.
\]
This follows directly from the two root projections and their
moving/stationary channels. Compare the nonzero diagonal entry
$sr^2$ of $B_0$ on the path $0111$. Its source and target products
of edge scalars are $p_i$ and $p_j$; hence $p_i=p_j$ for each
adjacent pair. All three $p_i$ are equal. The entry of the distant
interchange on the path $011$ is $h$; equal endpoint edge scalars
cancel, so an equivalence between the two displayed actions would
force $h=h^{-1}$, which is false.

All matrices except \eqref{l10m:C} are real, so conjugation exchanges
the actions. The source diagram reflection exchanges the adjacent
braids with their inverses and reverses the distant interchange.
The matrices $B_a$ are symmetric involutions, while
$C_a(h)^{-1}=C_a(h^{-1})$. Hence the same reflection gives the
stated exchange. At the dual-ring level the two oriented multiplication
tables are already related by exchanging $c,d$. No identification
of that optional oriented labelling with a value of $h$ is used in
the full-centre or categorification conclusion.
\end{proof}

\subsection{Three full centres by parabolic induction}\label{fc:n4parabolic}
An algebra in a parabolic subcategory is also an algebra in
the full category, with the same multiplication and section.
Induction therefore gives new boundary conditions without
solving further associativity equations. Minimal coset
representatives give the rank of the induced module category.
\begin{theorem}\label{n4p:main}
In the physical three-root boundary $\mathcal F^-_3$, the
vectors $L(0,0)$, $L(0,1)$ and $L(2,2)$ are the multiplicity vectors of the full centres of
connected separable algebra objects. Their module categories have
ranks $8$, $16$ and $12$, respectively. These are actual induced
module categories, with inherited algebra multiplication and physical
pivotal marking.
\end{theorem}

\subsubsection{The induction functors}

Work first with the positive unitary category $\mathcal C=\mathcal F^+_3$.
Put $\varphi=(1+\sqrt5)/2$.
For $J=\{1,2\}$ or $J=\{1,3\}$ let $\mathcal D_J$ be its full tensor subcategory on the indicated roots. Its simples are $X_w$,
$w\in W_J=\langle s_i:i\in J\rangle\subset S_4$, and its tensor data are the restrictions of the source. Thus $\mathcal D_{\{1,2\}}$ is the two-root category,
whereas $\mathcal D_{\{1,3\}}\simeq\Fib\boxtimes\Fib$ is the commuting product, with its marked tensor comparison.

Let $D_J$ be the set of shortest representatives of the cosets $dW_J$ in
$S_4/W_J$. For $d\in D_J$ and $w\in W_J$ one has
$\ell(dw)=\ell(d)+\ell(w)$ and therefore the simple-product
isomorphism
\[
                     X_dX_w\simeq X_{dw}.
\]
Write $\mathcal C_d$ for the full additive subcategory on these simples.
The functor
\begin{equation}\label{n4p:component}
 \mathcal D_J\longrightarrow\mathcal C_d,
                    \qquad U\longmapsto X_d\otimes U
\end{equation}
is a right $\mathcal D_J$-module equivalence. Its module constraint is
the associator
$(X_d\otimes U)\otimes V\to X_d\otimes(U\otimes V)$.
Coherence follows from the unit and pentagon identities in
$\mathcal C$. The functor is fully faithful because it sends
the distinct simples $X_w$ to the distinct simples $X_{dw}$ and each
simple endomorphism space is one-dimensional. It is essentially
surjective by the definition of $\mathcal C_d$.

Now let $A\in\mathcal D_J$ be a connected separable algebra already
constructed there. The full tensor inclusion leaves its unit,
multiplication and separability splitting unchanged, so it is an
actual connected separable algebra of $\mathcal C$ as well. Right
multiplication by $A$ preserves each $\mathcal C_d$. The equivalence
\eqref{n4p:component} therefore induces an equivalence of categories
of right $A$-modules
\begin{equation}\label{n4p:modulefunctor}
 (\mathcal D_J)_A\longrightarrow(\mathcal C_d)_A,
 (M,\mu)\longmapsto
 \bigl(X_d\otimes M,(1\otimes\mu)a_{X_d,M,A}\bigr),
\end{equation}
with the associator direction interpreted as in
\eqref{n4p:component}. Its action axioms and its inverse follow from
that module equivalence. Since the $\mathcal C_d$ exhaust all simple
objects of $\mathcal C$, this proves the linear-category decomposition
\begin{equation}\label{n4p:rank}
 \mathcal C_A\simeq\bigoplus_{d\in D_J}(\mathcal D_J)_A,
 \qquad
 \rank\mathcal C_A=[S_4:W_J]\,\rank(\mathcal D_J)_A.
\end{equation}
The left $\mathcal C$-action on $\mathcal C_A$ is inherited tensoring,
including the three-root mixed associators. Connectedness of
$A$ implies indecomposability: $A$ is a simple right $A$-module, and
every right $A$-module is a retract of a free module $X\otimes A$.
Thus \eqref{n4p:rank} counts the simples of one indecomposable module
category, not several independent module categories.

\subsubsection{The three algebras and their labels}

For $J=\{1,2\}$ Propositions~\ref{l10:pair} and~\ref{l10:rankfour} give the following algebras, now indexed by their module ranks,
\[
 A_2=\one\oplus X_{12}\oplus X_{21}\oplus X_{121},\qquad
 A_4=\one\oplus X_{121},
\]
with module ranks $2$ and $4$. Both bimodule sections remain
sections under the inclusion. The two algebras use respectively
$320$ and $24$ coefficient comparisons for each of associativity
and the dagger Frobenius identity. Since $[S_4:S_3]=4$,
equation~\eqref{n4p:rank} gives module ranks $8$ and $16$.

For $J=\{1,3\}$ use the regular Fibonacci bimodule. More explicitly,
$\Fib$ is a module category over $\Fib\boxtimes\Fib^{\rm op}$ by
\[
                 (U\boxtimes V)\cdot M=U\otimes M\otimes V,
\]
where the superscript denotes reversal of the tensor product.
Its constraints are the Fibonacci associator. In the normalized
multiplicity-one fusion bases, reversal replaces the only nontrivial
associator block by its transpose/inverse. The block below satisfies
$U=U^{\mathsf T}=U^{-1}$, and every other associator block is one.
The indicated basis identification is therefore an actual marked tensor
equivalence of $\Fib$ with its tensor reverse. For its simples $\one,\tau$, where $\tau^2=\one+\tau$, the regular bimodule interchange is the identity at $\one$ and has the following block at $\tau$,
\begin{equation}\label{n4p:U}
 U=\begin{pmatrix}\varphi^{-1}&\varphi^{-1/2}\\
 \varphi^{-1/2}&-\varphi^{-1}\end{pmatrix}.
\end{equation}
Its internal end at $\one\in\Fib$ is the connected separable
algebra
\[
                         A_{13}=\one\oplus X_{13}.
\]
Its multiplication is composition of internal endomorphisms, or
equivalently the canonical contraction of the duality channels
in $\bigoplus_{x\in\{\one,\tau\}}x\boxtimes x^*$.
The bimodule action supplies the multiplication on
$\one\oplus X_{13}$.
Its module category has the two Fibonacci simples. Since
$[S_4:S_2\times S_2]=6$, the induced module category has rank $12$.

The positive constructions are unitary and carry their module traces.
Transport all coefficients, including the algebra splitting, duality
and trace maps, to the Yang--Lee realization. The source comparison
is the marked pivotal boundary equivalence, so these become physical
algebras. The transported trace induces the spherical Morita-dual
pivot and the ribbon centre comparison. No positive dagger is asserted
on the negative branch.

Finally Lemma~\ref{r7:Llist} gives the exhaustive four-slot list
\[
 L(d,f)=\one+(4)+(f+1-d)((3,1)+(2,1,1))
        +f(2,2)+(2-f)\mathsf b+d\mathsf d,
\]
with $0\le f\le2$ and $0\le d\le f+1$. Its module-rank
pairing is $8+8f-6d$. Within this finite list, ranks $8$, $16$ and
$12$ force $(d,f)=(0,0),(0,1),(2,2)$, respectively. This proves
Theorem~\ref{n4p:main}.

The three induced ranks are distinct. Pairing with the lattice
vector therefore identifies their three rows in
Theorem~\ref{thm:N4-full-centres}. To reach the remaining
realizable row we return to an action by matrices.

\subsection{The rank-four module realizing \texorpdfstring{$L(2,1)$}{L(2,1)}}\label{fc:n4rankfour}
The action of each root now consists of two Fibonacci blocks.
We choose the blocks so that each adjacent pair restricts to the
required two-root action.
The two outer interchanges can have different phases, and it is
their relative phase that enters the comparison with the regular
action.

\begin{theorem}\label{n4r4:main}
The three-root category $\mathcal F^-_3$ has an indecomposable
rank-four module category whose full centre has
multiplicity vector $L(2,1)$. Its spherical Morita dual has rank eight
and ribbon centre $Z(\mathcal F^-_3)$.
\end{theorem}

\subsubsection{The four-object action}

Work first in the positive source. Put
$\varphi=(1+\sqrt5)/2$, $r=\varphi^{-1/2}>0$ and choose
$h=e^{\pi i/3}$; its conjugate also satisfies all the equations below.
The coefficient relations are
\[
 r^4+r^2=1,\qquad h^2-h+1=0.
\]
Let $m_0,\ldots,m_3$ be the simples of the target semisimple category. Denote the proposed action functors by $F_i$ and their matrices in this order by $N_i$. Thus
\begin{equation}\label{n4r4:matrices}
 N_1=N_3=\begin{pmatrix}
0&1&0&0\\1&1&0&0\\0&0&1&1\\0&0&1&0
\end{pmatrix},\qquad
 N_2=\begin{pmatrix}
0&0&1&0\\0&1&0&1\\1&0&1&0\\0&1&0&0
\end{pmatrix}.
\end{equation}
Each root has two regular Fibonacci blocks. Their ordered
(lower,upper) pairs are $(0,1),(3,2)$ for roots $1,3$ and
$(0,2),(3,1)$ for root $2$. On each block we take the quadratic
splitting of the regular Fibonacci category. Thus the unit-channel projection at the
lower point is $(1\ \ 0)$, while at the upper point it is
$(r^2\ \ 0\ \ r)$. The root-channel projection is respectively
$(0\ \ 1)$ and
\[
 \begin{pmatrix}0&1&0\\r&0&-r^2\end{pmatrix}.
\]
Inclusions are adjoints, and duality is the usual $r^{-1}$ multiple
of the unit channel.

As in Section~\ref{fc:regular}, the rightmost letter acts first
and the moving output precedes the stationary one. In these
bases the components of $121\to212$ at $m_a$ are
\begin{equation}\label{n4r4:Bsmall}
 B_0=\begin{pmatrix}0&0&-1\\0&-1&0\\1&0&0\end{pmatrix},\qquad
 B_3=\begin{pmatrix}0&0&1\\0&-1&0\\-1&0&0\end{pmatrix},
\end{equation}
\begin{equation}\label{n4r4:Blarge}
 B_1=\begin{pmatrix}
0&0&0&-1&0\\0&r&-r^2&0&0\\0&-r^2&-r&0&0\\
-1&0&0&0&0\\0&0&0&0&1
\end{pmatrix},\qquad
 B_2=\begin{pmatrix}
0&0&0&1&0\\0&-r&-r^2&0&0\\0&-r^2&r&0&0\\
1&0&0&0&0\\0&0&0&0&1
\end{pmatrix}.
\end{equation}
Since the first and third root functors coincide, the
inverse adjacent map $B_a^{\mathsf T}$ gives $232\to323$ at
$m_a$.

For the outer interchange $13\to31$ we take
\begin{equation}\label{n4r4:C}
\begin{aligned}
 C_0&=I_2,&
 C_1&=\begin{pmatrix}r^2&0&r\\0&1&0\\r&0&-r^2\end{pmatrix},\\
 C_2&=\begin{pmatrix}r^2h^{-2}&0&rh^{-1}\\
             0&h&0\\rh^{-1}&0&-r^2\end{pmatrix},&
 C_3&=\operatorname{diag}(h^2,h).
\end{aligned}
\end{equation}
Thus the two outer regular blocks have phases $1,h$. Reverse maps
are adjoints. Every displayed square matrix is unitary by the two
coefficient relations. We compare the resulting action directly
with the regular one.

\subsubsection{Descent of the four-object action}

The comparison with the regular action is the same as for
$L(1,0)$ on the source side. The interchange
$U=\left(\begin{smallmatrix}r^2&r\\r&-r^2\end{smallmatrix}\right)$
and the order of paths fix the unit-normalized projections,
the adjacent braids and the distant interchange. In particular
the reduced words $r_w$ and the maps $\Gamma$ of
Section~\ref{fc:l10module} are unchanged. On the target side
we now use \eqref{n4r4:matrices} in the recursion for
$\alpha_{i,w}$ and $\Theta_{u,w}$. Thus
\[
 T(e_w)=F_{r_w}(m_0),\qquad
 \Theta_{uv}=(\Theta_uL_v)(F_u\Theta_v).
\]
The codomain path basis consists of a regular source path ending at
$v$, followed by a four-object path for $r_v$ starting at $m_0$.

\begin{proposition}\label{n4r4:certificate}
For the six root projections, the maps $121\to212$, $232\to323$
and $13\to31$, and every $w\in S_4$, one has the exact equation
\[
 \Theta_{v,w}\,\widehat f_{T(w)}
       =T(f_w)\,\Theta_{u,w},\qquad f:u\to v,
\]
where $f_w$ is the regular source map. All $216$ equations
hold entry by entry. There are $35\,688$ entries in all.
In the reduced matrices the integer coefficients have
absolute value at most $6$, with equality attained.
\end{proposition}
\begin{proof}
Substitute \eqref{n4r4:matrices}--\eqref{n4r4:C} in
\eqref{l10m:finiteeq}, using
$\Z[r,s,h]/(r^4+r^2-1,s^2-2,h^2-h+1)$.
The four-object matrices do not involve $s$. Comparing the
coefficients after multiplication and reduction gives the
stated equality and bound. The identities for adjoint
inclusions and inverse braids follow from unitarity, and those
for the cups and caps from the specified duality maps.
\end{proof}

The proofs of Lemmas~\ref{l10m:fullness} and~\ref{l10m:descent}
apply to any number of simple objects in the target. The first
lemma gives generators for all morphisms of the source.
Proposition~\ref{n4r4:certificate} gives the intertwining
equations for these generators. To apply the second lemma
it remains to see that every target simple occurs as a summand of some $T(e_w)$. Indeed,
\[
 T(e)=m_0,\qquad T(s_1)=m_1,\qquad T(s_2)=m_2,\qquad
 T(s_1s_2)=m_3\oplus m_2.
\]
Every relation in the source therefore vanishes on all four
simples. The assignment extends by direct sums and splitting
idempotents to a coherent action of the three-root category.
This uses every source relation, including the mixed associators.

\subsubsection{Physical marking and the full-centre label}

The graph in \eqref{n4r4:matrices} is connected, so the module category
is indecomposable. The common trace has weights
$(1,\varphi,\varphi,1)$. On every root block it is the regular
Fibonacci module trace, and compatibility extends through words,
sums and retracts. Its internal-end algebra at the simple object
$m_0$ is connected and separable. Explicit multiplication entries
are obtained by composing the images of source fusion inclusions
with the two successive evaluation maps, as in equation~\eqref{l10m:multentry}. Thus the module action also specifies the full
algebra and its Morita class.

Transport all source, action, algebra, trace and splitting
coefficients to the physical negative branch. The trace weights
become $(1,-\varphi^{-1},-\varphi^{-1},1)$ and remain nonzero.
The marked boundary comparison is pivotal. The transported module trace
therefore supplies the spherical pivot on the Morita dual and
the ribbon Morita centre equivalence. Separability and trivial
full-centre twist transport algebraically; no positive dagger
is asserted on the negative category.

Lemma~\ref{r7:Llist} gives the exhaustive list, with actual module-rank pairing
$8+8f-6d$ for $L(d,f)$, with $0\le f\le2$ and
$0\le d\le f+1$. Rank four forces $f=1,d=2$. The multiplicity vector of the full centre is therefore
\[
                L(2,1)=\one+(4)+(2,2)+\mathsf b+2\mathsf d.
\]
The dual fusion category has rank $1+1+1+1+4=8$. This proves
Theorem~\ref{n4r4:main}. No uniqueness assertion is made from this
multiplicity vector alone.

We have thus obtained seven of the nine vectors. For the two
others the first question is whether an action of the roots
exists even on the simple labels.

\Needspace{9\baselineskip}
\section{Obstructions and parabolic restriction}\label{main:C7}
The four-slot vectors $L(1,2)$ and $L(3,2)$ would require module ranks $18$ and $6$, respectively. On restricting to two adjacent roots, a component
has at most six simple objects. At rank $18$ the character
of the action forces three components of size six. Removing
the loops from the three root matrices would then give a
transitive action of $S_4$ on eighteen points.

At rank $6$ the two adjacent restrictions are both regular.
They agree on the action of the common root. The question is
whether their associativity maps can be made compatible with
the interchange of the outer roots. We reduce the freedom in
this interchange to three nonzero scalars. One coefficient
of the associativity equation then gives a contradiction.

For a proposed five-slot module, pairing with induced full centres determines the sum of the full-centre vectors of the four-slot constituents. The four-slot classification then
limits the possible decompositions of that restriction, even
before we know the action matrices.
\subsection{The rank-eighteen obstruction for \texorpdfstring{$L(1,2)$}{L(1,2)}}\label{fc:n4rankeighteen}
The root objects are self-dual. Consequently their matrices
on the simple labels are symmetric and we can use the
decomposition of a Hecke module to count connected components
of its restrictions. We first relate the rank of such a module
to its full centre.

\subsubsection{The rank pairing and the Hecke character}

Let $\mathcal C=\mathcal F^-_3$ be the marked three-root
Fibonacci--Hecke boundary. Its complexified based ring is the
semisimple type-$A_3$ Hecke algebra, with normalized root generators
$X_i^2=1+X_i$. Put $\varphi=(1+\sqrt5)/2$ and $t=\varphi^2$.

\begin{theorem}\label{n418:main}
There is no connected based module of rank $18$ with symmetric nonnegative integral root matrices satisfying the quadratic, adjacent braid and distant commutation relations \eqref{n418:relations}. Consequently $L(1,2)$ cannot be the
multiplicity vector of a Lagrangian algebra in $Z(\mathcal C)$.
\end{theorem}

We shall also need the behaviour of the pairing under a change
of the acting category. The following form of reciprocity will
allow us to use reducible restrictions.

\begin{lemma}[Induction and the rank pairing]\label{n418:exponents}
Let $\mathcal B\subset\mathcal C$ be a full fusion subcategory,
$\mathcal N$ a semisimple $\mathcal B$-module category and
$\mathcal M$ a semisimple $\mathcal C$-module category. Restriction forgets the action outside $\mathcal B$ and induction sends $\mathcal N$ to $\mathcal C\boxtimes_{\mathcal B}\mathcal N$. Write
$z(\mathcal M)$ for the sum of the full-centre vectors of its
indecomposable summands, and likewise for $\mathcal N$. Then
\begin{equation}\label{n418:exponentformula}
 \langle z(\Ind_{\mathcal B}^{\mathcal C}\mathcal N),z(\mathcal M)\rangle
 =\langle z(\mathcal N),z(\operatorname{Res}^{\mathcal C}_{\mathcal B}
 \mathcal M)\rangle ,
\end{equation}
where the pairing in each centre is the ordinary dot product.
\end{lemma}
\begin{proof}
By the rank calculation in Proposition~\ref{prop:lagrangian},
the two sides are the ranks of the corresponding categories of
module functors. These categories are equivalent by the universal
property of $\mathcal C\boxtimes_{\mathcal B}\mathcal N$.
Restriction takes a functor $T$ to $n\mapsto T(\one\boxtimes n)$.
Its inverse takes $S$ to the balanced functor
$(X,n)\mapsto X\cdot S(n)$. The two identifications use the
module constraints, and both commute with direct sums.
\end{proof}
\paragraph*{Counting components by the positive character.}
On a connected based module the positive one-dimensional
character occurs once. Indeed the positive regular element
$\sum_w\varphi^{\ell(w)}X_w$ acts by a strictly positive matrix,
since every path is contained in a product of roots. Its image
is the common $\varphi$-eigenspace and its square is a positive
multiple of itself. The Perron--Frobenius theorem gives the assertion.
On restriction to a set of roots, the same argument gives one copy
per connected component.

For type $A_3$ write $T_i=\varphi X_i$ and use the ordinary
Young labels of $H_t(S_4)$, with $t=\varphi^2$. The conjugate
one-dimensional character $X_i\mapsto-\varphi^{-1}$ also occurs
once, by rationality of the matrices. Conjugation interchanges
the two representations of degree three. Indeed their generator
eigenvalue multiplicities are $(2,1)$ and $(1,2)$ by the
one-box branching rule, and the conjugation exchanges the two
eigenvalues. The unique degree-two representation is fixed.
Write $E_\lambda$ for the irreducible Hecke module of shape $\lambda$ and $m_\lambda$ for its multiplicity. In order $(4),(3,1),(2,2),(2,1,1),(1^4)$ the multiplicities and rank have the form
\begin{equation}\label{eq:rank-profile}
 (1,p,f,p,1),\qquad R=2+6p+2f.
\end{equation}
This uses only semisimple type-$A$ Hecke branching, valid at the
positive parameter $t>1$ \cite[Proposition~3.2, Theorem~3.3(d) and Corollary~3.5 at level one]{MathasRestrict}.

\subsubsection{Restriction to two roots}
The quadratic relation makes each root act by a matching
with one loop on each edge. For two roots the off-diagonal
edges form alternating cycles. The braid and commutation
relations bound their lengths.

Let $N_i$ be the action of $X_i$ on the simple objects of a hypothetical
module category. Frobenius reciprocity and $X_i^*=X_i$ make $N_i$
symmetric. It is nonnegative integral and satisfies
\begin{equation}\label{n418:relations}
 N_i^2=I+N_i,\qquad
 N_1N_2N_1=N_2N_1N_2,\qquad
 N_2N_3N_2=N_3N_2N_3,\qquad N_1N_3=N_3N_1.
\end{equation}

\begin{lemma}\label{n418:matchings}
Every symmetric nonnegative integral solution $N^2=I+N$ is a direct
sum of blocks
\[
 F=\begin{pmatrix}0&1\\1&1\end{pmatrix}.
\]
For two such matrices satisfying the adjacent braid, each connected
joint component has $2$, $4$ or $6$ vertices. For two commuting such
matrices, each connected joint component is either the identical
two-point pair or the four-point product pair
$I_2\otimes F,F\otimes I_2$.
\end{lemma}
\begin{proof}
The diagonal equation is $\sum_jN_{ij}^2=1+N_{ii}$, so
$N_{ii}\in\{0,1\}$ and each row has exactly one off-diagonal entry,
equal to $1$. Symmetry makes these entries a perfect matching.
The equation at a matched pair gives $N_{ii}+N_{jj}=1$.

For root matrices $A,B$, the union of their matchings consists of common edges and alternating
even cycles. On a cycle of length at least eight, an alternating
three-edge path of type $ABA$ ends three steps in one direction;
the all-moving $BAB$ path ends three steps in the other direction.
They are distinct endpoints. A path containing a diagonal step
cannot reach the first endpoint in three steps. Therefore that
entry of $ABA$ is $1$ and that of $BAB$ is $0$, a contradiction.
Cycles of lengths four and six are not discarded.

For commuting matrices the same argument with two-edge paths excludes
cycles of length at least six. On a common pair, opposite choices of
the loop vertex do not commute, so the two matrices coincide. On a
four-cycle the moving matchings commute. The remaining commutator
equations say that each loop indicator is constant along the other
matching. Together with complementary loop indicators on its own
edges, this is exactly the displayed product pair, up to relabelling.
\end{proof}

For $R=18$ we have $3p+f=8$, so $p\le2$.
On either adjacent pair the multiplicity of the positive
character is $1+p$ by removing a box from $(4)$ and $(3,1)$.
There must be at least three components by
Lemma~\ref{n418:matchings}. Hence $p=2$ and $f=2$, and
\begin{equation}\label{n418:character}
 (m_{(4)},m_{(3,1)},m_{(2,2)},m_{(2,1,1)},m_{(1^4)})=(1,2,2,2,1).
\end{equation}
Restriction to either adjacent pair gives
\begin{equation}\label{n418:adjacentchar}
 3E_{(3)}+6E_{(2,1)}+3E_{(1^3)}.
\end{equation}
Their three components must each have six vertices.

\subsubsection{A transitive action of the symmetric group}
The loops are needed for the Hecke relation. Since each
adjacent component is now a hexagon, deleting them leaves the
Coxeter relations.

\begin{proof}[Proof of Theorem~\ref{n418:main}]
Write $N_i=\sigma_i+D_i$, where $\sigma_i$ is its off-diagonal
perfect-matching permutation and $D_i$ its loop diagonal.
On an alternating six-cycle the two matching involutions generate
the regular $S_3$ action, so
\[
 \sigma_1\sigma_2\sigma_1=\sigma_2\sigma_1\sigma_2,
 \qquad
 \sigma_2\sigma_3\sigma_2=\sigma_3\sigma_2\sigma_3.
\]
There are no adjacent four-cycle components: they were excluded by
the exact character and component count above. On every outer
two-point or four-point component of Lemma~\ref{n418:matchings}, the
two matching permutations commute. Thus
\[
 \sigma_i^2=1,\qquad \sigma_1\sigma_3=\sigma_3\sigma_1,
\]
and the three $\sigma_i$ satisfy the Coxeter presentation of $S_4$.
They define a permutation action of $S_4$ on eighteen vertices.

The joint graph is connected by hypothesis. For the action of
an indecomposable module category this follows because the roots
generate $\mathcal C$.
Deleting loops does not change connectedness. Hence the permutation
action generated by $\sigma_1,\sigma_2,\sigma_3$ is transitive.
Orbit--stabilizer would force $18$ to divide $|S_4|=24$, which is
impossible.
\end{proof}

On a four-cycle, deleting the loops need not preserve the
braid relation. The exclusion of four-cycles by
\eqref{n418:adjacentchar} is therefore essential.

\subsubsection{Enumeration of the possible matchings}
There is a second proof by finite enumeration. It gives an
explicit entry of the failed braid relation for each choice
of the middle matrix. We first fix the outer pair by its
character.

For the outer commuting roots, ordinary Hecke restriction gives
\[
\begin{array}{c|ccccc}
\lambda&(4)&(31)&(22)&(211)&(1^4)\\\hline
\Tr_{E_\lambda}(X_1X_3)&t&t-2&3&t^{-1}-2&t^{-1}.
\end{array}
\]
Here $t+t^{-1}=3$. Combining with~\eqref{n418:character} gives
$\Tr(N_1N_3)=7$. If there are $a$ common two-point components and
$b$ product four-point components, then
\[
                     2a+4b=18,\qquad 3a+b=7.
\]
Thus $a=1,b=4$. After one common relabelling we may fix
\begin{equation}\label{n418:outer}
 N_1=(I_2\otimes F)^{\oplus4}\oplus F,
 \qquad N_3=(F\otimes I_2)^{\oplus4}\oplus F.
\end{equation}

With $N_1$ fixed, its nine matching pairs are ordered within each pair by putting the unlooped vertex first. Each of the three connected $(N_1,N_2)$ components must
contain exactly three such pairs. There are
\begin{equation}\label{n418:count}
                 \frac{9!}{(3!)^3\,3!}=280
\end{equation}
unordered partitions of the pairs into triples.

On one ordered triple the first root is $F\oplus F\oplus F$.
There are exactly six connected second-root matrices satisfying
the braid. They are obtained by permuting the three pairs in
\begin{equation}\label{n418:localB}
 B=\begin{pmatrix}
 0&0&1&0&0&0\\
 0&0&0&0&1&0\\
 1&0&1&0&0&0\\
 0&0&0&0&0&1\\
 0&1&0&0&1&0\\
 0&0&0&1&0&1
 \end{pmatrix}.
\end{equation}
For completeness, this six-element list is checked against every
possible second matching: the six vertices have $15$ perfect
matchings and $2^3$ choices of loop endpoints, giving exactly
$120$ matrices. Testing their braid and connectedness leaves precisely
these six. They are also the six pair relabellings of the
regular $S_3$ Hecke action.

For each partition in~\eqref{n418:count}, choose one of the six
matrices~\eqref{n418:localB} on each triple. This gives exactly
\[
                           280\cdot6^3=60\,480
\]
possible middle matrices. Every hypothetical $N_2$ occurs in this
list, because its connected components recover the partition and
its restricted matrices recover the three choices.

\begin{proposition}[Exact exhaustive calculation]\label{n418:finite}
None of these $60\,480$ matrices satisfies
$N_3N_2N_3=N_2N_3N_2$ with the fixed outer pair
\eqref{n418:outer}.
\end{proposition}
\begin{proof}
Enumerating the $120$ local matrices, $280$ partitions and
$6^3$ choices for a fixed partition gives the stated list.
For each triple the middle matrix satisfies the quadratic
relation and the first braid. Direct multiplication gives a
nonzero difference in the second braid in every case. All
entries of the factors are zero or one, so each entry of
a triple product is a sum of at most $18^2$ such terms.

Equivalently one can form the six local models from the
regular $S_3$ graph and count paths of length three. For each
of the $60\,480$ candidates the accompanying tables specify
two vertices and the unequal counts for the two alternating
words between them. This enumeration also verifies the first
braid independently.
\end{proof}

\subsubsection{Two obstructions from free modules}
For particular objects one can sometimes rule out a separable
multiplication more quickly. For $1+X_{12321}$ and $1+X_{2132}$
the free-module Gram matrices would be $I+R_{12321}$ and $I+R_{2132}$, where $R_u$ is right multiplication by $X_u$ in the regular Hecke basis. The first has rank $24$ and a characteristic factor
$(\lambda^2-\lambda-1)^5$; the second has rank $18$ and a factor
$(\lambda^2+\lambda-1)^3$. Both have negative eigenvalues.
For each matrix the accompanying calculations give an integer
vector of Gram value $-1$. These two tests concern the specified
objects. Theorem~\ref{n418:main} applies to every proposed
algebra with module rank eighteen.

\subsection{The rank-six associator obstruction for \texorpdfstring{$L(3,2)$}{L(3,2)}}\label{fc:n4ranksix}
In rank six the matching argument gives a possible based
module. Both outer roots act by the same matrix. Identifying
these matrices leaves an isomorphism between the two orders
of applying the outer roots, and this isomorphism has to be
compatible with both adjacent actions.

\subsubsection{The action on the simple labels}

\begin{theorem}\label{n4r6:main}
The four-slot vector
\[
                  L(3,2)=\one+(4)+2(2,2)+3\mathsf d
\]
cannot occur as the vector of the full centre of a connected separable algebra in $\mathcal F^-_3$. Equivalently, the indicated object of $Z(\mathcal F^-_3)$ admits no Lagrangian algebra structure. The obstruction comes from a mixed associativity equation for the three roots.
\end{theorem}

We use the associator of the marked three-root category.
The source coefficients are polynomials in a parameter $r$
satisfying
\begin{equation}\label{n4r6:field}
                         r^4+r^2=1.
\end{equation}
The positive branch is $r=\varphi^{-1/2}$. Its image under the embedding in Section~\ref{fc:scope} can be taken to be $i\sqrt\varphi$. Since the obstruction holds in the
quotient ring with arbitrary invertible gauge parameters, it holds
on both branches and does not require a unitary structure on a
hypothetical physical module category.

\begin{lemma}[Exponents for this vector]\label{n4r6:exponents}
If the asserted full centre existed, its module category would have
six simple objects. Its complexified Grothendieck module over the
Hecke algebra of $S_4$ would be
\[
                       (4)\oplus2(2,2)\oplus(1^4).
\]
Consequently the first and third root action matrices would be equal.
\end{lemma}
\begin{proof}
The pairing \eqref{eq:N4-module-rank} gives rank six.
Now \eqref{eq:rank-profile} forces $3p+f=2$, hence $p=0$ and $f=2$.
This gives the claimed decomposition.

In the trivial and sign representations the first and third Hecke
generators agree. They also agree in $(2,2)$: in its two standard
tableaux, the adjacent pairs $1,2$ and $3,4$ have the same row/column
status, so their seminormal diagonal matrices are identical. The
Hecke algebra is semisimple at the parameter, hence the two
generators agree on the whole module. The same is true for the
normalized root basis. Thus $N_3=N_1$.
\end{proof}

\subsubsection{Regularity of the adjacent restrictions}
The loop choices on a hexagon are constrained by the braid.
The resulting graph singles out the vertex corresponding to
the tensor unit. Its internal end determines the action as a
module category, including the module associator.

\begin{lemma}\label{n4r6:nimrep}
Every connected rank-six symmetric nonnegative integral pair
$N_1,N_2$ satisfying
\[
 N_i^2=I+N_i,\qquad N_1N_2N_1=N_2N_1N_2
\]
is the regular based module of the two-root Fibonacci--Hecke ring,
up to relabelling. In any realization there is a unique vertex whose internal end in the two-root category is $\one$. Every such module category is consequently the regular two-root
module category, including its associators.
\end{lemma}
\begin{proof}
By Lemma~\ref{n418:matchings} the graph is an alternating hexagon.
Write its successive vertices as $v_j$, with indices modulo six.
Let $d_j$ be the loop indicator at $v_j$ for the colour of the
edge to $v_{j+1}$. Comparing the braid entry from $v_j$ to
$v_{j+2}$ gives
\[
 d_{j+2}=1-d_{j-1}.
\]
Indeed the two paths must move along the indicated edges in order.
One stays at the last vertex, the other at the first. Thus opposite
indicators are complementary. The eight possible cyclic strings
are the six rotations of $000111$ and the two alternating strings.
The latter fail the braid. From a common lower vertex the two
three-step products have different coefficients at its first
neighbour, since a stationary middle step followed by another
stationary step is possible in only one of them.

There is therefore a unique lower vertex $m_0$, with two ascending
chains of length three meeting at the top. The words
$1,X_1,X_2,X_1X_2,X_2X_1,X_1X_2X_1$ applied to $m_0$ give
the six distinct vertices, each once. The loop rule is exactly
the regular descent rule. At $m_0$ the diagonal entries of these
six words are $(1,0,0,0,0,0)$, and every other vertex has a loop.

For an actual module category these diagonal entries are the
multiplicities of the simple objects in the internal end of that
vertex. That internal end is therefore the unit algebra. The functor
$X\mapsto X\cdot m_0$ from the two-root category is fully
faithful by internal-Hom adjunction and exhausts the six simples.
Its module constraints are the associator, so this is an
equivalence of module categories, not an inference of associators
from a based-ring match.
\end{proof}

Apply the lemma to a hypothetical module in
Lemma~\ref{n4r6:exponents}. It is connected under $N_1,N_2,N_3$;
since $N_3=N_1$, it is connected already under $N_1,N_2$.
Both adjacent restrictions are therefore equivalent to the regular two-root module category.
Use labels
\[
                        e,s,t,st,ts,o,
\]
where $s,t$ now denote the two simple reflections, acting by the matchings of roots $1,2$, and $o=sts=tst$ is the longest element. The outer root matchings have lower/upper pairs
$(e,s)$, $(t,st)$ and $(ts,o)$.

\subsubsection{Simultaneous choice of bases}
Fixing the regular action on the first two roots constrains
any subsequent change of bases on the second root. A change
permitted on that root must extend to a module automorphism
of the first pair. The telescoping of edge scalars along paths
will give precisely this extension.

\begin{lemma}\label{n4r6:normalization}
Any hypothetical action with these based-module data can be placed
in coordinates where both adjacent pairs are the standard
regular two-root action. In those coordinates the remaining distant
interchange has exactly three nonzero parameters $x,y,z$, one for
each outer two-point block, with matrices
\begin{equation}\label{n4r6:C}
 C_{\rm low}(u)=\begin{pmatrix}u^2&0\\0&u\end{pmatrix},\qquad
 C_{\rm high}(u)=\begin{pmatrix}
 r^2u^{-2}&0&ru^{-1}\\0&u&0\\ru^{-1}&0&-r^2
 \end{pmatrix}.
\end{equation}
Here $u=x,y,z$ on $(e,s),(t,st),(ts,o)$, respectively.
The parameters account for all changes of labels and bases
on the multiplicity spaces.
\end{lemma}
\begin{proof}
First identify the entire $1,2$ action with its regular
model using Lemma~\ref{n4r6:nimrep}. On each of the three two-point blocks of the first root identify the third root action with the regular Fibonacci action in \eqref{l10m:seed}. Each block
has unit internal end at its lower vertex, so this normalization is
an actual module equivalence.

The $2,3$ restriction is also regular. Its comparison with the
reference action has identity underlying label map: the unique
unit-return vertex is fixed, and its root translates determine
every remaining label. On a fixed one-colour regular block, any
label-preserving module constraint on the identity has the form
\[
 \gamma(\text{lower})=p,\qquad
 \gamma(\text{upper})=\operatorname{diag}(p^{-1},1),\quad p\ne0.
\]
Indeed the two quadratic projections give the product of the
moving coefficients equal to one and the stationary coefficient
equal to one. Thus the colour-$2$ part of the pair comparison is
specified by three edge scalars.

Because the colour-$2$ edges are a matching, choose scalars on the
six vertices whose ratios realize these three prescribed edge
scalars. More explicitly, write these vertex scalars as $s_v$ and
the already chosen pair comparison as $(\eta_2,\eta_3)$, choosing
the convention $\eta_2(v\to w)=s_w/s_v$. Define
\[
             \eta_1(v\to w)=s_w/s_v.
\]
For every word $a$ in colours $1,2$, the induced constraint on a
path $v=v_0\to v_1\to\cdots\to v_k=w$ is
\[
        (\eta_a)_{\text{path}}
              =\prod_{j=1}^k\frac{s_{v_j}}{s_{v_{j-1}}}
              =\frac{s_w}{s_v}.
\]
It is therefore scalar on the entire path space with these endpoints,
including every multiplicity space. Every morphism of the first two-root subcategory
$f:a\to b$ satisfies $\eta_b f=f\eta_a$ entry by entry. Thus
$(\eta_1,\eta_2)$ is one module automorphism of the whole already
fixed pair action. Apply the single generator gauge
$(\eta_1,\eta_2,\eta_3)$ to the hypothetical three-root action.
Its $1,2$ restriction stays fixed by the preceding equality, while
its $2,3$ restriction becomes the reference action by the defining
comparison equations for $(\eta_2,\eta_3)$. All quadratic splittings and
dualities remain in their prescribed coordinates. In particular no
second, independently chosen colour-$2$ identification is used.

The outer product acts separately on its three two-point components.
On each component the left Fibonacci module is regular.
Its module-endofunctor category is the tensor reverse of the
Fibonacci category, by evaluation at the lower vertex. The other
outer root has the moving edge from the lower vertex to the
upper one, with multiplicity one and no stationary term.
Its image in this endofunctor category is therefore the unique
nonunit simple. The resulting tensor functor matches the two
simples bijectively and is a tensor equivalence. For the Fibonacci generator $\tau$ a tensor autoequivalence fixing objects has tensorator entries $a,b$ on $\tau^2=\one+\tau$. The nonzero off-diagonal entries of $U$ in \eqref{n4p:U} force $a=b^2$, and the natural scalar $b$ on $\tau$
removes it. Thus the bimodule is the regular one.

Fixing the two individual Fibonacci actions leaves their relative
edge rescaling $u\in\C^\times$. To make this last exhaustion
explicit, let the two constraints of a bimodule comparison have
lower-edge coefficients $p,q$. Their upper-edge coefficients are
$p^{-1},q^{-1}$ and their stationary coefficients are one. The
common vertex coboundary with lower-edge coefficient $p$ removes
their common part, leaving $u=q/p$. If $\eta_{13},\eta_{31}$ are
the induced word constraints, the comparison equation is
\[
 C=\eta_{31}^{-1}C^{\rm reg}\eta_{13},\qquad
 C^{\rm reg}_{\rm low}=I_2,\quad
 C^{\rm reg}_{\rm high}
       =\begin{pmatrix}r^2&0&r\\0&1&0\\r&0&-r^2\end{pmatrix}.
\]
In the path orders of \eqref{n4r6:C}, the matrices of
$\eta_{13}$ at the two vertices are
$\operatorname{diag}(q/p,q)$ and
$\operatorname{diag}(p/q,p^{-1},1)$. Those of $\eta_{31}$ exchange
$p,q$. Substitution gives \eqref{n4r6:C}.
The moving-first path spaces have dimensions two and three, with
endpoint multiplicities one and two as displayed, so this calculation
includes the whole nontrivial matrix block. Both source roots act
within the same two-point component; no intertwiner can move its
endpoint to another component. This proves exhaustion of the three
parameters, without a unitarity assumption.
\end{proof}

\subsubsection{A coefficient of the mixed associativity equation}
We apply the comparison of Section~\ref{fc:l10module} in the
opposite direction. For an action that already exists, each
generator must intertwine the decompositions in the regular
category. We consider the braid on roots two and three with
a first-root action in the remaining word.

In the regular category on $S_4$ the elementary
interchange is
\[
                         U=\begin{pmatrix}r^2&r\\r&-r^2\end{pmatrix}.
\]
Let $F_i$ denote the hypothetical root functors on the six vertices and $e$ the common lower vertex. Put $T(e_w)=F_{r_w}(e)$ and form $\Theta_{u,w}$ using the reduced
words and quadratic splittings of Section~\ref{fc:l10module}.
In a module category these maps are the images of the source
decompositions, so
every source morphism must satisfy
\begin{equation}\label{n4r6:naturality}
 \Theta_{v,w}\widehat f_{T(w)}=T(f_w)\Theta_{u,w}.
\end{equation}
Formula~\eqref{r7:propagate} computes $f_w$ in the regular
category. The two adjacent restrictions fix the images of the
braids and their inverses in the chosen bases.

Take $f:232\to323$ and the source permutation $w=2341$, with
reduced word $123$. In the input word $232123$ choose the module
path
\[
                         (e,s,ts,o,o,o,o).
\]
On the output side choose the regular source path
\[
                    2341\to2431\to3421\to4321
\]
and the module path
\[
                         (e,s,ts,o,ts,ts,o).
\]
The output indexes row $2$ and the input column $6$ in the moving-first order, starting at zero.
All words here are reduced in the source. In particular $f_w=1$,
since every interchange on the path from the unit is between
one-dimensional blocks. The two paths to the chosen longest word
can be written as follows, with a single braid move at each step.
\[
\begin{aligned}
232123&\to231213\to231231\to213231\\
      &\to212321\to121321\to123121,\\
323123&\to321323\to321232\to312132\\
      &\to312312\to132312\to123212\to123121.
\end{aligned}
\]
In an action these paths compute the indicated maps, since the
reduced-word maps with unit component one are unique. Multiplying
the local blocks \eqref{r7:U} and \eqref{n4r6:C} along the paths
gives the following entries. The middle column of the table is the
selected column of the adjacent braid, and the last column is row $2$ of the comparison for $323$. The index $j$ runs over the intermediate paths supporting column $6$.
\[
\begin{array}{c|rr}
 j & \widehat f_{j,6} & (\Theta_{323,w})_{2,j}\\ \hline
 2&r&r^2y\\
 6&-r^2&ry
\end{array}
\qquad
 (\Theta_{232,w})_{2,6}=rxz .
\]
All other entries of the selected column vanish. The left side
of \eqref{n4r6:naturality} therefore gives $(r^2y)r+(ry)(-r^2)=0$.
The right side gives $rxz$, so the required equation is
\begin{equation}\label{n4r6:contradiction}
                           0=rxz.
\end{equation}
The coefficient $r$ is nonzero by \eqref{n4r6:field}, and $x,z$ are
invertible gauge parameters. Equation~\eqref{n4r6:contradiction} is
impossible.

This coefficient calculation is exact over
\[
       \Z[r,x^{\pm1},y^{\pm1},z^{\pm1}]/(r^4+r^2-1).
\]
The two $7\times7$ matrices and their selected paths are
given with the calculations of Section~\ref{fc:certificates}.
Lemma~\ref{n4r6:normalization} shows that every possible action
occurs among the choices of $x,y,z$ considered here. This proves
Theorem~\ref{n4r6:main}.
\subsection{Induction and restriction in five slots}\label{sec:five-restriction}
Induction from four slots produces seven modules of distinct
ranks. The same seven modules can be used as test objects.
By Lemma~\ref{n418:exponents}, pairing a proposed vector with
their full centres determines the sum of the full centres of
its four-slot constituents. A decomposition of that sum is
necessary. In some cases the resulting action on simple labels
gives a further obstruction. For $z(a,b,c,d)$ in \eqref{sl:n5} put $s=c+d$.

\begin{theorem}[Five-slot restrictions]\label{thm:five-restriction}
Of the $53$ vectors of \eqref{sl:n5}, seven are realized by
parabolic induction and twenty-seven are impossible. More precisely,
the following table gives disjoint sets of conclusions. The last
column counts vectors, retaining the ordered pair $(c,d)$.
\[
\begin{array}{llr}
\text{conclusion}&\text{parameters}&\text{count}\\ \hline
\text{realized}&s=0,\ (a,b)\notin\{(0,1),(0,3)\}&7\\
\text{excluded}&a=0,\ b=0,\ s>0&14\\
\text{excluded}&a=0,\ b\text{ odd}&11\\
\text{excluded}&a=0,\ b=2,\ s=1&2\\
\text{undecided here}&a=0,\ b=2,\ s=2&3\\
\text{undecided here}&a>0,\ s>0&16
\end{array}
\]
\end{theorem}
\begin{proof}
For $S_4\subset S_5$ the proof of \eqref{n4p:rank} applies with
index five. Inducing the seven four-slot modules gives
\[
\begin{array}{c|rrrrrrr}
\text{rank in four slots}&2&4&8&10&12&16&24\\
\text{rank in five slots}&10&20&40&50&60&80&120\\
(a,b)&(2,1)&(1,2)&(2,0)&(1,1)&(0,2)&(1,0)&(0,0).
\end{array}
\]
Indeed $\rk\mathcal M=120-40a-30b-24s$ is divisible by five
only if $s=0$ since $0\le s\le4$. The ranks then determine
$(a,b)$ uniquely in \eqref{sl:ineq}.

Suppose a module with vector $z(a,b,c,d)$ exists. Restrict it to the roots $1,2,3$ or $2,3,4$. In the order $(4),(3,1),(2,2),(2,1,1),(1^4),\mathsf b,\mathsf d$ of Lemma~\ref{r7:Llist} the sum of the constituent full-centre vectors has the form
\[
 (\alpha,\beta,\gamma,\beta,\alpha,2\alpha-\gamma,
                    \alpha+\gamma-\beta).
\]
Here $\alpha$ counts indecomposable summands, and $\beta,\gamma$ are their total multiplicities at the zero record for $(3,1)$ and $(2,2)$, respectively.
For each realized four-slot vector comparison of the ranks in the preceding table gives $z(2-f',d',0,0)$ for the induction of
$L(d',f')$. Pairing against the three vectors
$L(0,2),L(0,0),L(1,0)$ in Lemma~\ref{n418:exponents} gives
\[
 \alpha=5-a-b-s,\qquad
 \beta=3\alpha-2a-b,\qquad \gamma=2\alpha-2a .
\]
Indeed the three vectors are independent and span the
four-slot fixed space. In this order the pairings
on the four-slot side are
$2\alpha+6\beta+2\gamma$, $6\alpha+2\beta-2\gamma$
and $7\alpha-\beta-\gamma$.
In particular the last two coordinates of the restriction
are $2a,b$.

Suppose $a=0$. Each summand must then have $f'=2$.
By Theorem~\ref{thm:N4-full-centres} the only possibilities
are $L(0,2)$ and $L(2,2)$, of ranks $24$ and $12$.
Thus $b$ is twice the number of rank-twelve summands and
odd $b$ is excluded.
Every adjacent pair acts by regular hexagons. Indeed in a
summand of rank $24$ or $12$, equation~\eqref{eq:rank-profile}
bounds $p$ by $3$ or $1$, respectively. The number of
components for an adjacent pair is $1+p$ by the one-box rule.
As each has at most six vertices by Lemma~\ref{n418:matchings},
all must have six. Lemma~\ref{n4r6:nimrep} identifies their
action.
The two consecutive parabolics cover all adjacent pairs.
As in the rank-eighteen argument the matching permutations give
a transitive $S_5$-action. For $b=2$ and $s=1$ the rank is $36$,
which does not divide $120$.

Finally suppose $a=b=0$. In each of the two four-slot restrictions every component
has $24$ vertices. On each component the three matchings give a
transitive $S_4$-action, necessarily free since $|S_4|=24$.
This forces every distant pair to consist of product squares,
including the pair of end roots. Indeed all
pairs of disjoint transpositions are conjugate in $S_5$, and
$\sigma_1\sigma_3$ has no fixed vertex by regularity. Thus
$\sigma_1\sigma_4$ has none either.

It remains to show that these squares and hexagons make the action free. Take the common positive
dimension vector obtained from the positive regular element,
and scale its minimum entry to one. The height of a vertex
is the logarithm to base $\varphi$ of the corresponding entry.
Each edge changes height by one by the two by two root matrix.
On every two-colour component the heights are ordinary Coxeter
lengths up to translation, by the product-square and hexagon
descriptions. From any vertex descend until no descent remains, multiplying
the reflections in their order of action on the left.
The endpoint and the product in $S_5$ of the descending word
are independent of the choices. Indeed, two possible first steps
are the two descents from the top of a square or hexagon.
Following either to its bottom gives the same product by the
Coxeter relation, and induction on height completes the argument.
Adjacent vertices therefore have the same bottom, so connectedness
gives one common bottom. Write $p_v$ for the descending
product at a vertex $v$. For a descent $v\to\sigma_i v$
we have $p_v=p_{\sigma_i v}s_i$, where $s_i$ is the simple
reflection. Thus $p_{\sigma_i v}^{-1}=s_i p_v^{-1}$, and
the same equation holds on traversing the edge upwards.
The map $v\mapsto p_v^{-1}$ is equivariant for the left regular
action of $S_5$. It follows that the action on the vertices is
free. Transitivity now gives rank $120$, so $s=0$.

For a given $s$ there are $s+1$ ordered pairs $(c,d)$.
Summing over \eqref{sl:ineq} gives the last column.
\end{proof}
\Needspace{14\baselineskip}
\section{Tables and finite calculations}\label{main:C8}
For $V_{3,3}$ the centralizer of the currents has rank ten.
For $V_{3,4}$ it has rank eighteen. In both cases the modular
matrices can be compared with those of other categories in the
same rank. The comparison depends on the embedding of the
cyclotomic field, and the identification of labels need not
be unique even after the embedding is fixed.

The dimension equations and the fixed-vector calculations
below give other comparisons in small rank. Each concerns a
specified part of the categorical data. For example, the
six vectors at $V_{3,6}$ solve the modular equations, while
the construction in Section~\ref{detail:mass-four-fusion}
starts with a particular Lagrangian subgroup.

\subsection{Comparison with the Anyon Atlas}\label{sec:anyon-atlas}\label{sec:atlas}
The Anyon Atlas \cite{BCPT,BCPTZ,AtlasDB} listed $175\,985$ records on 4 December 2026, including $169\,011$ bosonic records in ranks $1$--$42$ and $6\,974$ fermionic records in ranks $2$--$26$. At both $(N,k)=(3,3)$ and $(3,4)$, the centralizer of the simple currents has an exact catalogue match at its given embedding of the cyclotomic field. The matches are B10-00111 and B18-01908, respectively.

For $(N,k)=(3,3),(3,4),(4,3),(3,6)$ we have $\gcd(N,M)=1$, so the current group gives a nondegenerate pointed factor. Denote its centralizer by $\mathcal K$. Restrict the grafted matrices to the neutral-current labels, divide every $S$-entry by the vacuum entry, and take the ribbon twists $T_{ii}/T_{00}$. In the table $a$ acts \emph{on the Atlas record} by $\sigma_a(e^{2\pi ix})=e^{2\pi iax}$. The column headed $a$ lists all exponents modulo the conductor producing a match. Each exponent in that column gives exactly eight vacuum-preserving bijections of labels.
\begin{center}\small
\begin{tabular}{ccclcl}
\toprule
$(N,k)$&Bulk rank&$\operatorname{rk}\mathcal K$&Atlas record&Conductor&$a$\\\midrule
$(3,3)$&30&10&B10-00111&20&$1,9,11,19$\\
&&&B10-00112&20&$3,7,13,17$\\
$(3,4)$&54&18&B18-01906&60&$11,23,47,59$\\
&&&B18-01907&60&$17,29,41,53$\\
&&&B18-01908&60&$1,13,37,49$\\
&&&B18-01909&60&$7,19,31,43$\\
\bottomrule\end{tabular}\end{center}

\paragraph*{Exact comparison.}
For each $w$ contract two rows of the integer stabilizer-character matrix of Section~\ref{sec:modular} against $\exp(-2\pi i(x,K_w y))$ on $D_w$, and multiply by $\sqrt{|D_e|/|D_w|}/|C_W(w)|$. The common factor $\sqrt{|D_e|}$ cancels in the normalization. In identity, transposition and three-cycle order the square-root ratios are $(1,1/\sqrt5,1/4)$ at $(3,3)$ and $(1,1/\sqrt3,2/5)$ at $(3,4)$. The neutral phases and matrix coefficients lie in $\Q[z]/(\Phi_{20})$ and $\Q[z]/(\Phi_{60})$, respectively. For each unit $a$ modulo the conductor the checker reduces every exact Atlas expression in the same field. A partial permutation must preserve the twist, vacuum row, diagonal entry and all entries between labels already assigned. Exhausting these choices and verifying every entry of each completed permutation gives the table. Any two identifications for one exponent differ by an automorphism of the modular data. The resulting Verlinde coefficients agree. The programs, computed permutations and checksums are in \path{checks/dec04/atlas/} of \cite{FlohrChecks}. The offline test checks the permutations and checksums using the Flohr matrices. The independent comparison and the dimension searches below use the public catalogue \cite{AtlasDB}.

\paragraph*{Which records occur.}
At $(3,3)$ the Frobenius--Perron dimension is $720+320\sqrt5$ and the twist order is $20$. The interval of Frobenius--Perron dimensions $[1435,1436]$ contains four records. B10-00189 and B10-00190 have twist order $10$. Of the two in the table only B10-00112 has all categorical dimensions positive. The Atlas gives its realization as $Z(2D2)$. Section~\ref{sec:V33} compares the Grossman--Izumi matrices independently.

At $(3,4)$ the Frobenius--Perron dimension is $15600+9000\sqrt3$ and the twist order is $60$. The four rank-eighteen records in the table lie in the same Atlas Galois orbit. B18-01907 and B18-01909 have positive dimensions. The other two have global categorical dimension $15600-9000\sqrt3$. All four are marked prime and lack a listed realization. Theorems~\ref{thm:thirty-characters} and~\ref{thm:fifty-four} identify the labelled VOA modular data at the two levels. The separate pivotal comparison with the rank-twelve boundary $\mathcal N$ at $(3,4)$ is stated in Proposition~\ref{prop:N3k4}.

At $(4,3)$ and $(3,6)$ the bulk ranks are $116$ and $120$,
and the Frobenius--Perron dimensions of the centralizers are $1159188.8197\ldots$ and
$1241824.3224\ldots$. Checking all $772$ bosonic records at rank
$29$ and all $16\,502$ at rank $40$ gives no entries in the
respective closed dimension windows $[1159188,1159190]$ and
$[1241823,1241826]$. Catalogue coverage is incomplete at these ranks.

\subsection{Dimension equations for subgroups of orders two and three}
For three slots put $P=P_{S_3}(t)$, the Frobenius--Perron index of the lattice extension. All dimensions here are Frobenius--Perron dimensions. The full boundary has dimension $3M^2P$, of which the lattice charges account for $3M^2$. Consider the dimension equations obtained by retaining, besides the identity, only permutations in a subgroup of $S_3$ of order two or three. A transposition has charge stabilizer of order $M$, a three-cycle one of order $M^2$. Thus the proposed extra orbits have sizes $3M$ or $3$, respectively. Denote the dimensions on them by $d$ or $d_1,d_2$. The following test imposes the product and total dimension equations and, in the second case, the indicated integral decomposition of $P$.
\begin{proposition}[A finite test of alternative dimension data]
\label{prop:N3dimension-calibration}
Put $P=P_{S_3}(t)$. The order-two necessary equations
\[
 d^2=M+cd,\qquad 3M^2+3Md^2=3M^2P,
 \qquad c\in\Z_{\ge0},\ d>0
\]
have no solution. For $3\le M\le9$, the order-three equations
\[
 d_i^2=M^2+a_i d_1+b_i d_2,\qquad
 d_1^2+d_2^2=M^2(P-1),\qquad
 P=3+n_1d_1+n_2d_2,
\]
with nonnegative integral coefficients and algebraic integers
$d_1\ge d_2\ge M$, have only the dimension pair
$(d_1,d_2)=(6t,6t-3)$ at $M=3$.
These are tests of necessary dimension data for the smaller
subgroup alternatives; they assert neither a classification of
supported modular commutants nor a categorification.
\end{proposition}
\begin{proof}
Put $P=P_{S_3}(t)=(M+3)^2t-(M+3)$.

\emph{Order two.} The equations $d^2=M+cd$ and $3M^2+3Md^2=3M^2P$ give $cd=M(P-2)$ and $c^2(P-1)=M(P-2)^2$.  Comparing the coefficients of $1$ and $t$, with $t^2=(M+2)t-1$, gives $c^2=M(M^3+8M^2+19M+8)$ and $c^2=M(M+1)(M^2+7M+14)$, which differ by $2M(M+3)$.

\emph{Order three.} We give an exact finite exclusion for $3\le M\le9$. Set $S=P-3$, $R=M^2(P-1)$, $K=\Q(t)$ and $B=n_1^2+n_2^2>0$. The last two equations give
\[
 (d_1,d_2)=B^{-1}\bigl(S(n_1,n_2)\ \pm\sqrt{BR-S^2}\,(-n_2,n_1)\bigr).
\]
If $n_1n_2>0$ and the displayed square root is outside $K$, comparison of its coefficient in the equation for $d_1^2$ gives $-2Sn_1n_2/B=-a_1n_2+b_1n_1$, an impossibility since $S\notin\Q$. If just $n_j>0$, then $d_j=S/n_j$. If the other dimension is outside $K$, its coefficient in the equation for $d_j^2$ vanishes. Thus $d_j^2=M^2+c d_j$ for an integer $c$ and $n_j^2=-\operatorname{Norm}_{K/\Q}(S)/M^2$. In increasing order of $M$, these seven values are
\[
 27,\quad 439/16,\quad711/25,\quad119/4,\quad1531/49,\quad2103/64,\quad311/9.
\]
None is the square of an integer. Every solution of the full system therefore has $d_1,d_2\in\mathcal O_K$, by the assumed algebraic integrality of the candidate dimensions.

To bound the enumeration let $D$ be the square-free part of $M(M+4)$
and put $H=M(M+3)(\lfloor\sqrt{M+2}\rfloor+1)$. For either candidate $d=d_i$ write $2d=u+v\sqrt D$ with $u,v\in\Z$. Then the sum-of-squares equation gives $|d|\le\sqrt R<H$
in each real embedding, with $R$ taken in that embedding. Thus
\[
  |u|\le 2H,\qquad Dv^2\le4H^2,\qquad u^2-Dv^2\equiv0\pmod4 .
\]
Among the integral pairs in these bounds we retain those for which
$d\ge M$ in the positive embedding and $d^2\le R$ in both.
Indexing by $4d^2=(u^2+Dv^2)+2uv\sqrt D$ pairs each entry with
the entries at $4R-4d^2$. We count each unordered pair once.

For each $x=d_i^2-M^2$ and for $x=S$ we seek
$a,b\in\Z_{\ge0}$ with $ad_1+bd_2=x$. Comparison of the
coefficients of $1,\sqrt D$ determines $a,b$ unless the two
columns are proportional. In that case it suffices to test
$b=(x-ad_1)/d_2$ for the integers $0\le a\le x/d_1$ in the
positive embedding. All sign tests use only signs of integers
and comparisons of their squares.
\[
\begin{array}{c|rrrrrrr}
 M&3&4&5&6&7&8&9\\\hline
 \text{candidate dimensions}&32&113&256&120&160&413&773\\
 \text{unordered pairs summing in squares to }R&1&2&6&0&0&2&1\\
 \text{also passing both product tests}&1&0&1&0&0&1&0\\
 \text{also passing }S&1&0&0&0&0&0&0
\end{array}
\]
The surviving pair at $M=3$ is $(6t,6t-3)$ with $(a_1,b_1)=(15,15)$, $(a_2,b_2)=(12,12)$ and $(n_1,n_2)=(3,3)$. These necessary dimension equations therefore leave this single pair; they do not construct a category realizing it.
\end{proof}

\subsection{The modular equations at two square masses}\label{fc:other}
The square masses in the examples $(n,k)=(2,11),(3,6)$
are $9$ and $4$. In each case $\gcd(n,M)=1$. The Fourier
formula of Section~\ref{fc:fourier} applies with
$B_w=M+2-w-w^{-1}$. The scalar from the translation by $\rho$
is now $\e(-M\rho^2)/\sqrt n$ and cancels against the pointed
factor. The two resulting fixed spaces have different dimensions.

\begin{theorem}\label{sl:other}
At $(n,k)=(2,11)$ the neutral category has rank $12$, with three
twist-one labels and a one-dimensional fixed space. Its unique
Lagrangian vector is $(1,1,2)$. The first two labels are the zero
record with partitions $(2),(1,1)$; the third has fixed states
$(1/3,1/3),(2/3,2/3)$.

At $(n,k)=(3,6)$ the neutral category has rank $40$, with nine
twist-one labels and a three-dimensional fixed space. In the exact
certificate order its complete list is
\[
 (1,2-a-b,1,3-a-b,3-a-b,b,a,a,b),
 \qquad a,b\in\Z_{\ge0},\quad a+b\le2.
\]
There are six vectors. The first three labels are the zero-record
partitions $(3),(2,1),(1^3)$; the next two have fixed states
$0,1/2,1/2$ with partitions $(2),(1,1)$, respectively, on the repeated state. The
remaining four records are the forward and reverse cycles on
$\{1,2,4\}/7$ and $\{3,5,6\}/7$, in that order.
\end{theorem}
\begin{proof}
We determine the ranks by reduction modulo a prime and exhibit
rational solutions of the complementary dimension. This is the
same argument as in Section~\ref{fc:vectors}.
For $(2,11)$ the neutral group orders are $9,13$; conductor $117$
and denominator $78$ suffice. A rank-two minor reduces to $525$
modulo $937$ under $\zeta_{117}\mapsto833$. The rational kernel
is generated by $(1/2,1/2,1)$, which gives the claimed normalized
vector.

For $(3,6)$ the group orders are $16,32,49$; conductor $112$ and
denominator $336$ suffice. A rank-six minor reduces to $56$
modulo $113$ under $\zeta_{112}\mapsto3$. Exact row reduction
gives the displayed two-parameter affine family. Its nonnegative
polytope is the triangle with vertices $(0,0),(2,0),(0,2)$, hence
contains exactly the six listed integral points. All Fourier
reductions, twists, kernel equations and minors are exact.
The twist exponents themselves are recorded as rational numbers;
the Fourier conductor need not contain every twist root.
\end{proof}

\subsection{Reproduction of the finite calculations}\label{fc:certificates}
The accompanying programs evaluate the Fourier sums, the
decompositions of free modules and the equations on multiplicity
spaces. The file \path{Verification_Index.csv} in \cite{FlohrChecks} lists files, origins and checksums.
Its line references are to v1. The named programs under \path{verification/} are
reconstructions sharing calculation code. The command \texttt{python3 reproduce.py --list}
lists their calculations and principal outputs. The command
\texttt{python3 reproduce.py} runs the common calculations from
the root of the supplement. Paths beginning with \path{CHECKS/}
are relative to \path{verification/}. An output listed by
filename is in the same directory as its program.

\paragraph*{Lattice and charge calculations.}
The Gram matrix $B_+$ of the unimodular overlattice and the integral inclusion matrix $D$ are obtained from
\path{checks/support/lattices/overlattice.py}. The subgroup
and cochain calculations are in \path{checks/nov28/certificates/}.
In that directory \path{charged_hecke/stable_boundary.py} computes charged multiplication before condensation and \path{metabolic_corner.py} computes it afterwards. The shared-prime example uses \path{ramified_nine.py}.
The programs \path{even_marking_probe.py},
\path{lattice_corner.py} and \path{binary_code_corner.py}
give the lifts, the subgroup cochains and the seven-coordinate
example. In this example the program checks braided commutativity
and associativity of the algebra cochain on all pairs and triples.
It verifies \eqref{eq:subgroup-cochain:torsors} for every pair on
each intersection for all $5\,040$ permutations. It also evaluates
$100$ products in the basis \eqref{eq:subgroup-cochain:basis}
and checks associativity on $50$ triples of basis elements.

For the $54$ characters of Theorem~\ref{thm:fifty-four}, \path{checks/dec04/physical54.py} forms the induction Gram matrix, tests its three kernel vectors, counts the orbits of off-diagonal principal pairs and checks the Fourier identities
coefficient by coefficient.

\paragraph*{Fourier columns and module ranks.}
The programs \path{checks/verify_mass_one.py} and
\path{checks/verify_other_masses.py} compute the vector lists.
The program \path{check_C.py} compares them at mass one with
the cycle calculation and evaluates the $7\cdot53$ pairings
in Theorem~\ref{thm:five-restriction}.
The table \path{c-results/Five_slots.csv} gives the
multiplicities, both ranks and the possible four-slot
decompositions. The same program checks the orbit polynomials,
the indicators in rank $116$ and the index in
Proposition~\ref{prop:D4rankten}.
The dimension enumeration is in \path{checks/verify_supplement.py}.

\paragraph*{The two rank-seven rings.}
For $R_7$ the $21$ regular interchange matrices are given by
\path{CHECKS/stream_B/R7_regular_path_basis.py}. The arithmetic
of the multiplication table is computed by
\path{CHECKS/stream_A/verify_R7_arithmetic_invariants.py}.
Its output \path{R7_arithmetic_invariants_exact.json} includes
the power basis, the trace form, the codegrees and the minimal
polynomials of the quotients.

The scripts
\path{CHECKS/stream_A/certify_L10_counterexample.py} and
\path{CHECKS/stream_A/certify_L10_R7_indicators.py}
write the complete integer tables, all linear parameters, the
central-idempotent reconstruction and the indicator polynomials.
They check all $2\cdot7^4$ associativity identities and the $420$ exact inequalities for $R_7$.
The input to the ring reconstruction consists of the seven
twist-one Fourier columns. The calculation first derives both
multiplication tables from the linear constraints, then compares
them with the tables obtained from the displayed matrices.
The proof of Theorem~\ref{l10:correction} is also independently
checkable from the two displayed integer matrices.
The adjacent module calculation is reproduced by
\path{CHECKS/stream_A/verify_L10_adjacent_pair_algebra.py};
its output records all $640$ full coefficient comparisons and
the free-module Gram matrix.
The rank-four calculation is reproduced by
\path{CHECKS/stream_A/verify_N3_rank4_module_algebra.py},
including its $48$ coefficient identities and complete
free-module Gram factorization.

\paragraph*{The equations for an action.}
The programs \path{checks/verify_algebras.py} and
\path{checks/verify_modules.py} give the multiplications and
the free modules. For the three-root actions,
\path{checks/verify_actions.py} and \path{checks/verify_action_replay.py}
evaluate the two sides of \eqref{l10m:finiteeq}. One evaluation
reduces products of basis monomials. The other multiplies
polynomials before reduction and constructs the source maps
with the opposite order of interchanges using \path{checks/verify_source.py}. For the two-object
action the $312$ orthogonal propagation matrices and $216$
source components agree. The four-object action can also be
checked with the conjugate phase. The file
\path{checks/module_actions.json.gz} contains both sides with a
hash for each equation. Path indices begin at zero and omitted
entries vanish. The maxima $391$ and $6$ refer to the reduced
sides of the equations.

\paragraph*{The obstructions.}
The programs \path{checks/verify_four_slots.py} and
\path{checks/verify_sparse.py} compare the second braid
on all $60\,480$ candidates. The first unequal entries are
in \path{checks/rank18_witnesses.csv.gz}. In rank six
\path{checks/verify_gauge.py} obtains $C(q/p)$ from the two
edge scalars and verifies its inverse. The calculation in
\path{checks/verify_mixed.py} gives the two Laurent matrices
of the mixed relation, including the paths and entries used
in \eqref{n4r6:contradiction}. The exhaustiveness of the
choice of bases is proved in Lemma~\ref{n4r6:normalization}.

\begingroup\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.295\textwidth}>{\raggedright\arraybackslash}p{0.68\textwidth}@{}}
\toprule
\textit{Calculation} & \textit{Program and output files}\\\midrule\endhead
Mass-one $n=2,3,5$ vectors &
\path{CHECKS/stream_B/verify_small_Lagrangian_vectors_exact.py}\newline
\path{Lagrangian_N2_N3_N5_exact.json}\\[3pt]
The two additional masses &
\path{CHECKS/stream_B/verify_other_Lagrangian_vectors_exact.py}\newline
\path{other_Lagrangian_vectors_exact.json}\\[3pt]
Two-root rank-four ring &
\path{CHECKS/stream_B/verify_N3_rank_four_ring_exact.py}\newline
\path{N3_rank_four_ring_exact.json}\\[3pt]
Two-root algebra identities &
\path{CHECKS/stream_B/audit_N3_algebras_arbitrary_precision.py}\newline
\path{N3_algebras_arbitrary_precision_audit.json}\\[3pt]
The $R_7$ algebra &
\path{CHECKS/stream_B/verify_R7_separable_algebra.py}\newline
\path{R7_separable_algebra_exact.json}\\[3pt]
Rank-ten module &
\path{CHECKS/stream_B/verify_R7_actual_module.py}\newline
\path{R7_actual_module_exact.json}\\[3pt]
Four-slot exact Fourier columns &
\path{CHECKS/stream_B/verify_R7_center_exact.py}\newline
\path{R7_center_exact.json}\\[3pt]
Unique $R_7$ Gram factor and ring &
\path{CHECKS/stream_C/verify_R7_unique_Gram_factorization.py}\newline
\path{R7_unique_Gram_factorization_exact.json}\\[3pt]
Three-root $L(1,0)$ module &
\path{CHECKS/stream_A/verify_L10_full_module.py}\newline
\path{L10_full_module_exact.json}\newline
\path{L10_full_module_exact_matrices.json.gz}\\[3pt]
Regular source components &
\path{CHECKS/stream_B/audit_L10_source_components.py}\newline
\path{L10_source_components_independent_audit.json}\\[3pt]
Outer interchange at $h=1$ &
\path{CHECKS/stream_A/audit_L10_raw_outer_gauge.py}\newline
\path{L10_raw_outer_gauge.json}\\[3pt]
Rank-four three-root action &
\path{CHECKS/stream_A/verify_N4_rank4_full_module.py}\newline
\path{N4_rank4_full_module_exact.json}\newline
\path{N4_rank4_full_module_exact_matrices.json.gz}\\[3pt]
Rank-eighteen matchings &
\path{CHECKS/stream_B/verify_N4_rank18_nimrep.py}\newline
\path{N4_rank18_nimrep_exact.json}\\[3pt]
Rank-eighteen path counts &
\path{CHECKS/stream_B/audit_N4_rank18_nimrep_sparse.py}\newline
\path{N4_rank18_nimrep_sparse_audit.json}\newline
\path{N4_rank18_nimrep_sparse_witnesses.json.gz}\\[3pt]
Two Gram obstructions &
\path{CHECKS/stream_B/verify_N4_small_algebra_Gram_obstructions.py}\newline
\path{N4_small_algebra_Gram_obstructions_exact.json}\\[3pt]
Rank-six matchings &
\path{CHECKS/stream_A/verify_N4_rank6_nimrep.py}\newline
\path{N4_rank6_nimrep_exact.json}\\[3pt]
Rank-six mixed equation &
\path{CHECKS/stream_A/verify_N4_rank6_mixed_obstruction.py}\newline
\path{N4_rank6_mixed_obstruction_exact.json}\\[3pt]
Changes of bases &
\path{CHECKS/stream_B/audit_N4_rank6_gauge.py}\newline
\path{N4_rank6_gauge.json}\\[3pt]
\bottomrule
\end{longtable}
\endgroup

For the two algebras of Section~\ref{fc:two} and the algebra with dual ring $R_7$, the independent calculations in the table start from the coefficients at the unit. They change the order of the mixed interchanges and recompute the two contractions in each associativity and Frobenius equation. In order of module ranks $2,4,10$, the three comparisons give $320+320$, $24+24$ and $173+173$ equalities. The Hecke recursion gives free-module Gram matrices of ranks $2$, $4$ and $10$, respectively.

\Needspace{21\baselineskip}
\subsection{Concluding remarks}
The conformal lattice inclusion of Part~I gives both the
pointed category of local modules and the tensor category of
all boundary modules. Part~II recovers $\Rep(V_{N,k})$ as the centralizer of the reverse local category in the Drinfeld centre of the boundary. The quadratic form on the local charges decides
the centre question. The representation category is itself
a centre precisely when $N$ is an odd square. More generally
the anisotropic part of the lattice discriminant form measures
the least Frobenius--Perron dimension of a fusion category whose centre contains $\Rep(V_{N,k})$.

For an individual full centre the associator is essential.
At mass one in four slots the rank-six example satisfies the
relations on simple labels, yet one mixed associativity
equation rules it out. Conversely, the two actions in
Proposition~\ref{l10m:twophases} have the same multiplicity
vector and are inequivalent over the fixed source. Determining
which objects admit a multiplication and classifying those
multiplications are therefore distinct problems.

In five slots induction and restriction leave nineteen
multiplicity vectors undecided. It remains to determine which
of them occur, and, even for the realized vectors, to classify
the algebra structures up to isomorphism.

\clearpage
\phantomsection
\end{document}